\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage{enumitem,booktabs,array,graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{needspace,thmtools,thm-restate}
\usepackage{xurl}
\definecolor{deepblue}{RGB}{25,62,99}
\definecolor{deepgreen}{RGB}{16,92,75}
\definecolor{deepred}{RGB}{118,39,34}
\usepackage[unicode,hypertexnames=false,colorlinks,linkcolor=deepred,citecolor=deepgreen,
  urlcolor=deepblue,linktocpage,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1,depth=2}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[2]
\setlist{leftmargin=2em}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\crefname{claim}{Claim}{Claims}
\crefname{observation}{Observation}{Observations}
\numberwithin{equation}{section}
\newcommand{\roomforstatement}{\par\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\roomforstatement}
\AddToHook{env/lemma/before}{\roomforstatement}
\AddToHook{env/proposition/before}{\roomforstatement}
\AddToHook{env/corollary/before}{\roomforstatement}
\AddToHook{env/definition/before}{\roomforstatement}
\AddToHook{env/claim/before}{\roomforstatement}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\diag}{diag}

\newcommand{\tor}{\mathrm{tor}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\gbar}{\overline{\Q}}
\newcommand{\gh}{\widehat h}
\newcommand{\gE}{\mathbb{E}}
\newcommand{\gP}{\mathbb{P}}
\DeclareMathOperator{\gStab}{Stab}

\DeclareMathOperator{\gLip}{Lip}
\DeclareMathOperator{\gPic}{Pic}
\DeclareMathOperator{\gDiv}{Div}

\newcommand{\gR}{\widehat{\Z}}

\hypersetup{pdftitle={Integral division points on semiabelian varieties},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={Diophantine geometry and the Grant--Ih conjecture},
  pdfkeywords={semiabelian variety, integral point, division group, logarithmic equidistribution}}
\title{Integral division points on semiabelian varieties}
\author{Kun He\thanks{Renmin University of China.
  \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}}
  \and Wenjie Jian\thanks{Beijing Institute of Technology.
  \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
Let $G$ be a semiabelian variety over a number field and let $\Gamma$
consist of all division points of a finitely generated group of
geometric points. We study which effective divisors can be avoided
on reduction by a Zariski dense subset of $\Gamma$ outside finitely
many places. We prove the non-density conjecture of Grant and Ih.
Density requires a single translation by an element of $\Gamma$
that makes every geometric component a torsion coset. Conversely,
in that case a fixed enlargement of the set of places suffices for
density. We control logarithmic singularities on Galois orbits by
a tail estimate that retains the original height under passage to
quotients. Its finite-place input is a separation theorem for
division points in a fixed local field. We prove it by comparing
two filtrations on polynomial spaces and evaluating them on a
common affine set of division markings.
\end{abstract}

\medskip
\begin{center}
\begin{minipage}{0.86\textwidth}\small
\textbf{Revision note.} The earlier manuscript was withdrawn.
This version replaces the orbital estimates and the construction
of simultaneous local comparisons. The statements and proofs here
are independent of the withdrawn text. The paper uses the December
2026 preprints on arithmetic tensor geometry specified in the
references. A statement on the use of AI appears at the end.
\end{minipage}
\end{center}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\section{Integral points in a division group}\label{sec:intro}

Consider the two fibers $X=2$ and $Y=3$ in the two-dimensional
torus. Translation by $(2,3)$ carries the coordinate subtori onto
them. If the allowed points are obtained by dividing integral combinations of
$(2,3)$ and $(3,1)$, many of them can avoid both fibers on reduction outside
a fixed set of primes. Replace the two fibers by $X=2$ and $X=3$.
Each fiber separately still has a translating point in the same
division group. Their ratio $3/2$ has infinite order, however, so
no single translation makes both fibers torsion cosets. This
compatibility condition occurs even before one asks what happens
for a divisor which is not a union of cosets.

Let $k$ be a number field, $\bar k$ an algebraic closure and $S$ a
finite set of places containing the archimedean ones. Let $G/k$ be a
semiabelian variety, an extension of an abelian variety by a torus.
For any finitely generated subgroup $\Gamma_0\le G(\bar k)$ put
\[
       \Gamma=\{P\in G(\bar k): [n]P\in\Gamma_0
                             \text{ for some integer }n>1\}.
\]
This is the entire division group. It contains all the torsion and
does not depend on whether $n=1$ is allowed.

For a nonzero effective divisor $D$ on $G$, write
$D_{\bar k}=\sum_{i=1}^r m_iD_i$ with distinct geometric prime
components and $m_i>0$. Fix a completion $G\hookrightarrow\bar G$
and any fixed integral model $\mathcal X$ of the completion. Put
\[
          T_D=\overline{\supp D}\ \cup\ (\bar G\setminus G).
\]
A geometric point is \emph{integral relative to $D$ outside $S$}
if its closure misses the closure of $T_D$ over the ring of
$S$-integers. Thus the point avoids the support generically and,
on passage to a finite field of definition, the test is at every
place over every finite place outside $S$. For data over $\bar k$
we use a field defining them and the pulled back model. Write
$I_S(D,\Gamma)$ for the set of such points in $\Gamma$.

\begin{theorem}\label{thm:main}
With the data above, if $I_S(D,\Gamma)$ is Zariski dense in
$G_{\bar k}$, there is a point $Q\in\Gamma$ such that for
\emph{every} $i$ there are a semiabelian subvariety
$B_i\subset G_{\bar k}$ and a torsion point $t_i$ with
\begin{equation}\label{eq:cosets}
                         D_i=Q+t_i+B_i .
\end{equation}
Conversely, if \eqref{eq:cosets} holds with a common $Q$, there
is a finite $S_0\supseteq S$ on $k$, for the given model, such that
$I_{S_0}(D,\Gamma)$ is Zariski dense.
\end{theorem}

The forward implication is Conjecture~1.1 of Grant and Ih
\cite[pp.~2011--2012]{GI}, in contrapositive form. Their translation
preserves multiplicities, which do not affect avoidance. The
converse allows one enlargement of $S$ for all points. Even on
$\Gm$ with $D=(1)$ and $\Gamma$ all roots of unity, a root of
prime-power order reduces to $1$ at a place above that prime.
Our construction for the converse uses two coprime orders.

\subsection{Earlier results and the local problem}

Baker, Ih and Rumely \cite[Theorems~0.1 and 0.2]{BIR} treated
torsion points on the multiplicative group and on elliptic curves.
For abelian varieties and $\Gamma_0=0$ the forward implication is
Ih's conjecture \cite[Conjecture~3.2]{BIR}. Grant and Ih proved the
division-group assertion in dimension one
\cite[Theorems~1.3, 2.5 and 3.7]{GI}. Habegger and Ih
\cite{HI} studied the finer problem of prescribing an interval of
heights on $\Gm$. We use Grant and Ih's primitive torsion
estimates to obtain a limit in the rational span of the generators.
Taking all codimension-one quotients occurring in the divisor
simultaneously then detects a common $Q$.

In higher dimension one encounters averages of logarithms with
singularities along a divisor. On tori, Dimitrov and Habegger
\cite[Theorem~1.1 and Corollary~1.4]{DH} obtained a quantitative
result for essentially atoral Laurent polynomials, with the
condition imposed at every embedding for their application to
units. Gualdi and Sombra \cite[Theorem~4.3]{GS} give a finite-place
logarithmic limit for strict sequences of torsion points.
Schefer \cite[Theorems~3 and 5]{Schefer} obtained a quantitative
$p$-adic estimate for Laurent polynomials on torsion orbits and
an application to $S$-units when all complex conjugates of the
polynomial are essentially atoral. On abelian
varieties over global function fields de Jong, Looper and Shokrieh
\cite[Main Theorem]{DLoS} treat prime-to-characteristic torsion
with a geometric specialness condition. Over number fields we use
the local-to-global constant of de Jong, Laga and Shokrieh
\cite[Theorem~B]{DLS}. As pointed out in their Remark~1.2,
averaging over all torsion of a given level differs from averaging
over one Galois orbit. Division points bring a further difficulty.
The heights of the points on those orbits need not tend to zero
or even stay bounded.

Our local estimate permits a varying polynomial over a fixed number
field. We use $\C_p=\widehat{\overline{\Q_p}}$, $|p|_p=p^{-1}$,
and write $H\le u^{o(1)}$ to mean $H\le u^\epsilon$ eventually for
each fixed $\epsilon>0$. The height of a coefficient is its absolute
logarithmic Weil height.

\begin{theorem}[Finite-place separation]\label{thm:local}
Let $K$ be a number field, $G/K$ a semiabelian variety with split
torus kernel and positive-dimensional abelian quotient, $v\mid p$ a
finite place and $L/K_v$ finite. Fix a compatible embedding
$\overline K\hookrightarrow\C_p$ and a closed affine embedding
$\zeta:V\hookrightarrow\mathbb A^m$ of a $K$-open neighborhood of
zero in $G$. There exists a compact open subgroup $U_0\subset V(L)$
with the following property.

For each compact open subgroup $U\le U_0$, fix any number field
$K\subseteq E_0\subset L$, points $H_1,\ldots,H_s\in G(E_0)\cap U$
and constants $C,D_0>0$. There is no sequence of powers of two
$u_0\to\infty$ on which one can find
$x\in G(\overline K)\cap U$, integers $q>0,b_i$, and
$Q\in E_0[Z_1,\ldots,Z_m]$ satisfying
\begin{align}
 [q]x&=\sum_i[b_i]H_i,\qquad
    3+q+\max_i |b_i|\le u_0^C,\label{eq:small-local}\\
 \deg Q&\le D_0,\qquad \max_{c\text{ coefficient of }Q}h(c)
                         \le u_0^{o(1)},\nonumber\\
 &\hspace{18mm}0<|Q(\zeta(x))|_p\le e^{-u_0}.\nonumber
\end{align}
The empty list is allowed, with maximum zero.
\end{theorem}

The field, the list of points and both constants may depend on
$U$. The subpower condition is on logarithmic height. Even a bound
on the global degree of $x$ by a fixed power of $u_0$ need not give
the asserted exclusion by the product formula.

\begin{proof}[Proof of \Cref{thm:main} from \Cref{thm:local}]
If the exceptional translation does not exist, density gives the
generic sequence of \Cref{g:reduce}. We use \Cref{thm:local} in
\Cref{g:fixedfield}, including for torus quotients by adjoining an
elliptic factor. Together with the complex estimate
\Cref{g:arch} and the orbital decomposition \Cref{g:directions},
this yields the tail bounds of \Cref{g:bound}. By
\Cref{g:height} they force bounded coefficients. The difference
laws of \Cref{g:limits} and the product formula then exclude the
sequence in each of the abelian, mixed and toric cases, as detailed
in \Cref{g:height}. Every change of field and of model in this
argument only enlarges the set of eligible points. The converse
is proved independently in \Cref{g:reverse}.
\end{proof}

\section{Proof overview}\label{sec:overview}

One way to see the issue with integral division points is to start
with a Laurent polynomial $f=1+\sum_{a\ne0}c_aX^a$ whose constant
term is a vertex term. Take the ground field $k$ large enough to
split the torus and define the generators and the equation before
forming orbits. Suppose all nonzero coefficients and all coordinates
of the generators are units outside $S$. At an integral division
point $P$, the value $f(P)$ is also a unit outside $S$, after a
fixed adjustment of the model. If $Q$ is a uniform conjugate of $P$,
the product formula reads
\[
                 \sum_{v\in S}n_v\gE\log|f(Q)|_v=0,
 \qquad n_v=[k_v:\Q_v]/[k:\Q].
\]
At infinity all conjugates have the same coordinate moduli.
Average on the entire product of circles with those moduli.
Jensen's formula gives a nonnegative answer by the vertex
normalization. At a finite place the maximum modulus of the terms
is at least one. Could one replace the two orbit averages by
these bounds? A set of probability $1/d$ at depth $d$ below the
expected value already changes the answer by a constant. Weak
equidistribution does not detect this set.

\subsection{Heights on quotients and the two uses of torsion}

A division point has a rational vector of coefficients in the
chosen generators modulo torsion. Its conjugates have the same
vector. We will use two different pieces of information about
these conjugates.

\paragraph{The size of an orbit on a quotient.}
Write $d$ for the degree of an image and $N$ for the least positive
integer making that image rational under multiplication. A random
conjugate difference detects the full power of each prime in $N$
with probability at least one half. Thus one difference has order
at least $\sqrt N$. Estimating this order first on the abelian
quotient and then on the torus gives $N\ll d^{16}$. We recover an
exact integral relation of size polynomial in $d$ and the original
coefficient size, even if the projected generators have become
dependent.

This estimate gives the small-orbit part of the argument at every
place. At infinity the finite-precision comparison theorem of
\cite{Pink} yields a polynomial in the logarithm of the size of the
relation plus a term linear in the logarithmic radius. We realize
the logarithms by integrals over spheres on affine surfaces, with
a separate moving factor for each significant torus ratio. In a fixed finite extension of a nonarchimedean completion,
\Cref{thm:local} gives a subpower bound on depth at subpower
radius, with an additional linear radial term in general. A uniform torsion intersection bound and torsion separation
put the excessively close conjugates in such a field, unless
they are already close to the locus of positive-dimensional cosets
in the target.

For large orbits a fixed local field contains only boundedly many
conjugates, since their differences are torsion. At infinity
the Galois action involves powers $s^2,s,1$ on the torus, abelian
quotient and Kummer coordinate. Even for $\Gm\times A$, a common
scalar on the first two pieces would generally conflict with
the Weil pairing. We use a bounded-denominator change of coordinates
and two kinds of quadratic progression. Each conditional distribution
has a direction in which one can average a short segment at a
power-saving cost. The direction can vary between distributions.
A segment with excessive contact either occupies little time near
the divisor or comes close to the coset locus or the boundary.

\paragraph{The law when the rational coefficients stay bounded.}
In this regime degrees tend to infinity on every positive-dimensional
quotient by genericity. For independent conjugates
$Q_0,\ldots,Q_b$, the joint tuple
$(Q_i-Q_0)_{1\le i\le b}$ escapes proper algebraic subgroups
in probability. It consists entirely of torsion. This permits use
of the small-point theorem of \cite{Kuhne} even when the original
sequence does not have small height. At a complex place one difference
suffices, by squaring Fourier coefficients. At a finite place,
tropicalization of the abelian quotient gives only the distribution
of valuation coordinates. If the good reduction part has dimension
$b>0$, we use $b$ differences. Confining all $b+1$ reductions to a
proper subvariety would give difference data of dimension at most
$(b+1)(b-1)$, whereas the joint skeleton reduces to the generic
point in dimension $b^2$. A separate incidence argument, with
$\dim G+1$ differences, shows that cancellation between different
torus characters has probability tending to zero at each fixed
positive depth.

\paragraph{Removing the truncation.}
The common height scale $H\ge1$ controls the original rational
coefficients. For a sum of distinct weight terms $f_a$ set
\[
 Z=\left(\log\max_a|f_a(Q)|_v-
                         \log\left|\sum_a f_a(Q)\right|_v\right)_+ .
\]
In \Cref{g:bound} we show that $\Pr(Z>t)\ll_M t^{-M}$ for $H\le t^2$,
and likewise for proximity on the abelian base. To pass to a
quotient, recompute its degree but retain $H$. A large spread of
the radial weights gives a gap across which one can discard the
lower terms unless a shorter sum already has large loss. A small
spread allows passage to the quotient detected by just the weight
differences. Splitting the tail integral at $\max(U,\sqrt H)$ gives
$\gE(Z-U)_+/H\ll1/U$. Replacing $H$ by different heights inside
this integral would lose the comparison with the product formula.

For a mixed group the cancellation loss does not by itself account
for the base height. The extra term is the height of the least
divisor $B$ clearing the coefficient poles. Its ampleness follows
from finite stabilizer. This controls $H$ together with the maximum
of the terms. In particular the tail estimate rules out escape in
height. At bounded height, equality in Jensen's formula would bound
all coefficients on the limiting compact coset. On a positive-dimensional
base it would remove every pole of $B$. For a torus, simultaneous
equality at the vertices makes the equation, after a translation,
integral with all its one-variable specializations at torsion
parameters having only roots of unity. For an abelian variety the
contradiction takes a different form. The zero-mean normalization
of the local heights leaves a strictly positive global constant
even at arbitrarily small height.

\subsection{Why the finite-place estimate needs many evaluations}

We explain the mechanism of the longer part of the proof. The
following description gives the three inequalities to keep in
mind when reading it. All objects in those inequalities are
constructed in the later sections.

Suppose \eqref{eq:small-local} holds with a nonzero but extremely
small value. We lift the relation to the pullback $J$ of the
universal vector extension of the abelian quotient. This puts us
in dimension $D=2g+t$ with an invertible square period matrix.
The lift also introduces new directions, so counting coordinates
alone would give an incorrect dimension. We use a varying algebraic
family of dimension $r$ containing a branch very close to the given
tuple. The subgroup generated by differences in its projection
has a period lattice of rank $h$. In \Cref{a:rank} we show
\[
                                1\le r<h\le D .
\]
The nonzero value forces the projected family into a proper
subvariety of a coset. Endomorphisms killing its abelian image
then constrain the vector coordinates. Together these give the
strict inequality.

Choose a large fixed jet order $R$ and degree $d=\lfloor cR\rfloor$
with $c$ small and fixed before $R$. On a smooth germ of dimension
$r$ the sum of dimensions of the jets of degrees $<i$, $1\le i\le R$,
is at most $R^h$. The other center is an analytic arc satisfying
the group relation exactly. A polynomial with zero constant term
in the relation logarithm vanishes there. We want to exploit the
difference between the costs at the two centers on a family of
\[
                Q_h=\binom{d+h}{h}
\]
independent polynomial coordinates. The arithmetic marking of
division points gives one evaluation for each
$\nu\in\mathcal N=\{\nu\in\Z_{\ge0}^h:|\nu|\le d\}$.
In a common complex marking these evaluations are
$P(v+A U\nu)$ modulo a power of an auxiliary prime $\ell\ne p$,
up to units. Both $v$ and $U$ are common and $U$ is invertible.
At the corresponding receiving place, only that row needs to
become evaluation at zero in its arc marking, as illustrated in \Cref{fig:eval}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
    row/.style={draw=deepblue!50,fill=deepblue!3,rounded corners=1.5pt,
                minimum height=7mm,minimum width=3.4cm},
    flow/.style={->,draw=deepgreen,semithick}]
\begin{scope}[shift={(0.25,0.12)},x={(1.03cm,0.11cm)},y={(0.28cm,0.96cm)}]
  \fill[deepblue!5] (0,0)--(3,0)--(0,3)--cycle;
  \foreach \i in {0,...,3}{
   \pgfmathtruncatemacro{\m}{3-\i}
   \draw[deepblue!35,thin] (0,\i)--(\m,\i) (\i,0)--(\i,\m);
   \draw[deepblue!35,thin] (\i,0)--(0,\i);
   \foreach \j in {0,...,\m}{\fill[deepblue] (\i,\j) circle[radius=1.9pt];}
  }
  \foreach \i/\j in {0/3,1/1,3/0}{
   \fill[deepgreen] (\i,\j) circle[radius=2.7pt];
   \node[above left,inner sep=2pt] at (\i,\j) {\scriptsize $(\i,\j)$};
  }
  \coordinate (p) at (0,3);
  \coordinate (q) at (1,1);
  \coordinate (r) at (3,0);
\end{scope}
\node[deepblue] at (1.9,4.1) {\bfseries Common marking};
\node[deepblue] at (6.1,4.1) {\bfseries Evaluation};
\node[deepblue] at (10.8,4.1) {\bfseries Arc marking};
\foreach \point/\name/\yy in {p/{(0,3)}/3.1,q/{(1,1)}/1.8,r/{(3,0)}/0.5}{
  \node[row] (a\point) at (6.1,\yy) {$P(v+A U\name)$};
  \node[row,fill=deepgreen!3,draw=deepgreen!60] (b\point) at (10.8,\yy)
                        {$P_{\name}(0)$};
  \draw[flow] (\point) to[out=12,in=180] (a\point.west);
  \draw[flow] (a\point.east)--(b\point.west);
}
\end{tikzpicture}
\caption{The case $h=2$, $d=3$. A single affine change places all ten
indices on the left. At each receiving embedding only the indicated
row becomes constant evaluation. Each comparison uses the same
complex polynomial space. Lines joining different receiving spaces
are unnecessary.}
\label{fig:eval}
\end{figure}

The precision of the algebraic matching may be shorter than the
band of digits measuring a length. Split the band into segments
of width at most the available precision. In a segment a Newton
basis gives diagonal entries
$A^{|\mu|}\prod_i\mu_i!$ up to an invertible triangular matrix.
The factorials disappear after normalization by $\log k$ as the
arithmetic scale $k$ grows. The part of the loss from $A$ is
bounded by choosing $\ell$ from a sufficiently large \emph{finite}
list before the final subsequence is taken. Constructing this
list requires some care. One copy of each polynomial system is
obtained as a rational Hodge subquotient. To use a change of
integral coordinates as a permutation at every division level,
we fix these direct presentations over independent columns and
exclude the primes dividing their lattice indices
(\Cref{a:scales,w:direct}). A second presentation, used to
encode vanishing, can depend on the chosen prime. Its isogeny
may have a kernel on the finite groups. We retain that kernel
in the length calculation of \Cref{f:kernelcost}. The two exterior
pieces of the band have zero loss by the extreme values of a
smaller concentric grid.

\subsection{The length calculation in advance}

The comparison uses the geometry of placed tensors developed in
\cite{ATG,Adelic,Monodromy,Padic,Pink}. We recall the ingredients
at their points of use and specify the extensions to changing
families and odd prime alphabets. In particular, we use the
finite-precision theorem in its elementary enlargement setting
$\mathrm U$. The local separation assertion of this paper requires
new comparisons for moving centers. We do not infer it from the
statement of a transcendence conjecture.

A wire in the calculation is a sequence of finite abelian groups.
The objects on a wire have a nonnegative length and a modular
order, and one can take images, restrictions and associated graded
objects. Two flags on a Euclidean lattice give such an object.
The length is a band term minus a log covolume plus the weighted
heights of the flags. One flag is the ordinary Hodge filtration.
The other records vanishing of jets. Its weight $w$ in the length
formula, counting both real copies, is bounded below by a fixed
positive number. We arrange that auxiliary coefficients encode
the jets using all proper subsets of $d+1$ columns. Every monomial
of total degree $\le d$ occurs in at least one such subset. The
missing column also provides the translation variable in the
averaging argument for a term that must be subtracted.

Let $X$ be the common length remaining after matching the path
polynomials in $h$ variables with the equations of the first germ.
Let $Y_\nu$ be the sum of the image lengths on the segments for
one evaluation, and let $Z_\nu$ be the length of the corresponding
full image at its receiver. For a common baseline $B_{\rm band}$,
the inequalities of \Cref{f:bounds,f:segments} are
\begin{align*}
 Q_h(B_{\rm band}-C'd)-wR^h&\le X,\\*
 X&\le \sum_{\nu\in\mathcal N}Y_\nu+
         2J_{\max}\delta_* Q_h\, hd/(h+1),\\*
 Y_\nu&\le Z_\nu\le B_{\rm band}-wR .
\end{align*}
The first loss is the cost of the polynomial basis and of the
$r$-dimensional germ. The second is the joint interpolation
kernel on at most $J_{\max}$ central segments, with normalized
valuation at most $\delta_*$. In the last inequality, matching on
the exact arc loses the constant column in each of $R$ jets.
One common output at zero input suffices to certify this loss.
There is no need for the scalar images on the two ends to have
identical ranks.

Cancel the baseline and divide by $Q_h$. The three errors are
$C'd$, $wR^h/Q_h$ and at most $2J_{\max}\delta_*d$.
First $c$ makes the first small compared to $wR$.
The second is bounded independently of $R$ at that $c$.
Finally the finite prime list allows $\delta_*$ small enough
after the number of central segments is known. This contradicts
the loss $wR$.

\subsection{Simultaneous choices and reading guide}

The remaining issue is why these lengths can all be measured
together. We use a comparison of row volumes at a complex and a
finite place. A row in the comparison is a system of linear forms
on a product of tensor factors. The hypotheses include bounds
on its coefficients and on the convergence radii of the series
describing them. The estimates are for a prescribed family of
formulas, before choosing embeddings or local functionals.
At a moving center one first obtains a proportion $\rho_u$ of
embeddings and a height bound proportional to it, then chooses
covers. The density penalty $1/\rho_u$ cancels against this height
in the comparison. Each arc list is transported with its own
correct marginal law. We only sum the failure probabilities over
the fixed set $\mathcal N$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 block/.style={draw=deepblue!55,fill=deepblue!3,minimum width=7.2cm,
               minimum height=8mm,align=center,rounded corners=1pt},
 side/.style={anchor=west,text width=5.5cm,font=\footnotesize,align=left},
 path/.style={->,deepblue,semithick}]
\node[block] (n1) at (0,0) {Family, jet order and direct lattices};
\node[block] (n2) at (0,-1.22) {Arithmetic formulas and their finite prefixes};
\node[block] (n3) at (0,-2.44) {One base sample sequence and level set $J_k$};
\node[block] (n4) at (0,-3.66) {Grid, continuity point and depth parameters};
\node[block] (n5) at (0,-4.88) {One level $2^{j_k(m)}$ with $j_k(m)\in J_k$};
\node[block,fill=deepgreen!4,draw=deepgreen] (n6) at (0,-6.1)
        {Lengths in the receiving spaces};
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6}{\draw[path] (n\i)--(n\j);}
\node[side] at (3.92,0) {Choose the auxiliary prime after excluding the fixed lattice indices.};
\node[side] at (3.92,-1.22) {Include alternative precisions, static formats and transport parameters.};
\node[side] at (3.92,-2.44) {Keep the joint success indicators. Each $J_k$ is unbounded.};
\node[side] at (3.92,-3.66) {The same weight $\eta$ will enter every length.};
\node[side] at (3.92,-4.88) {At fixed $m,k$, exceed all thresholds of the finite diagram.};
\node[side] at (3.92,-6.1) {Pass to the limits in block length, scale $k$, then precision $m$.};
\end{tikzpicture}
\caption{Order of choices in the local proof. Each vertical step
retains the data above it. The block-length limit is taken with the
chosen level fixed. Neither the grid nor the arithmetic sample is
chosen again for a different reading.}
\label{fig:limits}
\end{figure}

To make the comparison at the center of a complex disk, we evaluate
on a circle, use the Fourier basis and keep a window of modes after
setting preceding modes to zero. Measuring a product of $b$ such
windows separately would amplify an error by $P^b$ for $P$ windows.
Instead we use windows whose indices have fixed sum. This reduces
the amplification to $O_b(P)$. The terms subtracted in this
calculation involve one factor at a time. For these terms we need
a two-sided estimate even on the arc. Integrating out the missing
column and comparing clipped means gives exactly that estimate.
A common auxiliary factor can be canceled between two windows.
It must still be present for comparison with the disk center.

The order of choices is shown in \Cref{fig:limits}.
The arithmetic sampling retains a whole sequence of success indicators. It gives arbitrarily large successful replica levels
on one sequence of block lengths, with the base template tests
already satisfied. The geometry then gives one grid with actual
representatives at the vertices, and the finite diagram of all
required comparisons can be realized at any sufficiently high
level. This order allows a single successful level for that
diagram. At the receiving place we recover total lengths by
testing both ends of a line, and restriction lengths by testing
specified quotient rays. On the arc a restriction length can only
increase. Before subtracting a kernel length we obtain its exact
value independently from the common comparisons.

\paragraph{Reading the proof.}
\Cref{part:global} can be read with \Cref{thm:local} as its only
new local input. For the local argument, \Cref{part:arithmetic}
constructs the family, markings and sampling law. Its finite list
refers forward to the formulas for the matrices and their estimates.
\Cref{part:geometry} proves the sample and length rules used to
interpret these formulas. \Cref{part:windows} constructs the
transports and passes from the circle to a single replica level.
\Cref{part:final} gives the comparisons and the length calculation.
The preselection estimates in \Cref{a:tests,w:rows,h:tests}
concern individual laws and algebraic formulas. The joint selection
in \Cref{a:sample} precedes the application of the grid theorem to
the selected samples.
\paragraph{External inputs.}
We use the editions of the five OpenAI preprints released on
December 11, 2026. Each reference links to the source at a fixed
revision. It is useful to separate their roles.
\begin{itemize}[itemsep=2pt]
\item \Cref{g:arch} uses \cite[Theorem~7.6(ii)]{Pink} on a specified
comparison graph. The later use of the same paper concerns
presentations and transport of filtrations.
\item \Cref{sec:prices} combines \cite[Theorem~A.1]{Adelic} with
\cite[Theorem~A.1]{ATG}. The former gives a family of local laws,
the latter an integral of cut ranks for the geometric value on a
finite abelian code.
\item \Cref{a:sheets,a:law} use the methods of
\cite{Monodromy,Padic} for producing algebraic points and comparing
linear systems. \Cref{part:geometry,part:windows} explain the
extensions of \cite{Adelic,Padic,Pink} needed for the choice of
prime, motion of the base and multiple evaluations here.
\end{itemize}

\clearpage
\subsection{Notation across the local argument}\label{sec:notation}

The global ground field $k$ gives way to the number field $K$ of
\Cref{thm:local}. From \Cref{part:arithmetic} on, $k$ is the growing
scale. The table records the notation used to pass between parts.
A subscript on a coefficient or a formal variable is local to the
given coordinate system.

\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}%
 >{\raggedright\arraybackslash}p{0.48\textwidth}%
 >{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Symbol & Meaning & Introduced in\\
\midrule
$G,A,\alpha:J\to G$ & Group, abelian quotient and pullback of its universal vector extension & \Cref{a:local}\\
$D=2g+t$ & Period rank, with $g=\dim A$ and $t$ the torus rank & \Cref{a:local}\\
$u_0,u,k$ & Original depth, aligned depth and comparison scale $u^{\alpha_0}$ & \Cref{a:lift,a:scales}\\
$\mathbf a=(n,-m_i)$ & Primitive row of the lifted relation & \eqref{a:primitive}\\
$r,h$ & Dimension of the moving family and rank of the period sublattice & \Cref{a:rank}\\
$X,U,Z,t$ & Primary, free and dependent coordinates and the arc parameter & \Cref{a:germs}\\
$R,d,l_d$ & Jet order, polynomial degree and number $d+1$ of columns & \Cref{a:scales}\\
$\ell,b_1,b'$ & Auxiliary prime and lower and upper marking levels & \Cref{a:scales}\\
$T_{\mathbf a},V,V_H,V_-$ & Weighted path sum and its polynomial lattices, including the zero-constant sublattice & \Cref{a:protect,f:adapted}\\
$\nu,\mathcal N,Q_h$ & An evaluation index, their simplex and its cardinality & \Cref{a:eval}\\
$B,n_*,\lambda$ & Block length, number of replicas and $(n_*B)^{-1/2}$ & \Cref{a:law}\\
$H,P_{v,\theta}$ & Geometric and sampled local tensor functionals & \Cref{sec:prices}\\
$R_*,d_{\rm raw}$ & Distance scale $k\sqrt{\log k}$ and original metric & \Cref{h:sec-templates}\\
$l_c,T$ & Lower temperature and width of the final interval, $1/4,1/2$ & \Cref{f:selection}\\
$W_{ij},\eta$ & Grid of metric representatives and weight of the active flag & \Cref{h:grid,h:active}\\
$P,m_B,N_B$ & Window count, window width and total mode count $P m_B$ & \Cref{w:recover}\\
$D_T,J_T,O$ & Scalar table, output image and object at zero input & \Cref{f:testonce,f:tables}\\
$B_{\rm band},w$ & Common length per constant and twice the active weight & \Cref{f:bands}\\
\bottomrule
\end{tabular}
\end{center}

In the geometric calculations $r$ locally denotes $\log k$.
In the jet and interpolation counts $r$ always means the dimension
in \Cref{a:rank}. The Hodge grid $W_{ij}$ is distinguished from
the formal period variables of the same indices by the ambient
space. In a logarithmic matrix $u,B$ also denote the moving
coordinate and the auxiliary coordinate with fixed center $b_0$.

\clearpage
\part{From integral points to local separation}\label{part:global}
\section{The common translate}\label{g:cosets}

A single component which is a coset gives a condition on one
one-dimensional quotient. The compatibility of these conditions is a
rational linear question. We first establish the limiting statement
which allows us to pose that question, and then treat the converse
directly by reduction of torsion points.

\subsection{Models and changes of field}\label{g:models}

Write $0$ for the identity, including on a torus, and use additive
notation for group laws. We keep the same algebraic closure on changing
the number field. We use the closure condition of \Cref{thm:main} on the given model.
If the convention for integral models does not include properness
of the ambient model, delete a fixed finite set of primes first.
The generic fiber is proper and this property spreads to a
nonempty open of the base. Equivalently, compactify the separated
finite-type model over the base by \cite[Theorem~38.33.8]{wAbhyankar}.
The boundary of this compactification
has empty generic fiber after taking the closure of the original
model inside it, so its proper image lies over finitely many primes.
This deletion only weakens the forward test and is allowed once
in the converse.

For a variety $V$ with the resulting open model
$\mathcal V$, integrality of a geometric point means that over a finite
field of definition it extends to a section of $\mathcal V$ at
\emph{every} place outside the given set. In the situation of
\Cref{thm:main} take the complement of the two closed sets in the proper
model. Properness gives the section in the ambient model. Whether it
meets either closed set is unchanged on passage to a larger field,
since a point of intersection has a point over it after finite base
change. Equivalently one can use flat closures on the base change.
A morphism between the open generic fibers of two such models extends
after deleting finitely many base primes. Indeed one spreads out the
finitely many affine charts, their maps, covering conditions and
overlap identities. The same argument works for an isomorphism and
its inverse. Every use of this observation concerns a fixed finite
collection of data.

For later use, let
\begin{equation}\label{g:extension}
  0\longrightarrow T=\Gm^t\longrightarrow G
    \xrightarrow{\pi} A\longrightarrow 0
\end{equation}
be an extension of an abelian variety. We may arrange a smooth group
model of this sequence, with abelian scheme quotient, outside a fixed
finite set. The split torus torsor is a product of punctured line
bundles, so its local trivializations spread out as well. At every
remaining place $w$ of any finite extension, a point $P$ with $[n]P$
integral in the group model, $n>0$, is integral there. In fact $\pi P$
extends by properness, and has an integral lift $P_0$ by a local
trivialization over its reduction. Then $[n](P-P_0)$ lies in the
integral torus. Each coordinate of $P-P_0$ has valuation zero.
This works even at primes dividing $n$. In particular, all torsion
points and the division group of any fixed integral generators are
integral in this model.

\subsection{An estimate on a curve}

For a group $B$ over an algebraically closed field of characteristic
zero put $V(B)=B(\bar k)\otimes_{\Z}\Q$ when the field is $\bar k$,
and write $[x]_{\Q}$ for the image of $x$. Its kernel is torsion.

\begin{lemma}\label{g:curve}
Let $B$ be a one-dimensional semiabelian variety over a number
field $F$. Suppose $x_j$ are distinct points of the division group of
a fixed finitely generated subgroup $\Lambda$ and are integral relative
to the identity outside a fixed finite set of places. Then
$[x_j]_{\Q}\to 0$ in
$\langle[\Lambda]_{\Q}\rangle_{\Q}\otimes_{\Q}\R$.
\end{lemma}

The point which is removed here can itself belong to the division
group. We give the isogeny argument, specifying the parts of the curve
theorem of Grant and Ih that we use.

\begin{proof}
We may split the torus and rationalize the generators and all geometric
endomorphisms. For complex multiplication we may also pass to a fixed
isogeny $\widetilde B\to B$ from a curve with maximal order, by
\cite[Lemma~3.8(ii)]{GI} and duality. Lift each $x_j$ arbitrarily.
The lifts remain distinct and integral relative to zero by spreading
out the isogeny. They are in the division group of the subgroup
generated by lifts of the generators and the finite kernel. Convergence
passes down under the induced linear map.

Thus $R=\End(B)$ is $\Z$ or the ring of integers of an imaginary
quadratic field. Set $r=2$ for an elliptic curve without complex
multiplication and $r=1$ otherwise. We use three facts from
\cite{GI}.
\begin{enumerate}
\item The Galois image on $T_\infty=B(\bar F)_{\tor}$ contains an open
subgroup of $\prod_{\mathfrak p}\GL_r(R_{\mathfrak p})$, in the
coordinates $(\operatorname{Frac}(R_{\mathfrak p})/R_{\mathfrak p})^r$
on primary torsion. Here $R_{\mathfrak p}$ denotes the completed ring.
See Lemma~2.2 and Proposition~3.1.
\item The quotients by $B[\mathfrak a]$ for nonzero integral ideals
$\mathfrak a$ have a finite list of representatives over $F$,
also for successive quotients. If the full fiber through a point is
integral relative to zero, so is its image. See the proof of
Theorem~3.7, in particular $(**)$ on p.~2025, $(***)$ on
p.~2027 and (a)--(e) on p.~2028, and $(*)$ on p.~2017 for the torus.
Indeed, at good places the kernel is finite flat and its geometric
special points lift after a finite extension, so a zero reduction
downstairs would give one upstairs in the fiber. We include the bad
places of the finitely many representatives in the fixed exceptional
set.
\item Over a fixed number field with a fixed set of places as above, a
nontorsion rational point cannot be integral relative to \emph{all}
points of exact annihilator $\mathfrak n$ for unbounded
$\mathrm N\mathfrak n$. On the torus the rational point must be a
unit outside the set. These are Propositions~3.4(ii), 3.5(iii) and
2.3, the last applied to the product of the differences from primitive
roots. For bounded torsion orders we use finiteness of rational
points integral relative to zero on a fixed field, by Siegel's theorem
or the unit equation as in \cite[Lemma~2.4 and \S3.3]{GI}.
\end{enumerate}

\paragraph{A quotient with bounded remaining translation.}
Take a nontorsion $x=x_j$ and $m>0$ with $[m]x\in B(F)$.
Put $F_\infty=F(T_\infty)$, $J=\Gal(F_\infty/F)$, and
\[
   H=\{\sigma x-x:\sigma\in\Gal(\bar F/F_\infty)\}\le B[m],
   \qquad \mathcal B=\prod_{\mathfrak p}\Mat_r(R_{\mathfrak p}).
\]
These differences form a subgroup since the acting group fixes torsion.
Conjugating $\sigma$ shows that $J$ preserves $H$, since any two
conjugates of $x$ differ by torsion. There is a fixed even integer $b$
such that
\[
                       b\mathcal B H\subset H.
\]
Indeed choose $b$ so that $J$ contains the independent factors
$1+b\Mat_r(R_{\mathfrak p})$ at $\mathfrak p\mid b$ and the full
linear groups elsewhere. Differences from the identity give the
assertion at the former primes. Elsewhere any scalar is a difference
of units since the residue field has at least three elements. Use
differences of diagonal matrices and elementary transvections to get
the individual matrix units with arbitrary coefficients. This only
uses finitely many factors on any given torsion vector.

The finite submodule $\mathcal B H$ is $B[\mathfrak d]$ for an ideal
$\mathfrak d$. In each nonzero primary component take a vector whose
annihilator $\mathfrak p^k$ has \emph{largest exponent} $k$. It has
the form $\varpi^{-k}v$ modulo the lattice, with a unit coordinate
in $v$. Matrices take $v$ to every integral vector. Maximality gives
the reverse inclusion, and the idempotents of the product separate
the components. In particular $b\mathcal B H=B[\mathfrak a]$ with
exponents $(v_{\mathfrak p}(\mathfrak d)-v_{\mathfrak p}(b))_+$.
Quotient by this subgroup and identify the target with a representative
$B_i$. For the resulting map $\rho$, the point $y=\rho x$ is integral
relative to zero since the fiber lies in $x+H$. Moreover $z=[b]y$
belongs to $B_i(F_\infty)$ since $b\rho H=0$.

\paragraph{Removing the bounded denominator.}
The torsion fields of $B$ and $B_i$ agree, by isogenies in both
directions. The central scalar $\lambda$ equal to $1+b$ at primes
dividing $b$ and $2$ elsewhere belongs to $J$, acts by the same
scalar on the target torsion, and satisfies $\lambda-1=b u$ for
$u\in\gR^\times$. Write $s$ for this element of $J$.
The cocycle $c(\gamma)=\gamma z-z$ takes values in $B_i[m]$.
Computing $c(s\gamma)=c(\gamma s)$ gives
\[
   b u c(\gamma)=(\gamma-1)c(s).
\]
Thus $P=[b^2]y-u^{-1}c(s)$ is rational over $F$, and is an $S$-unit
in the torus case. All its $b^2$-division points are defined over a
fixed finite extension $L$ independent of $x$. Indeed the relevant
rational group is finitely generated by Mordell--Weil or the unit
theorem, so adjoin division points of generators and the finite
kernel. Consequently $y=w+t$ for $w\in B_i(L)$ and a torsion point $t$.

\paragraph{The primitive part.}
Over $L$ choose an open product subgroup as in (i), with congruence
factors $1+\mathfrak p^{c_{\mathfrak p}}\Mat_r(R_{\mathfrak p})$ at
a finite set $B_0$, $c_{\mathfrak p}\ge1$. Let $M/L$ be its finite
fixed field in the torsion field. Write $t=t_0+t_*$ for the parts on
and off $B_0$. If the $\mathfrak p$-part of $t_0$ has annihilator
$\mathfrak p^{d_{\mathfrak p}}$, put
\[
    \mathfrak s=\prod_{\mathfrak p\in B_0}
              \mathfrak p^{(d_{\mathfrak p}-c_{\mathfrak p})_+}.
\]
Varying just these factors gives all translates of $y$ by
$B_i[\mathfrak s]$. In local coordinates with
$t_{\mathfrak p}=\varpi^{-d_{\mathfrak p}}e_1$ this amounts to varying
the first column of the congruence correction. Quotient again, by
$\psi:B_i\to B_j$ with this kernel. The image is integral relative
to zero and equals $P'+Q$ with $P'=\psi(w+t_0)\in B_j(M)$,
$Q=\psi(t_*)$. The annihilator $\mathfrak n$ of $t_*$ is coprime to
$\mathfrak s$, so $\psi$ identifies the $\mathfrak n$-torsion.
The remaining full linear factors act transitively on the primitive
vectors there. Hence $-P'$ is integral relative to every primitive
$\mathfrak n$-torsion point. It is nontorsion, and on the torus it is
an $S_M$-unit. By (iii) the norm of $\mathfrak n$ is bounded. There
are only finitely many $i,j$ and fields $M$ in this argument. Adjoining
all the resulting $Q$ and applying (iii) again shows that
$\psi\rho x$ belongs to a fixed finite set on the representatives.

Fix return isogenies $B_j\to B$. We have proved that
$\alpha_j x_j$ belongs to a finite set for some nonzero $\alpha_j\in R$
on the nontorsion subsequence. Since $R$ is discrete in $\C$ and each
nonzero endomorphism has finite fibers, $|\alpha_j|\to\infty$ there.
In the finite-dimensional $\operatorname{Frac}(R)$-span of the
generators and these images modulo torsion, multiplication by
$\alpha_j^{-1}$ after extension to $\R$ tends to zero in operator norm.
The original real space embeds as a subspace, and torsion contributes
zero. This proves the lemma.
\end{proof}

\subsection{Compatibility and the quotient by a stabilizer}

\begin{proposition}\label{g:reduce}
If the integral division points are dense, then either the common
translate in \Cref{thm:main} exists or, after a fixed finite field
extension and enlargement of the set of places, there is a generic
sequence of integral division points for a geometrically integral
divisor $E$ with trivial translation stabilizer on a group
\eqref{g:extension} of dimension at least two. If $t>0$, then $E$
dominates $A$. Here generic means eventually outside each proper
geometric closed subset.
\end{proposition}

\begin{proof}
Suppose first that every component has the form $D_i=a_i+B_i$.
Take the one-dimensional quotients $\pi_i:G\to G_i=G/B_i$ and set
$q_i=\pi_i a_i$. Existence and semiabelianity of the quotients follow
from \cite[Theorem~2.7.2 and Corollary~5.4.6]{Brion}. Spread out the
maps $\pi_i-q_i$ from the complement to the punctured curves. By
density one can choose a single sequence $P_j$ for which the images in
each of the quotients are distinct, avoiding a finite union of fibers
at each step. Apply \Cref{g:curve} to $\pi_i P_j-q_i$ using the group
generated by $\pi_i\Gamma_0$ and $q_i$. Put $\Pi=(\pi_i)_i$, $q=(q_i)_i$
and $W=\langle[\Pi\Gamma_0]_{\Q}\rangle_{\Q}$. In the realification
of $W+\Q[q]_{\Q}$ we have
\[
        [\Pi P_j]_{\Q}\longrightarrow[q]_{\Q}.
\]
The left side lies in the closed subspace $W\otimes\R$, so $[q]_{\Q}$
lies in $W$, by extension of a rational basis. Clear denominators
and divide the resulting point of $\Gamma_0$ to obtain a single
$Q\in\Gamma$ with $q_i-\pi_i Q$ torsion for all $i$. Torsion in $G_i$
lifts to torsion in $G$ since $B_i$ is divisible on geometric points.

Otherwise choose a component $Z$ which is not a coset. Its full
translation stabilizer $H$ is a closed subgroup, given set-theoretically
by $\bigcap_{z\in Z}(Z-z)$, smooth in characteristic zero. Quotient
by $H$, including its component group. The quotient map is open and
$Z$ is saturated, so its image $E$ is closed with inverse image $Z$.
It is an integral divisor by the fiber dimension formula and has
trivial stabilizer. If the quotient had dimension one, $Z$ would be
a coset of $H$, forcing $H$ connected by irreducibility. Also a
non-dominating divisor in an extension with $t>0$ has full torus
fibers over a dense open of its image by dimension, so is stabilized
by $T$. These observations give the required geometry. Spread out the
quotient on the open complements as in \Cref{g:models}. The image of
the original dense set is dense, and lies in the division group of
the projected generators. Over the countable algebraic closure we can
enumerate the proper closed subsets and avoid the first $j$ at step $j$.
\end{proof}

\subsection{The converse}\label{g:reverse}

Suppose $D_i=Q+t_i+B_i$ with $Q\in\Gamma$ and all $t_i$ torsion.
Define $\pi_i,G_i$ as above and $d_i=\rank_{\Z}H_1(G_i(\C),\Z)$.
Choose a finite extension defining the data, and spread out the group
models, the quotients, the sections $Q,t_i$ and the identification
of the original open model with the complement of the fibers over
$\pi_i(Q+t_i)$. Include the places below all deleted primes in a
fixed enlargement $S_0$ on the original field.

Given a geometric torsion point $\tau$, choose a finite extension
defining it, and take \emph{any} place $w$ there outside $S_0$. By
\Cref{g:models}, $Q+\tau$ extends to the group model at $w$.
In the kernel of reduction on each $G_i$, torsion has order a power
of the residue characteristic. Indeed multiplication by a unit
integer has invertible linear term in formal coordinates and is
injective there. Thus if the order of each $\pi_i(\tau-t_i)$ has two
different prime factors, the section avoids the divisor and the
boundary at every such $w$, and also avoids the divisor generically.

For coprime integers $a,b>1$, take $\tau$ uniform on
$G[ab]=G[a]\oplus G[b]$. The maps on torsion to $G_i$ are surjective
by divisibility of $B_i$. The probability that the primary part
supported on primes dividing $a$ of $\pi_i(\tau-t_i)$ is zero is
at most $a^{-d_i}$, and likewise for $b$. The two events are independent
for each $i$. A fraction at least
\[
       1-\sum_i\big(a^{-d_i}+b^{-d_i}-(ab)^{-d_i}\big)
\]
therefore passes the test. Take distinct primes $a,b>2r$ for $r$
components and fix one successful $\tau_0$. Adding torsion of order
coprime to $ab$ preserves both nonzero parts. The set
\[
         Q+\tau_0+\bigcup_{(m,ab)=1}G[m]
\]
is contained in $\Gamma$ and is Zariski dense. Indeed its image is
dense in the compact complex abelian quotient, and in every fiber it
meets it contains a translate of the torus torsion of orders prime to
$ab$, Zariski dense by the Laurent polynomial identity principle.
The projection is open. This proves the converse with the same $S_0$
for all these points.

\section{Denominators and directions in a Galois orbit}\label{g:orbits}

Fix a sequence \eqref{g:extension} over $F$, and $z\in G(\bar F)$
some positive multiple of which is rational over $F$. We use
\[
     N=N_F(z)=\min\{a\ge1:[a]z\in G(F)\},\qquad d=[F(z):F].
\]
All conjugates lie in $z+G[N]$. The two results of this section have
different functions. A degree estimate detects small orbits on
quotients. On large complex orbits we will average on short real
segments, each chosen after conditioning on part of the orbit.

\subsection{Recovering an integer relation}

We use Serre's homothety theorem in the form
\cite[Theorem~3.1]{GM}. On the $n$-torsion of a fixed abelian
variety over $F$, every $c$-th power in $(\Z/n)^\times$ acts as a
Galois scalar for a fixed $c$. There are $\gg_c\sqrt n$ such powers.
Indeed the kernel has size at most $(2c)^{\omega(n)}$ by the structure
of the unit groups at prime powers, where $\omega(n)$ counts distinct
prime factors. Each local factor of
$\varphi(n)/((2c)^{\omega(n)}\sqrt n)$ is at least one at all
sufficiently large primes and is bounded below by a positive constant
at each remaining prime.

\begin{lemma}\label{g:den}
We have $N\ll_{G,F} d^{16}$. Suppose that $Q_1,\ldots,Q_s\in G(F)$
are fixed and $[z]_{\Q}=\sum_i r_i[Q_i]_{\Q}$ with $r_i\in\Q$.
For a fixed positive integer $h$ depending also on the list there are
integers $e_i$ with
\[
       [hN]z=\sum_i[e_i]Q_i,\qquad e_i=h\lfloor Nr_i\rfloor+O(1).
\]
The bounds are independent of the representation and of $z$.
The empty list is allowed.
\end{lemma}
\begin{proof}
Take $\sigma$ uniform on the Galois group of a normal closure of
$F(z)/F$. For $p^a\parallel N$, the probability that $\sigma z-z$
has order divisible by $p^a$ is at least $1/2$, since the stabilizer
of $[N/p]z$ is proper. Taking the expectation of the logarithm of the
order gives a difference $y$ of order at least $\sqrt N$ defined in
degree at most $d^2$. The order $t_0$ of $\pi y$ is $O(d^4)$ by
Serre's theorem. The coordinates of $[t_0]y$ generate all roots of
unity of order dividing its order $u_0$. Thus
$\varphi(u_0)\le [F:\Q]d^2$ and $u_0\ll_F d^4$ as well.
Now $\sqrt N\le t_0u_0$.

Choose a group model as in \Cref{g:models} in which all $Q_i$ are
integral outside a fixed set. Its group of integral points is
finitely generated, since its image lies in $A(F)$ and its kernel
is a product of groups of units outside that set. Every rational
point in the division group of the $Q_i$ belongs to this group by
\Cref{g:models}. In particular,
$[N]z-\sum_i[\lfloor Nr_i\rfloor]Q_i$ does, and its class modulo
torsion lies in a fixed bounded parallelepiped. A lattice meets this
set in finitely many points and the torsion subgroup is finite.
Take a common positive multiple sending all the resulting differences
into $\sum_i\Z Q_i$ and choose expressions there. This gives the
asserted $h$ and errors.
\end{proof}

\subsection{Galois scalars on the graded pieces}

Fix a complex embedding. The maximal compact subgroup $C_G$ is a
real torus $\R^D/\Z^D$, $D=t+2\dim A$, using a period basis.
Use its flat metric on each translate. Let $\mu_z$ be uniform
probability on the $F$-orbit $\mathcal O_z$.

\begin{proposition}\label{g:directions}
For $D>0$ the measure $\mu_z$ is a finite convex combination of
probabilities $\nu$ supported on $\mathcal O_z$. Each $\nu$ admits
a unit vector $e_\nu$ such that for every Lipschitz $f$ on $z+C_G$
and every $r\in\R$,
\begin{equation}\label{g:line}
 \left|\int (f(y+r e_\nu)-f(y))\,d\nu(y)\right|
 \ll (\|f\|_\infty+\gLip f)N^{-1/(128D^2)} .
\end{equation}
The constant depends on the group, field, embedding and basis.
\end{proposition}

The two nonconstant weights of the representation will produce
quadratic progressions. We first arrange that their coefficients
have large joint order.

\begin{lemma}\label{g:weights}
Put $R=\gR$. In a splitting of the full Tate module adapted to
\eqref{g:extension}, adjoin the Kummer column of $[N]z$ using a
compatible division system through $z$. The image of this extended
representation contains
\[
  M\Delta(s)M^{-1},\qquad
  \Delta(s)=\diag(s^2 I_t,s I_{2\dim A},1),
       \qquad s\in (R^\times)^m
\]
for fixed $m$ and a block upper unitriangular $M$ over
$R\otimes\Q$. A fixed integer clears the denominators of both $M$
and $M^{-1}$, uniformly in $z$.
\end{lemma}

\begin{proof}
The Tate module splits as an $R$-module by freeness of the quotient.
Take successive divisions at indices $N j!$ and project to all levels
to obtain $z_n$, with $z_N=z$, $[l]z_{ln}=z_n$. The column
$(\sigma z_n-z_n)_n$ is a cocycle, giving a representation
$\widetilde\rho$ with diagonal blocks $\chi I_t,\rho_A,1$,
where $\chi$ is the cyclotomic character. Modulo $N$ it acts on
$(Q-z,1)$ by sending $Q$ to $\sigma Q$ for $Q\in\mathcal O_z$.

For every $s\in(R^\times)^c$ one can lift the diagonal $\Delta(s)$.
Apply Serre's theorem to $A\times A^\vee$ and use compactness over
all finite levels, with finite intersections handled at their least
common multiple. The perfect equivariant Weil pairing
\cite[Ch.~I, \S13]{Milne} forces $\chi=s^2$. If $A=0$, use the
finite index of the cyclotomic image. Empty blocks will be omitted.

Choose $s_0\in(R^\times)^c$ with $n_0/(s_0^2-1)\in R$ for some
positive integer $n_0$. For $p>2c+1$ choose a $c$-th power whose
square differs from one modulo $p$, and at the other primes use
$(1+p)^c$. For a lift of $\Delta(s_0)$ with off-diagonal blocks
$X_0,Y_0,Z_0$ in positions $12,23,13$, respectively, set
\[
 X'=-\frac{X_0}{s_0(s_0-1)},\qquad
 Y'=-\frac{Y_0}{s_0-1},\qquad
 Z'=-\frac{Z_0+X_0Y'}{s_0^2-1}.
\]
The unitriangular matrix $M$ with these blocks conjugates
$\Delta(s_0)$ to the chosen lift, and $n_0^2$ clears the denominators
in both directions.

In the image conjugated by $M^{-1}$ let $U$ be the kernel on the
diagonal blocks. The image $L_1$ of $U$ on blocks $12,23$ and the
image $L_2$ on block $13$ of the kernel of that projection are
compact additive groups, hence $R$-modules by density of $\Z$.
For any conjugated lift $h=u\Delta(s)$ write $X,Y,Z$ for the blocks
of $u$. The commutator with $\Delta(s_0)$ belongs to $U$ with
blocks
\[
    (1-s_0)X,\quad (1-s_0)Y,\quad
    (1-s_0^2)Z+s_0(s_0-1)XY.
\]
Thus $n_0(X,Y)\in L_1$. Take $e=n_0\,n_0!$. For every unit $a$,
$\sum_{j<e}a^j\in n_0R$ by grouping into $n_0$ equal blocks modulo
$n_0$. In
\[
  h^e=u'\Delta(s^e),\qquad
  u'=\prod_{j=0}^{e-1}\Delta(s)^j u\Delta(s)^{-j}
\]
with increasing factors, the two adjacent blocks of $u'$ are
$(SX,SY)$ for $S=\sum_{j<e}s^j$. Those of $h^e$ are
$(s^e SX,SY)$. Left multiplication by an element of $U$ with
projection $-(SX,SY)$ cancels the blocks in $u'$ before the final
diagonal multiplication. For the remaining top right block $Z_1$
the commutator now gives $n_0Z_1\in L_2$. Raising to $e$ again
multiplies that block by $\sum_{j<e}s^{2ej}$, so it too can be
canceled. We obtain $\Delta(s^{e^2})$, proving the lemma with
$m=ce^2$.
\end{proof}

\subsection{Two sources of quadratic progressions}

\begin{proof}[Proof of \Cref{g:directions}]
Write $t_{\gamma,Q}=\gamma Q-Q$ and
$U_0=\ker(\chi,\rho_A)$. The least common multiple $h$ of the orders
of $t_{\tau,Q}$ for $\tau\in U_0$ is independent of $Q\in\mathcal O_z$
by normality. It is attained. Indeed the image of $U_0$ modulo $N$
is contained in a product of unitriangular groups at the prime powers
dividing $N$. Each is a $p$-group at its own prime. The image splits
as the product of its primary factors, since taking integer powers
isolates each factor. Choose the maximal order at each prime and
combine the choices.

If $h\ge\sqrt N$, choose such a $\tau_Q$ separately for each $Q$.
Write $V=t_{\tau_Q,Q}$, $W=(\rho_G(\tau_Q)-1)V$, where $\rho_G$
is the linear action. Its difference from the identity squares to
zero for $\tau_Q$, so
\[
         \tau_Q^j Q=Q+jV+\tbinom j2 W.
\]
Average over $Q$, over uniform $j\bmod 2h$, and apply an independent
uniform element $\gamma$ of the finite image of $U_0$. For fixed
$Q,j$ the product $\gamma\tau_Q^j$ is uniform in that image. Thus
the resulting distribution is $\mu_z$. Conditioning on $Q,\gamma$
gives progressions whose two torsion coefficients have joint order
$H=h$, where joint order denotes the least common multiple.

If $h<\sqrt N$, choose $s_*\in(R^\times)^m$ as in the construction
of $s_0$, with $d_0/(s_*^2-1)\in R$, and write $\sigma_*$ for the
lift in \Cref{g:weights}. The kernel of $\rho_G(\sigma_*)-1$ on
torsion is killed by $d_0^2$, first on the quotient and then on
the torus. Since $[\sigma_*,\gamma]\in U_0$, comparison in the two
orders gives
\[
 h(\rho_G(\sigma_*)-1)t_{\gamma,Q}
    =h(\rho_G(\gamma)-1)t_{\sigma_*,Q}.
\]
Hence $N$ divides $d_0^2 h\ord(t_{\sigma_*,Q})$ for each $Q$.
Let $d'=n_0^4$. The two projectors for weights one and two conjugated
by $M$ and multiplied by $d'$ are integral matrices $B_1,B_2$.
Apply them to any integral lift of $(Q-z,1)\bmod N$, reading the
first $D$ entries modulo $d'N$ as points $V,W\in G[d'N]$.
Since inclusion of $G[N]$ in $G[d'N]$ multiplies coordinates by $d'$,
the lift of $s$ acts by
\[
               Q\longmapsto Q+(s-1)V+(s^2-1)W .
\]
The value at $s_*$ shows that the joint order $H$ is at least
$\sqrt N/d_0^2$. Choose a lift for each $m$-th power of a unit
modulo $d'N$. Averaging over these powers and over $Q$ gives $\mu_z$
because the lifts permute the orbit. Conditional on $Q$, the parameter
is uniform on the $m$-th powers of units modulo $H$ by surjectivity
of reduction.

\paragraph{Fourier estimate.}
Fix one conditional progression. From this point $V,W$ refer to
its two coefficients, which in the first case are $\gamma V,\gamma W$
in the notation preceding conditioning. Their joint order remains $H$.
For a frequency $k\in\Z^D$ write $k\cdot V=A'/q$,
$k\cdot W=B'/q$ modulo one with $(A',B',q)=1$.
For either conditional distribution we claim
$|\widehat\nu(k)|\ll_m q^{-1/8}$. Set
\[
    G_q(a,b)=q^{-1}\sum_{j\bmod q}\exp(2\pi i(aj+bj^2)/q).
\]
Translation by $q/(b,q)$ gives zero unless $(b,q)\mid a$.
On squaring, the inner linear sum for a difference $l$ vanishes
unless $q\mid 2bl$, so $|G_q(a,b)|^2\le(2b,q)/q$.
The first progression gives $|G_{2q}(2A'-B',B')|$,
at most $(2/q)^{1/2}$ since a nonzero sum requires $(B',q)\mid 2$.

For the second progression let $U=((\Z/q)^\times)^m$.
Average the substitution $s\mapsto us$ over $u\in U$,
use Cauchy--Schwarz in $s$, and enlarge the outer sum of squares
to all residues. Taking the ratio of the two units after expanding gives
\[
 |\widehat\nu(k)|^2
 \le\frac{q}{|U|^2}\sum_{u\in U}
       |G_q(A'(u-1),B'(u^2-1))|
 \le \sqrt{\frac2q}\left(\frac{q}{|U|}\right)^2
       \sum_{r\mid q}\frac{\#\{x\bmod r:x^2=1\}}{\sqrt r}.
\]
Indeed in a nonzero term $(B'(u^2-1),q)$ divides $A'(u-1)$,
hence divides $u^2-1$. Grouping by $(u^2-1,q)$ gives the second
inequality. The factors $q/|U|$ and the divisor sum are at most
$\prod_{p\mid q}4m$ and $\prod_{p\mid q}(1+4/(\sqrt p-1))$,
respectively. Each is $O_m(q^{1/16})$ by separating the finitely
many small primes. This proves the claim.

\paragraph{Choosing the direction.}
Put $M_0=\lfloor H^{1/(32D^2)}\rfloor$ and $Q_0=H^{1/(2D)}$.
For large $H$ the frequencies of sup norm at most $M_0$ with
$q<Q_0$ cannot span $\R^D$. Otherwise $D$ independent such rows
multiplied by their respective $q$ would give a matrix taking
both $V,W$ to zero modulo one. Its nonzero determinant would be
divisible by $H$, yet at most $D!M_0^D Q_0^D<H$ in absolute value.
Choose $e_\nu$ perpendicular to their span. Convolve $f$ with the
product of the one-dimensional Fej\'er kernels of order $M_0$.
The uniform error is at most $D\,\gLip(f)/(2\sqrt{M_0})$ since
$u^2(\sin(\pi M_0u)/\sin(\pi u))^2/M_0\le 1/(4M_0)$ on
$[-1/2,1/2]$. The perpendicular frequencies contribute zero to the
translation difference. All others together contribute
$O_m(M_0^D Q_0^{-1/8}\|f\|_\infty)$. As $H\gg\sqrt N$ these
bounds give \eqref{g:line}, with bounded $H$ absorbed into the constant.
\end{proof}

\section{Local coordinates and complex separation}\label{g:place}

We work with \eqref{g:extension}, including the cases of a torus and
an abelian variety. For $v\mid p$ use $|p|_v=p^{-1}$, and at infinity
use the ordinary modulus. Write $n_v=[F_v:\Q_v]/[F:\Q]$, using the
place below $v$ on the right. Local averages at a point defined over
an extension are taken on the full $F$-orbit in a fixed embedding
into $\C_v$, the completed algebraic closure. This averages over all
extensions with their local degree weights. We use natural logarithms,
absolute logarithmic heights $h$, and the notation $a_+=\max(a,0)$.

\subsection{Radius and proximity}\label{g:radius}

Compactify the torus fibers by $(\gP^1)^t$ using their transition
functions. The resulting smooth projective bundle product $\bar G$
is equivariant for the action of $G$. For a closed subset $Y$ of $G$
fix homogeneous equations $P_i$ of its closure in a projective embedding
and write
\[
 \lambda_{Y,v}(x)=
 \left(-\log\max_i\frac{|P_i(x)|_v}{\|x\|_v^{\deg P_i}}\right)_+ ,
 \qquad \lambda_{\varnothing,v}=0,
\]
where the norm is the maximum of the coordinates. At finite places
we also use the Berkovich analytification. We use logarithmic
comparisons with additive constants, for example
$\lambda_{Y,v}\ll1+\lambda_{Z,v}$ for $Y\subset Z$.
Indeed powers of the equations of $Z$ are in the ideal of $Y$ on
each normalized affine chart. Products of equations give the maximum
rule up to constants for a finite union. At a complex place this also
compares $1+\lambda_{Y,v}$ in both directions with
$1-\log\Delta_Y$, where $\Delta_Y$ is projective distance to the
closure truncated at one (one for the empty set), by the compact
\L ojasiewicz inequality \cite[Theorem~8]{Hab}.

There is a continuous radial map $b_v:G_{\C_v}^{\an}\to\R^t$ which
on classical points is a homomorphism extending $\log|\cdot|_v$ on $T$.
Write $R_v=\|b_v\|_\infty$. Choose algebraic sections $\sigma_i$
over a finite trivializing cover $U_i$ of $A$, and a continuous
partition of unity $\rho_i$ on the compact analytic base with
$K_i=\supp\rho_i\subset U_i^{\an}$. Use the fiber coordinates
\[
 z_i(x)=x-\sigma_i(\pi x)\in T,\qquad
 \beta(x)=\sum_i\rho_i(\pi x)\log|z_i(x)|_v .
\]
Here $z_i$ denotes the morphism on $\pi^{-1}U_i$. On the
analytification we use the seminorms of its coordinate functions,
take logarithms coordinatewise and extend each weighted term by zero.
The additive defect of $\beta$ on classical points is bounded.
Indeed for $a=\pi x$, $a'=\pi y$ the discrepancy between the three
local logarithms at $x,y,x+y$ is the logarithm of the modulus of
\[
                \sigma_i(a)+\sigma_j(a')-\sigma_k(a+a')\in T .
\]
It is bounded on the compact intersection of the inverse images
of $K_i,K_j,K_k$ under the two projections and addition in
$(A^2)^{\an}$. Average with weights $\rho_i(a)\rho_j(a')\rho_k(a+a')$.
The doubling estimate extends by density, so the series of
successive differences in
\[
                     b_v(x)=\lim_{l\to\infty}2^{-l}\beta([2^l]x)
\]
is uniformly summable. The defect disappears in the limit and
$\beta(x+\tau)=\beta(x)+\log|\tau|_v$ for $\tau\in T(\C_v)$ gives
the claimed restriction.

Over any compact piece of $U_i^{\an}$ the difference
$b_v-\log|z_i|_v$ is bounded, by the uniform estimate and the
transition functions. Thus $\{R_v\le C\}$ is compact in the
analytification for each finite $C$. Indeed over each $K_i$ it is closed
inside the region where every $|z_{i,l}|_v$ is bounded above and
away from zero by fixed constants. This closed polyannulus over
$K_i$ is compact in the analytified projective bundle. At finite
places the compactness here is in the Berkovich topology.

Any continuous map with the same homomorphism and restriction
properties differs from $b_v$ by a bounded amount on classical
points, by evaluating on the sections over the $K_i$. Doubling
gives equality there and hence everywhere. Composing $b_v$ with a
local Galois automorphism gives another such map, since the torus
is split and conjugation preserves the absolute value. Thus all
local conjugates have the same radial vector. At good places the
logarithms in integral charts already agree and add, since the
transition and group law factors are units. They give $b_v$ by
the same bounded comparison on the compact base domains reducing
into the model charts. For a \emph{classical} point $x$ we then have
$b_v(x)=0$ exactly when $x$ extends to the group model over the
valuation ring.

For a quotient $q:G\to G'$ with split tori,
$b'_v q=M_q b_v$, with $M_q$ the matrix on the torus. The difference
factors on classical points through the base, is bounded by compactness
using local sections, and is a homomorphism. In particular $R'_v(qx)
\ll_q R_v(x)$. Torsion differences leave the radius unchanged.
At infinity $\ker b_v=C_G$ since it is compact and the image is
a real vector space.

We record the estimates used below, suppressing $v$. For fixed
rational $h_0$ regular and invertible off $Z$ on $G$,
\begin{align}
 \lambda_{\partial G}(x)&\ll 1+R(x),\nonumber\\
 \lambda_{q^{-1}Y}(x)&\ll 1+R(x)+\lambda_Y(qx),\label{g:compare}\\
 \big|\log |h_0(x)|\big|&\ll 1+R(x)+\lambda_Z(x).\nonumber
\end{align}
The first follows on compact base charts using the coordinates
$z_i,1/z_i$ of the boundary. For the second apply the closed-set
comparison on the closure of the graph, including the boundary in
the first factor. For the last, cover $G\setminus Z$ by finitely
many principal opens $D_+(H)$ contained in it. On each, $h_0$ is a
quotient of a form by a power of $H$ of the same degree. Use the
largest normalized denominator, whose common zero locus with the
other denominators is contained in $\bar Z\cup\partial G$.
Repeat for $h_0^{-1}$.

If $f_a$ is a nonzero rational function transforming under fiber
translation by the character $a\in\Z^t$, let $Y_0$ contain the zeros
and poles of its coefficient section on $A$. Then
\begin{equation}\label{g:char}
 \left|\log|f_a(x)|_v-\langle a,b_v(x)\rangle\right|
       \ll 1+\lambda_{Y_0,v}(\pi x).
\end{equation}
In a trivialization $f_a=c_a(\pi x)z^a$, and one applies the
denominator argument to the base on compact pieces, with the chart
complement a bounded distance away. The same argument, using
powers in the ideal on each affine chart, gives the following useful
form. For fixed Laurent equations $F_\gamma$ of $Y$ over a base
chart and a compact piece therein, there are $c,C>0$ with
\begin{equation}\label{g:aff}
  \log|F_\gamma(x)|_v\le C(1+R_v(x))-c\lambda_{Y,v}(x).
\end{equation}
Indeed after homogenization on the fiber the equations vanish on
the closure over that chart. Apply the ideal inclusion on finitely
many normalized projective charts and then dehomogenize, at cost
$O(1+R_v)$.

\subsection{Periods for a semiabelian logarithm}

Here we describe explicitly the geometric input to the
finite-precision comparison theorem of \cite{Pink}. The presentation
matters because we will preserve a relation of logarithms while
changing a point on the comparison graph.

\begin{lemma}\label{g:spheres}
Fix algebraic Lie coordinates on $G/\gbar$, a compact subset of
$G(\C)$ in a prescribed open set and finitely many algebraic points
of $G$. There is a smooth connected algebraic base $S$, a morphism
$h:S\to G$, and a direct sum of path-geometric systems on it with
the following properties. The compact set is covered by images of
finitely many compact pieces inside marked open charts mapping
into the prescribed open set. The fixed algebraic points have
algebraic lifts in marked charts. On each such chart a logarithm
$V$ of $h$ and a fixed period basis $\Pi_l$ of $G$ have coordinates
rational over $\gbar$ in base coordinates, comparison matrices and
inverses, including a Tate block. The expressions for $\Pi_l$ are
constant on the chart. The expressions have bounded denominators
away from zero on slightly enlarged compact pieces.
\end{lemma}

\begin{proof}
Let $C$ be a smooth affine curve, $o\in C(\gbar)$, $t\in C-\{o\}$.
On $C\times(C-\{o\})$ let $D$ be the two disjoint endpoint sections
$o,t$, with canonical section $s_D$ of $\cO(D)$. In the total space
of $\cO\oplus\cO(D)$ use the surface family
\[
                             uv=s_D .
\]
This is smooth and affine over the parameter. In
$\bar C\times\gP^1_u$ over the parameter, blow up the two endpoint
sections at $u=0$. Delete the strict transform of $u=0$, the section
at infinity and the fibers over $\bar C-C$. The remaining chart is
$v=s_D/u$, and the deleted divisors give a relative simple normal
crossings boundary in a smooth projective family. Thus the top
cohomology $H^2$ with unit anchor is a generator in
\cite[Definition~6.7 and Proposition~10.1]{Pink}.

For a regular differential $\xi$ on $C$ the relative form
$\alpha=(du/u)\wedge\xi$ extends regularly, since for a local
parameter $a=uv$ at an endpoint, $(du/u)\wedge da=du\wedge dv$.
Above a path from $o$ to $t$ avoiding the endpoints in its interior,
take the circles $|u|=\|s_D\|^{1/2}$ for a smooth Hermitian metric.
They collapse at both ends. Straight local paths with quadratic
reparametrization at the ends give a piecewise smooth sphere cycle,
oriented with the circle first. Its period is
\[
               \int_\Sigma\alpha=2\pi i\int_o^t\xi.
\]
A loop avoiding the endpoints gives the same identity with a torus
cycle. Locally the cycles vary continuously and hence are flat in
homology. If $c$ is Betti-to-de Rham comparison and $\theta=2\pi i$,
the path integral is $\theta^{-1} b c^{-1}[\alpha]$ for a fixed
integral row $b$. The class of the relative algebraic form has
algebraic coordinates in the chosen frame. The loop expressions
are locally constant and remain constant by analytic continuation.

Take $\dim G$ smooth affine curves through the identity with tangent
vectors forming a basis, for example by taking coordinate axes in
an \'etale chart and shrinking. Use the pullbacks of the invariant
differentials. Addition from their product has invertible differential
at the base points. Over a nonempty open $V_0$ in $G$ it is finite
\'etale and surjective, and we can avoid the images of the loci
where any endpoint equals its base point. Take connected finite
\'etale levels killing Betti monodromy modulo four on the punctured
curves. Use two copies of their product and let $h$ be the difference
of the two sums. Every $x$ lifts at a submersion point by choosing
$y\in V_0\cap(x+V_0)$ and lifting $y,y-x$, algebraically for
algebraic $x$. The path integrals give $V$. Loops on $V_0$ generate
$H_1(G,\Z)$, by perturbation off the complement of real codimension
at least two. Positive multiples lift to loops under the finite
cover, so the curve periods span the period lattice rationally.

Use the product and direct sum convention and the markings following
\cite[Definition~6.7]{Pink}, with the decomposition in all three
realizations, a separate Tate summand and slightly larger sectors
for continuation. Small interior charts and then compactness give
the finite cover. Shrinking to principal affine charts before
taking compact pieces bounds the inverses of all denominators.
\end{proof}

\subsection{A pointwise estimate at infinity}

\begin{proposition}\label{g:arch}
Let $Y\subsetneq G_{\gbar}$ be a fixed closed subset with algebraic
defining equations, and $P_i$ fixed algebraic points of $G$.
There are constants $C,B\ge1$ such that if $x\in G(\C)\setminus Y$
and $[n]x=\sum_i[m_i]P_i$ for integers $m_i$ and $n>0$, then
\[
 \lambda_{Y,\infty}(x)
   \le C(1+R_\infty(x))+C\big(\log(2+n+\|m\|_\infty)\big)^B .
\]
The constants include the embedding and equations.
\end{proposition}

\begin{proof}
We spell out the specialization of
\cite[\S\S7.1, 7.4--7.6, Theorem~7.6(ii)]{Pink}. Use its countably
saturated elementary enlargement $\mathrm U$, realized by a
nonprincipal ultrapower on the positive integers, and precision
parameter $g=0$. For a positive infinite $u$, a subpower is bounded
by $u^\delta$ for every standard rational $\delta>0$. A number is
moderate when its positive logarithm of modulus is subpower, and
negligible when zero or its inverse fails to be moderate. The latter
form the maximal ideal of the former ring. Low polynomials have
subpower degrees, list lengths and logarithmic coefficient heights
over a single field of subpower degree, in fixed ambient dimension.
Their evaluation preserves residues. The assertion we need gives
a representative of the same residue on the comparison graph with
\emph{gap}, meaning every low polynomial taking a negligible value
there vanishes. It applies to a moderate graph point of a fixed
presented system, including inverse matrices and inverses of local
boundary equations. Markings continue in a slightly larger sector.
We use no free coordinates.

If the estimate fails, take the $j$-th violation with $C=B=j$.
In the ultrapower $u=\lambda_{Y,\infty}(x)$ is infinite,
$R_\infty(x)=o(u)$ and $\log(2+n+\|m\|_\infty)\le u^{o(1)}$.
Over a fixed compact piece of an affine trivialization write
$x=\sigma(a)+\iota(z)$, where $\iota:T\to G$ is the inclusion.
Choose a nonvanishing equation $\sum f_k(a)z^k$ as in
\eqref{g:aff}. Delete zero subsums until no nonempty subsum vanishes.
Divide by $z^{k_0}$ of largest modulus among the remaining monomials.
The cost in the logarithm is $O(1+R_\infty(x))$, so the result
is negligible. Keep the indices $J$ for which $w_k=z^{k-k_0}$
is not negligible. The index $k_0$ remains, the coefficients are
bounded, and
\begin{equation}\label{g:tiny}
                   0\ne \sum_{k\in J} f_k(a)w_k
                    \quad\text{is negligible}.
\end{equation}

Apply \Cref{g:spheres} to the compact section image and the $P_i$.
Use one moving lift $t$ of $\sigma(a)$, with logarithm $V$, and
separate factors with fixed algebraic lifts of $P_i$, with logarithms
$V_i$. Include for each $k\ne k_0$ in $J$ the Kummer path system
at $w_k$, pulled back by $w_k=b_k^4$ for level four.
The comparison has rows $(1,0)$ and $(L_k,\theta)$ with
$L_k=\log w_k$. Its presentation on the dense open $w_k\ne1$
uses $xy=(z-1)(z-w_k)$ with $z\ne0$ and the indicated Tate twist,
and the two endpoint symbols give the extension at one
\cite[\S10.1, The Kummer system and its arithmetic normalization]{Pink}.
Choose bounded arguments, $L_{k_0}=0$. Since both $w_k$ and its
inverse are moderate, so are the boundary coordinates and inverse
matrices in these factors. The other factors are on compact pieces.
Thus this single direct sum on the product base is eligible for the
comparison theorem.

Choose a torus logarithm $\ell$ of $z$ with bounded imaginary parts.
Its size is $O(1+R_\infty(x))=O(1+\|m\|_\infty/n)$ by additivity.
There are period coefficients $h_l$ with
\[
 U_*=\sum_i m_i V_i+\sum_l h_l\Pi_l-nV=n\,d\iota(\ell).
\]
A fixed real left inverse of the period basis gives
$|h_l|\ll n+\|m\|_\infty$. Choose algebraic linear forms $\rho_k$
restricting via $d\iota$ to $k-k_0$. For bounded integers $j_k$,
\[
      d\pi(U_*)=0,\qquad n(L_k-j_k\theta)=\rho_k(U_*).
\]
These and $h(t)=\sigma(\pi h(t))$ are low equations after clearing
denominators. Notice that the unrestricted torus logarithm $\ell$
has disappeared.

Take the representative with gap. All cleared denominators on the
compact pieces stay nonzero, and the moving lift stays in the slightly
larger marked chart. The fixed algebraic lifts stay fixed by their
coordinate equations, so their comparisons and the $V_i$ do too.
The periods are constant there and the Tate block is unchanged.
The first equation forces $d\pi(V')=d\pi(V)$, hence $a'=a$.
The section equation now gives $\exp_G V'=\exp_G V$.
The difference is infinitesimal and a period, so $V'=V$.
The remaining equations give $L'_k=L_k$ and $w'_k=w_k$.
But the low polynomial obtained by clearing denominators in
\eqref{g:tiny} must vanish at the new point. This contradicts its
unchanged nonzero value.
\end{proof}

\section{From a small subgroup to orbital tails}\label{g:tails}

We prove a consequence of \Cref{thm:local} which will be used both on
the abelian quotient and on quotients that retain some of the torus.
The local theorem concerns one fixed local field. A conjugate may
generate a very large extension of that field. The reduction to a fixed
field uses several conjugates at once.

Let $P_j$ be generic in the division group of fixed points
$P_1^*,\ldots,P_s^*\in G(F)$, and write
$[P_j]_{\Q}=\sum_i r_{ji}[P_i^*]_{\Q}$. In the following estimates
$H_j\ge1$ is \emph{any} sequence such that
$\|r_j\|_\infty\ll H_j$. We keep this same sequence under every
quotient. Let $Q$ be uniform on $\mathcal O_{P_j}$. For a quotient
$q:G\to G'$ defined over $F$ the image $qQ$ is uniform on the
corresponding orbit. With $z=qQ$, $N=N_F(z)$, $d=[F(z):F]$ and
$D'=\rank H_1(G'(\C),\Z)$, \Cref{g:den} gives
\begin{equation}\label{g:cost}
  [n]z=\sum_i[e_i]qP_i^*,\quad
  n+\|e\|_\infty\ll d^{16}H_j,\qquad d\le N^{D'}.
\end{equation}
Each image in a positive-dimensional quotient is generic, even
allowing the choice of conjugate to vary with $j$, since each
geometric closed subset has only finitely many conjugates.
We arrange that the tori in the finitely many quotients used below are
split, extending $F$ before forming the averages.

\subsection{Points in a fixed local field}

\begin{lemma}\label{g:fixedfield}
Fix $v\mid p$, a finite extension $L/F_v$ and a proper closed subset
$Y$ of $G'$ over $F$. Suppose $j$ tends to infinity along a subsequence,
$z=qQ\in G'(L)$, $W\to\infty$ and $d H_j\le W^{O(1)}$. Then
\[
                   \lambda_{Y,v}(z)\le C(1+R_v(z))+W^{o(1)} .
\]
Here $C$ depends only on the fixed group, target, local data and
coordinates. The subpower assertion allows dependence on the fixed
polynomial bound and the generators.
\end{lemma}

\begin{proof}
First suppose $R_v(z)\le W^{o(1)}$ and
$\lambda_{Y,v}(z)\ge W^\epsilon$ along a subsequence, with fixed
$\epsilon>0$. Choose a compact open subgroup $U_0$ in a fixed affine
chart $V$ at zero with closed coordinates $\xi$, as in
\Cref{thm:local}. For a pure torus $G'$ first apply that theorem to
$G'\times E_\circ$ with $E_\circ$ given by $y^2=x^3-x$, using the product of $V$
and the chart $Y\ne0$ at $[0:1:0]$ of the projective cubic. Let
$\widetilde U_0$ be the resulting compact open subgroup and put
$U_0=\{x\in G'(L):(x,0)\in\widetilde U_0\}$. This is compact open
in $G'(L)$. A forbidden sequence for any fixed $U\le U_0$ as in
the theorem would give one in the product with
$\widetilde U=\widetilde U_0$, by adjoining zero to every point
and ignoring the elliptic coordinates in the polynomials. This
uses no openness of $U\times\{0\}$ in the product.

Translate $z$ by the negative of
$\tau=(p^{t_1},\ldots,p^{t_{t'}})$ in the split torus so that
$z-\tau$ has radius at most $\log p$, with $|t_l|\ll1+R_v(z)$.
The set of such translated points is relatively compact in $G'(L)$,
by compactness of the base and bounds above and below on the torus
coordinates on compact base charts. Pass to a subsequence tending to
$x_0$. Take an affine trivialization $M$ over the base near $\pi'x_0$.
On $M\times V$ choose a principal open containing $(x_0,0)$ on which
addition lands in $M$. Such opens over $F$ cover the locus in
question. Denote its equation by $h_0$. On a product of a small coset
$x_0+U$ and a compact open subgroup $U\le U_0$ we can arrange
$|h_0|_v$ constant and nonzero. Choose an algebraic
$a_0\in x_0+U$ defined over a fixed number field $F\subset E\subset L$.
For this density assertion, approximate a minimal polynomial of a
primitive local generator over $F_v$ by one over $F$. Hensel's and
Krasner's lemmas give a dense number subfield of $L$. Approximate
in \'etale coordinates over that field and use the local inverse
and quasi-finiteness to obtain the required algebraic point.

Now $y=z-\tau-a_0\in U$. In the equations of \eqref{g:aff}, the
base coordinate is that of $a_0+y$ and the fiber coordinates are
those of $a_0+y$ multiplied by $p^{t_l}$. Clearing denominators by
a fixed power of $h_0(a_0,y)$ gives polynomials in $\xi(y)$ over $E$.
Indeed all the fixed functions of $a_0+y$ are in the localization
of the affine coordinate ring by this one element. The degrees are
bounded and the coefficient heights are $O(1+\max_l|t_l|)$.
At least one value is nonzero, and by \eqref{g:aff} it has modulus
at most $\exp(-cW^\epsilon)$ for some fixed $c>0$ eventually.

The relation \eqref{g:cost} for $y$ now involves the additional
fixed generators $a_0$ and the coordinate copies of $p$, with
coefficients $-n$ and $-nt_l$. Its integer vector lies in the
sublattice of combinations of these and the old generators with
radial map zero. Express it in a fixed lattice basis, at bounded
linear cost. The resulting points lie in the compact kernel of
$b_v$ in $G'(L)$, so multiplying through by the index of $U$ there
puts these fixed generators in $G'(E)\cap U$. All integer sizes
are still polynomial in $W$. Taking the largest power of two
below $cW^\epsilon$ contradicts \Cref{thm:local}. This proves the
subpower bound at small radius.

For arbitrary radius, a rational function is a quotient of two
sums of terms of distinct torus weights by trivializing over the
function field of the base. For any such finite family $(f_a)_{a\in I}$
of nonzero terms write, for $\varnothing\ne J\subset I$,
\begin{equation}\label{g:loss}
  L_{J,v}(x)=
  \left(\log\frac{\max_{a\in J}|f_a(x)|_v}
                    {|\sum_{a\in J} f_a(x)|_v}\right)_+ .
\end{equation}
Genericity avoids zeros and poles of these finitely many rational
functions eventually. Let $Y_0$ be the union of zeros and poles of
the coefficient sections. When the base is a point take $Y_0$ empty.
For $|J|\ge2$ let $q_J$ quotient out the identity component in the
torus of the common kernel of the weights $a-a'$, $a,a'\in J$.
The ratios $f_a/f_{a_0}$, $a_0\in J$, and their sum descend to the
quotient. Let $Z_J$ be the union of their zero and pole sets.
By \eqref{g:compare} and functoriality of the radial map,
\begin{align}
 R_J(x):=R_v(q_J x)&\asymp
      \max_{a,a'\in J}|\langle a-a',b_v(x)\rangle|,\label{g:spread}\\
 L_{J,v}(x)&\ll 1+R_J(x)+\lambda_{Z_J,v}(q_J x).
 \label{g:lossbound}
\end{align}
The first assertion uses that the differences span the rational
character space of the quotient torus.

We claim $L_{I,v}(z)\le W^{o(1)}$. Induct on the number of terms.
It holds for one. The small-radius case on the base makes
$\lambda_{Y_0,v}(\pi'z)$ subpower, so by \eqref{g:char} the differences
between actual log moduli and the radial weights are subpower.
Let $B$ be one plus twice the maximum of these absolute errors plus
the maximum loss of a nonempty proper subsum. If the spread of the
actual log moduli exceeds $2|I|B$, an adjacent gap greater than $2B$
splits off a nonempty top block. Its sum dominates all the lower
terms by the definition of $B$. Otherwise $R_I(z)\ll B$ and we
apply the small-radius result on the quotient in \eqref{g:lossbound}.
In both cases the claim follows. The projected degrees have only
decreased. Finally divide any nontrivial homogeneous equation by
the appropriate power of a largest coordinate. Express each of the
finitely many resulting rational functions as a quotient as above.
The claim, \eqref{g:char} and the triangle inequality bound the
absolute log modulus by $C(1+R_v(z))+W^{o(1)}$, as required.
\end{proof}

\subsection{The exceptional locus of a target}

For irreducible $Y\subsetneq G'$ with finite stabilizer let $W(Y)$
be the union of the cosets of positive-dimensional connected algebraic
subgroups contained in $Y$. It is closed. Indeed, on
$Y\times\gP(\Lie G')$ impose vanishing of the derivatives of local
equations to every order along the indicated invariant direction.
This is a closed condition independent of the equations by the
product rule, and its projection is closed. Over $\C$ the condition
gives a whole complex one-parameter orbit by continuation. Its
Zariski closure is a translate of a positive-dimensional algebraic
subgroup. Conversely such a translate supplies a direction.
This argument also defines the locus over the field of the data.
The locus is proper. Otherwise a complex point generic over $\gbar$
would lie on such a coset, hence in $Y\cap(Y-u)$ for a torsion point
$u$ outside the finite stabilizer. This is a proper algebraic subset
over $\gbar$.

We use the following consequence of uniform Mordell--Lang
\cite[Proposition~2.3, Theorem~4.5 and Corollary~4.6]{Scanlon}.
There is a bound $m$ on the size of
$(x+G'_{\tor})\cap(Y-W(Y))$ for all geometric $x$. In fact the
closure of the torsion in each translate of $Y$ is a union of
uniformly boundedly many torsion cosets. Those of positive dimension
give no points outside $W(Y)$. This applies over $\C_v$ too. The
translates in question can be taken over $\gbar$ when testing
algebraic points, or the finite data witnessing more than $m$ points
can be embedded into $\C$ over $\gbar$.

\begin{lemma}\label{g:lock}
Take $F$-equations for $Y$ and $W(Y)$ as above.
At a finite place there are a fixed finite extension $L/F_v$ and a
constant $C$ such that, for any algebraic $z$ with a positive multiple
in $G'(F_v)$,
\[
   \lambda_{Y,v}(z)> C(1+R_v(z)+\lambda_{W(Y),v}(z))
                \quad\Longrightarrow\quad z\in G'(L).
\]
\end{lemma}

\begin{proof}
First, the proximity to a fixed closed subset $Z$ over a finite
local field is bounded on torsion outside $Z$, on any power of $G'$.
We give the passage from \cite[Theorem~0.2 and \S1.1]{Corpet} to
our equations because the affine distance there uses a maximum
over a cover. If the bound failed, take a limit point of the
torsion points in the compact analytic set of radius zero. The
limit $\xi$ lies on $Z$. Cover the group by finitely many affine
opens all containing the scheme point underlying $\xi$. For each
point and that scheme point one can choose a homogeneous form
vanishing on the boundary and missing both by prime avoidance,
then take a finite subcover. Scale all affine coordinates by large
powers of a uniformizer so that their moduli are less than one near
$\xi$ on the common intersection. In each chart the ideal of integral
polynomials vanishing on $Z$ is finitely generated over the valuation
ring polynomial algebra. The values of the generators tend to zero,
and dominate those of every integral polynomial in the ideal there.
This contradicts the cited separation on that fixed cover.

Consider the difference map
$\delta(x_0,\ldots,x_m)=(x_i-x_0)_{1\le i\le m}$. The complement
of $\delta((Y-W(Y))^{m+1})$ is constructible, hence a finite union
of differences $F_l-Z_l$ of closed subsets with $Z_l\subset F_l$.
On the closure of the graph over $F_l$, if all the $x_i$ lie in
$\bar Y$, either the differences lie in $\bar Z_l$, some $x_i$
lies in $\overline{W(Y)}\cup\partial G'$, or the differences are
on the boundary. This follows on the open group from the definition,
and the boundary alternatives cover its complement. The projective
ideal comparison bounds $\min_i\lambda_{Y,v}(x_i)$ by a constant
times one plus the maximum proximity to these alternatives.
If $z$ has local degree greater than $m$, take $m+1$ distinct local
conjugates for the $x_i$. Their differences are torsion and belong
to the complement by the choice of $m$. Their boundary and
$Z_l$ proximities are bounded, whereas all $x_i$ have the same
proximities to $Y,W(Y)$ and the same radius. This proves the desired
inequality in contrapositive form. There are only finitely many
extensions of a fixed $p$-adic field of degree at most $m$ inside
a fixed algebraic closure, so their compositum works.
\end{proof}

\subsection{A uniform real segment estimate}

At a complex place write $c:\R^{D'}\to C_{G'}$ for the period
parametrization and $\Delta_*=\min(\Delta_{W(Y)},\Delta_{\partial G'})$.
For some fixed $\alpha>0$, uniformly in $x\in\bar G'(\C)$ and
$\|e\|=1$,
\begin{equation}\label{g:segment}
 \left|\{u\in[0,1]:\Delta_Y(x+c(ue))\le2e^{-s},\
                     \Delta_*(x+c(ue))\ge e^{-\alpha s}\}\right|
                   \ll e^{-\alpha s}
\end{equation}
for large $s$, where bars denote Lebesgue measure.

To see this, take the sum $\Phi$ of squares of absolute values of
the homogeneous equations normalized by the corresponding powers of
the Euclidean norm. It is real analytic. For some $m\ge1$ the
derivatives of orders $0,\ldots,m$ along the segment at zero have
common zero set contained in
$(\overline{W(Y)}\cup\partial G')\times S^{D'-1}$. Indeed the
invariant derivatives of the algebraic equations generate a
finitely generated ideal in each chart with projective direction
parameters. A finite order suffices there by Noetherianity, and
doubling this order detects the leading nonzero term of the sum of
squares. A finite cover suffices. The real velocity in Lie coordinates
is nonzero. The compact \L ojasiewicz inequality \cite[Theorem~8]{Hab}
now bounds the largest derivative below by $c_0\Delta_*^D$ for some
$c_0,D>0$. The functions are restricted analytic in finitely many
compact charts. Also $\Delta_Y\le 2e^{-s}$ implies
$\Phi\ll e^{-c_1s}$ for a fixed $c_1>0$.

Divide the interval into $O(e^{\alpha Ds})$ intervals of sufficiently
small constant times $e^{-\alpha Ds}$ in length. On every interval
meeting the indicated set one derivative of order $1\le k\le m$
has modulus at least $(c_0/2)e^{-\alpha Ds}$ throughout, by a
uniform bound on the next derivatives, provided $\alpha D<c_1$.
If the set in this interval has length $l>0$, take $k+1$ points
of it separated by $l/(2k)$, successively from the left.
The divided difference mean value theorem gives
$l\ll\exp(-(c_1-\alpha D)s/k)$. Choose $\alpha\le1$ small enough
that $(c_1-\alpha D)/m-\alpha D\ge\alpha$. Summing proves
\eqref{g:segment}.

\subsection{Tail bounds with the original scale}

\begin{proposition}\label{g:bound}
For each fixed proper target $Y$ on a quotient $G'$ there is
$\delta_Y>0$ such that, for every fixed $B,M>0$ and fixed place $v$,
\begin{equation}\label{g:tail}
 H_j\le t^B,\quad R_v(qP_j)\le t^{\delta_Y}
     \quad\Longrightarrow\quad
 \gP\{\lambda_{Y,v}(qQ)>t\}\ll_{v,B,M} t^{-M}
\end{equation}
for all sufficiently large $j,t$. For each fixed sum as in
\eqref{g:loss} we also have, without a radius restriction,
\begin{equation}\label{g:tailL}
 H_j\le t^B\quad\Longrightarrow\quad
                 \gP\{L_{J,v}(Q)>t\}\ll_{v,B,M,J}t^{-M}.
\end{equation}
Here we take the field of the orbits large enough for the finite
collection of targets and quotients in the proof. The implied
constants and the lower thresholds for $j,t$ may depend on $v$
and all fixed data, including the sequence. The exponent $\delta_Y$
can be chosen simultaneously for all finite places and then
decreased to work at the finitely many infinite places.
\end{proposition}

\begin{proof}
Split into geometric components, quotient by a positive-dimensional
connected stabilizer if present, and for finite stabilizer pass to
$W(Y)$. This gives a finite recursion, since apart from splitting
into components the target dimension decreases. For a stabilizer
quotient use \eqref{g:compare} and reduce the exponent $\delta_Y$
strictly below one and below the exponent downstairs. For a union
take an exponent smaller than every component exponent. All fields
and splittings can therefore be fixed in advance, including the
targets in \eqref{g:lossbound} for all subsums. Put
$\delta_\varnothing=1$.

For an irreducible target with finite stabilizer, at a finite place
take $\delta_Y<\min(1/2,\delta_{W(Y)}/2)$. The probability of
$\lambda_{W(Y),v}>t^{1/2}$ is $O(t^{-M})$ by induction, using
$2B,2M$. Otherwise \Cref{g:lock} puts all points of depth greater
than $t$ in one fixed $L$. At most $\#G'(L)_{\tor}$ points of the
orbit are there, by taking differences. This number is finite since
the torsion is in the compact radial kernel and a sufficiently small
open logarithm group is torsion free. For $d>t^M$ this suffices.
For $d\le t^M$ a violation along $j,t\to\infty$ contradicts
\Cref{g:fixedfield} with $W=t$ since $dH_j\le t^{M+B}$ and
$t^{\delta_Y}=o(t)$.

At infinity choose $0<b<1/(2\max(1,B_Y))$, where $B_Y$ is the
exponent of \Cref{g:arch}, and take
$\delta_Y<\min(b/4,b\delta_{W(Y)}/4)$. If $\log N\le t^b$ then
\eqref{g:cost} and \Cref{g:arch} give depth $o(t)$. Otherwise
discard the event $\lambda_{W(Y),v}>t^{b/4}$ by induction.
With $s=t^{b/2}$, the remaining event of depth greater than $t$
lies in $\Delta_Y\le e^{-s}$ and $\Delta_*\ge2e^{-\alpha s}$
for large $t$, by the boundary and distance comparisons. Majorize
it by a product of two piecewise linear cutoffs in the distances,
supported on the set of \eqref{g:segment} and bounded by one. Its
Lipschitz constant in flat coordinates is $O(e^s)$ uniformly,
since the action is smooth on the compactification. Apply
\Cref{g:directions} to each conditional measure, integrating the
translation length from zero to one in its own direction. By
\eqref{g:segment} the bound is
$O(e^{-\alpha s}+\exp(s-c t^b))$ for fixed $c>0$, also after
averaging the components. This proves \eqref{g:tail}.

For \eqref{g:tailL} induct on $|J|$, the singleton case being zero.
Take $0<\omega<\min(1,\delta_{Z_J})$. If $R_J\le t^\omega$,
\eqref{g:lossbound} reduces the assertion to \eqref{g:tail}
at a fixed multiple of $t$, increasing $B$ slightly. Otherwise
discard $\lambda_{Y_0,v}(\pi Q)>t^{\omega/2}$ by \eqref{g:tail}
on the base, which has zero radius. By \eqref{g:spread} the
radial weights have an adjacent gap $\gg_J t^\omega$ in decreasing
order. Split there, retaining the upper block $J'$. By
\eqref{g:char} the sum of the lower terms has modulus at most
\[
   |J|\exp\big(O(1+t^{\omega/2})-c_J t^\omega\big)
       \max_{a\in J'}|f_a(Q)|_v .
\]
If $L_{J',v}\le t^{\omega/2}$, this is less than half the modulus
of the upper sum, so $L_{J,v}\le t^{\omega/2}+\log 2<t$.
For the finitely many possible upper blocks apply induction with
$2B/\omega,2M/\omega$. This argument includes $A=0$.
\end{proof}

In particular for any nonnegative $Z$ bounded by a constant times
one plus a loss or a proximity on a quotient of radius zero, we have
\begin{equation}\label{g:ui}
 \frac{\gE(Z-U)_+}{H_j}
 \le\frac{(\sqrt{H_j}-U)_+}{H_j}
     +\frac{1}{H_j}\int_{\max(U,\sqrt{H_j})}^\infty C t^{-2}\,dt
 \ll U^{-1}
\end{equation}
for all large $j,U$. Indeed take $B=3,M=2$ to absorb fixed
rescalings when $H_j\le t^2$. The splitting point in this integral
uses the original $H_j$ also for losses on lower-dimensional
quotients.

\section{Bounded coefficients and differences of conjugates}\label{g:limits}

Assume now that the rational vectors $r_j$ are bounded. We will use
ordinary weak equidistribution only for bounded tests. The estimates
of \Cref{g:tails} will then remove the truncation. At a finite place
one must distinguish an analytic product from a topological product.
All random tuples below are formed first on classical points.

\subsection{The joint difference law}

Let $Q_0,\ldots,Q_k$ be independent and uniform on $\mathcal O_{P_j}$.
Their differences from $Q_0$ give a torsion point
\[
              D_{j,k}=(Q_1-Q_0,\ldots,Q_k-Q_0)\in G^k.
\]
For fixed $k$ its law converges at each place to the canonical torsion
limit $\eta_k$ on $(G^k)_{\C_v}^{\an}$. This measure is invariant under
all torsion translations and gives mass zero to every proper algebraic
closed subset, including ones defined over $\C_v$.

Here are details of the topology we use. At a finite place the image of
$\gbar$ in $\C_v$ is countable and dense. For $x$ algebraic over
$\Q_p$, approximate a monic polynomial $P$ of degree $n$ annihilating
$x$ by monic rational polynomials $P_i$ of the same degree. Some root
of $P_i$ has distance at most $|P_i(x)|_v^{1/n}$ from $x$. Then
pass to the completion. On bounded coordinate boxes this countable
coefficient field suffices to approximate polynomial seminorms
uniformly. Using rational intervals gives a countable base, so the
locally compact Hausdorff spaces here are metrizable. In particular
we can take subsequential limits on compact spaces. Convergence on
compactly supported continuous tests to a probability measure gives
ordinary weak convergence, by cutting off outside compact sets of
arbitrarily large limiting mass.

To prove the assertion, observe first that for every positive-dimensional
quotient $\psi$ over a fixed finite extension $F'/F$,
\[
      \min_{Q\in\mathcal O_{P_j}}[F'(\psi Q):F']\longrightarrow\infty .
\]
Otherwise, splitting the torus over a further fixed extension,
\Cref{g:den} gives only finitely many possibilities for the integer
relation and hence for $\psi Q$, contradicting genericity.
Every algebraic subgroup of $G^k_{\C_v}$ descends to $\gbar$. Indeed
its identity component has dense torsion, as in \Cref{g:reverse},
and each component has a torsion representative by divisibility.
For any proper subgroup, write a nonzero quotient killing it as
$\sum_i\psi_i(x_i)$, with $\psi_l\ne0$. Condition on the $Q_i$ for
$i\ne l$, including $Q_0$. Membership of $D_{j,k}$ in the subgroup
fixes $\psi_l(Q_l)$. Split the original orbit into orbits over a
field defining the maps. On each, the image is uniform on a full
orbit. The displayed minimum for the map to its image proves that
the probability tends to zero.

The law of $D_{j,k}$ is a mixture of full torsion orbits.
By K\"uhne's strong equidistribution theorem
\cite[Theorem~1 and (1)]{Kuhne} on $G^k$, any strict sequence of
torsion points has the asserted limit, since the canonical heights
are zero. For a fixed test and tolerance the orbits violating this
tolerance lie in finitely many proper subgroups. Otherwise enumerate
the countably many such subgroups and choose a violating point
avoiding the first $l$ at step $l$. Thus the preceding probability
bound gives convergence of the mixture. For a fixed torsion
translation, work over a field defining it. The translated laws
also escape proper subgroups since adjoining one torsion point to
a proper subgroup still gives a proper subgroup. Both laws have the
same limit by the theorem over the larger field, proving invariance.
If an irreducible proper closed subset of least possible dimension
had positive mass, its distinct torsion translates would have pairwise
null intersections. There could be only finitely many of them.
Divisibility makes the action of the torsion group on this finite
set trivial, contradicting its Zariski density.

\subsection{Compact tori and abelian skeletons}

At infinity, translate each orbit to $C_G$ by subtracting the positive
real torus element with logarithm $b_v(P_j)$. For each nontrivial
character of $C_G$ the squared modulus of its average is its average
on $D_{j,1}$, tending to zero since $\eta_1$ is Haar measure.
Thus on every subsequence with limiting radial vector the original
law converges to translated Haar measure on the corresponding
compact coset.

\begin{lemma}\label{g:skeleton}
If $G=A$ is abelian, at each finite place the orbit measures converge
to the canonical probability on the skeleton of $A^{\an}_{\C_v}$.
\end{lemma}
\begin{proof}
Write the Raynaud uniformization as $p:E\to A^{\an}=E/M$ with
$q:E\to B^{\an}$ a torus extension of a good reduction abelian variety
of dimension $b$. The valuation map on $E$ descends to
$\operatorname{trop}:A^{\an}\to\R^r/\Lambda$ with skeleton section
$u\mapsto\xi_u$. We use \cite[\S4, Lemma~4.6, Example~7.2 and
Corollary~7.3]{Gubler}. The canonical probability is the image of Haar
probability under this section, also for powers. This is exactly
$\eta_k$ on $A^k$, by applying \cite[Theorem~3.7]{Yuan} for doubling
and \cite[Theorem~1]{Kuhne} to the same generic sequence of torsion
points, which exists by countability and torsion density. The
character argument applied to tropicalization on classical points
shows that any weak limit $\nu$ of the original laws projects to Haar
probability. It remains to force support on the skeleton.

Suppose $b>0$. For a proper closed set $Z$ in the special fiber
$\widetilde B$, let $U_Z$ consist of points having some lift whose
$q$-image reduces into $Z$. This set is open by anticontinuity of
reduction and openness of the lattice quotient. If it has positive
$\nu$-mass, take an open set $U$ of positive mass with compact closure
$K\subset U_Z$. In $(A^{b+1})^{\an}$ take the intersection of the
inverse images of $K$ under all projections. Its image $D$ under
the analytic difference map to $(A^b)^{\an}$ is compact.
It misses the skeleton. Indeed realize a point of the intersection
over a complete algebraically closed extension of its completed
residue field. Using the local sections of the lattice quotient,
lift all its coordinates with base reductions in $Z$. The lifted
differences have joint reduction in the image of $Z^{b+1}$ under
the difference map on $\widetilde B$. This image has dimension
at most $(b+1)(b-1)<b^2$. In contrast, any lift of a skeleton
point has generic base reduction by the supremum norm description
of the skeleton, preserved by translations by lattice elements.
But the closed-set and open-set weak convergence inequalities on
the chosen subsequence give
\[
        0=\eta_b(D)\ \ge\ \limsup_j\gP(D_{j,b}\in D)
                       \ \ge\ \nu(U)^{b+1}>0 .
\]
Thus $\nu(U_Z)=0$. There are only countably many $Z$ over the
residue field $\overline{\F}_p$, so almost surely every lift has
generic base reduction. For $b=0$ this is automatic.

On a formal affine trivialization with generic fiber $V$ take a
countable dense subalgebra of $\cO(V)$ by projecting polynomials
over the countable dense field through a Tate algebra presentation.
Consider all finite Laurent polynomials $\sum h_a z^a$ with these
coefficients. The formal special fiber here is smooth and irreducible.
Its reduction agrees with the canonical reduction, and there is
a unique point above the generic point
\cite[\S\S2.2 and 2.6]{Gubler}. Its seminorm on base functions
is the supremum norm by the formula of Example~7.2 there.
For $x\in A^{\an}$ write $\widetilde u\in\R^r$ for any lift of
$\operatorname{trop}x$, using the corresponding lift of $x$ to $E$.
The ties
\[
     (a-a')\cdot\widetilde u
              =\log\|h_a\|_V-\log\|h_{a'}\|_V,\qquad a\ne a',
\]
for nonzero coefficients give a countable union of Haar null images
in the tropical torus. Indeed in a fundamental domain we need only
exclude countably many lattice translates of these hyperplanes.
Outside them each polynomial has norm
$\max_a\|h_a\|_V e^{-a\cdot\widetilde u}$, the skeleton norm.
This argument works on a finite trivializing cover. To pass from
the countable tests to the whole seminorm, enclose each radius
$e^{-\widetilde u_i}$ strictly between radii in $p^\Z$.
On the resulting closed strict affinoid polyannulus over $V$ the
tests are dense in the affinoid algebra. Equality thus holds on the
whole algebra. This proves $x=\xi_{\operatorname{trop}x}$ almost
surely and identifies every limit.
\end{proof}
\subsection{Cancellation in a torus fiber}

\begin{lemma}\label{g:shallow}
Suppose $t>0$ and $f=\sum_{a\in I} f_a$ is a sum of nonzero
rational functions with distinct torus weights. At any finite place,
for every $\epsilon>0$,
$\gP(L_{I,v}(Q)\ge\epsilon)\to0$.
\end{lemma}

\begin{proof}
Set $k=\dim G+1$ and $\delta=e^{-\epsilon}$. Over a nonempty
open of the base all terms are regular and nonzero on the fibers.
In $(\gP^{|I|-1})^k\times G^k$ take the closure $W$ of the image
\[
  (x,z_1,\ldots,z_k)\longmapsto
           \big(([f_a(x+z_j)]_a)_{j=1}^k,z\big)
\]
where each sum $x+z_j$ belongs to the indicated fibers. Projection
to $G^k$ is projective and dominant, with fiber dimension at most
$\dim G<k$ on a dense open. Write $\Omega$ for the image under this
projection of the analytic closed conditions in $W^{\an}$
\[
          \left|\sum_a u_{j,a}\right|\le\delta\max_a|u_{j,a}|,
                           \qquad 1\le j\le k .
\]
It is closed by properness. We prove $\eta_k(\Omega)=0$.

Fix an analytic $z$ in the dense open. Work over the completed
algebraic closure of its completed residue field. The reduction
$\widetilde V$ of the projective fiber, in the Segre embedding, has
dimension $<k$. Indeed in each degree of its homogeneous ideal pivot
a basis on a maximal absolute minor. Cramer's rule makes all entries
integral, and the identity pivot block shows these rows span the
integral part over the valuation ring and retain their rank on
reduction. Thus the reduced equations have the same Hilbert function
before taking radicals. Any projective point over a valued extension
reduces into this zero set after normalizing each block.

In $\widetilde V\times(\Gm^t)^k$ the conditions
$\sum_a\tau_j^a\bar u_{j,a}=0$ have joint dimension at most
$\dim\widetilde V+k(t-1)<kt$, since the $k$ variable blocks are
independent and distinct Laurent monomials remain independent in
the residue characteristic. Their projection is therefore annihilated
by a nonzero polynomial $P_z$. Translation of $z$ by $\tau\in T^k$
multiplies the $j,a$ coordinate by $\tau_j^a$, preserving $W$ under
this simultaneous action. For $\tau\in\mu_l^{tk}$, $l$ prime to $p$,
if $z+\tau\in\Omega$, pull a witnessing point back to the fiber at
$z$, passing to a valued extension if necessary. Reduction gives
the displayed incidence equations since $\delta<1$. Thus
$P_z(\bar\tau)=0$. The $l$ roots reduce distinctly, so the fraction
of these $\tau$ is at most $\deg P_z/l$ by induction on the number
of variables. No uniformity of this degree in $z$ is required.

Average $\mathbf 1_\Omega(z+\tau)$ over these translations.
The average tends to zero pointwise on the dense open, of full
$\eta_k$-mass. Bounded convergence and torsion invariance prove
the claim. Finally the event that $Q_1,\ldots,Q_k$ all have loss
at least $\epsilon$ implies $D_{j,k}\in\Omega$, with $x=Q_0$.
Its probability is the $k$-th power of the required probability
and tends to zero by closed-set convergence.
\end{proof}

\section{The product formula and the equality cases}\label{g:height}

We now rule out the generic sequence of \Cref{g:reduce}, assuming
\Cref{thm:local}. We first choose all geometric targets, then take
one field of definition for the finite recursion of \Cref{g:bound}.
We enlarge $S$ to include all exceptional places of the models
and all primes of nonintegrality of the generators, including any
fixed points adjoined below. In the pure torus case we also include
every finite place at which a nonzero coefficient of the normalized
Laurent equation in \Cref{g:poles} fails to be a unit. Every such
enlargement precedes the choice of the sequence of height scales $H_j$.
Such changes preserve the hypothesized integrality in the direction
used here. Write $\gE_j$ for the full orbit average of $P_j$ in
the chosen field and take a basis of the generators modulo torsion
to define $r_j$.

\subsection{The scale}

For a symmetric ample height $\gh_A$ on the base (zero for a point),
\begin{equation}\label{g:norm}
    \|r_j\|_\infty\ll
         \gh_A(\pi P_j)^{1/2}+\sum_{v\in S}R_v(P_j).
\end{equation}
Indeed the right side is a seminorm on the real vector space of the
generators modulo torsion. Here we use the quadratic canonical height
\cite[Ch.~I, \S5 and the introduction]{Milne},
\cite[\S\S3.2--3.4]{DLS}. The parallelogram identity follows from
the theorem of the square by applying the height relation to
multiples and dividing by their squared multiplier. A nonzero null
vector would give infinitely many distinct integral combinations
of bounded seminorm by rounding its integer multiples.
Their projections are rational points of bounded ample height, hence
finite in number. On a fixed fiber the differences are torus points
with unit coordinates outside $S$ and bounded log moduli at $S$,
again finite in number. In both instances finiteness follows by
bounding the coefficients of the integral minimal polynomials of
affine coordinates of bounded height and degree. Thus the seminorm is
a norm. This argument applies also after adjoining fixed generators.

\subsection{The abelian case}

If $G=A$, write $L^0=\cO(E)$, ample since the stabilizer is finite
\cite[proof of Theorem~B, p.~16]{DLS}. We can translate to
$X=E-a$ with $L=\cO(X)$ symmetric. Indeed
$\Delta=[-1]^*L^0\otimes(L^0)^{-1}$ belongs to $\gPic^0(A)$.
For $\phi_{L^0}(y)=t_y^*L^0\otimes(L^0)^{-1}$ choose $a$ with
$\phi_{L^0}(2a)=\Delta$ by surjectivity
\cite[Ch.~I, \S8, in particular Proposition~8.14]{Milne}.
Then $[-1]^*(t_a^*L^0)\otimes(t_a^*L^0)^{-1}$ equals
$\Delta\otimes\phi_{L^0}(2a)^{-1}$. Translate the sequence as well,
adjoining $a$ to the generators. Before fixing the orbit field,
we also arrange split semistable reduction at every bad place.
Indeed \cite[Ch.~I, Theorem~17.3]{Milne} gives semistable reduction
after finite extension, and a further finite residue extension
splits each of the finitely many tori. The local extensions can
be realized inside one finite normal extension by approximation
of their defining polynomials and Krasner's lemma. This satisfies
the reduction hypothesis for the description in \cite[\S2.1]{DLS}.

Set $H_j=1+\gh_L(P_j)$ for this translated sequence.
Let $\widehat\lambda_{X,v}$ be the N\'eron function normalized
to have canonical mean zero. We use
\cite[Example~1.1, Theorem~B, (5.1) and Lemma~5.1]{DLS}, in the
number field case. At finite places rescale their local functions
from $|\varpi_v|=e^{-1}$ to $|p|_v=p^{-1}$ by multiplying by
$\log(p)/e_v$, where $e_v$ is the absolute ramification index.
The change of weights compensates exactly. For each $w\mid v$
the rescaled functions agree on the common completed algebraic
closure, by the canonical metric expression \cite[(5.3)]{DLS}
and the same skeleton probability. The zero-mean functions
are the correspondingly scaled model intersection functions at
good places. Applying the
formula over a field of definition of the point, with the same
constant by extension invariance, gives
\[
       \sum_{v\in S}n_v\gE_j\widehat\lambda_{X,v}
          =\gh_L(P_j)+\kappa(A,X)
          \ge\min(1,\kappa(A,X))H_j.
\]
The constant is positive since $X$ has positive dimension and
finite stabilizer, so cannot be a torsion coset. We can arrange
a rational point off $X$ over a fixed extension as required there.

The positive part of each local function is
$O(1+\lambda_{X,v})$ by comparison in local equations. Hence
\eqref{g:norm} and \eqref{g:ui} apply. If $H_j\to\infty$ on a
subsequence, truncating the functions above at $U$ and dividing by
$H_j$ gives an upper limit $O(1/U)$, impossible. If $H_j$ is bounded,
\eqref{g:norm} gives bounded coefficients. For each $v$ the function
$\min(U,\widehat\lambda_{X,v})$ extends continuously to the compact
analytic space. By \Cref{g:limits,g:skeleton} its limiting mean is
at most zero. Removing the truncation by \eqref{g:ui} gives the same
contradiction. This use of \cite{DLS} requires no general logarithmic
equidistribution theorem at infinity.

\subsection{A horizontal divisor and its poles}\label{g:poles}

Assume $t>0$. On the generic torus fiber take an irreducible Laurent
equation of $E$. Choose an integral functional $u$ separating its
exponents, and divide by the unique term of smallest weight. Thus
\[
 f=\sum_{a\in I}f_a,\qquad f_0=1,\qquad
 f_a(x+\tau)=\tau^a f_a(x),\qquad
 k_a=\langle u,a\rangle>0\quad(a\ne0).
\]
The weights span $\Q^t$ since a subtorus annihilating them stabilizes
$E$. In a local trivialization write $f_a=c_a z^a$. Define the
effective divisor $B$ on the base by
\[
           \operatorname{mult}_Z B=-\min_a\ord_Z c_a
                    \quad(Z\text{ a prime divisor on } A).
\]
This is independent of the chosen regular trivialization at the
generic point of $Z$. Distinct characters cannot cancel identically
there after clearing the indicated poles. Every vertical prime
divisor lies over a prime divisor of the base and equals its full
inverse image. Consequently
\begin{equation}\label{g:divisor}
       \gDiv(f)=E-\pi^*B,\qquad \gDiv(f_a)+\pi^*B\ge0 .
\end{equation}

If $\dim A>0$, then $B$ is ample and nonzero. To prove this put
$C=\gStab_A(B)^0$ and $H=\pi^{-1}C$. Regular functions of weight
$a$ on $H$ form a finite-dimensional space, being sections of the
associated line bundle on $C$. This space is nonzero by restricting
a suitable translate of $f_a$ to $H$ over a coset disjoint from
$|B|$. Translation acts algebraically on this space, as can also be
seen by evaluation at a finite set of points separating a basis.
Its projective action factors through $C$ because $T$ acts by
scalars, and is trivial since $C$ is proper and the projective
linear group is affine. Thus each $f_a$ transforms on translation
by $H$ by a character of $H$ extending $a$. The equality holds on
every translate over the complement of $|B|$ and hence rationally.
The restrictions of characters of $H$ to $T$ are injective on the
character group. The common kernel has dimension at least
$\dim H-t=\dim C$ and stabilizes $E$. Hence $\dim C=0$, ruling
out $B=0$. Each prime component of $B$ is pulled back from an ample
divisor on the quotient by its connected stabilizer
\cite[proof of Theorem~B]{DLS}. The product of these quotient maps
has finite kernel, since a connected group preserving $B$ preserves
its finitely many components. Pullback of the external product,
with the given multiplicities, proves ampleness.

\subsection{The cost of cancellation}

Take a continuous adelic metric on $\cO(B)$, the model metric
outside $S$, and put $\lambda^s_{B,v}=-\log\|s_B\|_v$ for the
canonical section. On a point base use $B=0$, $\lambda^s_{B,v}=0$.
Use the targets $|B|$ and those in \eqref{g:char} and
\eqref{g:lossbound} for every subsum, and let $L_v=L_{I,v}$.
The sequence eventually avoids all their inverse images. Put
\[
   H_j=1+\gh_A(\pi P_j)+\sum_{v\in S}R_v(P_j)+\|r_j\|_\infty ,
   \qquad M_v(x)=\max_{a\in I}|f_a(x)|_v .
\]
At every $v\notin S$ we have the exact equality on each conjugate
\begin{equation}\label{g:outside}
      \log|f(Q)|_v=\log M_v(Q)=\lambda^s_{B,v}(\pi Q)\ge0 .
\end{equation}
Indeed spread out \eqref{g:divisor} with no extra vertical terms
over the ring of integers outside $S$. In a local integral
trivialization, multiplying each term by an equation of $B$ gives
an integral element, while multiplying the sum gives a unit by
avoidance of $E$. Apply the ultrametric inequality.

Let $h_{\max}=\sum_v n_v\gE_j\log M_v$.
The product formula, $f_0=1$ and \eqref{g:outside} yield
\[
  0\le h_{\max}\le\sum_{v\in S}n_v\gE_j L_v,\qquad
  h_B(\pi P_j)\le h_{\max}+
      \sum_{v\in S} n_v\gE_j(\lambda^s_{B,v}(\pi Q))_+.
\]
Ampleness bounds $\gh_A$ by $O(1+(h_B)_+)$ on a positive-dimensional
base. Moreover
\[
       \sum_{v\in S} R_v(P_j)\ll 1+h_{\max}+\gh_A(\pi P_j).
\]
For the latter estimate cover the base by compact pieces of finitely
many trivializations. The logarithms of the fiber coordinates differ
by bounded amounts from $b_v$. Since the weights span, their norm
is bounded by a fixed multiple of the sum of the absolute log moduli
of $f_a$ and all local coefficients $c_{\alpha,a}$ evaluated at the
base. We may sum over every chart since genericity avoids the omitted
sets and the zeros and poles of all these rational functions.
Average on the orbit, using
$n_v\gE|\log|\gamma|_v|\le2h(\gamma)$ for a nonzero algebraic
number and its conjugates. Here $h(f_a(P_j))\le h_{\max}$ and
$h(c_{\alpha,a}(\pi P_j))\ll 1+\gh_A(\pi P_j)$ by writing each fixed
rational function as a quotient of sections of the same ample power.
Combining with \eqref{g:norm} gives
\[
          H_j\ll 1+\sum_{v\in S} n_v\gE_j
                     \big(L_v+(\lambda^s_{B,v}(\pi Q))_+\big).
\]
At each fixed $v\in S$, even at bad reduction,
$(\lambda^s_{B,v})_+\ll_v 1+\lambda_{|B|,v}$. Indeed, on finitely
many compact pieces of trivializing charts the norm of a local
frame is bounded above and away from zero. For a local equation
$b$ of $B$, a fixed power of each dehomogenized equation of $|B|$
is a regular multiple of $b$ by equality of radicals. Taking the
largest normalized equation gives the bound, allowing arbitrary
multiplicities in $B$. The base has radius zero, so \eqref{g:ui}
applies to this positive part as well as to $L_v$.
Thus $H_j$ is bounded, since on an unbounded subsequence division
by $H_j$ after truncation contradicts \eqref{g:ui} as in the
abelian case. This applies to the torus too.
\subsection{A vanishing mean at the complex places}

Take a subsequence on which the radial vectors converge for every
$v\in S$. At each finite place in $S$, \Cref{g:shallow} and
\eqref{g:ui} imply $\gE_j L_v\to0$. Thus
$\liminf_j\gE_j\log|f|_v\ge0$. At infinity let $\nu_v$ denote
the limiting translated Haar measure from \Cref{g:limits}. The orbits
are in a fixed compact set. The pole set over $|B|$ has measure zero
by projection to $A(\C)$, and on every remaining torus fiber the
constant coefficient one ensures a null zero set. We have
$(\log|f|_v)_-\le L_v$, where $x_-=(-x)_+$. Truncate the negative
part and pass to the limit by almost everywhere continuity. Its
integral under $\nu_v$ is finite by \eqref{g:ui}. Truncating both
ways and then letting the upper and lower cutoffs tend to infinity,
using \eqref{g:ui} only for the negative part, gives
\begin{align*}
    \liminf_j\gE_j\log|f|_v
       &\ge\int\log|f|_v\,d\nu_v\\
       &=\int\!\int_0^1
          \log\left|1+\sum_{a\ne0} f_a(x)e^{2\pi i k_a y}\right|
                                      \,dy\,d\nu_v(x)\ \ge0.
\end{align*}
The equality uses invariance along the circle specified by $u$.
The last inequality is Jensen's formula. By \eqref{g:outside} the
sum over $S$ of the weighted averages is nonpositive. Therefore
the inner mean vanishes almost everywhere at every infinite place.
For $\nu_v$-almost every $x$, all roots of
$1+\sum_{a\ne0}f_a(x)Z^{k_a}$ therefore have modulus at least one.
At these $x$ its coefficients are bounded by $2^{\max k_a}$ by
factorization, with no collisions between exponents.

When $\dim A>0$, continuity and full support extend these bounds to
the whole limiting compact coset off $\pi^{-1}|B|$. Over compact
pieces of every trivialization the monomials have moduli bounded
below there by a positive constant, and the coset projects onto
$A(\C)$. Thus the coefficients $c_a$ are locally bounded across
$|B|$ and have no poles, contradicting $B\ne0$.

\subsection{The torus equality case}\label{g:torus}

It remains to consider $G=\Gm^d$, $d\ge2$. Write
$f=\sum_{m\in I}a_m X^m$, with all $a_m$ units outside $S$.
The Newton polytope is full dimensional. Write
$s_v=\lim_j b_v(P_j)$ on $S$, zero elsewhere. Then
$\sum_v n_v s_v=0$. At finite places the previous argument gives
the exact limit $\log\max_m(|a_m|_v e^{\langle m,s_v\rangle})$,
and at infinite places the positive part of the logarithm is now
bounded on the compact set. Thus
\begin{equation}\label{g:mahler}
  0=\sum_{v\nmid\infty}n_v\log\max_m(|a_m|_v e^{\langle m,s_v\rangle})
      +\sum_{v\mid\infty}n_v\int_{(S^1)^d}\log|f_v(e^{s_v}z)|\,dz .
\end{equation}
For every vertex $m_0$ each local quantity is at least
$\log|a_{m_0}|_v+\langle m_0,s_v\rangle$. At infinity take a primitive
integral direction with unique maximum at $m_0$ and unique minimum
at another vertex. Complete it to a unimodular matrix of rows.
In the associated monomial change of variables the first exponent
is the pairing with this direction. After removing the lowest power,
Jensen's formula in the first variable gives the bound by the leading
coefficient. The sum of these lower bounds is zero for each vertex.
Hence all the bounds are equalities at every place.

Take affinely independent vertices $m_0,\ldots,m_d$, and solve
$b^{m_i-m_0}=a_{m_0}/a_{m_i}$ for $b\in(\gbar^\times)^d$.
For every $w\mid v$ the equalities give $\log|b|_w=s_v$ by linear
independence. Consequently
$g(X)=f(bX)/(a_{m_0}b^{m_0})$ has algebraic integer coefficients
with all vertex coefficients of modulus one at every place. At
every complex embedding its log mean on the unit torus is zero.

In the same monomial coordinates, remove the lowest first-variable
power from $g$. Both extreme coefficients are single monomials
of modulus one on the remaining unit torus. Applying Jensen to this
polynomial and its reciprocal gives roots all of modulus one for
almost every choice of the remaining variables. This holds everywhere
there by continuity of roots and nonvanishing of the leading
coefficient. Specialize the remaining variables to any roots of unity.
After division by the leading unit the polynomial is monic integral.
Every conjugate of each root has modulus one by the same argument
at all complex embeddings. The powers of such a root have bounded
degree and bounded integral minimal-polynomial coefficients, so the
root is torsion. The torsion on $g=0$ therefore projects in these
coordinates onto the torsion of a $(d-1)$-torus and is dense on
the geometrically irreducible hypersurface. By
\cite[Theorem~4.5]{Scanlon} it is a torsion coset, contradicting
finite stabilizer for $d\ge2$.

This completes the reduction of \Cref{thm:main} to \Cref{thm:local}.

\clearpage
\part{Arithmetic of the local approximation}\label{part:arithmetic}
\section{The local relation and separation from moving cosets}\label{a:local}

We argue by contradiction in \Cref{thm:local}. We will first replace a very
close approximation by a family of algebraic points. Two features of
this replacement matter later. The family will have dimension strictly
smaller than the rank of the periods that it generates, and a single
algebraic point on it will admit many prescribed local realizations.
The first issue already arises in choosing coordinates. Working over
$\Q$ introduces extra factors, and adjoining vector coordinates
introduces extra dimensions. We must account for both.

Write $\pi:G\to A$ for the abelian quotient, $T=\Gm^t$ for its kernel,
and $g=\dim A>0$. We use the diagram
\[
 J=G\times_A E(A),\qquad
 \alpha:J\longrightarrow G,\qquad \rho:J\longrightarrow E(A),
 \qquad D=\dim J=2g+t .
\]
Here $E(A)$ is the universal vector extension. Its vector kernel is
$U(A)=H^1(A,\mathcal O_A)^*$, of dimension $g$. We use the additive
covariant functors $E$ and $U$, with their actual maps of extensions
and compatibility with base change, as in
\cite[\S5.1, Proposition~5.2 and its proof]{BrionVector}. In particular
$U$ takes isogenies to isomorphisms. The dimension $D$ is also the rank
of $\Lambda_G=\ker(\exp_G:\Lie G(\C)\to G(\C))$ at any complex
embedding. All number fields below are viewed in an algebraic closure
with the given embedding into $\C_p$, unless another embedding is specified.

\subsection{Choices independent of the number of points}\label{a:small}

Take a finite local field $F_{\rm loc}$ containing $L$ and the images of
all embeddings of $K$ into $\C_p$. Put $d_{\rm loc}=[F_{\rm loc}:\Q_p]$.
We fix once and for all an element $\theta$ with
\begin{equation}\label{a:theta}
 \Q_p(\theta)=F_{\rm loc},\quad v_p(\theta)=1,\quad
 g_{\rm irr}(\theta)=0,\quad
 g_{\rm irr}(0)=(-p)^{d_{\rm loc}},\quad
 g_{\rm irr}\equiv t^{d_{\rm loc}}\pmod p
\end{equation}
for a monic polynomial $g_{\rm irr}\in\Z[t]$ of degree $d_{\rm loc}$.
For degree one take $\theta=p$. Otherwise, for an integral primitive
element $\lambda$ of the local extension, the element
$\lambda_0=d_{\rm loc}\lambda-\operatorname{Tr}(\lambda)$ is primitive
and has trace zero. Thus $z=\exp_p(p^2\lambda_0)$ has norm one and
generates the same field, by the logarithm. This works also for $p=2$.
The minimal polynomial of $pz$ has the prescribed leading and constant
terms and intermediate coefficients in $p\Z_p$. Approximate the latter
by elements of $p\Z$. Hensel's lemma gives a root in $F_{\rm loc}$
arbitrarily close to $pz$, and Krasner's lemma gives
\eqref{a:theta}. The purpose of the fixed constant term will be to
encode digits using a power series with zero constant term.

Fix a field $K_{\rm End}$ over which all endomorphisms of
$A_{\overline K}$ are defined, an integral basis $(e_\mu)$ of that
ring, and an isogeny to a product of geometrically simple factors with
projections $p_B:A\to B$ (one per copy). We may take these over the same
field. Indeed, the endomorphisms act on the period lattice, hence are
finitely generated as a $\Z$-module. Clear denominators in a complete set
of rational projection idempotents, take the images, and use the same
inclusions and projections to realize homomorphisms among the factors.
We use complete reducibility and the division algebra
$\End^0(B)=\End(B)\otimes\Q$ as in
\cite[Ch.~I, \S\S2, 10, in particular Proposition~10.1]{Milne}.
Set $K_0=K_{\rm End}(\theta)$, without requiring $K_0\subset L$.

We shrink $V$ to a principal neighborhood $V'$ of zero, adding a
reciprocal to its original closed coordinates, denoted for the moment
by $\xi$ (these are $\zeta$ of \Cref{thm:local}). We use $\zeta$
for the enlarged embedding from now on. The original polynomial can
ignore the extra coordinate, with its degree and heights unchanged.
We can arrange an \'etale projection $\pi_{\rm et}:V'\to\mathbb A^{g+t}$
with bounded fibers such that every coordinate satisfies a polynomial
over the projected coordinates with leading coefficient nowhere zero
on $V'$. Indeed, translate the embedding to put zero at the origin and
project by a general $K$-linear matrix. A dimension count on the locus
at infinity gives no base point there. The projection is finite, by
extending it to the projective closure. Its zero fiber is transverse at
zero. For the other points, the incidence of pairs $(z,P)$ with
$z\ne0$, $Pz=0$ is a vector bundle over the smooth punctured variety of
total dimension equal to that of the matrix space. Generic smoothness
gives transversality there as well. Invert a polynomial of the target
nonzero at zero and vanishing on the image of the non-\'etale locus.
Finiteness gives the asserted monic relations for the old coordinates,
and the new one has a linear relation. We keep the original polynomial
$Q$, independent of the added variable.

Write $\mathcal J=\operatorname{Res}_{K/\Q}J$. On an affine neighborhood
$V_J\subset\alpha^{-1}V'$ of zero include $\zeta\circ\alpha$ among
the closed coordinates. Expanding in a $\Q$-basis of $K$ and translating
gives rational closed coordinates $Y$ on
$\operatorname{Res}_{K/\Q}V_J$, with $Y(0)=\mathbf1$. Fix an \'etale
subtuple $p_0$ at zero. Over $F_{\rm loc}$ we write
\[
 z^\sharp=(z,0,\ldots,0)\in\prod_{\sigma:K\to F_{\rm loc}}J^\sigma ,
\]
placing $z$ in the distinguished factor. In particular the active
coordinates $\zeta\circ\alpha$ are fixed $K$-affine functions of $Y$.

Choose a sufficiently small compact open logarithm lattice
$\widetilde U_0\le J(L)$, with $U_0=\alpha(\widetilde U_0)$.
This image is compact open by smoothness. We impose the following
finite list of conditions.
\begin{itemize}
\item The group $U_0$ lies in $V'(L)$ and in a fixed open logarithm
ball of $G(\C_p)$. The maps $\pi_{\rm et}$ and the logarithms of
$G,A$ on their corresponding small neighborhoods are bi-Lipschitz
onto their images. The set $\widetilde U_0^\sharp$ lies in the
\'etale locus of $p_0$, with all $Y$-coordinates in
$1+\mathfrak m_{F_{\rm loc}}$.
\item Fix an affine chart at zero of $E(A)$. All the maps
$E(e_\mu)\rho$ send $\widetilde U_0$ into one small logarithm
lattice of $E(A)(L K_0)$. Their coordinate formulas there, and those of
addition and inversion on this lattice, have fixed denominators that
do not vanish on the indicated sets.
\item For every $p_B$ the points $p_B e_\mu\pi(U_0)$ and their
logarithms lie in a ball of convergence of the local exponential
isomorphism of $B$, in fixed linear coordinates. We impose the same
condition for $e_\mu=1$.
\end{itemize}
These conditions follow by continuity and the analytic inverse
function theorem. For the logarithm one can integrate the invariant
differentials degree by degree. They are closed by commutativity,
and the integer denominators from integration have $p$-adic reciprocal
norm at most their degree. On a smaller ball the resulting series and
its inverse converge, and the addition identity follows by differentiation.
Integer linear combinations in the last condition stay in the same
ball. Every $[p^j]\widetilde U_0$ satisfies the same conditions, and these
groups form a neighborhood basis. The radius needed for the logarithm
estimate on powers of $B$ is justified below.

\begin{lemma}[Integral lift]\label{a:lift}
Suppose the data excluded in \Cref{thm:local} exist in some
$U\le U_0$, with parameter $u_0$. After a change of scale, there are
a fixed number field $K\subseteq E\subset L$, fixed points
$\widetilde P_i\in J(E)\cap\widetilde U_0$ for $1\le i\le s$, and
$\widetilde x\in J(\overline K)\cap\widetilde U_0$ above $x$ such that
\begin{equation}\label{a:primitive}
 [n]\widetilde x=\sum_{i=1}^s[m_i]\widetilde P_i,\quad
 n>0,\quad \gcd(n,m_1,\ldots,m_s)=1,\quad
 n+\max_i|m_i|\le u^{C_{\rm lift}} .
\end{equation}
Here $C_{\rm lift}\ge1$ is fixed, $P_i=\alpha(\widetilde P_i)$, and
\begin{equation}\label{a:smallvalue}
 \deg Q=O(1),\quad Q\in E[Z],\quad
 \max_c h(c)\le u^{o(1)},\qquad 0<|Q(\zeta(x))|_p\le e^{-u},
\end{equation}
where $c$ runs over the coefficients. Every fixed positive rational
power of $u$ is eventually an integral power of two.
\end{lemma}

\begin{proof}
For $u_0=2^b$, set $a=\max\{i:i!\le\sqrt b\}$ and
$u=2^{a!\lfloor b/a!\rfloor}$. Then $u\le u_0\le u^2$ eventually,
and the exponent of $2$ is eventually divisible by each fixed integer.
If there are no points on the right of the original relation, then $x=0$
by torsion-freeness. The product formula contradicts \eqref{a:smallvalue}.

Choose algebraic lifts of the original points in $\widetilde U_0$ and
an algebraic $\Z_p$-basis $(v_j)$ of
$\widetilde U_0\cap U(A)(L)$. The fibers are affine spaces and
$\overline K\cap L$ is dense in $L$ by approximation of a primitive
element. Approximating a lattice basis modulo $p$ times the lattice
preserves the basis property. Adjoin these finitely many coordinates
to the original number field. For any lift $y\in\widetilde U_0$ of $x$
write the discrepancy $[q]y-\sum_i[b_i]\widetilde P_i$ as
$\sum_j c_j v_j$. Choose integers $0\le d_j<p^{v_p(q)}$ with
$c_j-d_j\in q\Z_p$. Subtract $\sum_j((c_j-d_j)/q)v_j$ from $y$.
The new point is algebraic, since the equation on the affine fiber
has a unique solution. Adjoin the $v_j$ as additional fixed points.
Divide the relation by the common gcd in the torsion-free group.
This gives \eqref{a:primitive} with the asserted bounds.
\end{proof}

In this part a quantity is called \emph{small} in an arithmetic bound
if it is at most $u^{o(1)}$. A small algebraic point has small degree
and small absolute logarithmic height in fixed coordinates. A small
polynomial has small degree and maximum coefficient height, with all
coefficients in a common field of small degree. For boundedly many
variables these conditions bound the sum of the coefficient heights
by $u^{o(1)}$. Arithmetic statements about sequences will also hold
on every further subsequence. A short integral matrix has small
entries in absolute value. These conventions distinguish the bounds on
entries from those on their logarithms.

\subsection{Uniformity in the algebraic subgroup}

Use the standard compactification by a product over $A$ of
$\mathbb P(\mathcal O_A\oplus\mathcal L_i)$ for
$\mathcal L_i\in\operatorname{Pic}^0(A)$, with the product of the
tautological bundles twisted by a sufficiently large fixed power of a
symmetric very ample bundle $L_A$. We use the corresponding projective
degree. For a connected algebraic subgroup $H$ put
\[
 B=\pi H,\quad G_B=\pi^{-1}B,\quad T_H=(H\cap T)^0,\quad
 m_H=[H\cap T:T_H],\qquad D_H=\deg\overline H .
\]

\begin{lemma}[Equations and periods]\label{a:periods}
The groups $B,H$ are defined over $K_0$. In fixed integral bases there
are boundedly many endomorphisms $e$ of $A$, with entries
$O(D_H^{O(1)})$, killing $B$ and with common differential kernel
$\Lie B$. There are characters $\chi:G_B\to\Gm$ over $K_0$ trivial
on $H$, with weights $v$ on $T$ of norm $O(D_H^2)$, whose differentials
cut out $\Lie H$ inside $\Lie G_B$. At each complex embedding a basis
of $\Lambda_H$ extends to a basis of $\Lambda_G$ with change-of-basis
matrix and inverse of size $O(D_H^{O(1)})$.
\end{lemma}

\begin{proof}
Let $b=\dim B$, $a=\dim T_H$, and denote the primitive exterior vectors
of $\Lambda_B,\Lambda_{T_H}$ by $p_B',p_T'$, with exterior degree zero
interpreted as $1$. Then
\begin{equation}\label{a:degbound}
 \|p_B'\|\ll\deg_{L_A}B,\qquad
 (\deg_{L_A}B)m_H\|p_T'\|_1\ll D_H .
\end{equation}
The first inequality is the flat volume formula for a polarized
complex torus. For the second, use the flat unitary metrics of the
$\mathcal L_i$ and the resulting semipositive relative Fubini--Study
forms. In flat frames the latter are just the standard fiber forms of
mass one. In the top power of the first Chern form giving the degree,
keep the terms with $b$ base factors and $a$ distinct fiber factors.
All other terms are nonnegative. Integration over $H$ suffices, since
the boundary has smaller complex dimension. Each fiber over $B$ is a
union of $m_H$ translates of $T_H$. Integrating the fiber forms in a
set of $a$ coordinates gives the absolute value of the corresponding
minor of $p_T'$, by the degree of the projection, and zero if the
projection has smaller rank. This proves \eqref{a:degbound}.

Cramer's rule supplies boundedly many integral vectors of size
$O(D_H)$ spanning the rational period space of $B$. Killing them
gives integral linear equations in the coordinates of $e$. A rational
basis of solutions can again be chosen integral with polynomially
bounded entries. Complete reducibility gives the common differential
kernel and identifies $B$ as the identity component of the kernel.
Likewise take independent equations of size $O(D_H)$ for the subtorus
and multiply their weights by $m_H$ to kill $H\cap T$. They descend
along $T\times H\to G_B$. Such an extension of a weight is unique
because $B$ has no characters. Galois invariance gives descent to $K_0$,
and the identity component of the common kernel is $H$.

For the period assertion let $K_G^{\rm per}=\operatorname{span}_{\R}
\Lambda_G$ and $J_G^{\rm per}=K_G^{\rm per}\cap iK_G^{\rm per}$.
Projection identifies $J_G^{\rm per}$ with $\Lie A$ over $\R$.
Indeed its real dimension is at least $2g$, and its kernel is zero
because $K_G^{\rm per}\cap\Lie T$ is the totally real span of
$\Lambda_T$, by exactness on periods. Write $s_G$ for the inverse.
The same argument for $H\to H/T_H$, followed by the isogeny to $B$,
shows that
\[
 \operatorname{span}_{\R}\Lambda_H
       = s_G(\Lie B)\oplus\operatorname{span}_{\R}\Lambda_{T_H}.
\]
Consequently its Pl\"ucker line is generated by
$F(p_B'\otimes p_T')$ for a fixed real matrix $F$ in each pair of
dimensions. Write $F=\sum_j c_jF_j$ with $\Q$-independent real $c_j$
and integral $F_j$. Every rational equation of this rational line
annihilates each $F_j(p_B'\otimes p_T')$. Some such vector is nonzero,
giving an integral representative of polynomial size. The period
sublattice is saturated, since the quotient by $H$ is semiabelian and
the sequence on periods is exact. Cramer's rule gives a spanning
matrix over $\Q$ of polynomial size with integral entries. Successive
two-row B\'ezout operations put its span on the first coordinate axes.
In fixed dimension there are boundedly many such gcd operations,
each with entries bounded by the current maximum up to an absolute
factor. The resulting unimodular matrix and its inverse therefore
have polynomial size, proving the assertion also for nonsplit $G$.
\end{proof}

\subsection{Separation and the vector coordinates}

Here are three height observations we will use. First, on a fixed
commutative group, a combination with short integral coefficients of
boundedly many small points is small. Indeed, compute it by doubling
and addition in depth $o(\log u)$. In fixed embeddings each operation
is covered by finitely many rational formulas of bounded degree, so
$1+h$ grows at most by a constant factor per step. A common field of
small degree suffices. The same depth bound gives small numerator and
denominator polynomials when the computation is done on a fixed chart
and the intermediate points lie in the domains of the chosen formulas.
For instance one may bound the logarithmic sum of absolute coefficients
at infinity and use the Gauss norm elsewhere.

Second, let $\Gamma$ be generated by fixed points on an abelian variety
over a fixed number field $E_1$. A small point $z$ in its division group
satisfies $[a]z\in\Gamma$ with $a>0$ small and short coefficients in
fixed generators. In fact \Cref{g:den} gives a small multiplier taking
$z$ into the Mordell--Weil group over $E_1$. The saturation index modulo
torsion and the torsion order there are fixed. In a basis modulo torsion
the coordinates of this multiple are bounded by a constant times the
square root of its canonical height. This follows from the positive
definite height pairing, also in dimension one. To see definiteness
directly, a real null vector would give infinitely many distinct lattice
points of bounded height by rounding its multiples, contrary to
Northcott. We use the parallelogram law for a symmetric ample bundle
and the bounded difference from the Weil height
\cite[Introduction and Ch.~I, \S5]{Milne},
\cite[\S\S3.2, 3.4]{DLS}. The assertion follows by expressing the
basis back in the generators. In particular a torsion point of small
degree has small order.

Third, use the radial homomorphisms $b_w$ of \Cref{g:radius}, with
absolute values and weights normalized together for the product formula.
For all algebraic $z\in G$,
\begin{equation}\label{a:radial}
 \sum_w n_w\|b_w(z)\|\ll 1+h(z),\qquad
 \log|\chi(z)|_w=\langle v,b_w(z)\rangle\quad(z\in G_B).
\end{equation}
For the inequality use the tautological metrics on the compactification.
In a bounded trivialization the local contributions of the fiber
coordinates are $\log^+|z_i|_w$ up to bounded errors, zero outside
finitely many base places. Hence their sum bounds the positive parts of
$b_w$, up to $O(1)$. Apply the same estimate to $-z$ for the negative
parts, using $h(-z)\ll 1+h(z)$. For the equality the difference is zero
on $T$, so descends to a continuous homomorphism on $B$. At infinity
use compactness. At a finite place one can work over each finite local
extension on which the data are defined, since $T$ is split and the
projection is locally open with sections. Compactness there suffices.
In particular, for a character as in \Cref{a:periods}, if $D_H$ and
$z$ are small, so is $\chi(z)$.

We record the precise logarithm estimates needed for moving points.
All local absolute values in these estimates satisfy $|p|_p=p^{-1}$.

\begin{lemma}\label{a:logs}
\begin{enumerate}
\item Suppose $a_1,\ldots,a_m$ are nonzero small algebraic numbers
in a fixed finite local field, $m$ is fixed, and $\log(3+\max |b_i|)$
is small for $b_i\in\Z$. If $\prod_i a_i^{b_i}\ne1$, then
$-\log|\prod_i a_i^{b_i}-1|_p\le u^{o(1)}$.
\item Let $B$ be a fixed geometrically simple factor, and fix a small
exponential ball in $\Lie B(\C_p)$ on which the exponential is a
group isomorphism onto its image. Suppose $z,z'$ are algebraic points
in this image, $z'$ is small, and
\[
 [a]z=\sum_i c_i(Q_i),\qquad a>0,\quad c_i\in\End(B),
 \qquad \log(3+a+\max\|c_i\|)\le u^{o(1)}
\]
for fixed algebraic $Q_i$. If $z\ne z'$, then
$-\log\|\log_B z-\log_B z'\|_p\le u^{o(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion use the consequence of Theorem~1 stated on
p.~337 of \cite{YuLocal}, with (1.1), (1.5) and (1.8) there.
The ramification index and residue degree of the chosen place of the
compositum are bounded by the fixed local degree. Thus for its
absolute degree $d'$ the bound, after converting the valuation by
$(\log p)/e_{\mathfrak p}$, is at most
\[
 O_{m,p,L'}\left((d')^{2(m+1)}\log(3d')
 \prod_i(1+\log p+h(a_i))\log(3+\max |b_i|)\right)
\]
with $L'$ the fixed local field. Equivalently, to use the unit version
of that theorem, one may adjoin $\zeta_{12}$ and an algebraic uniformizer
of $L'$, then remove the valuations from the bases. Their total weighted
valuation must be zero for a positive left side, and the removed
exponents are small by the height bound.

For the second assertion we spell out the uniformity in the transcendence
estimate. For a fixed power $B^m$, an algebraic subgroup Lie algebra
$V_1$ of codimension $g_B=\dim B$, and a logarithm $v$ of a point
$P=(P_i)$ defined with $V_1$ over a field of absolute degree $d'$, put
$A_1=d'(1+h(V_1))$ in fixed Pl\"ucker coordinates. Suppose no positive
multiple of $P$ belongs to a proper connected algebraic subgroup.
With these stronger avoidance hypotheses,
\cite[Theorem~1.3, (7) and the convention preceding \S1.2]{GaudronLocal}
gives
\begin{equation}\label{a:gaudron}
 -\log\operatorname{dist}_p(v,V_1)
 \ll A_1(d'\log(2d'))^{1/g_B}
 \prod_{i=1}^m\left(1+\frac{d'}{A_1}
            \max_{0\le j\le C A_1}h([j]P_i)\right).
\end{equation}
Indeed take $r=\mathrm e$, $y=0$, $g_i=t=g_B$ in that theorem, and
round the integer parameter up from $d'\max(1,h_{\rm orig}(V_1))$.
Norm and basis changes affect heights by $O(1)$ and distances by
constant factors. The place, models and bases are fixed over a field
of definition and then extended. The constant is independent of the
varying number field. For the prescribed ball use $p^jv$ first, with
$j$ fixed large enough that the norm in the theorem is below
$p^{-2/(p-1)}/\mathrm e$. Avoidance is preserved and the larger
multiples in the height bound are absorbed by increasing $C$. Scaling
back adds $\log |p^j|_p\le0$ to the left side. Thus the radius chosen
before $m$ was known suffices. The constants can depend on $m$.
If $h(V_1)$, $d'$ and the point heights are small, the right side is
small by the quadratic height bound on multiples.

Choose an $\End^0(B)$-basis for the span of the given fixed points
modulo torsion and take fixed positive multiples $R_1,\ldots,R_l$ in
the ball. This is possible by compactness over a finite local extension.
In taking logarithms of the relations below, first multiply all
the points by a fixed power of $p$ putting their images under the
finitely many endomorphism basis elements inside the same logarithm
chart. Such a power works on the fixed ball by boundedness of those
linear differentials and local compatibility of the exponentials.
Integer combinations stay in the chart. Divide the resulting linear
identities by that power.
After clearing fixed denominators and torsion we have
$[a']z=\sum_i c_i'(R_i)$ with the same logarithmic bound. For a tuple
independent over $\End^0(B)$ modulo torsion, every positive multiple
avoids every proper connected subgroup. Indeed any such subgroup
is killed by a nonzero homomorphism to $B$, by complete reducibility.
If $z'$ is independent of the $R_i$ modulo their span, apply
\eqref{a:gaudron} to $(R_i,z')$ and the kernel of
$\sum_i dc_i' v_i-a'v_{l+1}$. This is the Lie algebra of the connected
kernel component. Its height is small by minors, and replacing $z'$
by $z$ in the logarithm vector puts it in the kernel. This also treats
an empty fixed basis.

Otherwise, the second height observation applied to the images of the
$R_i$ under a fixed endomorphism basis gives
$[b]z'=\sum_i \phi_i(R_i)$ with $b>0$ and $b,\phi_i$ short.
At least one $\psi_i=b c_i'-a'\phi_i$ is nonzero, by torsion-freeness
of the ball. It is an isogeny. Apply \eqref{a:gaudron} to $(R_i)$ and
$\ker\sum_i d\psi_i$. Correcting only this one coordinate by
$(d\psi_i)^{-1}a'b(\log_B z-\log_B z')$ puts the logarithms in the
kernel. The inverse has norm at most $\exp(u^{o(1)})$ by the product
formula over the fixed field. This proves the claimed bound.
\end{proof}

\begin{proposition}[Separation from moving cosets]\label{a:separation}
Suppose \eqref{a:primitive} holds. Let $H$ vary among connected
algebraic subgroups of small degree and $b_0$ among small algebraic
points of $G$. If for some fixed $\delta>0$ there is a
$y\in b_0+H(\C_p)$ with $\|\zeta(y)-\zeta(x)\|_p\le e^{-u^\delta}$,
then eventually $x\in b_0+H$. This includes $H=0$.
\end{proposition}

\begin{proof}
Write $w=\log_G(x-y)$, of norm $O(e^{-u^\delta})$. We will use
that on a fixed exponential ball the exponential of a vector in the
Lie algebra of any closed algebraic subgroup lies in the subgroup.
For fixed such a vector the assertion holds on a small disk in the
scalar parameter by functoriality, and on the whole disk of convergence
by the identity theorem applied to the equations in our affine chart.
This avoids any uniformity assumption on charts of the subgroups.

\paragraph{The abelian quotient.}
For each $e$ from \Cref{a:periods}, the difference
$e\pi x-e\pi b_0=e\pi(x-y)$ has logarithm of norm
$O(e^{-u^\delta})$, uniformly since $e$ is an integral combination
of a fixed basis. Both images under every $p_B$ belong to the fixed
exponential ball. The second point is small, and the first satisfies
the hypotheses of \Cref{a:logs} using the fixed points
$p_B e_\mu\pi P_i$ and \eqref{a:primitive}. The two images must
therefore agree. The difference lies in a small torsion-free group,
so the isogeny to the product gives $e\pi x=e\pi b_0$. In particular
$d\pi(w)\in\Lie B$, whence $x-y\in G_B$ and $x-b_0\in G_B$.

\paragraph{Short relations over the prescribed abelian subgroup.}
Set $P_0=b_0$, $P(v)=\sum_{i=0}^s[v_i]P_i$,
$M=(-n,m_1,\ldots,m_s)$. The conditions
$e\pi P(v)=0$ modulo torsion are rational linear equations with
short numerators and denominators. To see this, take coordinates in
the fixed group generated by all $e_\mu\pi P_i$ for $i>0$, modulo
torsion. For $i=0$ the point $e\pi b_0=e\pi x$ is small and in
its division group, so the second height observation applies.
The vector $M$ solves these equations. By a maximal minor there are
short integral solutions $v_j$ and a small positive integer $\Delta$
with
\[
 \Delta M=\sum_j b_jv_j,\qquad \log(3+\max_j|b_j|)\le u^{o(1)} .
\]
The torsion points $e\pi P(v_j)$ have small order. Also the component
group of $\bigcap_e\ker e$ has small order. Indeed over $\C$ it is the
torsion of the cokernel of the simultaneous period matrix, whose rank
is bounded and whose entries are short. A nonzero maximal minor
bounds its order, with the empty minor equal to one. We may thus
take one small integer $c>0$ with $Z_j=[c]P(v_j)\in G_B$ for every $j$.

\paragraph{The characters.}
For $\chi$ as in \Cref{a:periods}, the values $\alpha_j=\chi(Z_j)$
are small by \eqref{a:radial}. There is a bound independent of $H,\chi$
on $\|d\chi\|_p$ for the induced norm on $\Lie G_B$.
Choose a fixed closed ball of radius $r_0\in|\C_p^\times|$ in the
exponential chart. For $\|v\|_p\le r_0$ in $\Lie G_B$, the analytic
function $\chi(\exp_G(tv))$ on $|t|_p\le1$ has derivative
$d\chi(v)$ times itself and value one at zero. The series
$\sum_{j\ge0}(d\chi(v))^jt^j/j!$ therefore converges there, forcing
$|d\chi(v)|_p\le p^{-1/(p-1)}$. In particular, for every integer $m$,
\[
 |\chi([m](x-y))-1|_p=|m\,d\chi(w)|_p\ll e^{-u^\delta}.
\]
In $Z_j$ replace $b_0$ by $x$. The result still lies in $G_B$,
now over $LK_0$. Its character value differs from $\alpha_j$
multiplicatively by $1+O_p(e^{-u^\delta})$, meaning the difference
from $1$ of their quotient has that norm bound, since $\chi$ kills
$y-b_0$. If $\alpha_j$ had a distinct conjugate over $LK_0$, their
ratio would satisfy the same bound, contrary to the product formula
for small numbers. Thus all $\alpha_j$ lie in this fixed local field.
Now
\[
 \prod_j\alpha_j^{b_j}=\chi([c\Delta n](x-y))
\]
must equal one by \Cref{a:logs}. The displayed local equality implies
$d\chi(w)=0$ for every such character. Thus $w\in\Lie H$ and $x-y\in H$,
as required.
\end{proof}

\begin{lemma}[Vertical coordinates]\label{a:vertical}
Let $e$ be a short endomorphism and $a_0$ a fixed positive integer.
If $z=e\pi([a_0]x)$ is small, then $Z=E(e)\rho([a_0]\widetilde x)$
is small. Near $[a_0]\widetilde x$ the equation $E(e)\rho=Z$ is given
by small polynomials with denominators nonvanishing at that point.
\end{lemma}

\begin{proof}
Write $e=\sum c_\mu e_\mu$. Put
$R_{i\mu}=E(e_\mu)\rho([a_0]\widetilde P_i)$ and let $\bar R_{i\mu}$
be their projections to $A$. The second height observation gives
$[a]z=\sum[d_{i\mu}]\bar R_{i\mu}$ with $a>0$ and $a,d_{i\mu}$
short. The row $(a m_i c_\mu-n d_{i\mu})$ is in the fixed integral
relation lattice of the $\bar R_{i\mu}$. In a fixed basis its
coefficients $k_j$ are polynomially bounded in $u$. Lifting the basis
relations using $R_{i\mu}$ gives fixed vectors $V_j\in U(A)$ and
\[
 [a]Z-\sum_{i,\mu}[d_{i\mu}]R_{i\mu}
       =\sum_j (k_j/n)V_j .
\]
Indeed the left side lies in the vector kernel, where division by $n$
is unique. The right side is small because the rational numbers
$k_j/n$ have height $O(\log u)$. Hence $[a]Z$ is small. Take a
section $s(z)$ from a fixed finite trivializing cover of the vector
torsor. The vector $[a]Z-[a]s(z)$ is small, so dividing by $a$ recovers
a small $Z-s(z)$. Finally, use the coordinate formulas of
\Cref{a:small} with binary addition for the $c_\mu$. The denominators
are nonzero at every intermediate value, and the depth is
$o(\log u)$. The first height observation proves the last assertion.
\end{proof}

\section{A family with fewer parameters than periods}\label{a:sheets}

We now construct the family. Its base coordinates are selected directly
from the observed points
\[
 X_u=Y(\widetilde x^\sharp,\widetilde P_1^\sharp,\ldots,
                 \widetilde P_s^\sharp)
       \in(1+\mathfrak m_{F_{\rm loc}})^M ,
\]
where $Y$ on a product denotes the concatenated coordinates.
We will obtain an algebraic family with a branch very close to $X_u$,
then bound the number of parameters by using \Cref{a:separation}.
A separate estimate, valid in \emph{all} polynomial degrees, will turn
this branch into a supply of algebraic specializations. Both arguments
allow the center to move with $u$. We adapt the method of
\cite[\S6, proof of Proposition~6.1]{Padic}, proving the required
uniform assertions below.

Throughout, $p$-adic polydisks and their sections are understood
in the sense of Berkovich analytic spaces over $\C_p$. In particular
an open polydisk is connected, being an increasing union of connected
closed polydisks with radii in the value group. A section of a finite
\'etale cover over it is a morphism on this whole disk. Two sections
agreeing over one classical point coincide, since the diagonal is
open and closed.
Thus a degree $e$ cover has at most $e$ such sections, each with
open and closed image over the disk.

\begin{proposition}[Moving centers]\label{a:family}
After passage to a subsequence there is a fixed subtuple
$a_u$ of $r$ coordinates of $X_u$, with $r\ge1$, and at each scale there
is a geometrically integral finite \'etale cover $Z_u\to U_u$ of a
principal open in $\mathbb A^r$ over a field $E_{0,u}$ of small degree.
The open contains the polydisk
$\Omega_u=\{\|A'-a_u\|_p<e^{-u}\}$. The cover has small degree, with an
affine presentation of small degree, and a map
\[
 c=(\widetilde y^\sharp,\widetilde P_1^\sharp,\ldots,
       \widetilde P_s^\sharp): Z_u\longrightarrow\mathcal J^{s+1}
\]
whose projection to the selected coordinates is the base map.
There is an analytic section $\Delta_u$ over $\Omega_u$ on which
\begin{equation}\label{a:branch}
 \|Y(c)-X_u\|_p\le\exp(-u^{1-o(1)}).
\end{equation}
At an algebraic point $b$ over $A'$ one has
$1+h(b)\le u^{o(1)}(1+h(A'))$. If a small polynomial $f_u$ on the
ambient affine coordinates satisfies
\[
 |f_u(Y(c(b_u^*)))|_p\le\exp(-u^{1-o(1)}),
 \qquad b_u^*=\Delta_u(a_u),
\]
then $f_u(Y(c))$ vanishes identically for all large $u$.
\end{proposition}

\begin{proof}
Call a subtuple $a_u$ independent for this construction if, on every
subsequence, for every sequence of nonzero small integral polynomials
$P_u$ there is a fixed $\eta>0$ such that eventually
\begin{equation}\label{a:avoid}
 |P_u(a_u)|_p>\exp(-u^{1-\eta}).
\end{equation}
The empty tuple qualifies. Inspect the coordinates successively,
retaining a coordinate when the enlarged tuple qualifies. Upon failure
take a subsequence with a witness for which
$|P_u(a_u,x_{j,u})|_p\le\exp(-u^{1-o(1)})$, by taking the successive
exponents $\eta=1/i$. Retained independence persists. We can use the
final $a_u$ in all the witnesses, ignoring variables added later.

We shall use the factor bound, for $P=c_0\prod_i F_i$ in $m$ variables
with integral content $c_0$ and primitive irreducible factors,
\begin{equation}\label{a:factor}
 \log|c_0|+\sum_i\log\|F_i\|_{\rm c}
             \le \log\|P\|_{\rm c}+O_m(\deg P),
\end{equation}
where the norm is the largest complex coefficient modulus. Indeed the
logarithmic Mahler measure is additive. It is bounded above by the
logarithm of the coefficient sum, and below by
$\log\|P\|_{\rm c}-m\deg(P)\log2$ by applying the univariate Jensen
formula and the elementary symmetric function bound in each variable.
Thus each discarded coordinate has a small primitive irreducible
witness $P_j(A',T)$ with the same type of decay. Its degree $m_j$ in
$T$ is positive by \eqref{a:avoid}. At least one coordinate is
discarded, since clearing denominators and taking the field norm of
$Q(\zeta\circ\alpha)$ in the active coordinates gives a nonzero small
integer polynomial violating \eqref{a:avoid}. The factors at other
embeddings have integral coefficients after clearing denominators.

Invert the leading coefficients $l_j$ and resultants
$\operatorname{Res}_T(P_j,\partial_T P_j)$, giving $U_u$.
These are nonzero small integral polynomials by the determinant
formula. At $a_u$ their absolute values are at least
$\exp(-u^{1-\eta})$ for a common $\eta>0$. They have the same absolute
values throughout $\Omega_u$. Choose a closest root $\beta_j$ of
$P_j(a_u,T)$ to $x_{j,u}$. The product formula for the polynomial
gives $|\beta_j-x_{j,u}|_p\le\exp(-u^{1-o(1)})$. In particular
$|\beta_j|_p\le1$. All roots have norm at most $|l_j(a_u)|_p^{-1}$.
The resultant formula, bounding the derivatives at the other roots
by $|l_j(a_u)|_p^{1-m_j}$, gives
\[
 |\partial_T P_j(a_u,\beta_j)|_p^{-1}\le
        \exp(u^{1-\eta+o(1)}).
\]
Choose $r_0$ just below $\exp(-u^{1-\eta/4})$ in $|\C_p^\times|$,
within a factor of two. On the closed base polydisk of radius $r_0$
the iteration subtracting $P_j$ divided by this fixed derivative is
a contraction on the ball of radius $\sqrt{r_0}$ around $\beta_j$.
Indeed, in translated variables the coefficients are integral,
the constant displacement is at most
$r_0\exp(u^{1-\eta+o(1)})$, and the Lipschitz constant is at most
$\sqrt{r_0}\exp(u^{1-\eta+o(1)})$. This works in the algebra of
analytic functions with the Gauss norm. The variation on $\Omega_u$
is at most $e^{-u}/\sqrt{r_0}$ by the coefficient estimate at the
center. This proves \eqref{a:branch} for the simultaneous roots.

Take the geometric component containing this section in the simultaneous
root cover. The section lies on one component by connectedness.
The orbit of the component has size at most $q_0=\prod_j m_j$,
so it descends to a field of degree at most $q_0$. Enlarge the field
to include $K_0$, the normal closure of $K$, and $E$. The degree is
still small. B\'ezout applied to the defining equations bounds the
degree of the affine closure. The elementary root height bound applied
after substitution of $A'$ gives the asserted height estimate.

To prove identical vanishing, work first in the full simultaneous
root algebra over $\Q(A')$, with basis $\prod_j T_j^{b_j}$,
$0\le b_j<m_j$. Take the characteristic polynomial of multiplication
by $f_u$, extending constants to its coefficient field. Clear
denominators, take the norm to $\Q$ and obtain a nonzero integral
polynomial $P(A',W)$ annihilating $f_u$ on the component. All degrees
and logarithmic coefficient bounds are small. In detail, reduction of a
monomial of degree $m$ uses powers at most $m$ of each $l_j$ in the
denominator and increases degree and logarithmic coefficient bounds
by at most $(1+m)u^{o(1)}$. This follows by multiplying the companion
matrices after clearing their denominators. The determinant size,
the number of coefficients, the logarithms of integer denominators
for the original coefficients and the field degree are all small.
By \eqref{a:factor} an irreducible integral factor still giving the
identity is small. If $f_u$ is nonzero on the component, this factor
has nonzero constant term in $W$. Evaluation at the center gives an
absolute value for that constant term at most
$|f_u(Y(c(b_u^*)))|_p$, contradicting \eqref{a:avoid} on any infinite
subsequence of failures.

Apply this argument first to the defining equations of the affine
chart of $\mathcal J^{s+1}$, then to the fixed point coordinates and
to the equations setting all inactive factors to zero over the normal
closure of $K$. Thus the root coordinates indeed define the indicated
map $c$. Apply it also to the polynomial giving $Q(\zeta(y))$ for
$y=\alpha\widetilde y$, using \eqref{a:smallvalue}. Its coefficients
have $p$-adic norm at most $\exp(u^{o(1)})$, so \eqref{a:branch}
preserves the required decay. Hence
\begin{equation}\label{a:qzero}
 Q(\zeta(y))=0\quad\text{on }Z_u,\qquad Q(\zeta(x))\ne0.
\end{equation}
This construction also makes sense for $r=0$. In that case the root
coordinates of the section are small algebraic numbers, by the
univariate root bound, and $y(b_u^*)$ is a small point. By
\eqref{a:branch} and \Cref{a:separation} with $H=0$ it equals $x$,
contradicting \eqref{a:qzero}. Thus $r\ge1$.
\end{proof}

\subsection{The strict inequality and all division levels}

\begin{proposition}\label{a:rank}
Let $H$ be the algebraic subgroup generated by the differences of the
values of $y=\alpha\widetilde y$ on $Z_u$, and put $B=\pi H$,
$H^\natural=H\times_B E(B)\subset J$. Then $H$ is connected of small
degree and
\[
 \widetilde y-\widetilde x\in H^\natural,\qquad
 [n]\widetilde y-\sum_i[m_i]\widetilde P_i\in H^\natural,\qquad
 1\le r<h:=\rank\Lambda_H=\dim H+\dim B\le D.
\]
We may fix $h$ on a subsequence. For each prime $\ell\ne p$ there is
$s_\ell\ge0$ with $\ell^{s_\ell}\le u^{o(1)}$ such that the geometric
monodromy on the compatible division points of $[a_0 n](y-x)$
contains $n\ell^{s_\ell}T_\ell H$ for every $a_0=p^j$, $j\ge0$.
Over $\Delta_u$ there is a compatible analytic system of such roots
in $H$.
\end{proposition}

\begin{proof}
The difference image is irreducible, symmetric, and contains zero.
The closures of its repeated sums grow in dimension until the first
equality, when the common closure is invariant under the difference
image and is a subgroup. Thus the alternating sum
$\Phi:Z_u^{2m}\to H$ is dominant for $m=\dim G$. Its graph has small
degree. Indeed, on a nonempty open where the addition formulas have
nonzero denominators, its equations consist of boundedly many
fixed rational expressions and the small-degree equations for the
root coordinates in each copy. Passing to an irreducible component,
closing and projecting gives the degree bound by B\'ezout. This
gives the assertion for $H$ as well. A small algebraic value $b_0$ of
$y$ exists by choosing integral base coordinates in a box of side
one greater than the degree of the polynomial defining $U_u$ and
taking a root tuple over them. We have $y(Z_u)\subset b_0+H$ and hence
$x\in b_0+H$ by \Cref{a:separation}. Now \eqref{a:qzero} forces
\begin{equation}\label{a:horizontal}
       \dim\overline{y(Z_u)}\le\dim H-1 .
\end{equation}
Here the equation is tested on the nonempty open of the coset in
$V'$, containing both the image and $x$.

For each $e$ of \Cref{a:periods}, the point $e\pi x=e\pi b_0$ is
small. By \Cref{a:vertical} the equations
$E(e)\rho(\widetilde y)=E(e)\rho(\widetilde x)$ have small cleared
numerators. The denominators are still nonzero at $b_u^*$.
Indeed, at $\widetilde x$ all intermediate arguments lie in the fixed
compact logarithm lattices. Each of the finitely many operations has
denominator bounded away from zero and a common Lipschitz bound $C$
in a fixed neighborhood of the corresponding compact set. The error
from \eqref{a:branch} increases by at most $C^{o(\log u)}$,
so every intermediate argument at $b_u^*$ stays in its neighborhood.
The cleared equations are exponentially small there because they
vanish at $X_u$ and have small complexity. By \Cref{a:family} they
vanish identically. Since the denominators are generically nonzero,
the morphism identities follow on the whole family.

In the vector kernel we have
$\bigcap_e\ker U(e)=U(B)$, identifying $U(B)$ with its image.
Indeed choose a complement to $B$ up to isogeny. On it the product
map $(e)_e$ is an isogeny onto its image, which has a retraction up
to isogeny. Apply the additive functor $U$ and use
\cite[Proposition~5.2]{BrionVector}. Subtracting a lift to $E(B)$ of
$\pi(y-x)$ now gives $\widetilde y-\widetilde x\in H^\natural$.
The second inclusion follows from \eqref{a:primitive}. The retained
coordinates vary freely while every other factor of $c$ is constant,
so $\dim\overline{\widetilde y(Z_u)}=r$. The fibers in
$H^\natural\to H$ have dimension $\dim B$. This and
\eqref{a:horizontal} give $r\le h-1$.

For the monodromy assertion work over $\overline K$ and put
$F_1=\overline K(H)$, $F_2=\overline K(Z_u^{2m})$ via $\Phi$.
The relative algebraic closure of $F_1$ in $F_2$ has small degree
$I$. In characteristic zero this degree is the number of irreducible
components of the geometric generic fiber. That fiber is given,
on the open used above, by fixing the target in the graph equations.
The same B\'ezout bound applies over an algebraic closure of $F_1$.
Shrinking this source open does not lose a geometric generic component,
since the components are conjugate. For any $M_1>0$ the extension
$F_{M_1}/F_1$ given by $[M_1]:H\to H$ is Galois with group $H[M_1]$.
The pullback has
$[F_{M_1}\cap F_2:F_1]\le I$ components by tensoring the function
fields. This number equals the index of monodromy on the division
torsor. The monodromy image for $\Phi$ equals that of $y-b_0$,
since the alternating sum adds and subtracts the images of the
individual factors and varying just one factor realizes the full
image. Equivalently this follows by taking loops on the product
over $\C$, or by the product formula for geometric fundamental groups.
The indices at all finite levels are thus bounded by the same $I$.
The image in $T_\ell H$ is closed by compactness, so its index is a
power $\ell^{s_\ell}\le I$. Multiplication by $a_0$ preserves it,
multiplication by $n$ scales it, and constants contribute no geometric
monodromy. Finally $y-x$ is in the fixed local logarithm ball on the
section. Division by $\ell^b$ there is multiplication of logarithms
by $\ell^{-b}\in\Z_p^\times$. Approximation by integers shows that it
preserves the intersection with every closed subgroup. This proves
the last assertion.
\end{proof}

\subsection{A height and a proportion chosen together}

A bound for small polynomials alone does not control the degree of a
section supplied by arithmetic bigness. We first remove the degree
restriction. Write $\|\cdot\|_u$ for the Gauss norm of the closed
polydisk of radius $e^{-2u}$ about $a_u$ or the indicated subtuple.
This norm is defined for arbitrary positive real radii.

\begin{lemma}\label{a:ball}
There is $\xi\in(0,1)$ such that eventually, for \emph{every}
integer $D'\ge1$, no nonzero $P\in\Z[A']$ of degree at most $D'$
satisfies both
\[
 \log\|P\|_{\rm c}\le D'u^\xi,\qquad
 \log\|P\|_u\le-D'u^{1-\xi}.
\]
\end{lemma}

\begin{proof}
Otherwise we may take a subsequence of failures with $\xi_u\to0$
in place of $\xi$. We exclude such failures by induction on the
number $m$ of variables, the case of an integer following from
$-\log|c_0|_p\le\log|c_0|$. Factor as in \eqref{a:factor}, and put
\[
 d_i=\deg F_i,\quad w_i=d_i/D',\quad
 H_i=d_i^{-1}\log\|F_i\|_{\rm c},\quad
 V_i=-d_i^{-1}\log\|F_i\|_u .
\]
All $V_i$ are in $[0,2u]$. Translation by an integral center preserves
the unit Gauss norm of a primitive polynomial. We have
$\sum w_i\le1$, $\sum w_iH_i\le u^{\xi_u}+O_m(1)$, and by
multiplicativity $\sum w_i V_i\ge u^{1-\xi_u}-u^{\xi_u}-O_m(1)$.
The factors with $V_i\ge L_0=u^{1-\xi_u}/2$ have total weight
$\gg u^{-\xi_u}$. One such factor $F$ of degree $d$ has
$\log\|F\|_{\rm c}\le d u^{o(1)}$. By \eqref{a:avoid} we must have
$d\ge u^\eta$ eventually for some fixed $\eta>0$, since otherwise
$d$ would be small on a further subsequence.

Choose a variable $T$ of degree $m_T\ge d/m$. The resultant
$J_1=\operatorname{Res}_T(F,\partial_T F)$ is nonzero of degree at most
$2d^2$, with $\log\|J_1\|_{\rm c}\le d^2u^{o(1)}$. The additional
logarithm in the Sylvester determinant bound is $O_m(d\log(2d))$,
even for arbitrarily large $d$. Translating $T$ to the center,
the norm of the coefficient of $T^j$ is at most
$\exp(-dL_0+2uj)$. In the Sylvester matrix with columns the shifts
of $F$ and its derivative and rows in increasing degree, the first
$q=\lfloor dL_0/(16mu)\rfloor$ rows therefore have all entries of
norm at most $\exp(-dL_0/2)$. Even the derivative entries use degrees
at most $q$. Other entries have norm at most one by integrality.
Since $dL_0/u\to\infty$, this gives
\[
 \log\|J_1\|_u\le-qdL_0/2\le-c_m d^2 L_0^2/u .
\]
The resultant is unchanged by translation. This is a failure in
$m-1$ variables with degree bound $2d^2$ and a possibly different
exponent tending to zero, a contradiction.
\end{proof}

\begin{proposition}[Simultaneous specialization]\label{a:count}
Fix any rational $0<\gamma<\min(1/2,\xi)$. At each sufficiently
large scale there exists a number $\rho_u\in(0,1]$ with
$2<\rho_u u^{1-\gamma}$ having the following property. Let $E_1$
be any number field and $T_1\to V_1$ any geometrically integral
finite \'etale cover of degree $e$ over a nonempty open in
$\mathbb A^r_{E_1}$. There is a closed point $t_1$ in any prescribed
dense open of $T_1$, with projection $A_0$, such that
\begin{align}
 1+h(A_0)&<\rho_u u^{1-\gamma},\label{a:countheight}\\
 \frac{\#\{\sigma:E_1(t_1)\hookrightarrow\C_p:
             \sigma|_{E_1}=\iota,\ \sigma t_1\in S\}}
      {[E_1(t_1):E_1]}&\ge\frac{\rho_u}{4d_{\rm loc}e}
                  \label{a:countmass}
\end{align}
simultaneously for each embedding $\iota:E_1\hookrightarrow\C_p$
with $\Omega_u\subset(V_1^\iota)^{\rm an}$ and each analytic section
$S$ of the cover over $\Omega_u$ at $\iota$. We identify a section
with its image. In particular $\rho_u$ precedes the choice of both
field and cover.
\end{proposition}

\begin{proof}
We give the argument at one scale, specifying the inputs from
\cite[\S6, (6.5)--(6.9)]{Padic}. All models used for intersections
are normal, integral, projective and flat over $\Z$. Write $[c]$
for the trivial bundle with norm $e^{-c}$ on $1$ at infinity.
For a relatively nef line bundle $J_1$ with
$d_{J_1}=\deg((J_1)_{\Q}^r)>0$, use the probability measure
$\nu_{J_1}$ at $p$ which assigns the normalized mass
$m_Y\deg_Y(J_1^r)/d_{J_1}$ to the valuation of each reduced component
$Y$ of multiplicity $m_Y$ in the special fiber. Lift to $\C_p$ by
Haar probability on each local Galois orbit. These measures give
zero mass to proper rational closed subsets of the generic fiber
and satisfy the projection formula under dominant generically finite
maps with pullback polarization
\cite[Definition~2.4 and \S2.8]{CLLocal}.
For a vertical rational Cartier divisor $V_p$ over $p$ with trivial
metric at infinity and local function $w$ (minus the logarithm of
a local equation), we use
\[
 \frac{(V_p\cdot J_1^r)}{d_{J_1}}=\int w\,d\nu_{J_1},\qquad
 h_{V_p}(z)=\frac{1}{[F:\Q]}
           \sum_{\sigma:F\hookrightarrow\C_p}w(\sigma z)
            \quad (z\text{ defined over }F).
\]
Such tests on higher models are uniformly dense among invariant
continuous functions. Indeed normalized blowups of ideals generated
by $p^m$ and homogeneous forms yield truncated negative logarithms
of the normalized forms. Products and sums of ideals give sums and
minima. Differences and rational multiples form a lattice separating
points on the Galois quotient, by polynomial seminorms in affine
charts, and containing the dense constants $\Q\log p$. The lattice
Stone--Weierstrass theorem applies. A nonnegative test has effective
divisor by the component valuations.

We use simultaneous approximation in the form of
\cite[Lemma~2.5]{Monodromy}, also \cite[(6.7)]{Padic}. On a model
with smooth generic fiber of dimension $r>0$, for a smooth
arithmetically ample $J_1$ and finitely many smooth Hermitian bundles
$D_i$, a single closed point in any dense open has heights within
any prescribed tolerance of $(D_i\cdot J_1^r)/d_{J_1}$ for all $i$.
Vertical rational tests are allowed after clearing denominators.
The generic fiber may have extra constants. For the ample case see
also \cite[Proposition~2.10.2]{SzLocal}. For a generically finite
pullback of $J_1$ add to a large multiple of the pullback a fixed
arithmetically ample bundle on the higher model. The normalized
intersections tend to those for the pullback by multilinearity, so
one obtains the same assertion.

\paragraph{Choosing the proportion.}
The union of the local Galois translates of $\Omega_u$ consists of
at most $d_{\rm loc}$ disks. Take a continuous invariant cutoff
supported there, equal to one on the corresponding closed disks
of radius $e^{-2u}$. Approximate within $1/8$ by a vertical test
on a modification of $\mathbb P^r_\Z$, subtract a model constant
between $1/8$ and $1/4$, and take the positive part. The resulting
effective $V_p$ has function $0\le w\le1$ supported on the union,
with $w\ge1/2$ on the smaller disks.
For $\mathcal H$ the pullback of $\mathcal O(1)$ with Fubini--Study
metric and a rational $\Lambda\in[u^{1-\gamma}/2,u^{1-\gamma}]$ set
$D_1=\mathcal H+[2]-\Lambda V_p$.
If $D_1$ were pseudo-effective, $D_1+\mathcal H+[2]$ would be big,
since $\mathcal H+[2]$ is big already by counting integral forms.
After clearing denominators this gives for some $l>0$ a nonzero
small section of $2l\mathcal H+[4l]$ vanishing along $l\Lambda V_p$.
It is an integral homogeneous form by normality of projective space.
Dehomogenizing gives a polynomial of degree at most $2l$ with
$\log\|P\|_{\rm c}=O_r(l)$ by Cauchy's inequality and
$\log\|P\|_u\le-l\Lambda/2$ since the smaller disk is integral.
This contradicts \Cref{a:ball} uniformly in $l$.

By \cite[Theorem~6.4(1)(i),(iii)]{IkomaLocal} there is a further
normal modification with smooth generic fiber and a smooth
arithmetically ample $J_1$ such that $(D_1\cdot J_1^r)<0$.
We may take it integral, by rational approximation of the positive
coefficients of ample summands followed by a sufficiently divisible
multiple, as in \cite[\S6, before (6.8)]{Padic}. Set
\[
 M_1=(\mathcal H\cdot J_1^r)/d_{J_1},\qquad
 \rho_u=\int w\,d\nu_{J_1}.
\]
The point heights for $\mathcal H$ are nonnegative, so $M_1\ge0$
by approximation. By the intersection identity and invariance,
\begin{equation}\label{a:rho}
  M_1+2<\Lambda\rho_u\le u^{1-\gamma}\rho_u,\qquad
  \nu_{J_1}(\Omega_u)\ge\rho_u/d_{\rm loc}.
\end{equation}

\paragraph{Counting individual branches.}
Only now choose the cover, and put $d_E=[E_1:\Q]$. Normalize the
generic fiber in $E_1(T_1)$, resolve in characteristic zero and
take a normal projective model of the graph. The resulting morphism
$f$ to the preceding model has generic degree $ed_E$. Over a dense
rational open $O$ it gives the original cover viewed over $\Q$.
Shrink $O$ to avoid the prescribed exceptional sets and their
conjugates. The omitted rational closed set has measure zero.
By the projection formula the normalized intersection with
$f^*\mathcal H$ is $M_1$. Each indicated sheet satisfies
\[
       \nu_{f^*J_1}(S|_O)=\frac{\nu_{J_1}(\Omega_u)}{ed_E}.
\]
Indeed, take a Galois closure, shrinking $O$ so it is \'etale there.
At any analytic base point, pass to the geometric fiber over its
completed residue field. The Galois group is transitive upstairs and
each of the $ed_E$ elements of the intermediate geometric fiber
has equally many preimages. The section singles out a degree-one
factor of the \'etale algebra. Averaging its pulled-back indicator
over the group and integrating proves the formula, whether or not
the remaining sheets split.

For each of these finitely many pairs $(\iota,S)$ take a continuous
test in $[0,1]$ supported on $S|_O$ with integral greater than
$\rho_u/(2d_{\rm loc}ed_E)$. Average over the local Galois group,
which preserves the integral and the average over all embeddings
of any closed point. Approximate each averaged test by a vertical
test within $\rho_u/(16d_{\rm loc}ed_E)$ and realize them on one
higher model. Approximate their heights and that of $f^*\mathcal H$
simultaneously with the same tolerance. The two function errors
and one height error total less than $3\rho_u/(16d_{\rm loc}ed_E)$.
Undoing the Galois average gives a mean for each original test
greater than $\rho_u/(4d_{\rm loc}ed_E)$ over all embeddings.
Only those extending $\iota$ and meeting $S$ contribute. Multiplying
by $d_E$ proves \eqref{a:countmass}. The Fubini--Study height
dominates the maximum-norm height, so
$1+h(A_0)<M_1+2$ gives \eqref{a:countheight} by \eqref{a:rho}.
\end{proof}

\section{The two centers and their jets}\label{a:germs}

At the first center we use a family of dimension $r$. At the second
we use an integral power series which satisfies the group relation
exactly and takes a prescribed constant jet at $\theta$. The two
constructions use the same primary variables $X=P_{\rm et}$, the
concatenated \'etale coordinates $p_0$ on $\mathcal J^{s+1}$. In this
section $t$ in a power series denotes its parameter, independently of
the torus dimension. Put $M'=(s+1)\dim\mathcal J$. For a fixed
$a_0=p^{j_0}$ let
\[
 X_*=p_0([a_0](\widetilde x^\sharp,\widetilde P_1^\sharp,\ldots,
                     \widetilde P_s^\sharp)),\qquad
 X_b=p_0([a_0]c(b)).
\]

\subsection{Equations before specialization}

\begin{lemma}\label{a:germideal}
For each fixed $a_0$ and all large $u$, there is a list $I_0$
of $M'-r$ small integral polynomials in $X$ such that
\[
 H(X_b)=0\quad\text{generically on } Z_u,\qquad
 |H(X_*)|_p\le \exp(-u^{1-o(1)})\quad (H\in I_0).
\]
The differentials of the list at $X_b$ have rank $M'-r$ throughout
a nonempty open of $Z_u$.
\end{lemma}

\begin{proof}
The map $p_0\circ[a_0]$ is \'etale on an open containing the compact
set $(\widetilde U_0^\sharp)^{s+1}$. Use a fixed finite principal cover
of this set with rational formulas for the coordinates. At each $X_u$
one of the denominators is bounded away from zero uniformly, by
compactness. The same holds at $Y(c(b_u^*))$ by \eqref{a:branch}.
Thus the image of the family has dimension $r$, and
$\|X_{b_u^*}-X_*\|_p\le \exp(-u^{1-o(1)})$.
Select $r$ algebraically independent coordinates $T_1,\ldots,T_r$ of
$X_b$ and denote the others by $S_i$. For a fixed $S_i$ substitute
the formulas above into all monomials of degree at most $m$ in $(T,S_i)$.
Clear a common power of the chosen denominator before reduction in the
full simultaneous root algebra of \Cref{a:family}. Thus no inverse on
another component is needed. With $D_1=\max_j\deg P_j$ the reduced
numerators have degree $O(mD_1)$ in $A'$ and logarithmic coefficient
bounds $m u^{o(1)}$, by the companion matrix computation.
Consequently there are at most $C q_0(1+mD_1)^r$ rational linear
constraints on $\binom{m+r+1}{r+1}$ coefficients. A small $m$ makes
the latter larger. Maximal minors give a nonzero integral solution of
small logarithmic size. By \eqref{a:factor} choose a small irreducible
factor vanishing on the family. It depends on $S_i$ and has generically
nonzero $S_i$-derivative, by separability and independence of $T$.
Doing this separately gives a diagonal nonsingular minor on a dense
open. The equations hold also at $b_u^*$ by regularity, and the bound
at $X_*$ follows from integrality and the distance estimate.
\end{proof}

\subsection{Local expansions and the integral arc}

We use a simple coefficient bound several times. A square system in
dependent variables $Z$ with invertible Jacobian at a point can, in
increments about the point, be put in the form
\begin{equation}\label{a:implicit}
 Z_i'=\sum_{\alpha,\beta}p_{i,\alpha,\beta}(X')^\alpha(Z')^\beta,
 \qquad |\alpha|+|\beta|\ge1,\qquad
 \beta\ne0\ \Longrightarrow\ |\alpha|+|\beta|\ge2 .
\end{equation}
This follows by multiplying by the inverse Jacobian and moving the
linear terms. For any place $v$, set $M_v=\max(1,\max|p_{i,\alpha,\beta}|_v)$.
In the solution the coefficients of degree $m\ge1$ are bounded by
\[
 M_v^{2m-1}C^{m\mathbf1_{v\mid\infty}}.
\]
Indeed each term is an ordered tree with $m$ leaves for the independent
variables. There are at most $m-1$ branching vertices and at most $m$
unary vertices, since each unary vertex has an independent variable as
child. In a fixed system the labels and arities belong to finite lists,
so the number of trees is at most $C^m$, by recording labels and
parentheses in traversal order. The bound gives convergence on the open
polydisk of radius $\exp(-2\log M_v-\mathbf1_{v\mid\infty}\log C)$.
In applying this estimate to regular functions, we include inverse
denominators among the unknowns. If a rational function on an affine
product is regular all along a closed subvariety, a denominator can be
taken equal to one there. Its denominator ideal restricts to the unit
ideal by the Nullstellensatz. This observation permits a single
expansion for varying parameters on such an affine set.

\begin{lemma}[Integral arc]\label{a:digit}
Fix positive integers $R,c_0^{\rm arc},b_{\rm sl}$. For any sufficiently
large fixed $j_0$ the following holds for all sufficiently large $u$.
There is an arc of $\mathcal J^{s+1}$ through zero in the coordinates
$Y$, with integral power series. It satisfies the group relation
\eqref{a:primitive} identically, and its primary coordinates obey
\begin{align}
 X(0)&=\mathbf1,\qquad
 X(\theta+\epsilon)=X_*\pmod{\epsilon^R},\label{a:flat}\\
 [t^m]X(t)&\in p^{c_0^{\rm arc}+b_{\rm sl}m}\Z^{M'},\qquad
 \log^+\|[t^m]X(t)\|_\infty\le C m\log u \quad(m\ge1).
 \label{a:arcslope}
\end{align}
The same assertions hold for all the $Y$-coordinates with the
corresponding constant jet. The exponent $C$ can be fixed independently
of $R,c_0^{\rm arc},b_{\rm sl},j_0$. At the complex origin the relative
logarithm in the distinguished factor has surjective differential
as a function of $X$ and vanishes along the arc.
\end{lemma}

\begin{proof}
Use formal parameters $w=p_0-\mathbf1$. There is an integer $M_0>0$
for which the formal group law, inverse and closed coordinates in
$\widetilde w=w/M_0$ have integral coefficients. In fact all are fixed
rational algebraic expansions at the identity. Apply \eqref{a:implicit}
to the chart and to the graph of each operation. Only finitely many
primes have $M_v>1$. Scaling clears the degree $m$ denominators
exponentially, and one can choose $M_0$ large enough to divide the
group law output back by $M_0$, since the linear terms are already
integral and $m/(m-1)\le2$ for $m\ge2$.

Complete $\mathbf a=(n,-m_1,\ldots,-m_s)$ to a unimodular matrix
with entries and inverse polynomially bounded in $u$, by successive
two-coordinate gcd operations. Let $W$ be the last $s$ columns of the
inverse. Then $\mathbf aW=0$, and the tuple of original lifts equals
$W\mathbf B$ in the group, with $\mathbf B\in\widetilde U_0^s$ given
by the last $s$ rows of the matrix. This step uses primitivity.

Write $b=b_{\rm sl}$, $c_*=c_0^{\rm arc}$,
$N_1=R d_{\rm loc}$, and set
\[
 q(S)=\big(p^{b d_{\rm loc}}g_{\rm irr}(S/p^b)\big)^R,\quad
 A_1=q(0)=(-p^{b+1})^{N_1},\quad P(S)=A_1-q(S).
\]
Evaluation at $\tau=p^b(\theta+\epsilon)$ identifies the $\Q_p$-span
of $S,\ldots,S^{N_1}$ with $F_{\rm loc}[\epsilon]/(\epsilon^R)$.
Indeed the kernel of evaluation on polynomials is $(q)$ by separability
and \eqref{a:theta}, and $q(0)\ne0$. The image of
$p^{c_*}\sum_{i=1}^{N_1}\Z_p S^i$ is an open lattice. Choose $j_0$
large enough that all coordinates of
$\widetilde w([p^{j_0}]\mathbf B^\sharp)$ are in it as constant jets,
and all these points lie in the domain of the formal group chart.
This is uniform in $\mathbf B$ because $[p^j]\widetilde U_0$ shrink
to zero. Write the preimage as $p^{c_*}\sum_i z_i S^i$.
Expand each component of $z_i$ in signed base $A_1$ with digits in
$\{0,\ldots,|A_1|-1\}$ by successive division. Replacing $A_1$ in
these expansions by $P(S)$ gives an integral series in $S$, since
$P(0)=0$. Evaluation still gives the desired jet since $P(\tau)=A_1$.
All substitutions converge in the truncated algebra with norm
$\|\sum_{i<R}z_i'\epsilon^i\|=\max_i|z_i'|_p p^{-i}$.

Apply $W$ using the integral formal group law, convert to the $Y$
coordinates and set $S=p^bt$. The relation and the constant jet
follow, and every positive degree coefficient before the final
substitution is divisible by $p^{c_*}$. At infinity, the digit series
are uniformly bounded on a fixed small disk where $|P(S)|\le1/2$.
Their input to $W$ is $O(|S|)$. Using the complex logarithm, applying
$W$ and exponentiating back keeps the result in a fixed bounded chart
on $|S|\le c\,u^{-C'}$ where $C'$ only bounds the exponent in the
entries of $W$. Cauchy's inequality gives \eqref{a:arcslope}, absorbing
the fixed factors including $p^b$ by increasing $C'$ by two. Finally
the relative logarithm is the sum with coefficients $\mathbf a$ of
the logarithms of the active projections in the local inverse charts.
Its differential is onto already in the first block since $n\ne0$,
and the group relation makes it identically zero from the zero branch.
\end{proof}

\subsection{A square system for the auxiliary points}\label{a:graph}

For a fixed $l_d=d+1$ with $1\le d<R$, introduce $l_d$ points for
each block $B_i$ of the active projection, $0\le i\le s$. We explain
one block, denoted $B'$. Choose a nonempty affine open $W\subset A$
with a section $\sigma:W\to J$ of the projection $\pi_J=\pi\alpha$
and \'etale coordinates $q:W\to\mathbb A^g$. This is possible by
trivializing the split torus and vector torsors. Put
\[
 d_{l_d}=-\sum_{j<l_d}d_j,\qquad y_j=d_j\ (j<l_d),\qquad
 y_{l_d}=d_{l_d}+\pi_J B',\qquad Y_j=\sigma(y_j).
\]
We require $d_j,y_j\in W$ for all $j$. The condition on the $d_j$
alone describes a nonempty open in $A^{l_d-1}$. We use independent
torsion points for the first $l_d-1$ entries later. With
$\iota:T\times U(A)\hookrightarrow J$ the residual coordinates
$z\in T$, $v\in U(A)$ are defined by
\begin{equation}\label{a:comp}
              B'=\sum_{j=1}^{l_d}Y_j+\iota(z,v).
\end{equation}
We write a superscript $0$ for the same construction at $B'=0$ with
the same $d_j$.

The independent coordinates other than $X$ are $U=(q(d_j))_{j<l_d}$
over all blocks, up to the shifts below. We put all other needed
coordinates in $Z$. There is a fixed integral square system
\begin{equation}\label{a:F}
 F(X,U,Z)=0,\qquad \# F=\dim Z,\qquad \det\partial_Z F\ne0
\end{equation}
at all the centers used below. It does not involve the arc parameter.
Here is a detailed construction.
\begin{enumerate}
\item Include an integral primitive element of $K$ with its separable
minimal polynomial. Coefficients in $K$ can then be represented by
rational polynomials in this coordinate.
\item On the restriction of scalars choose equations for the remaining
closed coordinates with invertible Jacobian at zero. Invert the
Jacobian determinant and any further fixed factors needed for the
distinguished projection to be in an affine \'etale chart of $J$.
For factors over $K$ use their product over the embeddings for a
rational open at zero. Adjoin the inverse with its equation.
Express the local parameters of $B'$ by graph equations on this open.
Their differentials with respect to the newly adjoined variables
give identity blocks after division by the nonzero denominators.
\item On $W$ similarly choose closed coordinates in addition to $q$
and equations solving for them, shrinking $W$ by inverting the
Jacobian determinant. Impose these equations at all the $y_j$.
To solve also for $q(y_{l_d})$, take \'etale coordinates $\eta$ at
zero of $A$ vanishing there, composed with
$y_{l_d}+\sum_{j<l_d}d_j-\pi_J B'$. The zero graph of the group
expression is closed in the affine product. The denominators of the
compositions can be chosen equal to one on this graph by the
denominator ideal argument above. With the other coordinates of
$y_{l_d}$ eliminated, the new Jacobian is invertible by translation
and the \'etale property of $q,\eta$.
\item On the same closed graph the coordinates $z,z^{-1},v$ of the
difference in \eqref{a:comp} are regular, hence restrictions of
polynomials. Add their graph equations. The last diagonal block is
the identity.
\end{enumerate}
These local equations suffice even if the chosen complete intersections
have other components away from the charts. The diagonal blocks verify
\eqref{a:F}. We can make affine changes $a\mapsto 1+p^{c_{\rm aff}}a$
on $U,Z$ except for $z,z^{-1}$ and clear fixed rational denominators.
We keep the unshifted coordinates when computing \eqref{a:comp},
undoing the affine changes first. We make the following estimates
before fixing the exponent $j_0$.

\begin{lemma}[Uniform expansion at torsion tuples]\label{a:torsion}
For each of the coordinates $Q'$ of $(X,U,Z)$ let $A_{Q'}$ be
its value at the original tuple of torsion points and $B_i=0$,
with all primary blocks at the identity. We can choose the shifts
so that these values are nonzero, of bounded height, and have
$|\log|A_{Q'}|_w|=O(1)$ at every $w\mid p$, uniformly in the torsion
tuples in the indicated opens. Apart from $z,z^{-1}$ these are units
at all such places. The normalized expansions at this center,
in the primary increments, have degree $i\ge1$ coefficients bounded
by $\exp(i A_w)$ with
\[
       A_w\ge0,\qquad \sum_w n_w A_w=O(1),\qquad
                     \max_{w\mid p} A_w=O(1).
\]
Here $n_w=[F_w:\Q_w]/[F:\Q]$ on a field of definition, with the
usual absolute values. At any algebraic center where the formulas
are defined, $h(Q')\ll 1+h(B)$ for $B$ the tuple of block points
in the chosen charts, including their restriction-of-scalars
coordinates.
\end{lemma}

\begin{proof}
For any fixed regular function on the indicated torsion open in a
power of $A$, its polar divisor is supported on the complement.
By \cite[Theorem~4.2]{DLS}, at a fixed finite place the N\'eron
function of that divisor is bounded above on torsion points off its
support, including points of order divisible by the residue
characteristic. Expressing the function as a ratio of two sections
of the divisor bundle and bounding the numerator norm on the proper
analytic space gives a uniform bound. The zero polar divisor case is
constant. Take the maximum for the finitely many places above $p$.
This applies to $z,z^{-1}$ and all the unshifted functions. Choose
$c_{\rm aff}$ an integer giving $v_w(p^{c_{\rm aff}}a)\ge1$ for
all the shifted values, using $v_w(p)=1$ even at ramified places.
For the extra coordinates at the identity the same rule uses just
their fixed values. Invert these shifted functions on the zero-center
open if needed. The torsion points under consideration remain in it.
At the common center the nonvanishing of the fixed additional
coordinates on the restriction of scalars is imposed by an open at
zero, denoted $W_{\rm et}^\circ$, and by its pullback $V_J^*$ to the
distinguished factor. Intersect its conjugates as necessary. At the
other coordinates we will use a sufficiently small local neighborhood
of the identity, as explained below.

All coefficients of \eqref{a:implicit} for the graph at $B_i=0$,
including inverse Jacobian entries and $A_{Q'}^{-1}$, are fixed regular
functions on the resulting open. The preceding bound applies again.
Their absolute heights are bounded because the canonical heights of
the torsion points vanish and the functions are fixed. Thus
$2\log M_w+\mathbf1_{w\mid\infty}\log C$, enlarged by the logarithms
of the normalization factors, has the asserted weighted sum. With a
general center the fixed formulas give the asserted height bound, using
that translation by a torsion point preserves the symmetric canonical
height. This last argument gives a height bound, without a uniform
bound at every finite place for general centers.
\end{proof}

On substituting the arc, for any preassigned integer $c_1>0$ we may
arrange
\begin{equation}\label{a:sub}
 \frac{Q'(t)}{A_{Q'}}=1+\sum_{j\ge1}q_j t^j,\quad
 |q_j|_w\le p^{-c_1j}\ (w\mid p),\quad
 \log^+|q_j|_w\le j P_w,\quad
 \sum_w n_wP_w=O(1+\log k),
\end{equation}
where $k=u^{1-\gamma/4}$. Indeed choose $c_0^{\rm arc}$ and
$b_{\rm sl}$ in \Cref{a:digit} after the fixed bounds $A_w$.
A term with $i\le j$ factors has norm at most
$e^{iA_w}p^{-ic_0^{\rm arc}-j b_{\rm sl}}$ at $p$.
At infinity there are at most exponentially many ordered compositions
and choices of coordinates, giving $P_w\le A_w+O(1+\log k)$,
and at other finite places $P_w=A_w$ suffices. This calculation
also permits any finite list of fixed chart transitions with the
same bounds. At a torsion center of a finite \'etale cover the argument
applies to regular coefficients upstairs by integrality after
shrinking the base. A monic equation bounds their local norms in
terms of its coefficients and bounds their heights in the same way.
For moving centers upstairs one uses the actual inverse Jacobian and
the height estimate in \eqref{a:implicit}, with weighted slope sum
$O(1+h(B))$. We use \Cref{w:charts} for the specific covers.

Choose $j_0$ large enough that the projected $[p^{j_0}]$-image of
the original lattice lies in the indicated local inverse charts,
including $V_J^*$. By \eqref{a:branch} the same holds at every
embedding landing on the prescribed section. The heights just proved
and \eqref{a:sub} give, at such an embedding fixing $\theta$,
\begin{equation}\label{a:match}
 Q'_{\rm comm}=A_{Q'}\left(1+\sum_{1\le j\le k^2}q_j\theta^j+e_{Q'}\right),
 \qquad |e_{Q'}|_p\le e^{-k^{1+\gamma/8}} .
\end{equation}
Indeed the primary error is $\exp(-u^{1-o(1)})$, even after the fixed
multiplication. In a sufficiently small fixed ball the normalized
series are uniformly Lipschitz by the $p$-adic slope bound, and
the omitted tail has norm at most $p^{-\lfloor k^2\rfloor-1}$.
The inequality $(1-\gamma/4)(1+\gamma/8)<1$ absorbs fixed factors.
The absolute error is therefore at most $e^{-k^{1+\gamma/16}}$.
All these estimates are uniform in the order of torsion.
To ensure the equality is on the stated branch, expand all closed
coordinates and inverted denominators at once. The series solve the
graph equations and the group identities by analytic continuation
from the origin. In particular, the last point stays in $W$ and the
torus ratios lie in $(1+\mathfrak m_{\C_p})^t$ after sufficiently
large fixed $j_0$. This argument uses the full closed coordinates
of the branch, beyond its \'etale parameters.

\subsection{Rank at the two centers and protected coefficients}\label{a:protect}

We give the algebra needed for the filtered spaces. Use a basis of
$\Lambda_G$ with the torus first, and write $\kappa:\Z^t\to\Z^D$
for this coordinate inclusion. Via $\alpha$ it is also a period basis
of $J$. Its square period matrix $\Pi$ in the invariant basis is
invertible by \Cref{w:paths}. Put $\vartheta=2\pi i$ and choose the
basis so that $\Pi\kappa=d\iota(\vartheta\,{\rm id},0)$ and the vector
inclusion is a coordinate map. For the row $\mathbf a$ of
\eqref{a:primitive} define
\[
 T_{\mathbf a}(W,S)=
 \sum_{i=0}^s\mathbf a_i
       \left(\sum_{j=1}^{l_d}W_{ij}+\kappa S_i\right),\qquad
 L_{ij}=\Pi^{-1}\log_J Y_{ij}.
\]
The variables $W_{ij}$ have $D$ entries and $S_i$ have $t$ entries.
Use the convention that a torus of dimension zero contributes no
variables. Set $V_{i1}^{\rm comp}=d\iota(0,v_i)$,
$V_{ij}^{\rm comp}=0$ for $j>1$, and let $\Pi_*$ be block diagonal
with blocks $\Pi$. Define
\[
 L_{\mathbf a}=T_{\mathbf a}
       \left(L+\Pi_*^{-1}V^{\rm comp},\,(\log z_i/\vartheta)_i\right).
\]
We normalize the \emph{sum} of the logarithms in \eqref{a:comp}
separately in each block. At the zero center start with the local
branches of \Cref{f:exactarc}. The sum
\[
                \sum_j\log_J Y_j+d\iota(\log z,v)
\]
is a period. Subtract it from the final endpoint logarithm.
The adjustment uses $O(1+\log k)$ periods in the chosen basis
on the good arc charts, by projection to $\Lie G$ as detailed in
\Cref{f:exactarc}. This choice of logarithms is independent of
the marking level $M$. Separately, the prescribed roots satisfy
the zero-center version of \eqref{a:total}, including $v/M$.
Continue these roots $r_j,r_z$ and the logarithms on a simply
connected product chart. The differences
\[
 \Delta_j=r_j-\exp_J(\log_J Y_j/M),\qquad
 \Delta_z=r_z/\exp_T(\log z/M)
\]
are continuous functions into the finite $M$-torsion and hence
constant. At the origin the two sum conditions give
$\sum_j\Delta_j+\iota(\Delta_z,0)=0$, since the vector contributions
cancel. Thus the total offset stays zero on the entire chart, even
for independently perturbed coordinates away from the graph. The
individual offsets are retained in the change of markings. Making
them vanish separately could require winding numbers of order $M$.

At the common center we take the sum of the local logarithms as
the branch of $\log_J B_i$ at the center. The corresponding total
offset is allowed to be arbitrary, fixed for all requests as in
\Cref{a:eval}. At either center, on the graph \eqref{a:F} we have
\[
 L_{\mathbf a}=\Pi^{-1}
           \sum_{i=0}^s\mathbf a_i\log_J B_i(X).
\]
Indeed in each block the discrepancy in logarithms is a locally
constant period, zero at the center. Thus on the graph
$L_{\mathbf a}$ depends only on $X$. Its differential is
surjective by the first block and the active projection.
Its substitution on the integral arc through zero vanishes identically
by \Cref{a:digit}.

For clarity we verify the relation to the auxiliary coefficients.
Every polynomial $P$ of total degree at most $d$ has a decomposition
$P(T_{\mathbf a})=\sum_{I\subsetneq\{1,\ldots,l_d\}}P_I(W_I,S)$
since every monomial uses at most $d$ columns. For $1\le m\le R$
denote by $j_m$ reduction modulo the $m$th power of the maximal ideal
at the center. Take the negative coefficients of
$P_I(L_I+\Pi_*^{-1}U_{{\rm dR},I},S)$ in the formal variables
$U_{{\rm dR},I},S$ through total degree $d$, as jets of order $<m$.
The negative of their sum after substitution of
$V^{\rm comp}_I,\log z/\vartheta$ is exactly
\begin{equation}\label{a:rankidentity}
                 j_m(P(L_{\mathbf a})).
\end{equation}
This is Taylor substitution term by term. Only the terms supported
on column one in the first variable can contribute, and for $1\notin I$
that variable has exponent zero. If the initial coefficients were
written as truncated jets in the endpoint coordinates $q_I$, we
substitute $q_I$ at the same centers. The increments are in the
maximal ideal, so this composition preserves the truncation.

Write $\mathcal B$ for all monomials of total degree $<R$ in
$(X,U,Z,t)$, $\mathcal B_0$ for those without $Z$, and $\mathcal T$
for those in $(U,t)$ only. Put $\mathcal F=F\mathcal B$, taking all
equations of \eqref{a:F} separately. At each center unshifted
monomials span the same jet space as translated ones by triangularity.
At a common center $X_b$ in the open of \Cref{a:germideal}, with
$t=\theta$ at the corresponding complex embedding, the rank added
by \eqref{a:rankidentity} modulo $\mathcal F\cup I_0\mathcal B$
is at most
\[
 \dim\C[[X-X_b]]/((I_0),\mathfrak m_X^m)
     =\binom{m+r-1}{r}\le m^r\le m^{h-1}.
\]
Indeed the graph equations eliminate $Z$ and the resulting functions
do not depend on $U,t$. The sum over $m$ is at most $R^h$.
Modulo $\mathcal B$ the added rank is zero.

At the arc origin, $X(0)=\mathbf1$, write
$f^\circ=f(X(t),U,Z,t)$ and use
\begin{equation}\label{a:protectset}
 \mathcal D_{\rm alg}=\mathcal F\cup
       \{f-f^\circ:f\in\mathcal B\cup I_0\mathcal B\}.
\end{equation}
Its image in each jet space is the kernel of the surjection obtained
by substitution of $X(t)$ and then of the graph for $Z$, with $U,t$
free. Containment follows by substitution. Conversely, modulo
$\mathcal F$ one can eliminate $Z$ in every jet and then subtract
the arc value of each remaining monomial, leaving just the claimed
image in $U,t$. Thus the total rank is $D_{\rm all}-D_{\rm tr}$,
where these are the sums of the dimensions of the full and the
$(U,t)$ jet spaces, respectively. For $P(0)=0$ the jets
\eqref{a:rankidentity} lie in the kernel, giving zero added rank.
Including $\mathcal F$ in \eqref{a:protectset} is essential for the
elimination of $Z$.

Finally we need actual integral polynomials for these operations.
Let $D_0(t)=g_{\rm irr}(t)^R$ and denote truncation at degree
$\lfloor k\rfloor$ in $t$ by $[\,\cdot\,]_{\le k}$. We use
\[
 f^c=[f(X_{[k]}(t),U,Z,t)]_{\le k},\qquad
 h_f^c=\left[
 \left[\frac{H(X(t))}{D_0(t)}\right]_{\le k}
                  m(X_{[k]}(t),U,Z,t)\right]_{\le k}
       \quad(f=Hm).
\]
Here $H\in I_0$, $m\in\mathcal B$ in the second expression, and $X_{[k]}=[X(t)]_{\le k}$. These formulas are independent of
the chosen algebraic point. We claim that the coefficients are integral
with logarithms of absolute values bounded above by
$k^{o(1)}+O(j\log k)$ in degree $j$ of $t$.

Only the quotient needs an integrality argument. Write
$D_0=t^{N_1}+p h_1$ with $\deg h_1<N_1$. Divide
$A=H(X(t))$ in $\Z_p[[t]]$ by $D_0$ to get $A=D_0Q_1+R_1$,
$\deg R_1<N_1$. Concretely, split off the degrees $<N_1$, replace
$t^{N_1}$ on the remaining quotient by $D_0-p h_1$, and repeat with
the error, gaining a factor $p$ each time. By \eqref{a:flat},
$R_1(\theta+\epsilon)=H(X_*)\bmod\epsilon^R$.
On polynomials of degree $<N_1$ this evaluation is a fixed linear
isomorphism over $\Q_p$ onto $F_{\rm loc}[\epsilon]/(\epsilon^R)$.
By \Cref{a:germideal} all coefficients of $R_1$ have norm at most
$\exp(-u^{1-o(1)})$. On the other hand the coefficient of degree $j$
in $1/D_0$ lies in $p^{-(j+1)N_1}\Z$ by the constant term in
\eqref{a:theta}. Thus through degree $k=u^{1-\gamma/4}$ the coefficients
of $A/D_0=Q_1+R_1/D_0$ belong to $\Z_p\cap\Z[1/p]=\Z$.

On a complex disk of radius $k^{-C_2}$ with $C_2$ sufficiently large,
$X(t)$ and $1/D_0(t)$ are bounded. Cauchy's estimate gives the stated
coefficient bound for the quotient. For compositions and products,
a monomial of degree $d_f=k^{o(1)}$ allows at most $(j+1)^{d_f}$
convolution choices, and the total positive degree is at most $j$.
This gives the same bound, also for the full tails by increasing
$C_2$. On $|t|=\exp(-c_*^{\rm arc} k^{a'})$ with $c_*^{\rm arc}>0$
fixed and $a'$ bounded away from zero, and with the other coordinates
and their needed inverses bounded by $k^{O(1)}$, each truncation
error, with any mixed derivative of order $<R$, is at most
$\exp(-c_*^{\rm arc} k^{1+a'}/3)$ for large $k$. Indeed derivatives
cost at most a polynomial in $j,k$ times $|t|^{-R}$ and the terms
form a geometric majorant from degree $\lfloor k\rfloor+1$.
This truncation at $k$ supplies the scalar polynomials. The moving
coordinates in \eqref{a:match} use the longer truncation at $k^2$.

\section{Division markings and a common interpolation set}

The required local realizations differ by translations at a low
division level. We will construct their distribution before choosing
any auxiliary torsion points. Higher markings preserve those
translations, even though a different system of coordinates will be
used to see the torus. Throughout this section a \emph{request} is one
index of the interpolation set.

\subsection{Order of the parameters}\label{a:scales}

Fix $\gamma$ as in \Cref{a:count}. Write
\[
 \alpha_0=1-\gamma/4,\quad k=u^{\alpha_0},\quad
 C_a=C_{\rm lift}/\alpha_0,\quad a_+=\gamma/1600,\quad a_-=a_+/2 .
\]
At each scale take the $\rho_u$ of \Cref{a:count}. For any joint
coordinate height $h_b$ satisfying
$1+h_b\le\rho_u u^{1-\gamma+o(1)}$ we have eventually
\begin{equation}\label{a:budget}
 \frac{1+\log k+h_b}{\rho_u}
       \le u^{1-\gamma+o(1)}\le k^{\alpha_0},
\end{equation}
because $\rho_u u^{1-\gamma}>2$ and $\alpha_0^2>1-\gamma$.
The presence of $\rho_u$ on both sides of the estimates will be
important. We do not assume a fixed positive proportion of embeddings.

Make the following choices, with the constants for the length
calculation in \Cref{f:bands,f:adapted}.
\begin{align*}
 \eps&=\frac{a_+}{2(D^2+(s+1)D+1)},&
 \beta_-&=1-a_-/10,& \beta_+&=1-a_-/20,\\
 w_*&=2(1-\beta_+)/3,& C'_{\rm lin}&=402+4C_a,&
 c&=\frac{w_*}{8(C'_{\rm lin}+1)} .
\end{align*}
Take an integer $R\ge\max(2/c,8h!(2/c)^h)$ and put
\begin{align*}
 d&=\lfloor cR\rfloor,\qquad l_d=d+1,\qquad
 \mathcal N=\{\nu\in\Z_{\ge0}^h:|\nu|\le d\},\quad
 Q_h=\#\mathcal N=\binom{d+h}{h},\\
 N_*&=R+2d,\qquad L_*=4+12N_*,\qquad
 J_{\max}=4+\lceil4L_*/\eps\rceil,\qquad
 \delta_*=\min\{1,w_*/(16J_{\max}c)\}.
\end{align*}
The row entries are bounded by $k^{C_a}$ and the period changes and
their inverses by $k^{o(1)}$ by \Cref{a:periods,a:rank}. In particular
the height exponent here is independent of the subsequent arc slope.

\paragraph{An exclusion before choosing the auxiliary prime.}
Fix the open $W$, the section $\sigma$ and the coordinates $q$ of
\Cref{a:graph}, including the shrinking used for its square system.
For each nonempty proper subset $I$ of the $l_d$ columns work on
\[
                  S_I=W^{(s+1)|I|}.
\]
The endpoints here are the coordinate projections followed by
$\sigma$. In particular the columns are independent. Neither the
point being approximated nor the power $a_0$ occurs in this base.
The true columns for $I$ will be obtained by pullback. The omitted
column lets us solve each sum constraint, so both the zero and
translated projections are dominant, as in \Cref{a:torus}.

Use the direct Hodge systems $V_I(-|\mu|)$ of \Cref{w:flags},
$|\mu|\le d$. These have the specified integral polynomial lattices.
By \Cref{w:direct}, for each we can fix, independently of $\ell$,
a presentation with a free lattice quotient $L'_{I,\mu}$ and
an integral map
\begin{equation}\label{a:direct}
 u_{I,\mu}:L'_{I,\mu}\hookrightarrow V_I(-|\mu|),
 \qquad d_{I,\mu}=[V_I(-|\mu|):u_{I,\mu}L'_{I,\mu}]<\infty .
\end{equation}
Use all components of the finitely many chosen charts in forming
the product of these indices. Take the empty product to be one.
Choose a list of $\lfloor C_a/\delta_*\rfloor+1$ distinct primes
$\ell\ge5$ different from $p$ and prime to this product.
Only finitely many primes have been excluded. Thus \eqref{a:direct}
is invertible at every $\ell$-power level used below. The separate
central isogenies $f_I$ in \eqref{w:chain} need no such property.

For each candidate now make the remaining choices of
\Cref{w:charts,w:framebound}, including the moving sources, their
initial covers and the Kummer centers. Shrinking the column opens
and pulling back to finite covers do not change the indices in
\eqref{a:direct}. Combine the fixed fields of definition for this
finite list as described after \Cref{a:double}. These fields are
used for comparisons and do not change the initial field or ball.
Once the fixed diagrams are known, the widths and upper level
can be chosen as in \Cref{f:bands} for each candidate.

Before choosing $a_0$, take the maximum of the finitely many required
finite-place slope bounds for all charts, including those for the
auxiliary deformations. More explicitly, in a coordinate transition
with inverse series of slope $A_{\rm tr}$ followed by a series of
slope $A_{\rm br}$, a term of degree $i$ followed by one of degree
$j\le i$ costs at most $i A_{\rm tr}+j A_{\rm br}$ in logarithmic norm.
Increase $A_{\rm tr}$ to include the closed coordinates, inverse affine
changes with loss $c_{\rm aff}\log p$, and a radius of uniqueness of
the branch. Include also the fixed bounds $4\log M_v$ from the
implicit equations of the charts. Choose $c_1\log p$ larger by at
least two than the sum of these bounds, and then
$c_0^{\rm arc},b_{\rm sl}$ to give \eqref{a:sub} on every chart.
This ensures zero remaining positive slope in the arc variable at
the prescribed finite places. Only now take one sufficiently large
fixed $j_0$ in \Cref{a:digit} and \eqref{a:match}. We apply
$[a_0]=[p^{j_0}]$ to all blocks. The original ball and the original
sequence remain fixed.

At each scale some prime in the list satisfies
$v_\ell(n)\le\delta_*\log_\ell k$. Otherwise their powers would
multiply to more than $k^{C_a}$ while dividing $n$. Fix such a prime
on an infinite subsequence and put
\begin{equation}\label{a:low}
 b_1=\lfloor\eps\log_\ell k\rfloor,\quad M_1=\ell^{b_1},\quad
 A_k=n\ell^{s_\ell},\qquad s_\ell=o(\log k).
\end{equation}
We work only at scales with $b_1\ge1$. We will use a fixed upper
marking level $b'\ge b_1$, $b'=O(1+\log k)$, covering all the bands
specified below, and $M=\ell^{b'}$. In particular $M$ here denotes
the marking modulus.

Enumerate the rational triples in the open box
\begin{equation}\label{a:box}
 a'\in(a_-,a_+),\qquad s_0\in(1-3a_+,1-2a_+),\qquad
             \beta\in(\beta_-,\beta_+).
\end{equation}
For each triple use $P=P(k)$ an even power of two of order
$k^{1-\beta}$, so $P^2\ll k^{a_-/5}$. For a fixed finite prefix
$k^{\beta-s_0}$ is eventually integral by \Cref{a:lift}. We spell
out the strict inequality in the comparison parameters. With
$c_{\rm prec}=\gamma/16$ choose $\bar a$ satisfying
\[
 \max\{a_-,5a_+/6,\max a',\max(1-s_0)/3\}
       <\bar a<a_+=c_{\rm prec}/100 .
\]
Then $\bar a<\min(1-\alpha_0,c_{\rm prec})/100$. The exponents $s_0$
and $1-5a_+/2$, including $o(1)$ perturbations, are in
$[1-3\bar a,1-2\bar a]$ for that prefix. We can use the smaller upper
endpoint in the comparison and $a_+$ in all costs. In particular
$1-\alpha_0=400a_+$, with no dependence on the length of the prefix.

\subsection{The marked cover}\label{a:markedcover}

Write $\widetilde E_{0,u}=E_{0,u}EK_0$, a field of small degree,
and let $\iota_0$ denote its distinguished embedding. Use the
\emph{unmultiplied} points
$B_0=\widetilde y$, $B_i=\widetilde P_i$ for $i>0$.
Above $Z_u$ consider the cover of markings
\[
 F_m:(\Z/M_1)^D\xrightarrow{\sim}G[M_1],\qquad
 F_m J_h((\Z/M_1)^h)=H[M_1],\qquad
 [M_1]r_i=\alpha B_i,\quad r_{\rm rel}=\sum_i[\mathbf a_i]r_i\in H,
\]
where $J_h$ is inclusion into the first $h$ coordinates and $m$
will index a chosen point. This is finite \'etale over
$\widetilde E_{0,u}$. The final condition is open and closed since
$[M_1]r_{\rm rel}\in H$ and membership is checked in $(G/H)[M_1]$.
The degree over $Z_u$ is at most $M_1^{D^2+(s+1)D}$.
Over $\Delta_u$, division in the logarithm ball gives roots for all
the blocks, with relative root in $H$ by the integer approximation
in \Cref{a:rank}. Constant torsion translations supply all the other
sheets, so the cover splits there.

Choose an arithmetic connected component meeting one of these sheets.
Over its field of constants $E'_u$, the relative algebraic closure
of $\widetilde E_{0,u}$ in its function field, this is a geometrically
integral finite \'etale cover $T_0\to U_{u,E'_u}$ of degree $e$.
Indeed the smooth component is normal so the constants are regular,
and extension to the algebraic closure splits it into the components
indexed by embeddings of the constant field. We have
\begin{equation}\label{a:markdegree}
 [E'_u:\Q]e
 \le[\widetilde E_{0,u}:\Q]\deg(Z_u/U_u) M_1^{D^2+(s+1)D}
 \le k^{(D^2+(s+1)D)\eps+o(1)} .
\end{equation}
Let $\mathcal S$ consist of the split sheets of $T_0$ over $\Delta_u$
for every embedding of $E'_u$ extending $\iota_0$. Each embedding has
the same number $\deg(T_0/Z_{u,E'_u})$ of sheets.

For $\nu\in\mathcal N$, the rule
$\tau_\nu:r_0\mapsto r_0+F_m J_h(\ell^{s_\ell}\nu)$, leaving the
remaining marking unchanged, defines an automorphism over $E'_u$.
Indeed the geometric monodromy on $r_0$ contains all translations by
$\ell^{s_\ell}H[M_1]$ by the proof of \Cref{a:rank}, while the basis
and all other roots are geometrically constant. Thus at every geometric
fiber element the rule stays in its geometric monodromy orbit. It
preserves every geometric component and hence fixes the field of
constants. Its inverse uses the negative translation.
Writing $s_{M_1,G}$ for division in the logarithm ball, the difference
\[
 r_{\rm rel}-s_{M_1,G}\left(\sum_i[\mathbf a_i]\alpha B_i\right)
                      =F_m J_h c(S)
\]
is constant in the marked coordinates on a sheet $S$, since it is
an analytic map from a connected disk to a finite constant space.
Here connectedness and sections are taken on the analytic space,
including when we evaluate the formulas at classical points. We have obtained a permutation
of $\mathcal S$ with
\begin{equation}\label{a:translation}
                  c(\tau_\nu S)=c(S)+A_k\nu\pmod{M_1}.
\end{equation}

\subsection{Two sampling bounds}\label{a:mark}

\begin{proposition}\label{a:double}
We can choose a finite list of marked points $b_m$ on $T_0$, outside
any prescribed proper closed set, with base heights as in
\eqref{a:countheight}. We may add compatible higher markings at level
$M$. On any sufficiently large number field of definition $F'$
there is a joint distribution of a uniform index $m$, an independent
uniform sheet $S\in\mathcal S$, and one embedding
$\sigma_\nu:F'\to\C_p$ for each $\nu\in\mathcal N$ such that
$\sigma_\nu b_m\in\tau_\nu S$ almost surely. With $\mu$ the uniform
law on all embeddings of $F'$ we have
\begin{align}
 \frac{d\operatorname{Law}(\sigma_\nu\mid m,S)}{d\mu}
     &\le k^{a_+/2+o(1)}/\rho_u,\label{a:density}\\
 \mathbb E f(\sigma_\nu)
     &\le[\widetilde E_{0,u}:\Q]\,\mathbb E_\mu f+k^{-2}
                       \label{a:mart}
\end{align}
for every fixed function $0\le f\le1$ of the embedding alone.
The second estimate may be applied separately to a different such
function for each request.
\end{proposition}

\begin{proof}
Take $p_*=\rho_u/(4d_{\rm loc}e)$ and $L_*'=\lceil k^4/p_*\rceil$.
Start with a field $F_0$ containing $E'_u$ and the data of the
exceptional set. At step $m$ apply \Cref{a:count} to the base change
of $T_0$ to $F_{m-1}$, obtaining $b_m$, and set $F_m=F_{m-1}(b_m)$.
In this paragraph $F_m$ denotes fields, separately from the torsion
bases. The degree of the cover is still $e$, and the same $\rho_u$
works throughout. Thus for each embedding of $F_{m-1}$ extending the
constant-field embedding of a sheet $S'$, the proportion of extensions
meeting $S'$ at $b_m$ is at least $p_*$. We exclude the complement
of the open of \Cref{a:germideal} and the fixed additional chart
conditions on $[a_0]c$. The latter hold at the section by the choice
of $j_0$ and \eqref{a:branch}, and hence on a nonempty open. We can
take images of proper closed exceptional sets under the finite maps
to the common base.

For the higher markings lift the first $h$ columns of the basis to
$H[M]$ and the rest to $G[M]$. This gives a basis by reduction
modulo $\ell$. Choose lifts of the roots under $[M/M_1]$ and lift
the relative root separately inside $H$. Their discrepancy
$\delta$ is in $G[M/M_1]$. With $\sum_i t_i\mathbf a_i=1$ correct
the roots by $[t_i]\delta$, taking $\delta$ to be the desired sum
minus the current sum. The roots now have relative sum in $H$ and
unchanged low reductions. They lift uniquely to roots in $J$ of
the indicated $B_i$ by divisibility and torsion-freeness of $U(A)$.

Take $F'$ containing the tower and the markings. Let $\mu_\iota$
be the uniform law conditional on the constant-field embedding
$\iota$ of $S'$. Let $\mathscr F_m$ record the restriction to $F_m$.
For $A_{m,S'}=\{\sigma b_m\in S'\}$ put
\[
 p_{m,S'}=\mathbb E_{\mu_\iota}(\mathbf1_{A_{m,S'}}\mid
       \mathscr F_{m-1})\ge p_*,\qquad
 D_{m,S'}=\mathbf1_{A_{m,S'}}/p_{m,S'} .
\]
Conditional on $m,S$ draw the embeddings independently, the one for
$\nu$ with law $D_{m,S'}\mu_\iota$ for $S'=\tau_\nu S$. Conditional
normalization gives a probability supported on the required event,
with density at most $[E'_u:\Q]/p_*$, proving \eqref{a:density} by
\eqref{a:markdegree}. For fixed $S'$ the differences $D_{m,S'}-1$
are orthogonal martingale differences of second moment at most $1/p_*$.
The $L^2(\mu_\iota)$ norm of their average is at most
$(L_*'p_*)^{-1/2}\le k^{-2}$. Apply Cauchy--Schwarz against $f$ and
average over the sheets. By \eqref{a:translation} and the equal number
of sheets per embedding, the uniform laws $\mu_\iota$ average to
the uniform law conditional on $\iota_0$. This proves \eqref{a:mart}.
Enlarging $F'$ simply draws uniform extensions conditional on the
restriction. Both estimates persist, by averaging $f$ on those
extensions.
\end{proof}

Here and below a field of definition is a number field. It may be
very large for a given scale. There is no factor involving $[F':E'_u]$
in either estimate. In particular we can use the compositum over
all marked points and all torsion tuples of a fixed order $N$,
including the roots, fixed-degree covers and their branches where
defined. We include $i,\sqrt2,\zeta_\ell,\sqrt\ell$ and use the same
field at all block lengths and replication levels. At infinity we
fix an embedding of the fixed field
$K_0E K_1(i,\sqrt2,\zeta_\ell,\sqrt\ell)$ and take a uniform extension.
Here $K_1$ contains the fixed fields needed for the comparisons
of \Cref{w:direct,w:charts}, including the charts, initial covers,
shuttles, checkpoints, marked cycles and polarizations. Make these
extensions after choosing the finite list of primes. The higher
lifts, vertex frames and regular matrices of \Cref{w:square} need
only be included in $F'$ at the current scale. In particular the
prescribed complex embedding fixes all the short steps on each
shuttle and the original checkpoint data.
Relative to the embeddings with the specified orientation of $i$
this costs the fixed factor $[K_0E K_1(i,\sqrt2,\zeta_\ell,\sqrt\ell):\Q]/2$.
All normalized height sums are unchanged by extension.
On the open of valid charts the height estimates of
\Cref{a:family,a:torsion} and \eqref{a:countheight} give
$1+h_b\le\rho_u u^{1-\gamma+o(1)}$ for the fixed list of coordinates,
inverses and fixed cover lifts, so \eqref{a:budget} applies.

\subsection{Transport of the block roots}\label{a:transport}

Return to the notation $F_m$ for the basis at $b_m$.
At both division levels replace the block $B_i$, its root $r_i$,
and the adapted basis $F_m$ by
\[
             B_i^*=[a_0]B_i,\qquad
             r_i^*=[a_0]r_i,\qquad F_m^*=[a_0]F_m .
\]
The action is bijective on every torsion fiber involved since
$(a_0,\ell)=1$. Division on the original ball commutes with this
action, so the relative coordinates in \eqref{a:translation} are
unchanged. Thus we still sample over the original sections with
\eqref{a:density} and \eqref{a:mart}. Use \eqref{a:comp} at the
multiplied points and at zero. For the calculation below denote
$B_i^*$ by $B_i'$.

Let $V_G$ be the original logarithm ball,
$T_1=(1+\mathfrak m_{\C_p})^t$, $S_G=V_G+T_1$,
$S_J=\alpha^{-1}(S_G)$. Multiplication by $M$ is invertible on
$S_G$ and $S_J$, with analytic inverses $s_{M,G}$ and $s_M$.
Indeed on $V_G$ use logarithms, and on $T_1$ use the binomial
series of exponent $1/M\in\Z_p$. The two agree on the intersection
as limits of the same integer multiples. This defines the inverse on
the sum, locally analytic by translation. On $S_J$ lift the inverse
in $G$ arbitrarily and correct by the unique vector-kernel division.
The inverses commute with reduction, in particular
$[M/M_1]s_M=s_{M_1}$. By \eqref{a:match} the ratios $z_i/z_i^0$ at
each receiving embedding are principal units. Only the last endpoint
varies, and
\[
 Y_{i l_d}-Y_{i l_d}^0
       = B_i'-\iota(z_i/z_i^0,v_i-v_i^0)\in S_J .
\]
We need no separate uniform logarithm chart for the moving sections.

At the common algebraic point choose roots $r_{ij},r_{z_i}$ satisfying
\begin{equation}\label{a:total}
 [M]r_{ij}=Y_{ij},\qquad r_{z_i}^M=z_i,\qquad
 \sum_j r_{ij}+\iota(r_{z_i},v_i/M)=r_i^* .
\end{equation}
These exist by correcting one arbitrary root by the torsion discrepancy.
The analogous zero-center choices $r_{ij}^0,r_{z_i}^0$ have total
root zero and use only the zero-center data. Suppress the notation
$\sigma_\nu$ on quantities evaluated there. The transported roots
\[
 r'_{ij}=r_{ij}^0+s_M(Y_{ij}-Y_{ij}^0),\qquad
 r'_{z_i}=r_{z_i}^0(z_i/z_i^0)^{1/M}
\]
obey the exact identity
\begin{equation}\label{a:error}
 \sum_j(r_{ij}-r'_{ij})+\iota(r_{z_i}/r'_{z_i},0)
                  =r_i^*-s_M(B_i')\in J[M].
\end{equation}
Indeed the difference in the vector coordinate of the residual factor
is $(v_i-v_i^0)/M$ by unique division. It cancels on adding the
transported summands of \eqref{a:comp}. In particular, for any
\emph{one} proper subset $I$ of columns we have a bijection of the two
root fibers with their uniform laws. Use the transported roots, adding
$r_i^*-s_M(B_i')$ to just one column omitted by $I$. This adjustment
leaves every column of $I$ and the torus root unchanged. The
bijection concerns the marginal for one subset only. The joint
law of \Cref{a:kernel} fixes the external roots deterministically.
For the entire diagram we retain the individual
differences in \eqref{a:error}, as in \Cref{w:sheets}.

\subsection{One affine set of evaluation points}\label{a:eval}

Choose a single final torsion basis
$F:(\Z/M)^D\xrightarrow{\sim}G[M]$ with standard torus columns first
(using the same primitive $M$th root of unity in each such column).
At fixed $k,M$ fix both this algebraic root of unity and $F$ for
all candidates, torsion tuples and requests, with their reductions
at every lower level. This is possible by the split exact sequence
of free modules on torsion. The basis $F_m^*$ adapted to $H$ can
vary with the candidate. Denote reduction to
$M_1$ by a subscript $b$. Let $w_{{\rm rel},\nu}$ be the coordinates
in $\sigma_\nu F$ of the sum of \eqref{a:error} weighted by
$\mathbf a_i$, identifying $J[M]$ with $G[M]$. Then
\begin{equation}\label{a:lowcoordinates}
 w_{{\rm rel},\nu}\equiv C_m(c(S)+A_k\nu)\pmod{M_1},
 \qquad C_m=F_b^{-1}(F_m^*)_b J_h .
\end{equation}
This follows by reducing \eqref{a:error} and using
\eqref{a:translation}. Both $C_m$ and $c(S)$ are common algebraic
marking data. Thus every low-level evaluation
$E_\nu(P)=P(C_m(c(S)+A_k\nu))\bmod M_1$ can be specified before the
receiving embeddings are drawn.

For the sign, encode a division point as $r-Fx$. When changing
markings, the new variable is
$F_{\rm new}^{-1}F_{\rm old}x+
 F_{\rm new}^{-1}(r_{\rm new}-r_{\rm old})$. For a torus variable
the linear change is multiplication by the cyclotomic unit, the
restriction of the same matrix to the first $t$ coordinates. Thus
$T_{\mathbf a}$ transforms by this matrix and the corresponding
weighted translation. In the same basis at $\sigma_\nu$, changing
from the original roots to the transported roots takes $T$ to
$T-w_{{\rm rel},\nu}$. The new polynomial is
$P_{\rm new}(T)=P_{\rm old}(T+w_{{\rm rel},\nu})$. Its value at zero
is the claimed evaluation modulo $M_1$, up to a unit in the presence
of a common Tate twist. A unit preserves the kernel.

At the one chosen complex embedding change from $F$ to the period
basis $F_{\rm per}$ associated with $\Pi$, and choose block logarithms
there once for all requests. Write $T_{\rm per}=A_\infty T+w_\infty$
for this affine change, where
$A_\infty=F_{\rm per}^{-1}\sigma_\infty F$. It is independent of $\nu$.
Take the short integral inclusion $\iota_H$ of the period lattice of
$H$ and the short left inverse $\pi_H$ from \Cref{a:periods}.
Since $\Lambda_H$ is saturated, the image of $A_\infty C_m$ modulo
$M_1$ is exactly that of $\iota_H$. Both maps are injective. Hence
\[
 A_\infty C_m=\iota_H U_H,\qquad U_H\in\GL_h(\Z/M_1).
\]
On the integral polynomial spaces
\[
 V=\{P(T_{\mathbf a}):\deg P\le d\},\qquad
 V_H=\{P(\pi_H T_{\mathbf a}):\deg P\le d\}\subset V
\]
in period coordinates, the evaluations restricted to $V_H$ are
therefore, up to units,
\begin{equation}\label{a:newton}
                 P(v_H+A_k U_H\nu),\qquad
 v_H=\pi_H(A_\infty C_m c(S)+w_\infty)\pmod{M_1}.
\end{equation}
The same $v_H,U_H$ occur for every request. For saturation,
substitute $W_{i1}=t_i X$ with $\sum_i t_i\mathbf a_i=1$ and set
the other variables to zero. This splits the pullback defining $V$.
Substitution of $\iota_H X$ splits the one defining $V_H$. In the
direct sum over proper subsets the compatible signed inclusions and
the total degree restriction are used as in \Cref{f:adapted}.

For a segment $\ell^j V/\ell^{j+m'}V$ of width $1\le m'\le b_1$
with $j+m'\le b'$, division by $\ell^j$ identifies the evaluation
kernel on $V_H$ with the one in \eqref{a:newton} modulo $\ell^{m'}$.
Indeed after multiplication by $\ell^j$ the test is divisibility by
$\ell^{j+m'}$. The joint kernel for one copy has logarithm to base
$\ell$ equal to
\begin{equation}\label{a:newtonsize}
 \sum_{\mu\in\mathcal N}
    \min\left\{m',\,|\mu|(v_\ell(n)+s_\ell)
                  +\sum_{i=1}^h v_\ell(\mu_i!)\right\}.
\end{equation}
Undo the common translation and invertible linear map. Use the monic
basis $\prod_i\prod_{j=0}^{\mu_i-1}(X_i-A_k j)$. Its values are
$A_k^{|\mu|}\prod_i\left(\mu_i!\binom{\nu_i}{\mu_i}\right)$, with the product
over $i$ applying to both factors. The matrix of products of binomial
coefficients is unitriangular in increasing total degree. This proves
\eqref{a:newtonsize}. For two real copies the contribution per
segment to the logarithm divided by $\log k$ is at most
$2\delta_* Q_h hd/(h+1)+o(1)$, since
$\sum_{\mu\in\mathcal N}|\mu|=Q_h hd/(h+1)$ by adjoining one slack
coordinate. A separate translation for every request would invalidate
this argument.

\section{Two coefficient bounds for the scalar matrices}\label{a:coeff}

The next two estimates explain why growing the marking modulus costs
only a logarithm at finite places. The first represents integer
coefficients by sums with small multiplicities and allows the
auxiliary value $b_0$ to vary infinitesimally. The second uses cyclic
differences before estimating denominators. The resulting inequalities
are used in \Cref{w:scalarbound}.

\begin{lemma}\label{a:polylog}
Fix integers $b_0\ge2$ and $r_{\max}\ge1$. For each integer
$K'\ge2$ there is a positive integer $U_{\rm dig}$ with
$\log U_{\rm dig}=O(K'\log K')$ such that for all $1\le r\le r_{\max}$
and $a\in\Z$ there are integral $c_{ij}$ satisfying
\[
 \sum_{i=1}^{K'}\sum_{j\ge0} c_{ij}\operatorname{Li}_r(T^iB^j)
   \equiv U_{\rm dig} aT\pmod{T^{K'+1},(B-b_0)^r}.
\]
Here $\operatorname{Li}_r(Z)=\sum_{d\ge1}Z^d/d^r$ is formal,
$|c_{ij}|\le (K')^{O(1)}$, and the support has
$j=O(i(\log(2+|a|)+K'\log K'))$. The constants depend only on
$b_0,r_{\max}$.
\end{lemma}

\begin{proof}
Set $U'=\prod_{q\le K',\ q\ {\rm prime}} q^{r_{\max}}$.
Use the fixed set $\mathcal P'$ of primes dividing $b_0$ or at most
$r_{\max}+1$, and set $E_n=\prod_{q\in\mathcal P'}q^{r v_q(n)}$.
We construct polynomials $P_n$ for $1\le n\le K'$ satisfying
$E_nP_n\in\Z[B]$ and
\[
 H_n(B)=P_n(B)+\sum_{\substack{d\mid n\\d>1}}
       \frac{P_{n/d}(B^d)}{d^r}
       \equiv\mathbf1_{n=1}U'a\pmod{(B-b_0)^r}.
\]
This is exactly the coefficient of $T^n$ in the required sum when
the coefficients in row $i$ are those of $P_i$.

For $q\in\mathcal P'$ multiplication by $E_n$ clears the $q$-denominators
of the known sum termwise. For $q\notin\mathcal P'$ the terms with
$q\nmid d$ are $q$-integral. If $q\mid n$, the rest sum to
$q^{-r}H_{n/q}(B^q)$. Write $\Theta=B\,d/dB$ and $H=H_{n/q}$.
The values $\Theta^hH(b_0)$ for $h<r$ lie in $q^r\Z_q$ by induction
and $q\le K'$. For $h\ge r$ they are integral because the factors
$d^h$ cancel $d^r$ in the expansion. With $x=b_0^{q-1}-1\in q\Z$,
\[
  (\Theta^h H(B^q))|_{B=b_0}
       =q^h\sum_{m\ge0}x^m
            \left(\binom{\Theta}{m}\Theta^h H\right)(b_0).
\]
The formula follows on monomials. For $m+h<r$ the factorial is a
unit and all derivatives already give $q^r$. For $m+h\ge r$ the
valuation is at least $h+m-v_q(m!)\ge r$. Indeed, when $m\ge q$,
$m-v_q(m!)\ge q-1$ by the factorial valuation formula. The transition
from the Taylor coefficients to these Euler derivatives has diagonal
$b_0^h h!$, a unit for $h<r$. This proves integrality of the jet after
multiplying by $E_n$.

Represent the prescribed integral jet successively in orders
$h=0,\ldots,r-1$. At order $h$ write its remaining coefficient in
signed base $b_0$ digits, use that digit polynomial in $B$ multiplied
by $(B-b_0)^h$, and subtract. This gives $E_nP_n$ with coefficients
bounded by a constant. To check the degrees write
$D_n=\max(0,\deg P_n)$, $L=1+\lceil\log_{b_0}(1+|U'a|)\rceil$,
and $V_n=\max_{d\mid n,d>1}dD_{n/d}$ for $n>1$.
Since $E_n/(E_{n/d}d^r)\le1$, each prescribed coefficient of the
jet for $n>1$ is at most $b_0^{V_n}(2+K'+V_n)^{O(1)}$ in modulus.
Indeed differentiating at most $r-1$ times costs a polynomial factor.
At each of the boundedly many digit steps the same estimate holds
with an increased polynomial exponent, since the preceding digit
polynomial has degree at most $V_n+O(\log(2+K'+V_n))$.
Thus
\[
 D_1\le L+C\log(2+L),\qquad
 D_n\le V_n+C\log(2+K'+V_n).
\]
It follows that $D_n\le nL+C'(2n-1)\log(2+K'+L)$ for sufficiently
large fixed $C'$. In the induction $d\ge2$ leaves at least
$C'\log(2+K'+L)$ to absorb the last logarithm, since
$n\le K'$ and the bound on $V_n$ is polynomial in $2+K'+L$ times
$1+C'$. Finally take
$E_*=\prod_{q\in\mathcal P'}q^{r_{\max}\lfloor\log_q K'\rfloor}$,
$U_{\rm dig}=E_*U'$, and $c_{ij}=[B^j](E_* P_i)$.
\end{proof}

\begin{lemma}\label{a:cyclic}
For $N\ge2$ and a primitive $N$th root $\zeta$ suppose
$\alpha_b\in N^{-1}\Z$ for $b\in\Z/N$, with integral cyclic differences
$\Delta^{d_0+1}\alpha$ where $(\Delta\alpha)_b=\alpha_{b+1}-\alpha_b$.
For either sign, write
\[
 H(v)=\prod_{b\bmod N}(1-\zeta^{-b}v)^{\pm\alpha_b}
                    =\sum_{h\ge0}c_h v^h.
\]
At each place over a prime $q$, with $v_q(q)=1$, one has
$v_q(c_h)\ge-(5d_0+2)v_q(N)h/N$.
\end{lemma}

\begin{proof}
If $q\nmid N$ use integrality of the binomial coefficients. Otherwise
write $\nu=v_q(N)\ge1$. Changing the exponents by integers multiplies
by an integral power series of constant term one, preserving any
bound of the stated form. For $d_0=0$ we therefore reduce to
$(1-v^N)^{a/N}$. The coefficient in degree $Nj$ loses at most
$j\nu+v_q(j!)\le2j\nu$.

For the induction let $R(v)=H(\zeta v)/H(v)=\sum_i R_i v^i$ and
$D(v)=vH'(v)/H(v)=\sum_{i\ge1}D_i v^i$.
The exponents for $R$ have difference order one smaller and
$v_q(D_i)\ge-\nu$. At a current degree $h'>0$ use
\[
 c_{h'}=
 \begin{cases}
 (\zeta^{h'}-1)^{-1}\sum_{i=1}^{h'}R_i c_{h'-i},
                                   &N\nmid h',\\
 (h')^{-1}\sum_{i=1}^{h'}D_i c_{h'-i},&N\mid h'.
 \end{cases}
\]
Along a descending chain from $h$ the $R_i$ lose at most
$(5(d_0-1)+2)\nu h/N$. At multiples of $N$ the additional loss is
at most $2\nu\lfloor h/N\rfloor+v_q(\lfloor h/N\rfloor!)\le3\nu h/N$.
Write $N=M_0 q^\nu$, $q\nmid M_0$. Other denominators have positive
valuation only at $h'=M_0 w$ with $e=v_q(w)<\nu$, where the loss is
$q^e/\varphi(q^\nu)$. For each $e$ there are at most
$h/(M_0q^e)$ such indices. Summing gives at most $2\nu h/N$.
Adding these bounds proves the induction.
\end{proof}

\subsection{Convergence and change of roots}\label{a:roots}
For a modulus $M=\ell^{b'}$, a $p$-unit $b_0$, and coordinates
$X_i=A_i(1+w_i)$ with $|w_i|_p<1$ and $|\log|A_i|_p|=O(1)$,
consider a monomial $m=u_1^L b_0^f X^\mu t^q$, $L\ge1$, $q\ge0$,
$|\mu|_1\le Lk^{o(1)}$ (absolute exponents). If $|t|_p\le1$ and
$-\log|u_1|_p\ge(1-o(1))k^{s'-a'}$ with $s'-a'$ bounded below
by a positive constant, then
\[
 \log|m|_p\le-(1-o(1))Lk^{s'-a'}+O(Lk^{o(1)})
                     \le-\tfrac12 Lk^{s'-a'} .
\]
Thus $(1-\zeta^{-b}m^{1/M})^{j/M}$ converges on the origin branch
for every root choice, since $j/M\in\Z_p$.
For $G^M=1$ and $\chi\in(\Z/M)^\times$ the projectors
$P_j(G)=M^{-1}\sum_{a\bmod M}\zeta^{-aj}G^a$ satisfy
$P_{\chi j}(G^\chi)=P_j(G)$ by reindexing. In changing endpoint
frames $F_a,F_b$ by $C_aF_aR_0,C_bF_bR_0$, a common right factor
$R_0$ cancels in the transition $F_b F_a^{-1}$. This cancellation uses
invertible square frames and the same stationary root factor at both
endpoints.

\section{A simultaneous choice of local realizations}\label{a:law}

The problem with sampling one row at a time is that the common
complex realization must serve all the evaluations \eqref{a:newton}.
Also, a one-sided bound on an arc volume cannot be subtracted from a
second one-sided bound. The construction below first compares full
rows, then uses translation of an omitted column to recover a
two-sided bound for the terms that must be subtracted. The last
selection keeps an entire sequence of successful levels in a single
model.

\subsection{The form of the tests and the selection theorem}

Use the geometric functional and the laws of the local functionals
of \Cref{sec:prices}, with a single exhaustion of the algebraic
numbers by totally imaginary fields containing $i$. For parameters
$c>0$ take the pushforward of the parameter-one law by
$P_c(x)=cP_1(x/c)$ on placements $x$, at each finite stage before
passing to the joint weak limit. This is the scaling in
\cite[\S7.1, varying the field and parameter]{Padic}. The deterministic
functional is homogeneous in the placement. We use that same
functional for the coefficient computations at every parameter.
The random local functionals enter the individual measurements.
For fixed $k$, block length $B$ and replication level $n_*=2^j$ put
\[
 R_*=k\sqrt{\log k},\quad \lambda=(n_* B)^{-1/2},\quad
 \theta_\infty=\lambda,\quad \theta_p=k^{a'}\lambda .
\]
We use the volumes, shifts, and wires of \Cref{h:sec-templates}.
All row volumes here are divided by their row count and by $R_*$,
and all distances by $R_*/\sqrt2$ in raw units.

A test specifies a finite formula for every permitted choice of the
discrete parameters, before the embeddings or functionals are drawn.
We recall exactly which row estimates are needed. Their verification
for the matrices of this paper is given in
\Cref{w:budget,w:scalarbound,w:rows,w:pivots} and the list of operations is specified
in \Cref{a:tests}. These verifications are for formal presentations and
individual local laws. They do not use a simultaneous choice.
For every fixed list and accuracy, the number of main rows is bounded.
For each triple in \eqref{a:box} there can also be $O(P)$ pairs of
rows, each using a \emph{single} factor of the window presentation.
These are the terms subtracted in \eqref{w:mainformula}.
They carry deterministic nonnegative weights $w_i$ of bounded sum
after taking out the common factor $O(P)$.

The full rows, after inverting an unscored whole minor, have the form
in \cite[Proposition~8.2]{Padic}. We recall the hypotheses to specify
the normalization. There are boundedly many block columns and a
bounded multiple of the dimension $d_b$ of the ordinary wire product
as hub dimension. The pivot columns have the identity wire blocks.
The column tags agree at the boundedly many cloud points of height
$O(\lambda k)$, $\lambda^2\log d_b=O(\log k)$, and the column scores
are $O(R_*)$. The matrix coefficients, before scoring, are over
$F'$ on a common rational exponent mesh fixed at $k$. For variables
of depths $S_z$, the bounds for every gate and inverse, including
the convolution allowance at infinity, are
\begin{align}
 \log^+\|C_I\|_v
     &\le b_v+\sum_z h_{z,v}(I_z+m_z),\quad
       I_z\ge-m_z,\quad \lambda S\cdot m\le C_{\rm pole}R_*,
          \label{a:rowbound}\\
 \delta&=\sum_v n_v\left(\frac{\lambda b_v}{R_*}
           +\sum_z\frac{h_{z,v}+\mathbf1_{v\mid\infty}}{S_z}\right).
          \label{a:rowdelta}
\end{align}
The constant $C_{\rm pole}$ may depend on the fixed formula. The
norm is the Euclidean operator norm at infinity and maximum entry
norm at finite places. At parameter $A\lambda$ the matched radii are
$\exp(-S_z/A)$, with rounding in the value group at $p$ as below.
Use uniform angles in the complex root variables and generic phases
at $p$ as in \cite[\S8.3, Lemma~8.3]{Padic}. The latter use iterated
limits on units with distinct residues in each coordinate. At a
fixed hub the generic value on a convergent Laurent series is the
supremum over the unit torus by that lemma, after rescaling to the
matched radii. The series converge on a strictly larger polydisk
after clearing the poles, by the strict good-place inequalities below.
The supremum may be taken over a countable dense set by continuity.
Use the completed local functionals of \Cref{f:field}.
For simultaneous evaluations at a fixed block index take bounded
families in $\C_p$ modulo families of limiting norm zero in the
iterated phase limit. This is a field since a family of positive
limiting norm admits a bounded inverse on a large set. At fixed
format \eqref{f:holder} makes the limiting value independent of
representatives. We take this phase limit at each fixed hub before
the hub tends to infinity. A common refinement of the root covers
suffices, as any fixed positive power identifies only boundedly
many of the distinct residues, and a finite partition leaves an
injective subsequence on a large set. For the supremum one may fix
elements of local modulus one in the countable dense field
of \Cref{g:limits}, and choose the rounding scalars there as well.
Their preimages under the random embedding are determined by
finite choices among conjugates. Finite truncations are measurable,
and continuity and convergence give measurability before taking
the hub limit. For further local coordinates choose the first
approximant within $1/n$ in a fixed enumeration and pass to the limit. In particular
the argument for selecting the sample will not require measurability
of an arbitrary ultralimit of functions of the angles.

We distinguish three classes as in \cite[Table~1]{Padic}.
The following bounds allow additional $o_B(1)$ at fixed $k,j$.
All estimates after the block-length limit are uniform in $j$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Class & Dependence & Upper bound for $\delta$\\
\midrule
Common 1 & Candidate and sheet, no arc variables
              &$k^{-1+10a_++o(1)}(1+h_b)$\\
Common 2 & Independent of candidate and request
              &$k^{-1+10a_++o(1)}$\\
Arc & Candidate only in specialized errors
              &$k^{-a_-/2+o(1)}$\\
\bottomrule
\end{tabular}
\end{center}
Both common classes omit the error variables. Any seed expression
used before a final gate must separately satisfy the Common 1 bound.
The arc calculation uses $t=\theta$ at $p$, with
$0<c_*^{\rm arc}<-\log|\theta|_p$ and $S_t=c_*^{\rm arc} k^{a'}$.
There are no poles in the error coordinates. At the receiving place
the $t$ slope is zero, and we require
\begin{equation}\label{a:arcerror}
 \frac{\theta_p}{R_*}\bigl(b_v+(-\log|\theta|_p-c_*^{\rm arc})m_t\bigr)
       +\sum_{z\ne t}\frac{k^{a'}h_{z,v}}{S_z}
       \ll k^{-1+4a_++o(1)}+o_B(1).
\end{equation}
The pure arc upper estimate in \Cref{w:rows} holds for every allowed
error specialization. For each row we account separately for its
pivot determinant corrections at the two places. The sum of their
absolute values in our normalized units is $o(P^{-2})+o_B(1)$ on
the specified good events under the actual sampling law.

Each pair of single-factor rows is the same formula evaluated at two
different base points. It has the form
\[
                \Psi\,\diag(V_1,\ldots,V_b,1)
\]
with fixed full row rank $\Psi$ and bounded input to output ratio,
with any complementary shifted wires in the last block. The varying
matrices $V_i$ and their inverses depend on just one proper subset of
columns and its chosen internal bases and branches. The wires, scores,
rounding choices, modes, constant matrices, permutations, projection
masks and angles are identical. The external roots, the final change
of markings and the other subsets do not enter. Thus at the receiving
place there is a single volume $x_i$ for the two rows. Write $b_i$
for the common complex volume and $a_i$ for the arc complex volume.
We will verify equality at the receiver and explain how, at infinity,
the equality needed for subtraction is obtained after integration.

\begin{theorem}[Simultaneous realizations]\label{a:sample}
For the countable list of \Cref{a:tests}, one can retain finite
prefixes of length $m(k)\to\infty$ arbitrarily slowly, and choose
one auxiliary torsion order $N(k)$ at each sufficiently large $k$.
There are a single candidate and starting sheet, torsion tuple,
external roots and bases, one common system of internal markings,
one complex embedding, one embedding at $p$ for each $\nu$, and
fixed transport angles for the retained formulas. They satisfy
\eqref{a:match}, \eqref{a:lowcoordinates}, \eqref{a:newton} and the
chart and minor bounds below. Moreover there are
\begin{enumerate}
\item a strictly increasing sequence $B_l=B_l^{(k)}$ and one sequence
of base samples, consisting of a single complex functional and one
finite-place functional per request and retained exponent triple at
each $B_l$,
\item an unbounded set $J_k\subset\Z_{\ge0}$ of successful replication
levels.
\end{enumerate}
All fixed tests of \Cref{h:tests} on the base samples eventually
pass. Simultaneously, for each $j\in J_k$ and $l>j$, at level
$n_*=2^j$ the retained main rows pass with errors at most
$1/(m(k)P)$ in the prescribed directions, absolute in the common
cases and positive part of the receiving value minus the complex
value for an arc row. The single-factor rows satisfy
\begin{equation}\label{a:single}
            P\sum_i w_i\bigl(|x_i-b_i|+|x_i-a_i|\bigr)
                      \le1/m(k).
\end{equation}
At each $j$ all functionals are obtained from the base sample by
\begin{equation}\label{a:scaling}
         \omega_{B_l}^{(j)}(T)=n_*^{-1/2}\omega_{B_l}(\sqrt{n_*}\,T),
\end{equation}
where the factor inside scales every placement. The conclusions
hold along any one nonprincipal ultrafilter on this sequence of
block lengths, for all fixed successful levels.
\end{theorem}

We prove this in stages. First we describe the joint law. Next we
bound the probability of missing a chart and control the change of
base points on the torus. We then prove, for every fixed finite list
and tolerance, the estimate
\begin{equation}\label{a:probgoal}
       \lim_{k\to\infty}\sup_{j\ge0}\limsup_{B\to\infty}
                  \Pr(\text{some test fails})=0.
\end{equation}
The last stage selects a single sequence with unboundedly many
successful levels. In \eqref{a:probgoal} the order $N$ can depend
on $k$ and the finite list, never on $B$ or $j$.

\subsection{The joint law and the transported markings}\label{a:kernel}

Take the candidates of \Cref{a:double} before choosing the torsion
tuple. For fixed $k,N$ take the common compositum described there.
It includes the algebraic section point $b_u^*$ and all points of
$Z_u$ over each candidate base projection, in addition to all
actually used finite covers and branches. Use one common field
containing the roots of unity for the ramification indices of the
charts. Their common multiple has logarithm $O_\ell(1+\log k)$
by \Cref{w:charts,w:budget}. At fixed $k$ the field for the
constant matrices and their inverses is independent of $N$.

Use a uniform algebraic tuple
$\mathbf d_{\rm alg}\in (A[N]^{l_d-1})^{s+1}$, independent of
$(m,S,(\sigma_\nu)_\nu)$ of \Cref{a:double} and of the complex
embedding. In the complex embedding $\mathbf d=\sigma_\infty
\mathbf d_{\rm alg}$ is uniform on the grid $\Lambda_N$ of the
corresponding real torus, even conditionally on all these choices.
The converse change from $\mathbf d$ to $\mathbf d_{\rm alg}$ is
also a bijection for each embedding. Use independent uniform angles
for the prescribed transport variables, sharing the angle at repeated
occurrences. Conditional on the embeddings take one complex and the
indicated finite-place functionals from the corresponding laws, on
the common full-measure set of local rules. Their marginals are those
of \Cref{sec:prices}. They may be taken independent given their
embeddings at the base level. Reuse them by \eqref{a:scaling}.
In particular we have no independence assumption across levels.

Use the same external basis $F$ and cyclotomic generator of
\Cref{a:eval} throughout the law at this scale. Choose the common
target roots in \Cref{a:transport} deterministically for each
candidate and algebraic torsion tuple. The zero-center roots use
the tuple alone. In particular the external permutation of
\eqref{w:directmark} at the standard arc uses no candidate data.
The internal markings are sampled separately. We give the construction since a constraint
on the sum of roots at this stage would bias the single-factor rows.
For each nonempty proper $I$ take the following finite choices at the
corresponding base point of \Cref{w:charts,w:sheets}.
\begin{enumerate}
\item Order the entire fiber of the finite \'etale cover. At the first
lift choose a branch of the normalized initial cover on the zero
section, then a higher branch over it. Equivalently take the disjoint
unions over all lifts and impose these projection conditions. We use
the extension after the indicated ramified change of parameter and
normalization, since the punctured cover itself has no fiber at zero.
\item At each required level $\ell^b$ take the direct sum of the
nearby local system fibers modulo $\ell^b$ over all lifts. Choose
ordered bases respecting the blocks and reducing to the previous
bases. Where a saturated chain is specified also choose compatible
adapted bases. Such bases exist by lifting invertible matrices
over $\Z/\ell^b$ block by block, using the freeness of the
successive saturated quotients.
\item For each prescribed pair of subgroups in the filtration, take
ordered cyclic generators giving an internal direct sum in its
quotient, and lifts in the larger group. Respect the ordered blocks
and use the empty list for the trivial quotient. This is possible
by the structure theorem for finite abelian groups. The corresponding
set section uses the least nonnegative residues in the cyclic factors.
\end{enumerate}
At each step choose uniformly from the compatible choices. Use
independent lists for the different $I$, with trivial choices for
constant factors. All the underlying objects, including projections
and reductions, are determined by the algebraic base. Earlier choices
only restrict the allowed subsets. Denote by $\mu_b$ the resulting
law at the common point, and by $\mu_a$ the law at the unperturbed
arc point. Thus $\mu_b$ uses the candidate and algebraic torsion
tuple, and $\mu_a$ uses the tuple alone. Sample $c$ from $\mu_b$
independently of the other sources conditional on those inputs.

These laws are defined on the whole grid. If the necessary chart,
denominator or covering data are absent at one point, replace the
affected module by zero and branch set by a singleton for that
side and block only. Undefined values extend by zero and missing
required data count as failure. In particular validity of an arc
block is a condition on its unperturbed algebraic point alone.
A default value for failed transport will only be used to make the
coupling a total function. It does not replace the marginal
$\mu_a$ at that grid point.

For each request the simultaneous transport on the valid charts
yields a bijection
\begin{equation}\label{a:coupling}
              c\longmapsto a_\nu=\Phi_{\nu,\mathscr G}(c),
                 \qquad (\Phi_{\nu,\mathscr G})_*\mu_b=\mu_a .
\end{equation}
Here $\mathscr G$ denotes the exterior data, including the candidate,
sheet, torsion tuple and embeddings. We explain the needed local
identification. At the unperturbed torsion point apply
\eqref{a:implicit} to the base and cover, including all the closed
coordinates of $W$ and the inverses defining the open. The finite-place
norms of the coefficients at the initial point are uniformly bounded,
say by $D'\ge1$, by \Cref{a:torsion}. Distinct lifts over that point
are separated by at least $1/D'$ in these coordinates. Indeed with
independent coordinates fixed, a nonzero solution increment $z$
satisfies $\|z\|\le D'\|z\|^2$ if $\|z\|<1$. For changed independent
coordinates with increment $q$, two solution increments $z,z'$ in
the small ball obey
\[
 \|z-z'\|\le D'\max(\|q\|,\|z\|,\|z'\|)\|z-z'\|.
\]
This uses the absence of a pure linear dependent term in
\eqref{a:implicit}. The choices in \Cref{a:scales} make the multiplier
strictly less than one, including after undoing the affine changes.
By \eqref{a:match} all the specified common base coordinates are in
this neighborhood and agree with the continued ones. The lifts stay
distinct and have the same cardinality, giving a fiber bijection.
The initial and higher normalized branches and the finite levels of
the nearby system continue on the same polydisk by \Cref{w:cover,w:framebound,w:sheets}.
All reductions, projections and subgroups are respected. The maps
of choices in the three steps are therefore bijective on each allowed
set and preserve its uniform law. Induction on the steps proves
\eqref{a:coupling}, including all subsets together. This proof needs
no simultaneous trivialization in the choice of an embedding.

On this event the corresponding single-factor row at $\sigma_\nu$
is literally the same row from either side. The base and perturbed
base agree with the same marked lift, all local disk parameters
are identical and the analytic series converge to the same functions.
The assertion remains true for each value of a cyclic mode and hence
after applying the same change of basis in those modes. Composition
and application of the fixed row matrix preserve equality. This proves
the assertion about $x_i$ in the theorem on the good event.
The external transformation \eqref{a:error} is used only in the final
evaluation and change of coordinates.

\subsection{Translation on the auxiliary torus}\label{a:torus}

We now prove the estimates for the chart conditions and for the
means of the single-factor rows. The torsion grid is in the real
torus
\[
 \mathbb T=(A(\C)^{l_d-1})^{s+1}\simeq\R^{n_0}/\Z^{n_0},
              \qquad n_0=2g(l_d-1)(s+1).
\]
Use the flat metric and normalized Haar measure. For a proper $I$
let $p_I^0$ take $\mathbf d$ to the columns of $(d_{ij})$ in $I$,
where $d_{i l_d}=-\sum_{j<l_d}d_{ij}$. This is a surjective torus
map with a fixed integral right inverse. If $l_d\in I$, choose
$j_*\notin I$ and solve for $d_{ij_*}$ using the sum, setting
other omitted columns to zero. If $l_d\notin I$, the projection
simply forgets columns. Thus the common column base for $I$ is
\[
        p_I^0(\mathbf d+x_I),
\]
where $x_I=0$ if $l_d\notin I$, and otherwise has entries
$-\pi_J B_i'$ in the omitted column $j_*$ only. This translation
depends on the common point. It is used to compare the two
\emph{averages} for this one $I$.

\paragraph{Uniform margins.}
For each fixed algebraic open in a power of $A$ needed at the zero
center, use homogeneous equations for its closed complement to form
a nonnegative real analytic function with that zero locus. Namely,
sum the squared moduli divided by the corresponding even powers of
the Euclidean coordinate norm and normalize to $[0,1]$. For each
such function $\phi$ there are fixed $C,\delta>0$ with
\begin{equation}\label{a:sublevel}
   {\rm Haar}\{\phi\le\eta\}\le C\eta^\delta\qquad(\eta>0).
\end{equation}
Indeed at every point some directional derivative of finite order
is nonzero by real analyticity and connectedness. On a smaller
box it stays bounded away from zero. If the order is $m>0$, on
each segment in that direction a sublevel set of length $L$ gives
$m+1$ points separated by $L/(2m)$, and the divided difference
estimate gives $L^m\ll\eta$. Order zero is immediate. Integrate
on the boxes and take a finite cover. The same estimate holds
after any translation or pullback by a surjective torus homomorphism.
All these functions are Lipschitz with a fixed bound for the fixed
maps under consideration.

On $\{\phi\ge\eta\}$ each of a prescribed finite list of regular
functions on the open has modulus at most $C\eta^{-C}$. To see
this, take finitely many homogeneous fraction presentations covering
the open. Powers of the equations of the complement belong to the
ideal of the denominators on the projective variety by the
Nullstellensatz. At a normalized point at least one denominator is
therefore of size $\gg\eta^C$. Apply this also to inverse Jacobians,
and to the coefficients of monic relations for fixed finite-cover
lifts. The inverse charts have radii $\gg\eta^C$ and bounded
derivatives of size $O(\eta^{-C})$ after decreasing the radius, by
\eqref{a:implicit}. All these bounds concern the fixed initial charts.

Let $\Phi_a$ be the minimum of the tests for the zero-center charts
of \Cref{a:graph} and all the $I$-opens of \Cref{w:charts} pulled
back by $p_I^0$. Include the nonvanishing functions used for
normalization. This minimum is independent of the candidate.
For a chosen candidate include also the tests for the last-column
chart after translation by the projections of every point above
its base projection in $Z_u$, and by the projection of the section
point $b_u^*$. Include the translated tests $\Phi_a(\mathbf d+x_I)$
for all these common points and all $I$. Denote the combined minimum
by $\Phi$. There are $O(d_Z)$ original functions and translates,
where $d_Z=\deg(Z_u/U_u)=k^{o(1)}$. We may take the same Lipschitz
constant $L_1\ge1$ for all the minima. By \eqref{a:sublevel} the bound
for $\Phi$ is $C d_Z\eta^\delta$ with fixed constants.
Set
\[
 \eta_k=\tfrac12(d_Z k^2)^{-1/\delta},\qquad
 K_k=\{\Phi\ge2\eta_k\},\qquad
 U_k=\{\operatorname{dist}(\cdot,K_k)<\eta_k/(2L_1)\},\quad
 \Omega_{a,k}=\{\Phi_a>\eta_k\}.
\]
The set $K_k$ has complement of measure $O(k^{-2})$. So does its
intersection complement on the uniform grid once
$\sqrt{n_0}/N<\eta_k/(4L_1)$, by covering with grid cubes and using
$\Phi\le3\eta_k$ on cubes at excluded points. The bound is uniform
in the candidate and embedding. The points of $U_k$ and their
prescribed translates have $\Phi_a\ge3\eta_k/2$. Hence $U_k$ lies
in $\Omega_{a,k}$, which does not depend on the candidate or its
embedding. All inverse chart and fixed coefficient bounds on slightly
smaller margins are polynomial in $k$.

In particular the algebraic open conditions at both sides hold on
$K_k$. They include the entire fiber over the candidate base projection
and the zero-center charts for the coverings. The closures of the
excluded loci project to proper closed sets whenever they are
avoided in the indicated fiber. This use of a whole fiber costs $d_Z$,
already included above. For the actual common point, nonvanishing of
the shifted coordinates also follows at the receiving embedding
from \eqref{a:match}. The conditions on algebraic data only have
failure probability $O(k^{-2})$ as well. When applying height estimates
below we first fix a valid algebraic pair $(m,\mathbf d_{\rm alg})$,
without conditioning on the complex margin.

For any fixed number of ordinary scalar matrices of bounded size
with entry heights $k^{o(1)}(1+\log k+h_b)$ the same bound holds
for every nonzero minor $\Delta$ and its inverse, by the determinant
expansion. The sum of the expectations of the positive logs of the
moduli of $\Delta,\Delta^{-1}$ under uniform embeddings at a given
place is at most $2h(\Delta)$. Thus except with probability
$O(k^{-5a_++o(1)})$ we have at infinity
\begin{equation}\label{a:minor}
 |\log|\sigma_\infty\Delta||\le k^{\alpha_0+5a_+}\le k^{1-100a_+}.
\end{equation}
This applies also to all nonzero common coordinates. At any receiving
embedding, \eqref{a:density} and \eqref{a:budget} give the threshold
$k^{1-100a_+}$ with failure probability at most
$k^{a_+/2+\alpha_0-1+100a_++o(1)}=k^{-299.5a_++o(1)}$.
These calculations are conditional on the candidate, the starting
sheet and the algebraic torsion tuple, using their original conditional
laws. Take a union bound on the bounded lists. A nonzero maximal minor
gives a right inverse on the image of norm
$\exp(o(k^{\beta_-}))$ by the cofactor formula. The case of rank zero
uses the zero map. The chart and minor failures together have
probability $o(P^{-2})$ for every retained triple.

\paragraph{Matching the moving complex base.}
The arc calculation at infinity uses the truncation in
\eqref{a:match} at $|t|=\exp(-c_*^{\rm arc}k^{a'})$, with deep
errors of modulus $\le e^{-C_2 k}$ for a fixed $C_2>0$.
All complex angles in the tests are included among the transport
angles, with one draw for each shared variable.
In a column base the first $l_d-1$ columns are stationary.
Their endpoint coordinates have identically zero matching error.
We omit those error parameters but retain the coordinates in the
jet rings. Where
$l_d\in I$ the last column is obtained by applying the local inverse
of $q$ to the shifted value, undoing the fixed affine normalization.
In particular in an unshifted $q$ coordinate the increment is
\[
 p^{-c_{\rm aff}}A_{Q'}
       \left(\sum_{1\le j\le k^2}q_j t^j+e_{Q'}\right)
\]
using relative errors. Equivalently one can absorb $A_{Q'}$ in an
absolute error. On $\{\Phi_a>\eta_k/2\}$ the constants and their
inverses are $k^{O(1)}$ and the archimedean slope in \eqref{a:sub}
is $O(\log k)$. The coefficients are regular functions of the tuple
there by the recursion \eqref{a:implicit}. Thus the increment is
$O(e^{-c'k^{a_-}})$ with a fixed $c'>0$. The inverse exists on a
disk of inverse polynomial radius. Taking this inverse from each
unperturbed point defines the moving point holomorphically, by
uniqueness of the local continuation from the zero increment.
Its group difference from $p_I^0$ has a unique small lift
$\delta_I$ to the covering vector space. On
$\{\Phi_a>3\eta_k/4\}$ both $\|\delta_I\|$ and $\|D\delta_I\|$
are $O(e^{-c'' k^{a_-}})$ after decreasing the constant, by Cauchy
on disks of radius $\gg k^{-O(1)}$. For $l_d\notin I$ take
$\delta_I=0$.

Let $L_I$ be the linear right inverse of $p_I^0$ on covering spaces.
For $\mathbf d\in U_k$ solve
\[
 \psi(\mathbf d)=-L_I\delta_I(\mathbf d+x_I+\psi(\mathbf d)).
\]
The right side is a contraction of a small closed ball about zero
of exponentially small radius. Its arguments stay in
$\{\Phi_a\ge5\eta_k/4\}$. The solution has exponentially small
$C^1$ norm by implicit differentiation. Hence at
$\mathbf d'=\mathbf d+x_I+\psi(\mathbf d)$ the perturbed arc base is
exactly the common base for $I$. The canonical disks at these equal
points, obtained by adding the same one-coordinate increment to
the same \'etale parameters, agree as well. The larger open
$\Omega_{a,k}$ is needed because the translated point need not lie
in $U_k$.

A smooth cutoff equal to one on $K_k$ with support in $U_k$ and
derivative $O(L_1/\eta_k)$ is obtained by convolving the indicator
of an intermediate neighborhood with a smooth kernel on the torus.
After multiplying $\psi$ by this cutoff we get a global map
$\Psi_I$ equal to the prescribed translation and perturbation on
$K_k$. The derivative of its perturbation has norm
$\tau_k'=O(k^{O(1)} e^{-c'' k^{a_-}})=o(1/P)$.
The lift is invertible by contraction since this norm is less than
one. Its Jacobian differs in absolute value from one by at most
$(2^{n_0}-1)\tau_k'$, using the singular value bounds
$1\pm\tau_k'$.

\paragraph{The means on the finite torsion grid.}
Fix $k,N,j$, the candidate, the sheet, all embeddings and the
transport angles. Conditional on these data the complex grid point
$\mathbf d$ is uniform, also when we fix the complex functional at
a given block length. Indeed the functional is sampled given the
embedding alone. As $\mathbf d$ varies,
$\mathbf d_{\rm alg}=\sigma_\infty^{-1}\mathbf d$ varies with it.
We leave all data derived from this tuple free, including the
external roots, which do not enter the paired rows. In particular
we average the internal markings at each grid point under its own
conditional law. We first use the standard arc law and account for
transport at the end.
At each complex point use the intrinsic finite marking sets of
\Cref{w:sheets}, identified with the algebraic ones at the grid
points by finite-level comparison. At the arc point use parallel
transport in the small chart from the unperturbed point. Truncate
each branch's volume to $[-L,L]$ for a fixed $L$, \emph{then}
average over the respective internal law. Take any sequence of
block lengths and complex samples on which the individual template
tests eventually pass, with a nonprincipal ultrafilter on it.
The two limiting functions $f_i,g_i$ for the common and standard
arc laws are continuous on $U_k,\Omega_{a,k}$, respectively, with a
common modulus $\omega_k$ independent of $N,j$, the sample, and
the exterior choices.

Here are the precise inputs for that last assertion.
Small complex disks centered anywhere in either open have radius
$\gg k^{-O(1)}$ on which the margin is still at least $\eta_k/2$,
allowing a further fixed reduction of this radius. All the required
mode circles of radius $e^{-k^\beta}$ are inside the inverse charts.
At fixed $k$ the constant transport matrices have a fixed field of
definition independent of $N$, with finitely many complex embeddings.
The estimates of \Cref{w:continuity} for an individual varying matrix
therefore apply with constants depending on $k$ and the list.
For bounded compositions, each prefix applied to the input has
distance from the origin $O_k(R_*)$ by the two operator bounds and
the template law. A common invertible suffix preserves the symmetric
volume difference. Telescope one changing matrix at a time, using
the individual estimate on the preceding fixed input. A fixed
surjection $\Psi$ in the row then costs at most the bounded factor
$D_{\rm in}/D_{\rm out}$, since the unnormalized symmetric volume
difference contracts under it and adds under direct sum. For cuts at
$\pm A R_*$ the discarded first moment in normalized units is at most
$C(k)^2/(4A)$ by $(x-A)_+\le x^2/(4A)$ for $x\ge0$. Thus the same
modulus argument applies to the uncut inputs by first fixing $A$
large. Parallel identifications preserve the laws, and clipping to
$[-L,L]$ is 1-Lipschitz. This proves the stated modulus for the
branch averages, using only rows with all varying matrices in the
same $I$.

At the matched base points the formulas, including input and fixed
surjection, are identical on corresponding branches. In particular
$f_i=g_i\circ\Psi_I$ on $K_k$. Extend these two functions off their
opens by zero, except on the finitely many omitted grid points,
where we use their actual clipped limiting means. These are Borel
extensions. With $\eta_0=O(k^{-2})$ the complement measure above,
change of variables gives a difference of integrals of at most
$2L\eta_0+L(2^{n_0}-1)\tau_k'$. For each function, replacing the
integral by its uniform grid average costs at most
$\omega_k(\sqrt{n_0}/N)+2L\eta_0$. Indeed a grid cube meeting $K_k$
is contained in the open, and all other cubes together have measure
at most $\eta_0$. Take $N$ large enough that the modulus contribution
is at most $1/(kP)$ for all the finitely many choices in the list.
This threshold depends only on $k$ and the list. The difference of
the two clipped grid means is bounded by
\begin{equation}\label{a:gridmean}
       6L\eta_0+L(2^{n_0}-1)\tau_k'+2/(kP)=o(1/P).
\end{equation}

We explain the return from ultrafilters to ordinary probabilities.
For each fixed $k,N,j$ choose a slowly increasing prefix of the
complex template tests whose failure tends to zero as $B\to\infty$,
by \Cref{h:tests} and \eqref{a:scaling}. This holds conditionally
on each complex embedding since their set is finite. For the fixed
conditioning data above the absolute difference of the two clipped grid
means at finite $B$ has limsup, uniformly over samples passing this
prefix, at most the right side of \eqref{a:gridmean}. Otherwise
choose violating samples on a subsequence. Their limit along any
nonprincipal ultrafilter contradicts \eqref{a:gridmean}, since all
grid and marking averages at fixed $k,N$ are finite. As the differences
are bounded, the same estimate holds for the limsup of the conditional
expectations, and reverse Fatou gives it after integration over the
conditioning data. This avoids interchanging an ultralimit and an
integral. Finally replacing the standard arc laws by the transported
ones changes the clipped comparison by at most $2L$ times the
probability of failed transport, by \eqref{a:coupling}. Summing with
the deterministic weights of bounded total mass gives
\begin{equation}\label{a:mean}
 \sup_j\limsup_{B\to\infty}
  \left|\sum_i w_i\,\mathbb E([a_i]_L-[b_i]_L)\right|=o(1/P),
 \qquad [x]_L=\max(-L,\min(x,L)).
\end{equation}
This estimate is for one retained triple and one request, with
constants uniform for each fixed finite list.

\subsection{Bounds under the actual distribution}\label{a:actual}

We work with a fixed finite set of instructions and a fixed tolerance
$\tau>0$. In this subsection estimates in $k$ are after the limsup
in $B$ at fixed $k,j$ and are uniform in $j$. The constants may
depend on the finite list. The inequality we use before conditioning
is \cite[Proposition~8.2 and (8.7)]{Padic}. For a row as in
\eqref{a:rowbound}, with $\delta=o(1)$ including the extra unit
slope at archimedean places, there is a common target
$E_\infty/R_*=O(1)$ computed with the deterministic functional.
At matched radii the total of the bad-place probability and the
good-place mean absolute discrepancy of the normalized volume from
that target is
\begin{equation}\label{a:rowmeasure}
            O\big(A(k^{-1}+\delta)\big)+o_B(1).
\end{equation}
This uses full place weights, $A=1$ at infinity and $A=k^{a'}$
at $p$. Good places satisfy $A(h_{z,v}+\mathbf1_{v\mid\infty})/S_z<1/2$
for each variable. At the specified arc value at $p$ the comparison
is one-sided. We use the explicit bound from \eqref{a:arcerror} and
\Cref{w:rows}. The hypothesis on the constant in the pole bound and
its role in that calculation are separate from the very small pole
bound for scalar matrices.

\paragraph{Quantities to be averaged.}
For one full row let $e_{\rm row}=E_\infty/R_*$ and write
$V_\infty^0,V_p^0$ for its normalized complex and receiving volumes
after pivoting, before any determinant correction. On the good
places put
\[
 D^{\rm piv}=|V_\infty^0-e_{\rm row}|+
 \begin{cases}
   |V_p^0-e_{\rm row}|&\text{for a common row},\\
   (V_p^0-e_{\rm row})_+&\text{for an arc row}.
 \end{cases}
\]
Use this row's own target at both places. We first bound the
bad-place probability and the expectation of $\min(1,D^{\rm piv})$ on
the good places. All changes of probability measure below concern
these quantities alone. The comparison of the original volumes
will follow under the actual law.

\paragraph{Common rows.}
For Common 1 fix the algebraic tuple, candidate, sheet and common markings.
Algebraic formulas have already been specified. The law of the
embeddings given this data is the one in \Cref{a:double}, since the
common markings are drawn using only the candidate and tuple. We
may restrict to pairs satisfying the algebraic chart requirements,
charging the failure separately. We do not condition on any test
involving a chosen embedding. The cost at $p$ in
\eqref{a:rowmeasure} is bounded, after the density change, by
\[
 \frac{k^{a_+/2+o(1)}}{\rho_u}\,
 k^{a'} k^{-1+10a_++o(1)}(1+h_b)
   \le k^{-1+11.5a_++\alpha_0+o(1)}
   \le k^{-388a_++o(1)}
\]
by \eqref{a:budget}. At infinity only a bounded density is needed.

For Common 2 keep the algebraic tuple fixed and average over the
candidate and sheet. At a given embedding integrate a bad-place
indicator or a deviation from $e_{\rm row}$ truncated at one
over the local law and the angles. The prescription is independent
of the candidate and request, so the same bounded function of the
embedding applies throughout that average. Equation \eqref{a:mart}
at the receiving place gives the cost
$O(k^{-1+11a_++o(1)}+k^{-2})$. We only apply \eqref{a:mart}
to bounded functions. Summing the two clipped deviations bounds
the clipped sum.

\paragraph{Arc rows and a single-request marginal.}
Start on the standard arc markings, without a common candidate.
The complex bad-place test and the deviation of $V_\infty^0$
from $e_{\rm row}$ use the standard algebraic arc data. At $p$ let $q_p$
be the uniform upper bound for $(V_p^0-e_{\rm row})_+$ in \Cref{w:rows},
valid pointwise for all the allowed matching errors.
The actual errors in
\eqref{a:match} are in every fixed prescribed error disk for large $k$,
since their negative logarithms exceed $k^{1+\gamma/16}$, whereas
the matched error depths are at most a fixed multiple of $k$.
Use the majorant $H_\nu=1$ on a missing standard chart or a bad
complex place, and elsewhere take
\[
             H_\nu=\min(1,|V_\infty^0-e_{\rm row}|+q_p).
\]
It depends on no chosen common marking, exterior evaluation
change or specialized error. The determinant terms are absent
from $H_\nu$.

Here is the precise conditioning argument. Fix $\mathbf d_{\rm alg}$
and one $\nu$. Integrate out all local variables of the other
requests. Let $Z_\nu$ consist of the complex embedding and functional,
the transport angles, and only the finite-place functionals for this
request. Given $(m,S,(\sigma_\mu)_\mu)$ it has a law
$\mathcal K_\nu(\sigma_\nu,\cdot)$, and the standard arc marking
law is $\mu_a$ at the fixed tuple. This statement concerns this
projection of the joint law. Different requests in general share
random variables. With $H_\nu(a,z,\sigma)\in[0,1]$ as above, put
\begin{equation}\label{a:envelope}
 f_\nu(\sigma)=
     \int H_\nu(a,z,\sigma)\,d\mu_a(a)\,
                                    d\mathcal K_\nu(\sigma,z).
\end{equation}
For the transported data, restrict the integrand to the event
$\mathcal H_\nu$ of valid exterior transport. Conditional on all
exterior data the map \eqref{a:coupling} preserves the measure.
If validity uses the complex embedding or angles, fix them too
before applying it. Dropping the indicator after this change only
increases the integral. Thus
\[
 \mathbb E\!\left[\mathbf1_{\mathcal H_\nu}
            H_\nu(a_\nu,Z_\nu,\sigma_\nu)\right]
  \le \mathbb E f_\nu(\sigma_\nu)
  \le [\widetilde E_{0,u}:\Q]\,\mathbb E_\mu f_\nu+k^{-2}.
\]
The last step uses \eqref{a:mart}, taking conditional means over
uniform extensions if the final field was enlarged. This is why
we specified the majorant on an entire standard arc fiber and
allowed only matching values to depend on the candidate.
We need no conditional independence assertion about the transported
markings. On missing charts we charge the exterior bad event or,
for the standard arc estimate, the missing unperturbed chart of
probability $O(k^{-2})$.

Use \eqref{a:rowmeasure} with $A=1$ at infinity and
$q_p=O(k^{-1+4a_++o(1)})+o_B(1)$ at the receiver. After averaging
over the algebraic tuple and allowing for the factor
$[\widetilde E_{0,u}:\Q]=k^{o(1)}$, the cost is
$O(k^{-a_-/2+o(1)})+o_B(1)$. In particular we do not pay a
factor $k^{a'}$ on the complex arc bound.

\paragraph{Returning to the original rows.}
Let $\mathcal A$ be the event that the requisite charts, transport
and place tests for this row are good. For an arc this includes
valid specialization at $p$ and the matched-radius test at infinity.
In all three classes the
estimates just proved, including the exterior failures, give
\[
 \sup_j\limsup_B\left(\Pr(\mathcal A^c)+
           \mathbb E[\mathbf1_{\mathcal A}\min(1,D^{\rm piv})]\right)
       =o(P^{-2}),
\]
since $P^2\ll k^{a_-/5}$. Under this same actual law let
$\mathcal D$ be the event on which the determinant estimates of
\Cref{w:scalarbound,w:rows} apply. On $\mathcal A\cap\mathcal D$ the sum
of the absolute normalized corrections for this row, including
inverses and dimension ratios, is bounded by a deterministic
$r_{k,j,B}\ge0$. By \eqref{w:detM}, \eqref{w:pivdet} and the scalar
estimate we have
\[
  \sup_j\limsup_B\big(\Pr(\mathcal A\cap\mathcal D^c)+r_{k,j,B}\big)
                =o(P^{-2}).
\]
Indeed \eqref{w:pivdet} averages over the selected tuples, with
boundedly many factors per tuple, and the individual minors in
the paired rows obey the same bound. These estimates are uniform
over rows at the fixed precision.
Define $D^{\rm row}$ by the formula for $D^{\rm piv}$ with the
original volumes and the same $e_{\rm row}$. On $\mathcal A\cap\mathcal D$,
\[
 D^{\rm row}\le D^{\rm piv}+r_{k,j,B},\qquad
 \min(1,D^{\rm row})\le\min(1,D^{\rm piv})+r_{k,j,B}.
\]
Thus the clipped expectation on this intersection is
$o(P^{-2})$ in the prescribed order. The bound $r_{k,j,B}$
enters once, with no density factor.

For the main rows the required discrepancy is at most $D^{\rm row}$.
For large $k$ and then large $B$ at each fixed $j$, we have
$r_{k,j,B}\le\tau/(2P)$ and $\tau/(2P)<1$. A failure at
threshold $\tau/P$ on the intersection then requires
$\min(1,D^{\rm piv})>\tau/(2P)$. Markov's inequality, adding the
probability of the complement separately, proves \eqref{a:probgoal}
for the bounded list of main rows.

\paragraph{Subtraction.}
Let $L$ exceed all the absolute normalized targets by at least
two, including the bounded dimension ratios for the given list.
For the $O(P)$ pairs of full rows take the intersection
$\mathcal G$ of $\mathcal A\cap\mathcal D\cap\{D^{\rm row}\le1\}$ for
both rows in every pair. The common row supplies the two-sided
bound for $x_i$. All three volumes
therefore have modulus at most $L$ on $\mathcal G$. Each paired
row is a pure full-row volume with no negative equation term.
The preceding estimates and a union bound give
\begin{align}
 \sup_j\limsup_B \Pr(\mathcal G^c)&=o(1/P),\notag\\
 \sup_j\limsup_B\sum_i w_i\,\mathbb E\left[
     \bigl(|x_i-b_i|+(x_i-a_i)_+\bigr)\mathbf1_{\mathcal G}
                                   \right]&=o(1/P).
                           \label{a:oneway}
\end{align}
To see the second line, on $\mathcal G$ use the two common
deviations to control $|x_i-b_i|$, and the receiving positive
excess and complex arc deviation to control $(x_i-a_i)_+$.
The clipped estimates suffice because deviations are bounded on
this event. The deterministic weights have bounded sum.

For any real triple,
\[
       |x-a|+|x-b|\le 2(x-a)_++2|x-b|+a-b .
\]
The contribution of the last term on $\mathcal G$ is bounded by
the absolute clipped mean difference in \eqref{a:mean} plus
$2L\sum_i w_i\,\Pr(\mathcal G^c)$. Combining with
\eqref{a:oneway} and applying Markov gives \eqref{a:probgoal}
for the error in \eqref{a:single} tested at $\tau$. This last
calculation takes place at each finite block length with bounded
clipped variables. The iterated limits can therefore be taken in
the displayed order. A finite union over requests, exponents,
formats and tolerances proves \eqref{a:probgoal} for the list.

\subsection{Keeping the entire sequence of level tests}

\begin{proof}[Completion of the proof of \Cref{a:sample}]
Let $T_m$ be the
increasing finite lists of \Cref{a:tests} with tolerance $1/m$.
By \eqref{a:probgoal} choose strictly increasing thresholds $K_m$
such that for $k\ge K_m$ and every $j$ the limsup of failure at
the chosen grid order for that list is at most $1/4$. Increase
the thresholds so that on the good events for this fixed list the
block limsup of each normalized determinant correction multiplied
by $P_0^2$ is at most $1/m$, using \Cref{w:rows}. Put
$m(k)=\max\{m:K_m\le k\}$, increasing the thresholds further whenever
a slower growth is needed. At this $k$ choose one $N(k)$ satisfying
all the requirements for $T_{m(k)}$. The exterior variables
(candidate, sheet, embeddings, torsion tuple, markings and transport
angles) form a fixed probability space with separable $L^1$,
a finite set times a finite-dimensional torus with the specified
law. It is independent of $B,j$.

At each $B$ draw the base functionals from the conditional laws at
$B^{-1/2}$ and $k^{a'}B^{-1/2}$, with the second indexed by the
retained triples and requests. Apply \eqref{a:scaling} for every $j$.
This has the correct marginal for each level, even if two parameters
in different formulas coincide. A fixed finite prefix of the tests
of \Cref{h:tests} for the complex radices $2,\ell$ and the finite
radix $\ell$ has failure probability tending to zero in the ordinary
$B$ limit. The complex density is bounded and the finite density in
\eqref{a:density} is bounded at fixed $k$, independently of $B$.
The number of retained triples and requests is finite there.
Consequently we can choose $q(B)\to\infty$ sufficiently slowly that
the event $\mathcal E_B$ of passing the first $q(B)$ template tests
has probability tending to one. Include all the local rules by
intersecting full-measure sets. For any fixed $j$, a rate $O(2^jB)$
in digits is still $O_j(B)$. Pulling the placements back by
$\sqrt{2^j}$ and dividing the values by $\sqrt{2^j}$ preserves the
template comparisons at that level. The directed increments transform
by $F(s)\mapsto 2^{-j/2}F(2^{j/2}s)$ and squared distances by the
factor $2^{-j}$. Rounding differences vanish at every fixed level.

We give the selection argument, in the form of \cite[Lemma~8.4]{Padic},
to make explicit the common sample. Form the whole binary string of
successes at $B$, one bit per $j$, setting every bit to zero on
$\mathcal E_B^c$. Each bit has probability of being one with liminf
at least $3/4$. For every finite word $v$ let $f_{B,v}$ be its
conditional prefix probability given the exterior variables. By
weak-* compactness of the unit ball of $L^\infty$ and separability
of $L^1$, pass to a common subsequence on which every $f_{B,v}$
has a weak-* limit $f_v$. Outside one null set, these limits are
nonnegative and consistent, with $f_\varnothing=1$ and
$f_v=f_{v0}+f_{v1}$. They define a probability law on infinite
binary strings at each such exterior point.

There is a further useful almost-sure assertion. If $f_v$ is
positive at the selected exterior point, the finite-$B$ probability
$f_{B,v}$ is positive infinitely often there. Indeed test weak-*
convergence against the indicator of the set on which $f_{B,v}=0$
from a fixed index onwards, then take the countable union over
indices and words. Under the averaged limiting law the event of
infinitely many ones has mass at least $3/4$, by continuity from
above applied to the unions of all later one-events. Hence one can
fix an exterior point outside the null sets and a word with
infinitely many ones for which every prefix has positive conditional
limiting probability. The excluded prefixes of zero mass form a
countable null union. Choose increasing $B_l$ and actual conditional
samples realizing the first $l$ bits of that word. From the first
one onwards these samples necessarily pass $\mathcal E_{B_l}$,
so all fixed template tests eventually pass. The positions of the
ones give $J_k$ and every $j\in J_k$ works for all $l>j$.
This establishes the asserted simultaneity. No statement of uniform
template convergence for $j$ growing with $B$ is required.
\end{proof}

\section{The prescribed finite comparisons}\label{a:tests}

We specify the list in \Cref{a:sample}. This section describes
the finite calculations before the sample is fixed. It refers to
the later constructions for their formulas, without assuming the
comparisons those constructions will yield. In particular no
geometric choice of a grid, continuous cut or successful replication
level is an input to a tested matrix.

\subsection{Underlying groups and changes of coordinates}

Fix the band widths, level $b'$ and norm exponents as in
\Cref{f:bands}. The choice uses the finite diagrams for all proper
subsets, their shifts, the integral sublattice bounds and the fixed
polynomial bounds for numbers of punctures. We use left-closed,
right-open bands, translating integer starting positions at unchanged
integer width. The high level $b'$ covers these widths, including
the enlarged band, and the stationary roots. Copies multiply the
number of factors but do not change this modulus. The motion bounds
for the grid will only be used to select depth parameters from a list.

Use the ambient product $Y^{\rm ext}$ in \Cref{f:restrictions}. Its
first block consists of the central Laurent systems with the lines
$\mathbf K_{|\mu|}$ of \Cref{w:charts}. On the empty subset
the two factors before tensoring with that line are $\Z(-R)$
and $\mathbf K_R$ in the basis $(1,-1),(0,1)$. In the second
block start with
\[
   \bigoplus_I A_I^{\rm top}\otimes\Z[S]_{\le d}
\]
in the direct Hodge construction, together with the witnesses and
both outputs. Here $I$ runs over proper subsets. For $I=\varnothing$
the direct system uses two copies of $\Z(-R-|\mu|)$ in the
coordinate basis for each $S^\mu$. Both flags are full through
$R+|\mu|$ before the output operation. Omit the torus shifts if
the torus is trivial. Include as separate ambient products the
scalar systems of \Cref{f:tables}, their input and output objects,
the total output system and all needed independent copies and
references. All comparisons start on these ambient groups.
An operation on a subquotient is specified by its inverse images
on the ambient groups. In particular, let $\psi$ denote the central
subquotient and isogeny map, $\pi_s$ the quotient deleting
the left cold part $B_{\rm top}$, and $\iota$ the prescribed
diagonal inclusion. The two subgroups to test are
\[
 K_0^{\rm ext}=\psi^{-1}B_{\rm top},\qquad
 K_{1,S'}=\psi^{-1}\bigl(\pi_s^{-1}(\iota S')\bigr).
\]
We take inverse images inside the domains of these partially defined
maps and then regard them as subgroups of the full ambient group.
The central domain is the direct sum of the upper members of the
chains in \eqref{w:chain}. The shifted quotient uses just the
left cold part and the indicated subband in the first block, acting
identically in the second. Additional scalar factors have identity
maps and zero kernel. Thus the definition uses no splitting of the
quotient. The ordered choices of \Cref{a:kernel} specify the matrices
for these computations.

Include the following rule for each direct quotient before
sampling. With the internal bases of \Cref{a:kernel} and the
external roots and basis of \Cref{a:transport,a:eval}, compute
$g_x$ by \eqref{w:directmark} at the original band width, reducing
the upper-level data. Apply $g_x$ to wires and $g_x^{-\mathsf T}$
to labels on each real copy. For the rank-one factors use the
normalized generators of \Cref{w:charts}. This is a final
permutation after the window operation and before the first
transition mixing the $S$ coefficients. In particular the direct
block is already in its prescribed lattice when $\psi$ acts as
the identity on it. Impose degree conditions, the diagonal and
the subsequent sums and evaluations only in external coordinates.
No support condition on a column of $u_{I,\mu}$ in the internal
basis is required.

On the common side prescribe $K_0^{\rm ext}$ and $K_{1,S'}$ for
\[
 M_A,\qquad M_{A,V},\qquad M_{A,V}\cap\ker Q,\qquad
 M_{L_1(V)},\qquad S_{1,\tau},\qquad S_{2,\tau}^{(\nu)}
\]
in the notation of \Cref{f:restrictions,f:segments}. Include all
segments and requests. The last two subgroups specify the matched
input $g=\ell^{j_\tau}P'$ and, in the second case, the additional
condition $E_\nu(P')=0\bmod\ell^{m_\tau}$. It is well defined by
$j_\tau+m_\tau\le b_{I_b}\le b'$ and $m_\tau\le b_1$. Indeed
two lifts of $\ell^{j_\tau}P'$ in the common band determine
the same $P'$ modulo $\ell^{b_{I_b}-j_\tau}$, hence also modulo
$\ell^{m_\tau}$. The map $E_\nu$ is
the algebraic formula in \eqref{a:lowcoordinates}. These tests use
Common 1. The further restriction to $V_H$ and computation of the
joint kernel in \eqref{a:newtonsize} take place at the complex
embedding only.

On the arc side prescribe the same subgroups in the arc markings,
replacing the one evaluation under consideration by
$P'(0)=0\bmod\ell^{m_\tau}$, and add
$K_{1,M_{L_{\mathcal D}(V_-)}}$ with $V_-$ the kernel of the
constant term. In particular we do not transfer the other requests'
evaluations to this receiver. The identities \eqref{w:intertwine},
\eqref{w:directmark} and \eqref{a:lowcoordinates}, with the inverse
substitution in
\Cref{a:eval}, identify the images of the common subgroups with the
indicated arc subgroups. The latter are computed in their own
markings. The comparison does not use a sampled receiver change of
basis as an additional arc gate. Actual matching in \eqref{a:match}
takes place only in the receiving specialization.

\subsection{Scalar rows, joint inputs and closure}

Write $[f]$ for the single scalar system of \Cref{f:tables}, with a
pair of entries in one column when necessary. The common ordinary
systems include the lists
\[
 [1],\ [f],\ [(1,f)],\ [\mathcal B],\ [\mathcal T],\
 [\mathcal F],\ [\mathcal F\cup\mathcal B_0],\
 [D_0\mathcal B],\ [(m,D_0m)],\ [\mathcal F\cup I_0\mathcal B].
\]
Include the separate columns, joint systems on independent inputs
with common output, and the kernels of the output projection $Q'$.
The arc systems include the ordinary formulas in their own markings,
all the combinations of \Cref{f:joint}, and the extra columns
$\langle f^c\rangle$, $\langle f-f^c\rangle$ and
$\langle(h_f^c,f^c)\rangle$ where defined in
\Cref{a:protect}. In particular for $f\in\mathcal B\cup I_0\mathcal B$
use the three single systems with functions $f-f^c,f^c,f$ and
\emph{one} system
\[
                 E_{12}^{(f)}=D\!\left(\binom{f-f^c}{f^c}\right)
\]
with one shared input $x$ and two output coordinates $Q_1,Q_2$.
Include the two projections and
$(x,Q_1,Q_2)\mapsto(x,Q_1+Q_2)$ to the third system.
When columns are independent the corresponding addition instead
retains the whole input tuple.

For each of the three arc concatenations in \Cref{f:tables} and
every subtable used, prescribe also the restriction to
$\ker Q'$, setting \emph{all} output coordinates of that table
to zero simultaneously. Include this test for every other arc
table whose output image is measured. This restriction computes
the output rank by \eqref{f:kernel}. The test at zero input
below serves a different purpose, namely \eqref{f:full}.

For every pair of a system and one of its rows give that row a
fresh copy of its entire input,
and concatenate the rows horizontally with one output in $D_*$
of \Cref{f:tables}. Include its single-row inclusions and the
zero-input template. In particular prescribe the displacement
$d(T_*r(j),r(j))$ of the hotter output reading of \Cref{f:zeroout}
for $1\le j\le m$ at precision $m$, and the exchanges of the
corresponding auxiliary subslots. Use the same output marking and
common multiplier in every such formula. The polynomials $I_0$ are fixed
before the candidate. Thus the standard arc list is independent
of the candidate in precisely the sense used in
\eqref{a:envelope}. The calculations on ordinary scalar matrices
in \eqref{a:minor} apply to the fixed-size jet coefficient matrices
and all their nonzero minors. Their height bound follows from the
small degrees and coefficient heights of $I_0$, the fixed graph
equations, and \eqref{a:budget}, by differentiation through the
fixed jet order. Algebraic scalar rows use the jet coordinates
before the analytic logarithm change of variables.

We describe how the additional tests of \Cref{f:receiver} are formed.
For each ambient object and each of its required independent products
include the distance to the origin, disjoint copies and swaps, the
positive and negative full anchors, self-shears by $\pm{\rm id}$
and the shears associated with the indicated arrows. For
$(x,y)\mapsto(x,y+Fx)$ on group coordinates, the label permutation
is $(\xi,\eta)\mapsto(\xi-F^{\mathsf T}\eta,\eta)$ in the dual
coordinates. All the arrows above are tested in this manner. Include
also positive rays for every required quotient of the labels.
For example let $K=K_{1,M_{L_{\mathcal D}(V_-)}}$ in the ambient
group $A'=Y^{\rm ext}\times D_{\mathcal D}$. The label map is
$(A')^\vee\to K^\vee$ with kernel $K^\perp$. Write the underlying
set as $K^\vee\times K^\perp$ by a cyclic section.
For the recentering integer $M_{\rm rec}$, $l_c=1/4$, $T=1/2$,
compare the ambient middle windows to
\[
 R_{K^\vee}(0,k(M_{\rm rec}+l_c+Tj'))\otimes
 R_{K^\perp}(0,k(M_{\rm rec}+l_c))\otimes{\rm ref}_{\rm aux}
                 \qquad (j'=1,2,\ldots).
\]
Here the temperatures are in the original units. The subgroup and
kernel digit counts add to the full number of digits. Splitting a
shared label into digits of the same temperature uses a bijection
of sets. On changing markings, a different section gives just a
kernel permutation controlled by the quotient label, preserving
this template by \Cref{h:templates} since the controlling interval
contains the other interval.

At each side separately enumerate the finite expressions obtained
by products, duals, kernels, quotients, intersections, sums, images,
inverse images, sums and compositions of homomorphisms, and sections
with their changes and the resulting cocycles. Include the segment
pairs $\ell^{j_\tau+m_\tau}V\subset\ell^{j_\tau}V$, evaluation
kernels, images and the graded systems of \Cref{f:segments}. The
number of segments is bounded in advance, and absent segments
give trivial groups. In each finite diagram include joint lower and
upper controls, homomorphism shears and quotient readings. For the
lower controls act on a fresh lower anchor by the listed permutations
controlled by the initial product, fresh copies and inner anchors.
For the upper controls add the chosen functions of fresh upper
anchors to the labels being tested. These are actual label
permutations, with no additional binary register. Choose a fixed
lexicographic rule for decompositions, lifts and least nonnegative
representatives where not already chosen in the internal markings.
Include all independent tensor powers and integral reading times.
Every operation has a finite description, giving a countable list.
For each fixed group in this list the rank is bounded and the
logarithm of its size is $O(\log k)$, with constants allowed to depend
on that group. Indeed the original modules have bounded rank and
$O(\log k)$ digits, subgroups, quotients and duals of finite abelian
$\ell$-groups do not increase this rank, and products add the bounds.
The arc closure uses its own sections and controls.

\subsection{Fixed formats for the window comparisons}

For an outer precision $m\ge2$ include times $|j'|\le m$ and powers
through $m$. Use
\[
 M_{\rm rec}=\lceil l_c+Tm\rceil+2,\qquad U_*=2M_{\rm rec}+2.
\]
Every indicated raw temperature is then nonnegative. Static templates
are approximated by \Cref{f:formats,w:tree}, and the two-window
construction of \Cref{w:two} supplies a common ordinary base. We
detail the restrictions on this use of static templates.

First, the digit counts of a quotient may depend on the sampled
markings. Each fixed test reserves $\lfloor C\log_\ell k\rfloor$
digits per control group with a sufficiently large fixed $C$.
Complete an unused part with origins on both sides of the distance,
with the control acting identically there. This is addition of an
unchanged factor. In a group of $b$ digits and boundedly many
temperatures $kt_i$, $0\le t_i\le C_m$, round each internal cumulative
digit count down to a multiple of
$\max(1,\lfloor\epsilon\log_\ell k\rfloor)$, retaining the end $b$.
There are boundedly many possibilities for fixed $\epsilon>0$.
In the canonical digit order of \Cref{f:formats}, the squared
distance of the two templates in the units above is
\[
           \frac{\log\ell}{\log k}
                    \sum_{j=1}^b(t(j)-t'(j))^2
\]
by \eqref{h:flat} and the common normalization. At most
$\epsilon\log_\ell k$ digits per division point change, and none
if the step is one. Thus $\epsilon$ can be chosen for the required
tolerance independently of the sample. Keep the actual section and
the actual final permutation for each alternative. Prescribe all
alternatives on both sides, with the same paired single-factor
tests, and choose the approximation only after the comparison.
The quotient and its ideal reading always have their exact sizes.

Next list the actual factors on the two operands of a distance test
separately, taking a static template with its padding as a single
position. Use the disjoint union of the two position lists. For each
position the two-factor construction of \Cref{w:two} gives one common
base. In the notation there, if the single-mode dimension is $D_i$
and the padding power is $h'$, the pairs of dimensions are
$(D_i,D_i^{h'-1})$ and $(D_i^{h'},1)$, both with the same
$m_B^2D_i^{h'}$ middle dimension. The auxiliary product can be
approximated within $1/(100m)$ total, splitting this tolerance
over the positions. An empty list can be given a trivial position.
The number of window factors remains twice the number of original
positions, independent of precision for a fixed test. Only the
internal tree and its powers vary. Auxiliary spectators used later
in metric recovery are unchanged factors and do not occur in the
arithmetic rows.

In the comparisons take the two orders of the operands, keeping the
variable matrices of the active leaves unscaled. Use
\Cref{w:pivots} with only the final indicated change of coordinates
and label permutation after the window operation. The applied matrix
for two final transformations $T_0,T_1$ is $T_0^{-1}T_1$. Include
the end windows and all thresholds. Each leaf prior to the final
transformation is expanded into full rows on the common ordinary base.
For example a term in the subtraction has just the inner equations
$E$, or a row of the form
\[
          (E,\ \Pi_{\le t}Sx,\ \Pi_{>t}(Sx+y))
\]
with the shifted complementary slot $y$, as in \eqref{w:single}.
Select the first full unscored block minor. Prescribe the identical
formula on the other side even when unused there. Neither another
position, the external roots nor a quotient decision enters these
paired rows. In particular neither $g_x$ nor any decision based
on its entries enters their matrices or weights. Every choice
of static format is tested before making the final permutation.
The elementary coefficients in \eqref{w:weights} are
nonnegative. In per-row units divide the coefficients, including
the dimension ratios, by $C_m P_0$ with $C_m$ fixed for the
individual comparison at precision $m$. This uses its bound for
$P/P_0$ independently of any longer prefix, giving weights with
sum at most one by
\Cref{w:pivots}. The number of rows is $O_m(P)$ and the remaining
amplification is $O_m(P)$. For a fixed test the outer constants
in the geometric comparison are those in \Cref{w:windows}.
A gate involving the arc in a leaf enters a full row in this
expansion. We never apply a bound for an ordinary seed to such a
whole tree.

\paragraph{Heights, radii and rounding.}
For each fixed list the numbers of ordinary factors and column
blocks are bounded, the temperatures are $O_m(k)$, and
$\lambda^2\log d_b=O_m(\log k)$. The latter follows from the
digit bounds, with the additional mode factors polynomial in $B$
at fixed $k,j$. Constant changes of labels and cyclic shifts are
permutation matrices. Their two operator norms are one and their
determinants have modulus one. For the remaining constant matrices
use the all-place bounds of \Cref{w:budget}, and for varying matrices
and inverses use \Cref{w:budget,w:scalarbound,w:rows}.
The latter include the specialization bound \eqref{a:arcerror}
and the determinant terms. Conjugating a cyclic matrix to read off
its values is an algebraic calculation of its determinant. The
test itself is on the cyclic matrix, so varying the number of modes
does not enlarge the field.

Before sampling include all positive integer depth tuples
\[
             (C_{e_a},C_2,C_{\rm pt},C_{\rm deep},C_{\rm disk})
\]
subject to the chart lower bounds and $C_{\rm disk}>C_{\rm pt}+2$.
Here $C_{e_a}$ ranges over the depths of the moving error
coordinates, with a common lower bound $C_2$ (one may take them
all equal). For $e_{Q'}$ in \eqref{a:match} use
$S_{e_{Q'}}=C_{e_{Q'}}k$. Its complex radius is
$\exp(-S_{e_{Q'}})$ and its matched radius at $p$ is
$\exp(-S_{e_{Q'}}/k^{a'})$ up to rounding. For each fixed
tuple \eqref{a:match} lies strictly inside this latter disk
eventually. The constant $C_2$ here is independent of the local
Cauchy radius exponent in \Cref{a:protect}.
Use a finite initial list at a time. For each rational triple
\eqref{a:box} the disk and encoding variables are distinct. The
disk circle has radius $\exp(-k^\beta)$ and may be represented by
$s=u_{\rm disk}^{M_s}$, $M_s=\lfloor k^{\beta-(1-5a_+/2)}\rfloor$,
with depth $k^\beta/M_s$ for $u_{\rm disk}$. If the same ramp
depth is desired throughout, put $N'=k^{\beta-s_0}\in\Z$ and
replace every occurring $u_{\rm disk}^{M_s j}$ by $U^{N' j}$.
This uses the actual exponents in the formulas and introduces
no root branch. The new depth and coefficient slope are the old
ones multiplied by $M_s/N'$, so their ratio and the radial term
are unchanged. The added unit slope in \eqref{a:rowdelta} costs
at most $k^{-s_0}$. At infinity each positive integral power of
an independent angle remains uniform. At $p$ choose residue units
so that each of the finitely many required powers has pairwise
distinct residues along the sequence. At each choice this excludes
only finitely many elements of the infinite residue field. Shared
roots are taken from a common variable in a fixed iteration order.

At fixed $k,j,B$ and a fixed list first bound the sum of absolute
multiplicities of the elementary scores in every final and
intermediate column by $L_{\rm score}$. This is given by the trees,
shifts, padding powers, threshold and tensor products, before the
embeddings. Round each positive score upwards with error less than
$e^{-k^2}R_*/(2(1+L_{\rm score})B^2)$ in the original score units.
Use exact zero and inverses for negative shifts. Equal scores use
the same choice. This is possible by density of the logarithmic
value group. The whole-column error is below $R_* e^{-k^2}$ and
vanishes in the block-length limit. The unscored block pivots keep
the scores on the input columns. Similarly make errors in logarithmic
radii smaller than $e^{-k^2}B^{-2}$ divided by one plus the largest
power required in the list, including the auxiliary power used to
clear a pole in the geometric calculation. These clearing powers
are removed before testing.

\paragraph{Exhaustion.}
Enumerate all the indicated instructions together with the rational
threshold meshes in both directions, the rational clipping and
approximation parameters, the positive integer depths, all dyadic
seed amplitudes, and the triples of \eqref{a:box}. Include positive
dyadic $\theta_0$ and all fixed multiples by $2^h$ with $h\in\Z_{\ge0}$ of
$2^{\lceil\log_2 k^{1-\beta}\rceil}$ for the window count, with
$m_B=2^{\lceil\log_2(\theta_0\sqrt{\log k}/\lambda)\rceil}$.
The scalar mode count is a power of two comparable to
$k^{-8}\sqrt{\log k}/\lambda$, and divides $m_B$ for large $k$
and then large $B$. In $T_m$ take the first $m$ choices of each
enumerated parameter, including amplitudes $2^{-q}$ for
$0\le q\le m$, and the required finite combinations. Fixed repeated
variables share one transport angle. Distinct depth alternatives may
use separate coordinates on a finite product of circles. Each
finite list therefore satisfies the hypotheses of \Cref{a:sample}.
All choices depending on the geometric grid or its orbit bounds
will be made among these alternatives. In particular one may first
apply \Cref{h:grid} to the chosen base samples and then take one
level from $J_k$ above any finite set of geometric thresholds for the
chosen precision, without changing the arithmetic data.

\clearpage
\part{Comparison of the two local geometries}\label{part:geometry}
\section{One geometric functional over the algebraic numbers}\label{sec:prices}

We turn to the comparison used to measure the families constructed
in \Cref{part:arithmetic}. In this part $H$ denotes a function on
tensors, unrelated to the height scale of \Cref{part:global}. There
are two different kinds of values. A deterministic value $H$ computes
the cost of operations on algebraic coefficients. The local values
$P_v$ are sampled, and also see norms. We need the same deterministic
function when the coefficient fields grow, including when we later
compute a cold limit over a fixed field.

\subsection{Placement rules}

A placed tensor has finitely many based legs at points of $\R^2$.
Group all legs at the same point, allowing insertion of trivial
factors. A restriction applies one linear map at each point.
Products group the tensor factors at each point. A direct sum on a
finite nonempty set $S$ of points gives separate coordinate blocks
at \emph{every} point of $S$. Set
\[
 W(S)=\sqrt{2\pi}\,\gE\max_{x\in S}g\cdot x,\quad
 g\sim N(0,I_2),\qquad
 \operatorname{soft}_a(z)=a\log\sum_j e^{z_j/a},
\]
using the maximum at $a=0$. The uniform increase of an operation
means the supremum of output minus input value on nonzero tensors
with arbitrary finite extra legs left unchanged.

We use \cite[Theorem~A.1]{Adelic} over totally imaginary number
fields. We recall its content to specify the normalizations. Use
$F_v$ for the Euclidean norm of coefficients at infinity and the
maximum norm elsewhere, with the associated operator norms and the
weights $n_v$ of \Cref{g:place}. Both functionals are finite on
nonzero tensors and take value $-\infty$ at zero. For each field
there is one $H$ and, for every $\theta>0$ and $v$, a stationary
law under translations of the plane for $P_v=P_{v,\theta}$ on
tensors over the completion.
\begin{enumerate}
\item Both functionals add on products, and moving a leg of dimension
$D$ by distance $r$ changes either value by at most $r\log D$.
The geometric functional is invariant under nonzero scalars,
homogeneous of degree one in the placement, and nonincreasing under
restriction. Its direct sum rule is $\operatorname{soft}_{W(S)}$.
\item On the support of the law, $P_v(c)=\theta\log|c|_v$ on scalars.
Single-point contractions of operator norm at most one do not
increase $P_v$. Its direct sum rule has parameter
$W(S)+\gamma_v$, where $\gamma_v=\theta/2$ at infinity and zero
elsewhere. The exponential of $P_v$ is continuous in the coefficients
and $P_v$ is plurisubharmonic at infinity.
\item For each nonzero algebraic tensor $T$ over the field,
\begin{equation}\label{f:adelic}
 P_v(T)\le H(T)+\theta\log F_v(T),\qquad
       \sum_v n_v(\gE P_v(T)-H(T))\ge0 .
\end{equation}
At each support point a linear operation $J$ over the field with
uniform increase at most $a$ for $H$ has uniform increase at most
$a+\theta\log\|J\|_v$ for $P_v$.
\end{enumerate}

\begin{proposition}\label{f:field}
One can choose $H$ on $\gbar$ and consistent local laws over
embeddings at the rational places, for which these assertions hold
on restriction to every number field $K$ containing $i$. The law
at a place of $K$ is obtained by conditioning on that place and
restricting to the completion. For every subgroup
$\mathcal C\le\prod_{j\in J} A_j$ of a finite product of finite
abelian groups and $T_{\mathcal C}=\sum_{c\in\mathcal C}
\bigotimes_j e_{c_j}$,
\begin{equation}\label{f:cut}
 H(T_{\mathcal C};x)
   =\sqrt{\pi/2}\,\gE_g\int_{\R}
          \log\frac{|\pi_I\mathcal C|\,|\pi_{J-I}\mathcal C|}
                         {|\mathcal C|}\,ds,
 \qquad I=\{j:g\cdot x_j>s\}.
\end{equation}
Here $\pi_I$ is coordinate projection. This formula is for $H$.
\end{proposition}

\begin{proof}
We give details of the restriction to fixed fields in the exhaustion
of \cite[\S7.1, Varying the field and parameter]{Padic}.
Take an increasing exhaustion $K_m$ containing $i$ and keep the
deterministic $H_m$. Sample embeddings uniformly at each rational
place, fixing the orientation of $i$ at infinity. Conditional on the
induced place take the local law. Use a joint weak subsequential
limit for the embeddings and the values on countably many formats,
algebraic coefficients, rational placements and required positive
parameters, including a sequence tending to zero. At any fixed
format and bounded placement the values on a fixed nonzero tensor
are bounded above and below uniformly at that rational place.
For $H_m$ this follows by extracting an entry and moving all the
legs together. For $P_v$ the corresponding bounds are
\[
   \theta\log\max_\alpha|U_\alpha|_v
        \le P_v(U)\le\theta\log F_v(U)+C_S
\]
since isometries at a single point reduce a vector to a single
coordinate of the same norm. Use exponential coordinates for zero
values. This gives compact metrizable coordinate spaces. The
movement bound extends the limiting values to all real placements.

For a fixed $K$, conditioning on $v$ is conditioning on a clopen
event of probability $n_v$. At each sufficiently late stage the
conditional law is the mixture of the restrictions at $w\mid v$
with weights $n_w/n_v$. Indeed local degrees add and at infinity
one embedding per conjugate pair has the fixed orientation.
The conditional laws converge on finite lists and the same rule
gives compatibility in towers.

To check support assertions, fix a format, parameter and compact
placement range. Choose $b>0$ bounding
$W(S)+(1+\#S)\gamma_v$. Combining $l$ summands costs at most
$b\log l$ above the maximum, by the direct sum rule followed by
addition at each point. Group the expansion of $(U+V)^{\otimes n}$
according to the number of occurrences of $U$. This yields
\[
 nP_v(U+V)\le b\log(n+1)+
 \max_{0\le j\le n}\left(jP_v(U)+(n-j)P_v(V)+b\log\tbinom nj\right).
\]
The binomial theorem and $n\to\infty$ give the triangle inequality
for $e^{P_v/b}$, and hence
\begin{equation}\label{f:holder}
 |e^{P_v(U)/b}-e^{P_v(V)/b}|\le e^{C_S/b}F_v(U-V)^{\theta/b}.
\end{equation}
In taking the joint limit, we record the embedding on the whole
algebraic closure, by its compatible restrictions to the fields
in the exhaustion. Conditional distributions exist on these
standard Borel spaces. All rules on the countable algebraic data
hold on a single set of full measure, hence conditionally with
probability one for almost every such embedding $\sigma$.
For a finite place, $\sigma(\gbar)$ is dense in $\C_p$ by the
polynomial approximation in \Cref{g:limits}. Thus \eqref{f:holder}
extends a sample on this set to all $\C_p$ coefficients at once.
The same works over $\C$ at infinity. This is the extension used
for auxiliary scores and generic phases with arbitrarily many
distinct residues. When we prescribe a finite embedding, we
integrate over its remaining extensions and the corresponding
functionals. On $K_v$ the resulting restriction agrees with the
law obtained by first restricting to $K$ and then completing. Every support point is a limit
of stage support points by positivity of its neighborhoods.
The convergence is locally uniform on compact coefficient sets
for the exponentials, and for $P_v$ off zero. At infinity this
preserves plurisubharmonicity, also at zero by the upper bound
and the value $-\infty$. Stationarity passes on finite lists.

For a $K$-linear operation $J$ form the tensor $T_J$ by feeding
each input leg the identity tensor with a dual extra leg at the
same point. Its geometric value equals the uniform increase.
The identity inputs have geometric value zero, and conversely
tensoring by $T_J$ and contracting at each input point implements
$J$ with any extra legs. Thus the finite-stage bound uses
$H_m(T_J)$ exactly. Since the operator norm is unchanged under
extension of the completion, the support limit and \eqref{f:holder}
give the claimed bound for all finite extra legs. For the mean in
\eqref{f:adelic}, retain the infinite places and any finite set
containing the places with $F_v(T)>1$. Omitted terms are nonpositive.
Pass the finite sum to the limit and then exhaust the places.
The sums decrease and remain nonnegative. Parameters beyond the
countable list can be supplied by
$P'_{v,c\theta}(T;x)=cP_{v,\theta}(T;x/c)$ by homogeneity of $H$.
All fixed fields have therefore been treated in one exhaustion.

Finally $W(\{x,y\})=\|x-y\|$ by the one-dimensional Gaussian
integral. For $S$ of positive diameter the function
$\exp(H/W(S))$ on tensors placed on $S$ is a restriction-monotone
semiring homomorphism preserving zero and one. The direct sum
rule gives additivity and a nonzero tensor at a single point has
value zero for $H$ by mutual restriction with the unit. Hence
$H/\log 2$ is an ordinary spectral system on the entire plane in
the convention of \cite[\S\S3--4]{ATG}. Apply
\cite[Theorem~A.1]{ATG} and convert back to natural logarithms to
obtain \eqref{f:cut}. Equivalently, every stage has the same cut
ranks by the minor criterion, and the movement bound allows
coincident and arbitrary real positions. This works simultaneously
for all finite formats and primes. For a scored tensor over a fixed
field, every unweighted sector in every tensor power is over that
field. Its geometric value is the restriction of this very $H$.
Thus the sector supremum and the subsequent hub limit in
\cite[\S B7]{Adelic} agree with the ones used here, in that order.
\end{proof}

\section{Lengths, restrictions and shared inputs}\label{sec:length}

We isolate the algebra that will be used after taking metric limits.
The model for the reader is the lattice of subspaces of a vector
space with dimension as length. In the application a wire is a
sequence of finite abelian groups and its objects are certain
points of a metric space. A homomorphism between the groups need
not carry one such object into another. We keep track of precisely
when this is known.

\subsection{The rules and their consequences}

We use the following terminology, with the geometric construction
and verification in \Cref{h:grading}. On a wire $M$ we have a bounded
modular lattice of objects with strictly increasing length $|X|$
and
\[
        |X\wedge Y|+|X\vee Y|=|X|+|Y|.
\]
The lower and upper objects are called cold and hot. Their lengths
are zero and the capacity $L_M$, respectively. In the normalization
of the final argument $L_M=\lim\log\#M_k/\log k$ on the selected
sequence. All restrictions and maps refer to the indicated groups
at each scale. An \emph{arrow} $f:X\to Y$ is a group homomorphism
satisfying the order condition on objects. For the identity this
means $X\le Y$. Arrows compose and can be added or subtracted with
the same source and target. All maps from the cold object and to
the hot object are arrows. Products add lengths, with the usual
projection and pairing properties. Isomorphisms of wires transport
objects isometrically with inverse transport along the inverse map.

The image $f_!X$ is characterized by $f_!X\le Y$ precisely when
$f:X\to Y$ is an arrow. The restriction $X|_S$ to a subgroup is
characterized by the inclusion arrow and the factorization of every
arrow to $X$ with range in $S$. Restrictions compose. Write
$|X|_S$ for the length of
$X|_S$, and use
\begin{equation}\label{f:kernel}
           |f_!X|_S=|X|_{f^{-1}S}-|X|_{\ker f}.
\end{equation}
In particular $|X|=|X|_{\ker f}+|f_!X|$.
Objects on the trivial group have zero length. A zero map therefore
has cold image. Projections of products have full image by the zero
sections. Restrictions to product subgroups commute with products
by the pairing property.

We detail the image laws. For $Z=(gf)_!X$, restrict
$f_!X\times Z$ to the graph of $g$. Its first projection has image
$f_!X$, since $(f,gf)$ factors through this restriction. First
projection is an isomorphism on the graph wire. Transport back
and project to $Z$ to get $g:f_!X\to Z$. The reverse inclusion
follows by composition. This proves $(gf)_!X=g_!f_!X$.
The sum or difference of maps on \emph{independent} inputs has
image $f_!X\vee g_!Y$, by testing on the two zero sections in one
direction and adding the two arrows in the other. Thus images
preserve joins. A map into a product has image length at most the
sum of its component image lengths. Also
\[
       (f_!X)|_S=(f|_{f^{-1}S})_!(X|_{f^{-1}S})
\]
with codomain restricted to $S$. The right side is contained in the
left and has the same length by \eqref{f:kernel}.

Two consequences will be useful. For the matching of outputs
$L=(X\times Y)|_{f(x)+g(y)=0}$ and $B=(\mathrm{pr}_1)_!L$,
\begin{align}
 |L|&=|X|+|Y|-|f_!X\vee g_!Y|,\label{f:match}\\
 |X|-|B|&=|f_!X\vee g_!Y|-|g_!Y|,\qquad f_!B\le g_!Y.\nonumber
\end{align}
Indeed the kernel on projection is $Y|_{\ker g}$ and the two
outputs agree up to sign. For a filtration
$M=M_0\supset\cdots\supset M_s=0$, put
$X_j=(M_{j-1}\to M_{j-1}/M_j)_!(X|_{M_{j-1}})$.
For a filtered map $e$ with induced maps $e_j$,
\begin{equation}\label{f:filtered}
        |X|=\sum_j|X_j|,\qquad \sum_j|(e_j)_!X_j|\le |e_!X|.
\end{equation}
The first equality telescopes by \eqref{f:kernel}. For the second,
restriction followed by projection into the graded target gives
$(e_j)_!X_j\le(e_!X)_j$.

\subsection{Testing the kernel once}\label{f:testonce}

A table is an object $D$ on an input wire and $s$ output wires.
A fixed object $O$ on one output wire represents a free output at
zero input. For a family $D_j$ with input objects $U_j$ and $s_j$
outputs suppose that the input projection to $U_j$ and zero-input
inclusion of $O^{s_j}$ are arrows, and
\[
                      |D_j|=|U_j|+s_j|O|.
\]
Form a single-output table $D_*$ with a distinct complete copy
of the input wire for each $(j,a)$, $1\le a\le s_j$. Suppose
that $D_j\to D_*$ taking $(x,y)$ to $(\iota_{j,a}x,y_a)$ is an
arrow, where $\iota_{j,a}$ fills just this copy. If
$D_*|_{x_*=0}\le O$, then
\begin{equation}\label{f:full}
          D_j|_{x=0}=O^{s_j},\qquad (\mathrm{pr}_x)_!D_j=U_j .
\end{equation}
In fact each coordinate of the left kernel maps to $O$. Pair these
arrows and use the reverse inclusion. Now \eqref{f:kernel} and
strictness give fullness. We will prove the hypothesis on $D_*$
using a single isometry in \Cref{f:receiver}.

Denote the output image of $D$ by $J_D$. For $s$ outputs containing
$O^s$ put $\rho_s(J)=|J|-s|O|$ and $\rho=\rho_1$. The relative
rank of either projection of a pair is at most $\rho_2$ of the pair,
since its kernel contains $O$. Under \eqref{f:full} a row projection
to a table on the same inputs, if an arrow, is onto whenever it
selects the indicated output slots. Indeed its image projects onto
the full input and contains the entire zero-input kernel, so has
the required length. Likewise for horizontal concatenation with
independent inputs and common outputs, individual embeddings and
the arrow adding outputs from the product imply that the output
image is the join. For the latter arrow its image has full input
projection and contains the zero-input kernel.

\begin{lemma}[Addition at a common input]\label{f:shared}
Let three one-output tables $D_1,D_2,D_3$ and a two-output table
$E$ satisfy \eqref{f:full} with the same input object $U$.
Suppose the two row projections of $E$ to $D_1,D_2$ and the map
$(x,y_1,y_2)\mapsto(x,y_1+y_2)$ to $D_3$ are arrows. Then
\[
 E=(D_1\times D_2)|_{x_1=x_2},\qquad J_{D_3}\le J_{D_1}\vee J_{D_2},
\]
using the natural identification of wires.
\end{lemma}
\begin{proof}
The projections give inclusion in the matched object. Input
difference on the product has image $U$, so the matched object has
length $|U|+2|O|=|E|$. This proves equality. At zero input the
kernel of the addition map is the restriction of $O^2$ to the
antidiagonal and has length $|O|$ by \eqref{f:match}. Thus the map
onto $D_3$ has full image by length, and taking outputs proves the
second assertion.
\end{proof}

In particular the only addition arrow required initially is from
the table already having one input. The restriction identifying
two inputs can be formed later in the receiving space.

\section{One sample for the two template geometries}\label{h:sec-templates}

The auxiliary prime has to survive an arithmetic selection. In particular
we cannot prescribe a single radix in advance. There is a second constraint.
The local functionals will have passed tests involving arithmetic data,
and the construction of the Hodge filtration has to work for those very
functionals. We give a version of the template comparison in
\cite[Theorem~B.13]{Adelic} and \cite[Proposition~7.3]{Padic}
in which the exceptional events are specified before choosing even a
subsequence of block lengths. We will need all bounded rates on the
selected sequence, including rates chosen after selection.

\subsection{Conventions for presentations}

Fix $k>1$ and a prime $\ell\ge5$, $\ell\ne p$. Throughout this part use
the exhaustion and the geometric functional $H$ of \Cref{sec:prices}.
It suffices to start the exhaustion above
$\Q(i,\sqrt2,\sqrt\ell,\zeta_\ell)$. We write $L$ for a radix. We use
$L=\ell$ at both places and also $L=2$ at infinity.
All logarithms in the metric calculations are natural. Set
\[
 r=\log k,\qquad R_*=k\sqrt r,\qquad
 \lambda=(n_* B)^{-1/2},\qquad
 \theta_\infty=\lambda,\quad \theta_p=k^a\lambda .
\]
Here $n_*$ is a power of two, $a>0$, and $B$ is the block length.
The cloud point of temperature $t$ is $(0,\lambda t)$ at \emph{both}
places. We start at $n_*=1$. We describe below the passage to independent
copies with scaled metric.

For a generator with $D$ independent rows at the hub $(h,0)$ and
remaining legs at cloud points put
\[
 v(U)=\lim_{h\to\infty}\big(P_{v,\theta_v}(U)
                -(h+\gamma_v)\log D\big),\qquad
 \gamma_\infty=\lambda/2,\quad \gamma_p=0 .
\]
The letter $v$ in $v(U)$ denotes normalized log volume. We take the
hub limit at fixed $B$. The temperature sets have bounded cardinality
and bounded temperatures, with bounds allowed to depend on the fixed
calculation, and $\log D=O(B)$. Write $Q_D(t)$ for the identity wire
from temperature $t$ to the hub, $O_D=Q_D(0)$. We often suppress $D$.

A presentation takes variables in a direct sum of generators, with
summand tags at the cloud points, imposes independent equations
$Ex=0$ and outputs $Sx$ surjectively on this kernel. Its volume is
$(f(E,S)-f(E))/D$, where $D$ is the output dimension, $(E,S)$ stacks
the rows, and $f$ is the row count times the volume of the generator
after applying the indicated rows. We use the bounds of
\cite[\S7.2]{Padic} on the number of summands and the total dimension
(polynomial in $B$ and $O(D)$, respectively). Small presentations start
with products of ordinary wires. Joins add the outputs on independent
variables, and meets equate them. A shift $[s]$ multiplies an output by
a scalar of scaled log absolute value $s$, rounded to within $o(B^{-1})$
at the finite place. Define
\begin{align}
 F^B_{AC}(s)&=v(A\vee C[-s])-v(A),\quad
 F_{AC}(s)=\lim_B F^B_{AC}(s),\label{h:call}\\
 d_{\rm raw}(A,C)^2&=2\int_0^\infty
                   (F_{AC}(s)+F_{CA}(s))\,ds.\label{h:metric}
\end{align}
A limit in $B$ without further qualification is along the chosen
nonprincipal ultrafilter. The relative law is specified by
$F_{AC}(s)=\mathbb E(\xi_{AC}-s)_+$ and
$\xi_{CA}\stackrel{\rm law}= -\xi_{AC}$.
We use \cite[Proposition~7.2]{Padic} and
\cite[Propositions~B.4 and B.11, Theorems~B.7 and B.12]{Adelic}.
The component of the origin consists of points whose volume difference
and two increments relative to $O$ are finite, the increments being
integrable on the positive axis and tending to zero there. Its metric
completion is $\mathrm{CAT}(0)$. The small completion is closed convex
and has an affine Hilbert-valued center. Tensoring with one fixed
generator preserves both increments. Products of small points of
center zero embed the Euclidean metric product isometrically.
In general the cross term in the squared product distance is twice
the inner product of the differences of centers. The reference point
has center zero.

\subsection{The tests and what they imply}

Let $D=L^{m_B}$, $m_B=O(B)$, and use the alphabet $\mathcal D=\F_D$
if $m_B>0$. For $b\le t$ let $R_D(b,t)$ be a shared label between
the hub and finitely many taps in $[b,t]$, including the endpoints,
with score $-\lambda(t-b)\log D/2$. At the diagonal take $Q_D(t)$.
For $t<b$ apply the normalized character matrix
\[
  M_{zx}=D^{-1/2}\chi_z(x),\qquad
  \chi_z(x)=\zeta_L^{\operatorname{Tr}_{\mathcal D/\F_L}(zx)}
\]
to the hub of $R_D(t,b)$. The one-letter alphabet gives the origin.
On $j$ equal registers choose bases $f_i,g_i$ of linear forms on
$\mathcal D^j$ and levels $t_i,b_i$. Take a basis adapted to both
\[
   \langle f_i:t_i\ge s\rangle,\qquad
   \langle g_i:b_i\le s\rangle\qquad(s\in\R).
\]
Such a basis results by splitting the first filtration on successive
quotients in bases adapted to the second and lifting in the indicated
subspaces of the second. Use the coordinates of the adapted forms
on the label tuple and put the corresponding template on each
coordinate, with its two inherited levels.

\begin{theorem}[Template geometry]\label{h:templates}
Under the tests of \Cref{h:tests} the following statements hold
at each indicated place. The rate is $c=\lim_B\log D/(n_*B)$.
\begin{enumerate}
\item Templates are independent of intermediate taps. After adjoining
an origin of equal dimension they belong to the centered small space.
The relative law of $Q_D(t),Q_D(t')$ is $N(0,c(t-t')^2)$.
\item The product just described depends only on the two flags with
their levels. For two lists $P,P'$ of levels on the same pair of
bases the squared raw distance is
\begin{equation}\label{h:flat}
 \frac c2\|P-P'\|_2^2=
 \frac c2\sum_{i=1}^j\big((t_i-t'_i)^2+(b_i-b'_i)^2\big).
\end{equation}
Both directed increments agree with those of the scored geometric
model defined below. The bases can vary with $B$, and bounded
temperature sequences use their limiting levels.
\item A label shared on $[b,t]$ can control any permutation on
another label shared on a subinterval, or a local linear isometry
on a wire at any temperature in the interval. This means that
the controlled operation at the hub fixes the product. The sizes
of the two registers may differ.
\end{enumerate}
\end{theorem}

In stating the tests we need the cold volume. For a scored tensor
$U$ take the projections of $U^{\otimes d}$ onto prescribed total
scores on each leg, writing $U_{d,\alpha}$ for the corresponding
unweighted tensor and $s_{d,\alpha}$ for the total score. Put
\[
 H^*(U)=\sup_{d,\alpha}
       \frac{H(U_{d,\alpha})+s_{d,\alpha}}d .
\]
Use $H^*$ and hub subtraction $h\log D$ to define cold volumes
and hence $F^{B,0}$ as in \eqref{h:call}. Keep the same rounded
scores on both sides. The cold model is deterministic.

\begin{proposition}[Tests before selection]\label{h:tests}
At $n_*=1$ there is a countable family of measurable tests on single
marginals. Each fixed test has failure probability tending to zero
in the ordinary limit $B\to\infty$. This holds for a common complex
marginal and any finite collection of requests with finite-place
parameters $k^a B^{-1/2}$, allowing densities with respect to the
standard marginals bounded independently of $B$ for each fixed $k$
and request. On any increasing sequence of block lengths on which
the local rules hold and each test eventually passes,
\Cref{h:templates} holds for \emph{every} nonprincipal ultrafilter
on that sequence, for all bounded rates.
\end{proposition}

Here is the family. For rational $c'>0$ set
$m_B=\lfloor c' B/\log L\rfloor$. Use any fixed $j$, two bases
defined over $\F_L$, two rational level lists on this pair, and
adapted bases over $\F_L$. Use only endpoint taps. Test in either
direction, for rational $s\ge0$ and integer $d\ge1$,
\begin{equation}\label{h:test}
       |F^B_{AC}(s)-F^{B,0}_{AC}(s)|<1/d .
\end{equation}
Take a trivial test when $m_B=0$. Field models, characters, rounding
and label enumerations are fixed once. These comparisons are measurable
by the evaluation and limit definitions of the volumes.
We prove the two statements together. First we bound every local
increment above by its cold counterpart. We then show that no loss
is possible in the limiting distribution. The last step recovers
all rates and varying bases from the stated tests on the actual sample.

\subsection{Cold apartments and one-sided comparison}

At fixed $B$, the cold calculation uses precisely the restriction of
$H$ from \Cref{sec:prices}. Indeed, with an auxiliary complex parameter
$e\downarrow0$ and the placements unchanged, the proof of
\cite[Proposition~7.3, cold model]{Padic} gives
\[
 H^*(U)-eC(U)\le\mathbb E_\infty P_{\infty,e}(U(e)),\qquad
 P_{\infty,e}(U(e))\le H^*(U)+eC(U).
\]
Here $U(e)$ uses multipliers $\exp(s/e)$ and $C(U)$ is the maximum
over archimedean embeddings of the positive log coefficient norm,
plus the weighted sum of these positive parts over the other places
for the unweighted tensor. In particular $C(U)$ is independent of
the scores and hub position. The inequalities follow by applying
the product bound to each sector and the local upper bound to all
sectors. There are polynomially many sector totals in a power of
a fixed format. After hub subtraction the extra error is at most
$e\log D/2$, by monotonicity and the lower bound obtained by
collapse at fixed $B$. Thus any finite list of the cold values is
realized in probability in this auxiliary limit, also on a fixed
positive-mass embedding cylinder. This permits the cold calculus
of \cite[\S B7 and Lemma~B.14]{Adelic}, including the Gaussian wire
law for arbitrary dimension. It uses no assertion that a sampled
local functional equals $H$.

We detail the change in \cite[Lemma~B.15]{Adelic}, following
\cite[Appendix~A.1]{Padic}. Write $x\in\mathcal D^j$ for the hub
label. Give each form an independent mask. For $M_0$ larger than all
absolute temperatures use the pairs
\[
 \begin{array}{c|cc}
 &\text{first tap}&\text{second tap}\\ \hline
 f_i&u_i\text{ at }M_0&u_i+f_i(x)\text{ at }t_i\\
 g_i&v_i\text{ at }-M_0&v_i+g_i(x)\text{ at }b_i .
 \end{array}
\]
If the side of a cut away from the hub meets $a$ pairs, $z$ pairs
straddle it and the complete forms on that side have rank $w$,
the projection sizes are $D^{a+w}$ and $D^{3j+z-a}$. Indeed every
pair met supplies one free mask, with just the indicated differences
or the hub label as additional data. Dividing their product by
the code size $D^{3j}$ gives cut rank $D^{z+w}$ by the coset
decomposition of the indicator matrix. In the projection of the
cloud interval only one extreme belongs to the side away from
the hub, so the complete forms on that side are independent.
After subtracting the collapsed cut integral, let $h\to\infty$.
The two sides for the hub are equiprobable, independently of the
vertical Gaussian, and the projected span is bounded by
$2\lambda M_0|G_y|$. In units $\log D$ the averaged difference is
$z+(2j-z)/2-j/2$. Integrating, using the Gaussian cut formula of
\Cref{sec:prices} and $\sqrt{\pi/2}\,\mathbb E|G_y|=1$, gives volume
\begin{equation}\label{h:mask}
   \lambda\log D\left(2M_0j+\frac{\sum b_i-\sum t_i}{2}\right).
\end{equation}

For the lattice identity use opposite characters on a mask pair.
Orthogonality gives
$D^{-1}\sum_u\chi_{-z}(u)\chi_{z'}(u+f(x))
 =\mathbf{1}_{z=z'}\chi_z(f(x))$.
In adapted coordinates with $t\ge b$, supply the template with
independent shared frequencies on $[t,M_0]$ and $[-M_0,b]$ and
evaluate the two phases at $t,b$. For $t<b$ the transformed
template supplies a frequency $y$ throughout $[t,b]$. Supply
$i$ on $[t,M_0]$ and $j'$ on $[-M_0,t]$, impose $i+j'=y$ at $t$
and evaluate $j'=y-i$ at the other required taps up to $b$.
The added volumes in units $\lambda\log D$ are $2M_0+b-t$ and
$2M_0$, respectively. Adding $|t-b|/2$ gives the same affine
formula in either case. If $f=A h'$ in adapted forms $h'$, its
frequencies are obtained by $A^{-\mathsf T}$. The $i$th row uses
only adapted top levels at most $t_i$, with intervals containing
$[t_i,M_0]$. The bottom inequality is reversed. These are local
operations at the available taps.

Two limits enter this lattice calculation. Summing out an
intermediate tap costs at most $e\log\sqrt D$, which vanishes
as $e\downarrow0$ at fixed $B$. This gives inclusion with
unchanged volume. For each shared label confined to the cloud,
first subtract its volume at that $B$. Its switch with the scalar
origin is a direct sum on the cloud and has cold volume at most
$2\lambda M_0\log 2$. This bound vanishes in the subsequent
$B$ limit. Thus the normalized label agrees with the scalar
origin in the limiting lattice, and the agreement persists on
tensoring by a common generator. The construction now puts
the normalized mask below the template product with equal
volume, hence gives equality. This argument precedes any test
of finite distance or transfer to the sampled local functionals.

Use the exact real normalization scores for the masks. They
are affine by \eqref{h:mask}.
For joint convexity, refine the sectors in each tensor power by
the multiplicities of every basis vector at each leg. The value of
the supremum does not change. Projection gives one inequality, and
reassembling the sectors costs at most the log of their polynomial
count times the width by the sum rule. Apply this to high powers
of each original sector and divide by the power to remove the cost.
Each refined nonzero expression is affine in the scores and convex
in placement by \cite[Lemma~3.2]{ATG}, with the same tensor on the
whole parameter segment. For a switch use both lists of cloud legs,
with separate tags and trivial factors on the unused branch.
Thus $H^*$ is jointly convex. To restore rounding, suppose the
total score on either branch changes by at most $\delta_B$.
The same multiplicity refinement works before and after rounding.
Every refined sector in a $d$th power changes score by at most
$d\delta_B$, so $H^*$ changes by at most $\delta_B$ and each
increment by at most $2\delta_B$. For the fixed lists here
$\delta_B=o(B^{-1})$ suffices. Comparing with the pair $(A,A)$
at threshold zero and taking limits now gives
$F_{AE}(us)\le uF_{AC}(s)$ and $F_{EA}(us)\le uF_{CA}(s)$ at the
point $E$ a fraction $u$ along any parameter segment from $A$ to
$C$, in the cold limit. Integrating proves geodesic interpolation
whenever the endpoints are in the origin component. To see that
all endpoints occur, use four different projective lines on two
registers for the two bases. The levels pair in ascending order.
The hyperplane $t_1+t_2=b_1+b_2$ is the sum of the two wire
subspaces where the lists agree up to a permutation. Each point
of the hyperplane is a midpoint of points in these subspaces.
For given $(b,t)$ take the other levels
$(b_2,t_2)=(U+(t-b)/2,U-(t-b)/2)$ with $U$ sufficiently large positive or
negative. Undo the adapted permutation. On the second register
$M$ interchanges the endpoints, since $M^2$ negates the label
and simultaneous negation at all taps cancels that permutation.
At a tie the inverse transpose at the single tap cancels $M$.
The aligned midpoint therefore has second factor $Q(U)$, and
another midpoint puts $O$ there. Cancellation of $O$ proves finite
distance. A bounded alphabet can instead be collapsed directly,
since moving its taps and removing the scores then costs $o(1)$.
This includes the binary exception to the four-line construction.

For two generators $A,C$ already in the origin component, the
directed triangle inequality through $A\otimes O$ gives
\[
 F_{A\otimes C,\,O\otimes O}(s)
 \le F_{CO}(s/2)+F_{AO}(s/2),
\]
by cancellation of the common generator in each comparison.
In the other direction the upper bound is
$F_{OA}(s/2)+F_{OC}(s/2)$. The bounds are finite, integrable
on the positive axis and vanish at infinity. The volume
differences add. Induction gives component membership for
all finite products, also after a common unitary relabeling
since it fixes the origin.

Here are details fixing the metric constant. Within an order chamber
one adapted basis works throughout. Single-coordinate speeds are
bounded independently of the other levels, by cancellation, simultaneous
temperature translation and the end exchange. Hence the distance
between two parallel parameter lines is convex and bounded on the
whole real axis, subdividing their joining segments into chambers.
It is constant. Midpoint comparison applied to a parallelogram and
then to its two diagonals gives the parallelogram identity, so the
squared metric is a single quadratic form. The wire law gives
squared speed $c$ on $Q_D(t)$. As
$Q_D(t)^{\otimes2}=Q_{D^2}(t)$, its squared distance from the
origin doubles on taking two copies. The cross term formula
of \cite[Theorem~B.12]{Adelic} then gives zero center. Thus in
an aligned apartment diagonal motions $db_i=dt_i$ are mutually
orthogonal. Interchanging the endpoints in just one
factor makes its antisymmetric motion orthogonal to the diagonal and
all other factors. In the four-line apartment the two adjacent orders
match one bottom first to one top and then to the other. Since the
quadratic form is the same in both chambers, the coefficient of
$db_i\,dt_i$ vanishes. Thus both squares have coefficient $c/2$.
Fixing all but two factors proves \eqref{h:flat} in general.
For varying levels tending to $P$, enclose them in a cube of radius
$\delta$ about $P$. Joint convexity bounds each cold increment
against $P$ by the sum of the corresponding nonnegative increments
at its finitely many vertices. After integration the bound is
$O_j(c\delta^2)$. This proves the assertion with varying temperatures.

We next use the actual local rules. Each branch has normalized volume
zero up to rounding, by the shared width
$h+\lambda|t-b|/2+o_h(1)$ and the isometry of $M$ (at $p$, both
matrices are integral because $L\ne p$). For a switch of total
register dimension $D_0$, separate its $d$th power by the number of
uses of the second branch. Each unweighted sector has norm at most
one at $p$ and Frobenius norm at most $(2D_0)^{d/2}$ at infinity,
by the disjoint tags and the orthonormal rows in each branch.
Using the local upper bound on the sectors and adding the $d+1$
sectors costs $O_{B,h}(\log(d+1))$ before division by $d$.
The term $(\lambda/2)\log D_0$ at infinity cancels in hub
subtraction. Thus for either direction
\begin{equation}\label{h:dominate}
 0\le F^B_{AC}(s)\le F^{B,0}_{AC}(s)+
             \mathbf{1}_{v\mid\infty}(\lambda/2)\log 2+o_B(1).
\end{equation}
Projection gives the lower bound. In particular every legal sample
gives a contraction in the limit, preserving all cold point identities
and membership in the origin component.

\subsection{Removing the loss in distribution}

Work first with the standard marginal, fixing any ultrafilter.
Call a switch balanced if its branches are ordinary wire products
on the same multiset of temperatures with arbitrary label
permutations at the hub. We claim that for either direction and
each threshold
\begin{equation}\label{h:balance}
 0\le F^0(s)-\lim_B\mathbb E F^B(s)
       \ \ll_{k,a}\ \sqrt{\lim_B(\log D_0)/B}.
\end{equation}
Here $F^0=\lim_B F^{B,0}$. Only the constant in this display
depends on the ratio of the two parameters. This is the balanced
switch argument of \cite[Lemma~B.16]{Adelic} and
\cite[Lemma~7.1 and proof of Proposition~7.3]{Padic}. We spell out
its use with the common $H$.

The formats agree, so we may use a single binary tag to select the
branch. Adding a shared binary tag on the cloud and contracting it
at the existing tag produces all the other tags. Conversely they
can be summed out. The cost is $O_j(\lambda)$ at fixed levels
and fixed $k,a$, disappearing before varying $j$. Fix $B$ and
$g>0$. Choose a $d$th power sector within $o_h(1)$ per copy of
the cold supremum at $h+2g$. It is that close at $h$ as well,
since movement costs at most $2g\log D_0$ per copy and the cold
volume after hub subtraction converges. In the bridge inequality
move the data legs and the hub apart by $g$ on each side, keeping
the tag fixed. The product dimension on either side is $D_0^d$
by zero padding. The displaced configuration after translation
differs from that at $h+2g$ just by the tag motion, so the
movement deficit per copy is at most $g\log2+o_h(1)$.

Use $\Sigma=\{\infty,2\}$ at infinity and
$\Sigma=\{\infty,2,p\}$ at $p$, with repetitions omitted.
In each application all places in the inequality have the
\emph{same} parameter $\theta=\theta_v$ of the target place.
The unweighted sector is integral everywhere finite, and has
squared Frobenius norm at most $(2D_0)^d$. Hence the positive
bridge term $(\theta/2)\log D_0$ per copy cancels either against
hub subtraction at infinity or against the upper bound for the
archimedean contribution when retaining $p$, with a loss at most
$(\theta/2)\log2$ in the latter case. Restore the score by
projection. The resulting bound for the gap, after taking the
hub limit, is
\[
 O\big(g+\theta^2\log D_0/g+\theta\big)+o_B(1).
\]
Passage through expectation follows from monotonicity and the
fixed-$B$ collapse bound. Taking $g=\theta\sqrt{\log D_0}$ proves
\eqref{h:balance} when $D_0>1$. The one-letter case is trivial.

Consider a countable collection of increments in both directions
at rational thresholds, including the tests, the following paths
with rational data, and their balanced comparisons. Their laws
have a joint weak limit along the ultrafilter in the countable
product of compactified real lines. Each support point is realized
along this very ultrafilter. Indeed take the largest $m\le B$ for
which the first $m$ coordinates can simultaneously be approximated
within $1/m$ in a compactifying metric by a legal sample. Every
fixed such neighborhood has positive mass on an ultrafilter-large
set, so $m$ tends to infinity. By \eqref{h:dominate} every coordinate
is uniformly bounded on a large set and expectations pass to this
law. Thus we may use the deterministic geometry at each support
point, and extend increments by continuity in the threshold.
The distribution is stationary under vertical translation of the
temperatures. Moving the hub vertically by $y$ has zero effect
after subtraction, by comparison in both directions with a hub
further away by $R$ and $\sqrt{R^2+y^2}-R\to0$ at fixed $B$.

Fix a rational positive rate, $\gamma>0$ and $b_*$. Use $j$ tops
on the coordinate forms and the following bottoms
\[
 (t_1,\ldots,t_j)=(\gamma,2\gamma,\ldots,(j-1)\gamma,t),\quad
 b_i=b_*+(i-1)\gamma,\quad
 g_i=\sum_{m=1}^j\alpha_m^{i-1}x_m ,
 \qquad 0\le t\le j\gamma .
\]
For each fixed $j$ take distinct $\alpha_m\in\mathcal D$ at large
$B$. Every initial $i$ rows are independent on every $i$ columns.
Thus in every strict chamber the two flags are opposite and levels
pair by increasing rank. At the two ends changing all tops to the
paired bottoms costs $O(\sqrt j)$ by contraction and leaves a
balanced pair. The directed increments are Lipschitz in the endpoints
by the directed triangle inequality and \eqref{h:metric}. Therefore
the mean loss of each increment on the whole segment is $O(\sqrt j)$,
uniformly in the threshold.

This bound cannot be integrated over an infinite interval. For
the two cold increments instead use $F^0_\pm(js)/j\le G_\pm(s)$,
where $G_\pm$ are the increments of the first step, from
$R(b_*,0)$ to $R(b_*,\gamma)$ and back. This follows by the directed
triangle inequality with equal thresholds, cancellation of common
factors, and translation. The sum of the $G_\pm$ has integral
$c\gamma^2/4$. The scaled mean loss is thus bounded by the minimum
of this integrable majorant and $O(j^{-1/2})$. It follows that
$\mathbb E d_{\rm raw}^2/j^2\to c\gamma^2/2$, and hence the mean
loss in distance is $o(j)$ by contraction. The sum of the losses
on any disjoint subintervals is bounded by the whole loss.

Each step, after cancellation and translation, has the same law
independently of $j$, hence zero loss almost surely. At a tie
$t=m\gamma$ split the coarsened top flag jointly with the bottom
flag. Only a plane changes. Its two top refinements and its bottom
line are distinct by opposition on both sides. They can be sent
by a common change of coordinates to $x_1,x_2,x_1+x_2$.
The bottom levels differ by $\gamma$. On the open windows
$((m-1)\gamma,(m+1)\gamma)$ with $m$ odd, the other factors are
fixed, and these windows have disjoint interiors. Translating
and dividing the loss by their number proves zero loss on every
fixed rational subinterval of the corresponding crossing. Varying
$b_*,\gamma$ and the common translation gives arbitrary rational
tie levels and bottom pairs, with window radius their spacing.
Fourier exchange gives the bottom tests since
$M^{\otimes j}\Pi_A=\Pi_{A^{-\mathsf T}}M^{\otimes j}$ for a
label change $A$. No independence of the repetitions has been used.

\subsection{Extending the tests on the selected sequence}

We give the deterministic extension argument both for the limiting
law above and for a sequence satisfying \eqref{h:test}. For the
latter, equality of increments first extends from rational thresholds
to real thresholds by the Lipschitz bound, giving the coordinate
and crossing tests just derived. First treat only a single coordinate
or the three specified lines. Using any additive basis on the hub and
its trace-dual on the cloud, the character matrix factors over digits.
The cloud relabeling is absorbed simultaneously at all taps. This
works in characteristic two as well. The forms over the prime field
respect this splitting.

If the actual rate is $c>0$, split off $\lfloor c' B/\log L\rfloor$
digits for rational $0<c'<c$. On the main factor one knows the
distance, and on the remainder one has contraction. Cancellation
of a fixed generator and the triangle inequality give the lower bound
\[
 \big(\sqrt{c'/2}-\sqrt{(c-c')/2}\big)\|P-P'\|_2 .
\]
Let $c'\uparrow c$ and extend to real parameters by contraction.
For rate zero contraction suffices. For the preceding distribution
argument at a fixed rational rate, this digit extension can simply be
omitted.

All aligned coordinate lines are now isometric. Thus the aligned
apartment is isometric by \cite[Lemma~B.8]{Adelic}, as is a closed
order chamber by using a fixed adapted basis there. For a single
top wall, take a ball of radius $3\rho$ about a generic point of
the wall avoiding every other wall, with $3\sqrt2\rho$ smaller
than all bottom gaps in the ball. A splitting for the coarsened
top flag and the bottom flag leaves the other summands fixed
when the tied plane is refined. The bottom flag splits by these
summands, even for nonconsecutive levels on the plane. When the
bottom line coincides with either refinement one aligned basis
works. Otherwise reduce the three lines to the preceding test
by a hub permutation, separately at each $B$. The finite relative
positions may always be fixed along the ultrafilter.

For $x,y$ in the ball of radius $\rho$ on opposite sides of the
wall $t_1=t_2$, change just $t_2(y)$ to $2t_1(y)-t_2(y)$ to
obtain $y'$. Its distance from the center is at most $\sqrt6\rho$.
The segment $[y,y']$ is isometric by the plane test. Its midpoint
and $x$ are in one closed chamber. Squared-distance comparison
against $x$ at this midpoint, with contraction on both end distances,
forces equality for both. A bottom wall is treated by exchange.
Generic segments avoiding intersections of walls now map to local
geodesics and hence to geodesics. Continuity gives all segments.
The varying-level assertion follows from cold contraction. Equality
of the integrals in \eqref{h:metric} and domination in both directions
imply equality of the two continuous increments everywhere.

In particular in the limiting law every fixed test coordinate equals
its cold value almost surely. The argument applied along an arbitrary
nonprincipal ultrafilter, so the failure probabilities in
\eqref{h:test} tend to zero ordinarily. Otherwise an ultrafilter
containing a bad subsequence would contradict this point mass limit.
The density bounds preserve convergence for each fixed test. On a
selected sequence we have just proved the assertion deterministically,
using no further sampling.

Finally repeat the four-line midpoint argument in the local space.
The initial wires are small and the output isometries preserve
smallness. Closed convexity gives $R(b,t)\otimes O$ in the small
completion. The squared distance from the origin doubles on taking
two copies, by \eqref{h:flat}. The center cross term thus vanishes.
To implement control, insert a tap of the controlling label at
each target tap and apply there the compensating permutation, or
the inverse transpose of the prescribed local isometry for a wire.
The same argument covers a one-letter register and mixed alphabets
at infinity. This proves \Cref{h:templates,h:tests} at the base
level. At level $n_*$ push the given functional forward by
$P'(U;x)=n_*^{-1/2}P(U;\sqrt{n_*}x)$, on the entire placement.
By homogeneity the parameters and all physical scores scale by
$n_*^{-1/2}$. For each fixed $n_*$, $O(n_*B)=O(B)$, so the base
case gives precisely the stated normalization.

\section{Registers, restrictions and finite representatives}\label{h:sec-registers}

We give a concrete realization of the length calculus of
\Cref{sec:length} and record how to return to finite presentations.
We will use two normalizations. At fixed $k$ the squared distance
is $2d_{\rm raw}^2/k^2$. In macroscopic units we divide this by
$r=\log k$. Energies always scale as squared distances. The
temperature variable in this section has already been divided by
$k$, so that $X[a,b]$ denotes $R_{|X|^B}(ka,kb)$ at the base level.
We distinguish central translation in temperature from a scalar
shift $[s]$ of a presentation.

\subsection{The stabilized spaces}\label{h:registers}

For each finite abelian $\ell$-group $X$ take a register on $X^B$
with permutations acting entrywise. At infinity use the complex
interpolation of \cite[Propositions~C.3--C.4 and Theorem~C.5]{Adelic}.
We write $W$ for its disk extension of continuous boundary data.
It commutes with tensor products and holomorphic pullback and
satisfies subharmonic comparison of distances. On surfaces with
fixed holes we use the energy $J$ of constant boundary values in
\cite[Definition~C.1 and \S C6]{Adelic}. We recall three features
needed to identify the space on which we apply these results.

\begin{enumerate}
\item Start with the small completion, enlarged by all polynomial
dimension origin registers as in \cite[\S C2]{Adelic}. For each
finite further list $E$ of origins of dimensions $\ell^{b_B}$,
$b_B=O(B)$, regard $E$ as part of the main list during this
enlargement. Take center zero and fixed points of finite
permutations of like polynomial auxiliary registers. Complete
the directed union as $E$ increases, and take fixed points
under finite permutations of like further origins. There are
infinitely many registers of each required type. At infinity
binary factors when needed have their own origins. The same metric
construction suffices at $p$.
\item Use the pointed limit $M\to\infty$ based on $X[-M,0]$.
The line $c_t=X(t)$ represented by $X[-M,t]$ has squared speed
$L_X=\log|X|$ in the fixed-scale units. Its parallel set is denoted
by $P_X$. We also use products with constant auxiliary factors.
\item Double whole states and complete the directed union, dividing
squared distance and energy at level $n=2^j$ by $n$. Allow
spectators, namely infinitely many auxiliary copies in specified
base states of each required type and at every birth level.
A spectator born at level $2^b$ has $2^{j-b}$ copies at level
$2^j$ for $j\ge b$. Hence the anchor line on this one spectator
has squared speed $2^{-b}L_X$, with $L_X$ as on the original
register. Complete over finite sets of spectators and
retain the points fixed under all finite permutations of like
spectators of the same birth level. We call these points supported
on the original registers. We continue to write $P_X$ for the
parallel set in the resulting space.
\end{enumerate}

Here and below the operations on targets in \cite[\S C6]{Adelic}
apply to nonempty closed convex $W$-stable subspaces, completed
directed unions along $W$-isometric embeddings and pointed metric
ultralimits. We justify the hypotheses. The center extends over
origin enlargements by continuity and additivity. For a disk $u$
with centered boundary and a fixed small point $C$ of nonzero
center $c$, consider
\[
 d(u(z)\otimes C^{\otimes m},O)-d(C^{\otimes m},O).
\]
This function is subharmonic and converges uniformly to
$\langle\operatorname{cen}(u(z)),c\rangle/\|c\|$ by the cross term
formula, since
$d(C^{\otimes m},O)^2=m d(C,O)^2+m(m-1)\|c\|^2$.
The limit vanishes on the boundary. Taking $C$ to be an interior
value proves that the entire disk is centered. Origin enlargements
preserve disks by the product rule. Permutations are $W$-isometries
and preserve the center, as can also be checked by testing its
inner product against a point in disjoint slots. Their fixed sets
are closed convex and stable under disks by uniqueness.
The templates of \Cref{h:templates} are admitted since swapping a
required auxiliary origin with a fresh one fixes the corresponding
generator. Any supported point can be approximated avoiding any
finite list of slots by moving the finitely many slots of an
approximation. An injective reindexing is thus immaterial on fixed
points, since on each finite support it extends to a permutation.
We use disjoint indices in tensor products. To compare two such
choices restrict each of the four infinite ranges to mutually disjoint
infinite subranges by selecting indices in turn, and change one
placement at a time. This proves that the product is well defined.
In particular all the metric products after centering are isometric.

By \cite[\S C4]{Adelic} the parallel set is closed convex and stable
under $W$, its longitudinal coordinate is harmonic on disks, and
translation $x\mapsto x+s$ along the line intertwines $W$. In fact
the sum of the two opposite Busemann functions is nonnegative,
subharmonic on disks and zero exactly on the parallel set. The
sum is additive on products. For a constant anchor we use the
entire space with trivial translation. A limit supported on the
original list of points parallel on enlargements by finitely many
anchor spectators is again parallel. Indeed on either end denote by
$F_s^\pm$ the flow for time $s$ at anchor speed. On the enlarged
parallel sets $F_{2s}^- F_s^+=F_s^-$ and symmetrically with the
signs reversed. The discrepancy on the original state is at most
twice its approximation error, since the flows are contractions
and act separately on products. These identities join the two rays
into a line, as in \cite[\S D2]{Adelic}.

\paragraph{Splitting independent coordinates.}
We give details of the replica argument in
\cite[Lemma~7.4]{Padic} to specify how it interacts with a varying
list. A copy pair can be refolded into one by inserting its copy
index as replica bit $j$. At level $2^d$ with $d\ge j-1$, pair
the spectator slots $2i,2i+1$ at birth level $2^b$, padding with
their base states. Put them in output slot $i$ of the same birth
level and insert their parity as bit $\max(j,b+1)$ among positions
$b+1,\ldots,d+1$. This commutes with appending later bits and
divides squared distance by two. A permutation of output slots
lifts to a permutation of input pairs. Write $R_j$ for the operation.
Using even and odd slots in the two factors, a finite approximation
at level $2^d$ gives exactly itself upon refolding its double for
$j>d$. Thus $R_j(x\otimes x)\to x$. Likewise the diameter of
the orbit under permutations of whole replica blocks in positions
after $d$ tends uniformly to zero with $d$. Apply the same
permutation on the spectators of a finite approximation. Together
they permute identical blocks of the approximation, and acting on
this finite list of spectators alone fixes the limiting point by
approximation away from the slots.

On $AB$ permute just the $A$ blocks after a cutoff, first up to a
finite level and then through all later levels. Projection on each
finite fixed set is the barycenter of the orbit. The sets decrease
and contain the product base, so the projections converge by the
projection inequality. An invariant $x$ has the property that
swapping the two $A$'s in $x\otimes x$ fixes the product. Indeed
after refolding this is just flipping a late bit on $A$, which
fixes $x$. The displacement after refolding is at most
$2d(R_j(x\otimes x),x)$. Before refolding it is $\sqrt2$ times
as large, and still tends to zero. By the swap
test \cite[Lemma~D.1]{Adelic}, $x$ splits. That test uses only
product isometry and the contraction of orbit barycenters, so also
holds at $p$. Explicitly, average the second copy in disjoint fresh
pools of its two factors. Before swapping, the extra whole state
is at distance $O(m^{-1/2})$ from the base after averaging over $m$
placements. After swapping, the two retained coordinates belong to
disjoint factors, whose averages converge by projection on nested
fixed sets. The same proof bounds distance to products by the swap
displacement, also for a signed swap with an invariant fresh base.
Conversely the late-orbit diameter bound on each product shows
that increasing the cutoff gives projection onto all split products.
On $P_{AB}$ these products are exactly $P_A\times P_B$. This
projection commutes with separate label permutations and preserves
the longitudinal coordinate by comparison to both ends of the anchor.

We will also need tensorization when the permutations are
\emph{synchronized}. The closed convex image of a metric product
is invariant. Projecting a joint fixed point onto this image
again gives a fixed point by uniqueness. The projection inequality
therefore puts the closest fixed point to a product in the image.
Within the image the fixed set is the product of fixed sets, since
each marginal action is onto its own permutation group. Minimizing
squared distance now separates. The same holds after the two
projection limits. There is no requirement of surjectivity onto
the product of the permutation groups.

\subsection{Readings, controls and arrows}

For an equal-fiber coordinate $S$ on the uniform label set the
reading $r_S(t)$, $t\ge0$, is $c_t$ on that coordinate and $c_0$
on a complement. Changing the complement gives a controlled
permutation and leaves the point fixed by \Cref{h:templates}.
This includes the reading of a quotient using any set section.
For $x\in P_X$ put
\[
 h_x(S)=\lim_{t\to\infty}\frac{d(x,r_S(t))^2-t^2 L_S}{2t},
 \qquad \mathcal L(x)=-h_x(X),\qquad L_S=\log\# S .
\]
Here $\#S$ is the number of fibers. The same definition makes
sense for a general ray of squared speed $L_S$, with its own
origin, also off the parallel set. The estimates
\begin{align}
 0&\le\frac{d(x,r_S(t))^2-t^2L_S}{2t}-h_x(S)
                    \le\frac{d(x,c_0)^2}{2t},\label{h:finite}\\
 d(x+s,y)^2&=d(x,y)^2+2s(\mathcal L(x)-\mathcal L(y))+s^2L_X
 \quad(x,y\in P_X)\label{h:splitting}
\end{align}
follow from squared-distance comparison to a distant point on the
ray, and parallel splitting. For the lower bound use the triangle
inequality towards infinity and factor the difference of squares.
In particular $h_x(S)$ is $\sqrt{L_S}$-Lipschitz in $x$. An isometry
fixing the reading at positive integer times leaves the height
unchanged. With both base distances bounded by $D$ the discrepancy
is at most $D^2/(2t)+(\sqrt{L_S}+D/t)d(Tr_S(t),r_S(t))$ for an
isometry $T$, by \eqref{h:finite} at $x,Tx$.

At infinity we also use arbitrary statistics on a uniform alphabet
of $L$-power size for either of the chosen complex radices. Write
$\mathrm H$ for Shannon entropy. On an original register there
is a reading of squared speed $\mathrm H(S)$, and
\begin{equation}\label{h:entropy}
 d(r_S(t),r_{S'}(t))
 \le t\big(\sqrt{\mathrm H(S\mid S')}+\sqrt{\mathrm H(S'\mid S)}\big).
\end{equation}
This holds at a common finite bottom as well. To verify
\cite[Lemma~D.2]{Adelic} here, take
$\min(|X|^B,L^{\lceil(B\mathrm H(S)+2B^{2/3})/\log L\rceil})$
equal cells. The statistic block lies with probability $1-o(1)$
among at most $\exp(B\mathrm H(S)+B^{2/3})$ names by Chebyshev's
inequality for the sum of self-informations. Split each such fiber
into full cells and pool the remainders. If the minimum is attained
at $|X|^B$, take singleton cells. The resulting partition determines
the statistic block outside an exceptional fraction $o(1)$, so
both conditional entropies are $o(B)$ by separating the error event
and using the chain rule. For two such partitions, their joint
conditional information given $(S,S')^B$ has expectation $o(B)$.
By Markov's inequality, except on a vanishing fraction the number
of joint names is at most $\exp(B\mathrm H(S,S')+o(B))$. Apply
the same cell construction with a diverging sublinear extra margin
to get a common approximate refinement. The finer cell count must
eventually be at least each of the others, or success probability
would be at most $1/L$. Counts thus divide. Reassign an $o(1)$
fraction of fine cells to balance the histograms exactly, since
their excess over uniform is bounded by the error fraction.
The corrected partitions are obtained from the original ones by
permutations of rank difference $o(\dim)$ from the identity.
These act trivially in the cloud limit by \cite[\S B3]{Adelic}.
The two refinement flats give \eqref{h:entropy} and uniqueness.
The same upper bound for flows from a common point follows by
convexity and comparison at infinity.

In particular the actual statistic controls permutations of a
fresh anchor at the reading temperature. Use the balanced cell
to decode the statistic block
and apply the prescribed permutation for the decoded value.
This fixes the product by \Cref{h:templates}. It agrees with
the desired gate on every target letter for all but $o(1)$ of
the source words. The difference of the permutation matrices
therefore has rank $o(\dim)$, so the two gates act identically
in the limit by \cite[\S B3]{Adelic}. The coding here is for a
fixed alphabet before the $B$ limit. On refolding $q$ copies
the squared speeds and the entropies in the distance bound
are divided by $q$.

In $[l,u]$, $T=u-l>0$, the lower cap for $x$ means that adding
its label to a fresh $c_l(X)$ fixes the product. The upper cap
means the same for adding a fresh $c_u(X)$ to its label. A joint
lower control allows a product of the labels to control a prescribed
permutation of a fresh $c_l$. An upper control allows translation
by any prescribed function of a fresh $c_u$.

At infinity at fixed $k$, the caps imply these stronger controls.
Here is why the auxiliary binary factor in
\cite[Appendix~A.2]{Padic} works for arbitrary $\ell$. Append a
copy of the controlling group and sufficiently many bits to a fresh
target at $l$, so that its size $d$ is at least eight and is even.
The factors have the very same taps, hence form one shared label
fixed by all constant permutations. In the fibers over the controller
the generated group contains the diagonal alternating group and
its conjugate by controlled addition. Each pair of different
translations separates the corresponding fibers because the
centralizer of $A_d$ is trivial. The even subgroup thus projects
onto each $A_d^2$ by simplicity. Inductively it is the full product,
since a surjection from a product of simple nonabelian groups to
$A_d$ factors through one coordinate. Acting identically on both
bit copies realizes any desired permutation and the extra factors
cancel by isometry. This also works for several controls, by first
adding into disjoint registers. For upper control, add the required
function into an intermediate hot anchor, add that anchor to the
target, and undo the first and then the second addition. This
commutator leaves just the required translation. The word lengths
can depend on the fixed alphabet. At $p$ and for growing groups we
use prescribed joint tests directly.

For $f:X\to Y$, put
\[
 S_f(X,Y)=(X,Y-fX),\qquad
 e_f(x\to y)=h_{x\otimes y}(Y-fX)-h_y(Y),\qquad
 D(x,y)=e_{\rm id}(y\to x).
\]
The defects are nonnegative, subadditive for composition, rows
and columns, and $D(x,y)-D(y,x)=\mathcal L(x)-\mathcal L(y)$.
These are \cite[Lemma~D.4]{Adelic}. The proof only uses additivity
on products and sublinearity of the Busemann reading in the
velocity in a flat. The latter follows from squared-distance
comparison after subtracting the quadratic term and then rescaling
time. For the necessary lower control on $x$ and upper control
on $y$,
\begin{equation}\label{h:shear}
 d(S_f(x\otimes y),x\otimes y)^2\le 2T e_f(x\to y).
\end{equation}
Indeed $S_f$ fixes $x\otimes(y-T)$ by the commutator through a
fresh $c_l$. Flow toward the $Y$ reading for time $T$. The
squared-distance comparison with $z=S_f(x\otimes y)$ gives an
upper bound $d(z,x\otimes(y-T))^2+T^2L_Y+2T(e_f-TL_Y)$,
which is \eqref{h:shear}. The reverse zero implication follows
by reading $Y$ after the shear.

One more operation at infinity will impose the upper cap. Translate
it to zero. Project in the enlarged parallel set onto invariance
under all translations controlled by the first $m$ fresh $c_0$'s.
These are finite orbit barycenters with nested fixed sets containing
the base. The limit is supported, since every finite pool permutation
eventually normalizes the group, and is parallel by the end-flow
criterion above. It is the projection onto the upper cap by the
commutator. Joint lower controls persist by convexity and invariance.
Comparison with $c_t$ for $t\to-\infty$ shows that length cannot
increase. Tensorization follows by using separate fresh pools,
since all jointly upper-capped states are fixed by these separate
groups, while the product of the separate projections already has
the joint upper cap. Translate back. This gives the upper-cap
projection of \cite[\S D4]{Adelic}.

\subsection{Grading and the macroscopic order}

Let $k$ tend to infinity along the chosen ultrafilter. For any
countable list of groups $X_k$ of bounded generator rank and
$\log |X_k|=O(r)$, take the pointed ultralimit of the $P_{X_k}$
in macroscopic units, based at $c_0$. The bounds are per list
entry. Close the list under all the finite products, maps, sections,
kernel and quotient coordinates and controlled permutations used.
The speed parameter is now $L_X=\lim_k\log |X_k|/r$.
By \eqref{h:finite}, readings commute with this limit on points
of bounded base distance. The split projection still projects
onto products of the limiting spaces. Indeed the projection
inequality passes directly to representatives. No uniformity in
the last replica bit as $k$ varies is needed.

\begin{proposition}[Grading]\label{h:grading}
Use either place, on this list. Start with parallel states having
the joint lower and upper controls in $[l,u]$ on all prescribed
products, including copies and the anchors used. Require both
self shears $S_{\pm{\rm id}}$ to fix the product of two copies.
Under products, group isomorphisms and grading, these properties
persist. On a wire $A$ put the label $X=A^\vee=\Hom(A,\Q/\Z)$,
and let a wire arrow mean that the transpose has zero label defect
in the reverse direction. This gives the calculus of \Cref{sec:length}.
In particular if $S\le A$, then
\begin{equation}\label{h:size}
 |x|_S=\frac{-h_x(S^\vee)-l L_{S^\vee}}{T},\qquad
 0\le |x|_S\le L_{S^\vee}.
\end{equation}
Here the reading heats the label quotient $S^\vee$ from zero,
and $|x|_S$ is the length of the restriction in units of the
temperature width. Equivalently use the translated origin at $l$
and divide temperatures and distances by $T$.
\end{proposition}

\begin{proof}
With the above realizations this is the group argument of
\cite[Proposition~7.5 and Lemma~7.6]{Padic}. We describe its
implementation because the same fixed-scale operation will be
used on points for which the self tests have yet to be proved.

For $0\to K\to X\to Q\to0$ use section coordinates. Flow $x$ for
time $s$ toward the quotient reading end with speed $\sqrt{L_Q}$,
project onto split products, and translate just the $Q$ factor back
by $s$, obtaining $p_s$. If $F_s$ is the flow and $m_s$ the
minimum of $d(F_s x,F_s z)^2$ on split products $z$, projection
and contraction give $d(p_s,p_t)^2\le m_s-m_t$ for $t\ge s$.
The limit is the grading $x_Q\otimes x_K$. It is nonexpansive,
preserves total length and tensorizes with product sections.
Writing $q_s=\mathcal L((p_s)_Q)$ and $q=-h_x(Q)$, one has
\[
 0\le q_s-q\le(m_0-m_s)/(2s).
\]
Indeed the nonexpansive operation fixes the reading ray, giving
the lower bound. For the upper one compare $d(F_sx,p_0)^2$ from
below by $m_s+d(p_s,p_0)^2+2s(q_s-q_0)+s^2L_Q$ and from above
by $m_0+2s(q-q_0)+s^2L_Q$ using comparison to a far point on
the ray. Thus $\mathcal L(x_Q)=-h_x(Q)$.

For $s\ge T$ the $K$ coordinate together with an unchanged
partner $Z$ retains lower control into $c_l$, and accepts
translations from $c_u$. The gates preserve the $Q$ reading.
For the $Q$ coordinate flow $Z$ and the fresh target up
\emph{together} with the quotient. Then $Q,Z+s$ control
$c_{l+s}$ because the permutation preserves the combined
reading. A prescribed translation can now be transmitted from
these controls through $c_{l+s}$ and $c_u$ into $K$ by the
commutator, since $l+s\ge u$. With no partner this gives all
required changes of section. With a fresh partner initially at
$u$, lift a translation into $Q$ to $X$ and cancel its extra
term in $K$ as a function of the new quotient and the partner.
This proves the upper test at $u+s$. For each test, project with
all partners on the side of the tested coordinate. Equivariance
under separate permutations and tensorization keep the test.
On the quotient side translate the entire side back. Induction
on the total number of gradings now gives joint controls, without
using a bound on a permutation word as the groups vary.

Transport the product section by a shear preserving $K\times K'$.
Section independence and contraction show that the sum of the
squared displacements of the two induced shears is at most the
original squared displacement. The corresponding sum of defects
is at most the original defect, by reading the target before and
after grading. Indeed the target ray is split and the unsheared
height is preserved. This proves persistence of the self tests
and the induced arrow rule. Applying the rule to identity maps
with zero or full kernel on one side gives the universal properties
of kernel and quotient and, by length conservation, independence
of the order of grading on a flag. Grading two inputs by the
difference of labels gives the meet on the quotient and the join
on the diagonal kernel, by the row and column rules. In particular
\begin{equation}\label{h:defect}
 D(x,y)=\mathcal L(x)-\mathcal L(x\wedge y)
       =\mathcal L(x\vee y)-\mathcal L(y).
\end{equation}
Opposite zero defects imply equality by the signed swap (three
elementary shears). This proves strictness and modularity.

Dualizing, the quotient of labels is restriction on wires, giving
\eqref{h:size}. In a product the length is additive. Taking the
wire quotient of $x\oplus0_B$ along $(a,b)\mapsto f(a)+b$
gives $f_!x$, since testing the row imposes no constraint on its
cold summand. For an injection it has length $|x|$ since the
restriction to the image dominates $x$ and the quotient cannot
gain length. Thus the complementary quotient is cold. For a
surjection it is the ordinary quotient. Factoring $f$ into these
two operations and grading the preimage of $S$ first gives
$|f_!x|_S=|x|_{f^{-1}S}-|x|_{\ker f}$. The anchors attain zero
and capacity after the normalization in \eqref{h:size}. This also
shows why subtracting a common zero-input object from two outputs
subtracts its length twice.
\end{proof}

\paragraph{Metric and energy versions.}
At infinity we will also use families with possibly unbounded
$\log|X|/r$. Here all comparisons in order mean that the positive
part of the difference divided by $r$ tends to zero. Differences
are formed on the same finite label system before passage to the
limit. We require fixed common caps and vanishing normalized defects
for the two self tests. The rules of \cite[Definition~D.10,
Proposition~D.11, Theorem~D.12, Lemma~D.13 and
Proposition~D.15]{Adelic} apply. Their inputs are the finite
grading, the defect inequalities, \eqref{h:splitting} and
\eqref{h:shear}, all established above without using the binary
alphabet. In particular order equality implies zero distance.
For a local pair, meaning both normalized directional defects
are bounded, in macroscopic units
\begin{equation}\label{h:metricD}
 d(x,y)^2=2\int_0^T\!\big(D(x-s,y)+D(y-s,x)\big)\,ds
 \le T\big(D(x,y)+D(y,x)\big).
\end{equation}
The grading by the difference of labels, called the comparator,
is nonexpansive even before taking the order limit. In the proof
of \eqref{h:metricD}, comparing two oppositely ordered pairs by
this contraction gives the nonnegative scalar product inequality
for ordered increments. For $x\ge y$, replace $x$ successively
by $(x-h)\vee y$, $h=T/n$. The decrease of squared distance to
$y$ lies between twice $h$ times the new and old length differences
from $y$ by that inequality and \eqref{h:splitting}. The sums
squeeze the integral. Splitting at the join gives the two terms
for a general local pair. Convexity of the defect in the shift
gives the chord bound. Equality for a comparable pair is called
saturation. In unit caps purity means
$D(x,c_t)=(1-t)\mathcal L(x)$ for $0\le t\le1$, using normalized
length from the cold anchor. In other caps change units affinely.
Local saturated edges transmit purity from either endpoint, and
clipping a pure point to a smaller interval preserves purity.

A residue means any fixed finite sequence of kernel and quotient
gradings. If it preserves the length difference of an interval, it
preserves order in both directions there, meets, joins, nonnegative
shifted defects and distances on local pairs. Indeed length loss
at each stage and on each subinterval is nonnegative. Use for
kernels the join expression for $D(x-s,y)$, and for quotients
the meet expression for $D(x,y+s)$, then \eqref{h:metricD}.
For $W$-disk centers the same assertion of commutation in order
requires continuous boundary data at each scale, with the interval
bounds and self and arrow tests uniform along the boundary.
The defect of two disks is subharmonic, since the sheared reading
is subharmonic by comparison and the subtracted full reading
harmonic. Thus the arrows to quotients pass to the centers. By
universality this gives one inequality between the quotient of the
center and the center of the quotients. Harmonicity of total length
and the common length offset give equality. The kernel argument
reverses the inequality. The same proof uses convexity for
geodesics and Jensen's inequality for barycenters. These statements
only concern fixed finite intervals of operations, with the
uniformity just specified.

At fixed $k$ and at infinity, splitting, grading and the upper-cap
projection do not increase the fixed-hole energy $J$. The first
and third are limits of finite orbit barycenters, so this follows
from \cite[Proposition~C.6 and \S C6]{Adelic}. A time-$s$ flow
to a reading end is a limit of common fractions towards a constant
far point and has the same property. Reverse translation on a
split factor is a $W$-isometry. Thus the assertion holds for
grading. On closed surfaces with finite monodromy respecting
the operations, pass to the finite trivializing cover and divide
by its degree. The same inequalities follow by hole sampling
\cite[Lemma~C.12 and \S C7]{Adelic}. In pointed limits fixed-hole
energies converge for each fixed tuple of lifted values by
\cite[\S C6]{Adelic}. Equivalently on a closed trivializing cover
one may use strong approximation for the initial field and lower
semicontinuity for the result, as in \cite[\S C9 and
Proposition~C.17]{Adelic}.

\subsection{Putting the lower temperature at a finite point}

The construction of the order uses the limit of an indefinitely
long shared label. An arithmetic operator, however, must act on a
finite presentation. The following form of
\cite[Lemma~H.2]{Adelic} includes a disk assertion useful when
approximating a field by finitely many boundary values.

\begin{lemma}[Recentering]\label{h:bottom}
In fixed-scale units for $[0,T]$, there is a contraction $\mathcal R$
to a pointed limit with a finite-bottom register $Y$ and a common
old register $X$. On capped states it is isometric, carries
$X(c)$ to $Y[0,c]$ for $0\le c\le T$ with the common base appended,
and intertwines group isomorphisms acting on $Y$ alone. It
tensorizes. At infinity it does not increase fixed-hole energy
and preserves this energy and $W$ interpolation on capped data.
For a step on $m$ cyclic groups, heating upper digits to $T$ and
leaving lower digits at zero, the discrepancy from the corresponding
finite step is at most $2T\sqrt{m\log2}$ at infinity, regardless
of the digit widths.
\end{lemma}

\begin{proof}
For $P=Y-X$ with cyclic subtraction the following paths, written
with juxtaposition for products, are geodesic in $h$.
\[
 \begin{array}{c|cc}
 &\text{first range}&\text{second range}\\ \hline
 a\le b\le c&
 X[a,h]Y[b,c]\quad(a\le h\le c)&
 X[a,c]P[b,h]\quad(h\ge c)\\
 a\le c\le d&
 X[a,c]Y[h,d]\quad(a\le h\le d)&
 P[h,c]Y[a,d]\quad(h\le a).
 \end{array}
\]
For digitwise subtraction the top and bottom forms are respectively
$(P,Y),(X,Y)$ in the first row and $(X,Y),(X,P)$ in the second,
so this is \eqref{h:flat}. As in \cite[Appendix~A.3]{Padic}, index
digits by increasing significance and in the first row replace
$h,c$ by $h+\eps_i,c+\eps_i$ with strictly decreasing positive
offsets. Just to the right of $c$, for $j<i$,
\[
 [b,h+\eps_i]\subset[a,c+\eps_j]\cap[b,h+\eps_j].
\]
In the second row offset $a,h$ by strictly increasing negative
$\eps_i$. Just to the left of $a$,
$[h+\eps_i,c]\subset[h+\eps_j,c]\cap[a+\eps_j,d]$.
Thus the lower pairs can correct the borrow, using the digits
in decreasing order so that the uncorrected lower pairs are
available. Joint conditional translations here can be implemented
by single controls. A three-cycle conditioned on several equalities
gains another condition by commuting it with a transposition
of two of its entries conditioned on the new equality, since
$\tau^{-2}=\tau$ for a three-cycle. A digit translation is even.
This proves the needed invariance without auxiliary bits at $p$.
Each branch is geodesic, and at the join the path agrees locally
with the digitwise geodesic. Let the offsets tend to zero at fixed
word length. Products follow by squared-distance addition.

In coordinates $(X,P)$ attach $P[0,T]$ to $x$, obtaining $z(x)$.
In coordinates $(X,Y)$ flow for time $s$ toward the negative
$X$ end at speed $\sqrt L$, $L=\log|X|$, to obtain $z_s(x)$.
Take the pointed limit as $s\to\infty$ based on
$o_s=X(T-s)Y[0,T]$. This is a contraction since $z(X(T))=o_0$.
The first crossing gives
$z_s(X(c))=X(T-s)Y[0,c]$ for $s\ge T-c$. All flows are limits
of fixed fractions towards a distant point. In particular the flow
of time $s$ to the end of a ray $r'$ from $w$ is approximated by
$[w,r'(t)]_{s/t}$ within $s d(w,r'(0))/t$, by comparison first
at $t$ and then at $s$. Thus they commute with pointed limits at
fixed time and with independent products.

We verify the two inequalities on the negative Busemann reading
$b^-$ of $z(x)$ for $x$ capped, normalized at $o_0$. In the new
limit the translates $s+t$ for fixed real $t$ give a whole line
parallel to the old anchor, since the distances to the reference
line stay bounded. The negative reading at the limit point equals
$b^-(z(x))$ by \eqref{h:finite}, and the positive one is its
negative. Append $X'$ initially at $T$ and lower it together
with $X$. The shear $X\gets X+X'$ at fixed $Y$ preserves the
initial product by the upper cap and control into $P[0,T]$.
It preserves the joint end. Therefore at the limit
$b^+(X'-X)=b^+(X)$. Sublinearity on the complete coordinates
$X,X'-X$ gives $2b^+(X)\ge b^+(X,X')=b^+(X)$. This proves
$b^-(z(x))\le0$.

In the other direction, at finite bottom $-M$ flow in $(X,P)$
toward decreasing bottom on $P$ for time $M$, and pass to the
$M$ limit. This contraction $\Phi$ sends $z(x)$ to $x_X P(T)$
and $X(c)Y[0,T]$ to $X(c)Y(T)$ for $c\le T$. For the latter
formula use the second crossing with $a=-M,d=T$ from $h=0$
downwards. Beyond $-M$, changing the top of $P$ from $c$ to
$T$ costs bounded distance and then $P$ controls replacing $Y$
by $X$, so this is the prescribed end. By the upper cap the
ray $x_Y P(T-s)$ starts at $\Phi z(x)$. Only for $s\ge T$ do we
use its expression $X(T-s)x_Y$, valid by the lower cap through
a fresh anchor at zero and sign invariance of the cold factor.
The negative reading relative to $\Phi o_s$ starts at zero on
this ray. By contraction of $\Phi$, $b^-(z(x))\ge0$.

Consequently the output reading of $\Phi z_s(x)$ equals $-sL$,
the maximal possible decrease. Equality forces the point on the
indicated ray by squared-distance comparison to a far point of
$\Phi o_t$ at fraction $s/t$. For $s\ge T$ we get
$\Phi z_s(x)=X(T-s)x_Y$. Both contractions are thus isometries
on these data. To remove the old action, start $X'$ at zero
instead. The lower cap gives the additional symmetry
$X'\gets X'-X$ at recentered temperature $-T$. Restore $X'$
to its reference. The sheared path realizes the maximal decrease
from $TL$ to $b^+(X'-X)=0$, so the symmetry holds at the
reference too. The two shears generate a signed swap. Conjugating
by it shows that all permutations on the old factor fix the
limit. Simultaneous isomorphisms preserve the difference construction,
and only their action on $Y$ remains.

For a step, replace cyclic subtraction by separate subtraction on
the two digit segments in each factor. The two versions have the
same starting point with $P[0,0]$ by controlled permutation.
At finite $M$ their two heated readings determine each other up
to $m$ borrow bits, so \eqref{h:entropy} for the common-start
flows gives the claimed error. Indeed replacing the common
complement by its anchor changes the ray by bounded distance
at fixed $M$, independently of the heating time. The separate
calculation gives exactly the finite step by the anchor formulas.
Pass to the $M$ limit and then apply the common contraction. This
argument does not require an upper cap for the step.

Both contractions do not increase fixed-hole energies by convexity
toward constant tuples and passage to limits. The recovery identity
for $s\ge T$ gives equality on capped tuples. To see explicitly
that this intertwines interpolation, first solve a fixed hole
problem for data $A$ and $\mathcal R A$, obtaining $u,v$. The
capped set is stable under interpolation by uniqueness, since
the two caps are equalities of $W$-embeddings after appending
constant anchors. Insert a circle of radius $\rho$ about an
interior point $z$. Giving it value $u(z)$ costs
$o(1/\log(1/\rho))$ by the insertion estimate
\cite[Lemma~C.10]{Adelic}. Indeed on the circle of radius
$\sqrt\rho$ the discrepancy is at most twice the modulus of
continuity there by comparison, also at every smaller inserted
radius. The same estimate holds with value $\mathcal R u(z)$
on the target by equality of energies, and with $v(z)$ by
insertion there. Symmetric comparison
\cite[Proposition~C.11]{Adelic} and nondecrease under insertion
bound the scalar energy of the boundary discrepancy by the
same order. If $D=d(\mathcal R u(z),v(z))>0$, this energy is at
least $\pi(D-o(1))^2/\log(R_0/\rho)$ on an annulus of fixed
outer radius $R_0$. Indeed on that outer circle the scalar solution
is $O(D/\log(1/\rho))$ by the zero-boundary Green function with
pole at $z$, and radial Cauchy--Schwarz gives the bound.
This contradiction identifies the solutions. For continuous disk
data put holes of radius $\delta/10$ spaced between $\delta$
and $2\delta$ on the circle of radius $1+\delta$ on the sphere,
with radially corresponding boundary values. At a unit boundary
point the nearest center is within $3\delta$. Comparison in a
ball of fixed radius $\eta$ about that center with a logarithmic
barrier bounds the boundary error by the modulus at $2\eta$
plus the data diameter times $\log30/\log(10\eta/\delta)$.
Let $\delta$ and then $\eta$ decrease to zero. Disk comparison
proves the assertion. Finite monodromy is treated on the
trivializing cover.
\end{proof}

\begin{proposition}[Common finite representatives]\label{h:recovery}
Fix $k$ and a finite diagram formed by independent products, common
factors, finite-bottom label permutations and fixed geodesic
fractions in these spaces, possibly after recentering. Test finitely
many distances and, at infinity, energies of constant boundary
tuples on fixed surfaces with holes, allowing finite monodromy on
the finite-bottom registers. For any positive tolerances, every
sufficiently large dyadic replica number admits representatives at
that level meeting all the tests. The input to multiple operations
is represented once. Copies use disjoint registers. Prescribed
templates with common bases can be represented literally.
\end{proposition}

\begin{proof}
Trivialize each monodromy on a finite cover and list all lifted
boundary values as permutations of the specified vertices. The
cover and surface are fixed before approximation. At fixed surface
the energy error is bounded by a constant times the joint diameter
times the sum of errors in the boundary values
\cite[\S C6]{Adelic}. Products, permutations and geodesic fractions
propagate an input error $\delta$ by at most $C\delta$ for this
finite diagram. First choose one sufficiently large ray time $s$
if present. Distances and the fixed-hole energies converge by the
target rules. Next approximate using finite spectators and take a
common replica level above their births. The support argument in
\Cref{h:registers} permits disjoint approximants. Add missing
base factors on the other sides of comparisons. Finally take a
common large finite $M$ by the pointed-limit rule. Each step uses
only a finite intersection. Equalities needed only in the limit
are imposed as distance tests, whereas designated products and
operations are performed on the chosen representatives.

The further origin slots may be made finite by approximation
in the centered stages already specified. Only $\ell$-power
origins enter the following padding. Binary registers and their
own origins at infinity remain separate factors. If the total exponent
is $e_B=O(B)$, complete to $\ell^{bB}$ by appending
one origin of dimension $\ell^{bB-e_B}$, taking $b$ a
sufficiently large multiple of the common replica number $n_0$.
This gives an entire block on $n_0 B$ letters of an elementary
abelian alphabet. The polynomial dimension enlargement is still
available. At subsequent levels take tensor powers and repeat
the permutations. The unscaled squared distances and energies
multiply by the copy number, exactly canceled by normalization.
As in \cite[\S H4c]{Adelic}, a fixed-level calculation requiring
finite polynomial supply may be approximated afresh at that level.
The proposition concerns fixed boundary tuples. It supplies no
upper bound for an arbitrary approximating interior field.
\end{proof}

\begin{lemma}[Uniform clipping]\label{h:clamp}
At either place let $A,C$ be products on a common register of
a bounded number of templates with $\log D/(n_*B)=O(r)$ and
temperatures $O(k)$ in raw units, with extra origins allowed.
Each product may be acted on by its own invertible matrix $U$
with $\limsup_B\theta_v\log^+\|U^{\pm1}\|_v=O(R_*)$.
In distance $d=\sqrt2\,d_{\rm raw}/R_*$ there are constants
$C_1,c_1>0$ depending only on these bounds and the count such that
for $M>0$
\[
 d\big((Z\vee C[-MR_*])\wedge C[MR_*], A\big)
       \le d(Z,A)+C_1e^{-c_1 M^2}.
\]
The same conclusion holds after adjoining a common small factor.
\end{lemma}

\begin{proof}
Write $T_H=\tfrac12\mathbb E(|\sqrt2\,\xi/R_*|-H)_+^2$ for the
sum of the two integrated tails in these units. The triangle
inequality for increments gives
$T_H(A,C)\le2T_{H/2}(A,B')+2T_{H/2}(B',C)$.
Ordinary wires against their origins have Gaussian laws with
bounded variance by \Cref{h:templates}. For $UO$ against $O$
the law has uniformly bounded support by the singular values or
elementary divisors. Simultaneous action by $U$ preserves the
increments since log volume gains the same determinant term
on both sides, including for presentations by acting just on
the output rows. Thus it suffices to treat one template against
the origin. At infinity use the four-line midpoint construction
above with $|U|=2(|b|+|t|)+1$ for the extra midpoint temperature.
All starting wire temperatures can be taken $O(k)$ by the linear
decomposition of the hyperplane. Midpoints preserve a uniform
Gaussian bound for $T_H$ by the chain inequality and scaling of
the relative variable on a segment
\cite[Theorem~B.7, proof]{Adelic}. Hub unitaries fix the origin
and common factors cancel. At $p$ transfer this single-template
bound by equality of both directed increments with the same
cold model. We obtain $T_H(A,C)\ll\exp(-cH^2)$.

Meets and joins with a fixed point contract both increments for
nonnegative thresholds by modularity. For $Y=A\vee C[-a]$,
$V=Y\wedge C[a]$, $a=MR_*$, the only nonzero directed increments
on the two steps are $F_{AY}(s)=F_{AC}(s+a)$ and
$F_{VY}(s)=F_{CA}(s+a)$ in raw units. The second follows by
intersecting $Y[-s]$ with $C[a]$. Hence
$d(A,V)^2\le4T_{\sqrt2 M}(A,C)$. Apply contraction to $Z,A$
and use the triangle inequality.
\end{proof}

\section{Real changes of basis and finite bands}\label{h:sec-bands}

The remaining geometric constructions are at infinity. We work in
the preceding complex space, keeping the same sample. Our proof
of the change of radix follows the finite-band argument of
\cite[\S E]{Adelic} with the modifications for base five in
\cite[Appendix~A.2]{Padic}. We give the estimates required for
arbitrary $\ell$, including the estimates uniform in the number
of unused digits. We use fixed-scale units until taking the
macroscopic order.

\subsection{The space and its linear action}

A band $I=[a,b)$ of integer digit positions on a real register
has label group $\ell^a\Z/\ell^b\Z$. Weights are $\ell^j$ at
position $j$. Its dual wire is $\ell^{-b}\Z/\ell^{-a}\Z$.
Take products on $m$ real registers, allowing different bands.
A \emph{common band} means one and the same interval on all
real registers, including both parts of every complex coordinate.
In the parallel sets attach the cold anchor $c_l$ below each
band and the hot anchor $c_u$ above, using ordinary digit
coordinates. This gives isometric inclusions preserving $W$.
Call the completed union the ambient space. A point is
\emph{localized} if, for all sufficiently large $n$, it is within
$Ce^{-cn}$ of a capped point on $[-n,n)$ with these tails.
For a family localized uniformly at scale $S\ge1$ we require
the bound with uniform constants for $n\ge CS$. The \emph{pad}
is the closure of localized points, as in
\cite[Definition~E.1]{Adelic}. Write $p_j$ for the reference
step cold below $j$ and hot from $j$ onwards.

Canonical restriction $\rho_I$ first takes the kernel of the low
digit quotient, then divides out the high subgroup. On the larger
parallel sets this uses fixed digit sections. The projection
argument in \Cref{h:grading} works in fixed product coordinates
before requiring caps. It is nonexpansive, fixes split points
and tensorizes, so extra product tails have no effect. This
defines a contraction on the ambient space. The extended
restrictions $\rho_n=\rho_{[-n,n)}$ tend to the identity uniformly
on compact sets by density. On a localized point the error is
at most $2Ce^{-cn}$. Restricting larger capped approximants shows
that every restriction of a pad point has caps. We do not assert
that adding tails gives caps for the enlarged cyclic group.
The pad is convex and stable under $W$. For boundary data with
common localization bounds, interpolate on the band and then
add the common tails. Comparison gives the same exponential
estimate. Approximate general boundaries by finite geodesic
polygons with localized vertices. For localized $x$ write
\[
 \mathcal L(x)=\lim_n
       \big(\mathcal L_{\rm fin}(\rho_n x)-\mathcal L_{\rm fin}(\rho_n p_0)\big).
\]
The successive differences are $O(\sqrt{n+1}\,e^{-cn})$ by
\eqref{h:finite} and the anchor speeds. The limit is continuous
on uniformly localized families, affine on geodesics, harmonic
on $W$ disks and additive on products.

\begin{proposition}[Real action]\label{h:action}
On the pad there is a continuous action $\rho_{\rm lab}$ of
$\GL_m(\R)$ by $W$-isometries, compatible with block products.
On labels multiplication by $\ell$ moves digits one place up.
Integral unimodular changes induce the exact group automorphism
on every common band. Matrices with
$\log\max(\|g\|,\|g^{-1}\|)=O(S)$ preserve uniform localization
at scale $S$. For localized $x$,
\begin{equation}\label{h:det}
 \mathcal L(\rho_{\rm lab}(g)x)-\mathcal L(x)
      =-T\log|\det_{\R}g|,\qquad
 g\cdot x=\rho_{\rm lab}(g^{-\mathsf T})x .
\end{equation}
The second formula defines the action in wire coordinates, using
the real dot product, hence the inverse conjugate transpose for
a complex linear map. In wire coordinates the sign in the first
formula is reversed.
\end{proposition}

\begin{proof}
We give the details needed in applying the proof of
\cite[Lemmas~E.2--E.4, Proposition~E.5 and Theorem~E.6]{Adelic}.

\paragraph{A localized point.}
On a finite symmetric band start with a reading, from cold through
time $T$, of all nonnegative positions and any equal-fiber statistic
on $[-R,0)$. Allow also its closed convex $W$ hull with the other
such readings. Impose the upper cap by the projection in
\Cref{h:registers}. When adding one digit use the same fresh
hot pool, taking its alphabet to be the larger group, and couple
the translations by dropping the added digit of each translating
amount. The smaller pool law is still uniform on translation
functions, since the fibers have equal size. A pool surjecting
onto the original group suffices by the commutator and the upper
cap. Conditional on the pool, for a new low digit a carry reaches
$-R$ with probability $O(\ell^{R-n})$. For a new high digit the
translated high digit is determined in either direction except
at a carry cell of probability $O(\ell^{-n})$, since the integer
part is read. One may resend all $O(n)$ digits on exceptional
letters. Consequently \eqref{h:entropy} gives an exponentially
small error when $n\ge C(R+1)$, uniform in the pool. This
bound passes to the hull by convexity and disk comparison, then
to orbit barycenters by contraction. Summing in $n$ gives a
localized point of length at most the original subtracted length.
In particular we have a localized partner at scale one from $p_0$.

\paragraph{Permutations of small support.}
On a capped group with $b$ digits, a permutation moving a
fraction at most $\eps$ has displacement at most
\begin{equation}\label{h:rare}
 C_\ell T(b+1)^6\eps^{1/4}.
\end{equation}
For external hot controls require the fraction bound in each
fiber. For a matching with a fixed group difference the factor
$(b+1)^6$ may be omitted. To see the latter, transpose two values
of a fresh digit over the first endpoints. At cold the operation
fixes the state, and at hot its displacement is at most
$2T\sqrt{H_2(\eps')}$ by \eqref{h:entropy}, where $\eps'\le\eps/2$
is the event probability and $H_2$ binary entropy. Indeed knowing
the event recovers either reading from the other. Conjugation
by translation by the given difference when the digit equals one
gives an edge from $(x,0)$ to $(x+d,1)$. Together with internal
transpositions on each fiber this connects the $2\ell$ letters
over each pair. A word depending only on $\ell$ therefore swaps
all pairs and leaves the digit unchanged. Use
$H_2(\eps')\ll\sqrt{\eps'}$.

Write each cycle as two reflections. Within each involution route
each pair via an independent uniform intermediate vertex, replacing
digits in order from either endpoint. At step $j$ on one side,
$\ell^j$ starts can reach a given vertex, each with probability
$\ell^{-j}$. The exponential moment of its load is at most
$\exp(e-1)$. A union bound over the steps and vertices gives a
choice with maximum load $O_\ell(b+1)$ per step. Erase loops and
color the paths greedily into $O_\ell((b+1)^3)$ vertex-disjoint
families, since each path has at most $2b$ edges. To swap the
ends, traverse the path and retrace all but the final edge.
Subdivide by path length, step, digit position and pair of values.
Each stage is a fixed-difference matching, including for products
of cyclic groups, and moves at most the original fraction. With
extra controls pad the schedules by identities. This proves
\eqref{h:rare}.

\paragraph{Implementing an absolute determinant-one matrix.}
Use the cube $[0,1)^m$ at mesh $\ell^{-2n}$ and a permutation
approximating a volume-preserving piecewise affine bijection of
common derivative $g$ to boundedly many mesh units outside an
exponentially small fraction. A bounded hyperplane arrangement
suffices on compact parameter sets. Elementary shears with rounded
increments modulo one, and reflections, supply such implementations
by elimination. Products and inverses have the same property,
discarding the cells near the finitely many cuts. Compact
uniformity follows also by a finite cover using continuous local
shear decompositions.

For derivative the identity, the displacement on $\rho_n x$ is
exponentially small for localized $x$, also with hot external
controls of uniformly bounded piece complexity. Here are the
three corrections. Set $d=\lfloor n/4\rfloor$. Use the top $d$
digits as address and the next $d$ as a buffer. They split off
hot to exponential accuracy. Except on $O(\ell^{-d})$ of the
addresses, the address determines the translation piece. Translate
the lower word cyclically using this address. This costs an
exponentially small displacement by the upper cap of the remaining
restriction. If the translation in mesh units is $qM+a$,
$M=\ell^{2n-d}$ and $0\le a<M$, the new address needs the
increment $q+\mathbf{1}_{z'<a}$ in terms of the new lower word $z'$.
Predict it from the new buffer. At most one buffer cell straddles
$a$ in each coordinate. The old address and new buffer are
jointly uniform, and the predicted pair agrees with the actual
high two blocks except on an exponentially small set, including
rounding at a cell boundary. Conditional on each new buffer,
retain one preimage per occupied address and match surplus to
missing addresses. The fraction changed, averaged over buffers,
is exactly the total variation error from uniform. The repaired
map on the high two blocks is a hot permutation. After these
operations the remaining error is a bounded displacement in mesh
units off an exponentially small set. Complete the induced partial
permutations within blocks of the lowest $d$ digits, using the
cold splitting and lower control. The crossings of these blocks
are exponentially rare. Apply \eqref{h:rare} to the residual
permutation on the original capped register.

Two implementations can now be compared by their quotient.
Extending the preceding implementation one radius at a time,
repeating it in the new high cells and leaving the new low digits
alone, gives a second implementation with uniformly bounded
complexity for that single comparison. Hence the sequence converges
exponentially in the ambient space. The lower control is preserved
by relabeling. For the upper cap pull any hot-pool translation
back through the permutation. The result has derivative the
identity for each value of the pool, so the preceding estimate
bounds its displacement uniformly. Distance to the fixed-set
projection is at most the supremum of the orbit displacements.
This restores the upper cap at exponential cost. Thus the image
is localized. The estimates give the group law, product rule and
continuity. For the latter, rounded elementary shears at fixed
radius are the identity near parameter zero. Their infinitesimal
directions and the conjugates of $E_{j1}$ by $1+E_{1j}$ span
$\mathfrak{sl}_m$ since the additional diagonal directions are
$E_{11}-E_{jj}$. The inverse function theorem yields local
continuous factorizations. The case $m=1$ here is discrete.
The action preserves $W$ by approximating continuous boundaries
by finite geodesic polygons and using the isometries of the
finite-band parallel sets.

\paragraph{General determinants.}
Act by $(g,h)$ with $|\det g\det h|=1$ on $x$ and a localized
partner. In two copies the swap of the first blocks commutes
with the action, so the result splits by the swap test applied
on canonical restrictions and then by closure. Both factors
are localized by restricting the product. Swapping two first
blocks with the same $x,g$ and different partners similarly
proves independence of the partner, and conversely for the
other block. Isometry, preservation of disks and the group law
follow by using common partners. For $(\ell,\ell^{-1})$ shift
the first digit list up and the second down, using the spare
high digit of the first at the top of the second and the spare
low digit of the second at the bottom of the first. This has
the required derivative and induces the individual shifts in
the limit on extending a fixed inner approximant by product
tails. Splitting singular values into $\ell$-powers and factors
in $[1,\ell]$ proves the scale bound. For absolute determinant
one, length is unchanged by the finite permutations and exponential
approximation. Balancing shows that the change for general $g$
is independent of $x$ and hence is a continuous character of
$|\det g|$. One upward shift costs $-T\log\ell$. This proves
\eqref{h:det}. Finally integral unimodular matrices preserve
both subgroup flags defining a common band. Use their exact
permutations and equivariance of capped grading.
\end{proof}

\subsection{Comparison, slicing and Maxwell states}\label{h:compare}

Fixed coordinate grading on expanding bands converges by contraction
and the product rule for appended tails. It intertwines the actions
of real matrices preserving the kernel, with their induced actions
on both outputs. Indeed integral unimodular matrices and individual
digit shifts do so. Conjugating integral elementary shears by shifts
gives the dense coefficients $\Z[1/\ell]$. Use continuity and
balance the two diagonal determinants by separate partners as in
\cite[Lemma~E.7]{Adelic}. This also removes dependence on a
linear complement. The comparator takes the low output on the
difference $X-Y$ and the high output on the diagonal kernel.
Thus it is nonexpansive for the product metric and equivariant
for simultaneous changes.

Slicing at $l<h<u$ means comparison on each finite band with
the constant anchor $c_h$. The two outputs have caps $[l,h]$
and $[h,u]$. For the extra upper control into the difference
grade the map $z\mapsto(0,-z)$ from a fresh $c_h$ put entirely
in quotient degree. For the lower control out of the diagonal
grade projection to the second factor with target in kernel
degree. Both shears on inputs have zero displacement, and
\Cref{h:grading} used the induced displacement inequality before
invoking self tests. These slices converge exponentially on
uniformly localized families. In fact separate subtraction on
one added digit sorts the two anchors by temperature. For a
new high digit use kernel coordinate $X$ and correct $Y$ at
the new digit by predicting the borrow from the highest
$\lfloor n/4\rfloor$ old digits. This prediction uses a split
hot block of $X$ and $Y$ at $h$. It fails only when the two
buffers agree. For a new low digit keep $Y$ and change $X$
cyclically in its lowest $\lfloor n/4\rfloor$ old digits,
split off cold, instead of propagating the carry further.
Each error has probability at most $\ell^{-\lfloor n/4\rfloor}$
and is covered by \eqref{h:rare} on the original capped inputs.
Fixed digit sections and contraction now suffice to compare
the outputs. This proves the assertions of
\cite[Proposition~E.8]{Adelic} with the new radix, including
equivariance as above and compatibility with central shifts
between translated cap intervals.

We say a point has a hot tail above $j$ if the digits from $j+i$
onwards split off as an independent hot anchor up to error
$Ce^{-ci}$, uniformly in the outer radius for large $i$. Use
the reversed definition below $j$ for a cold tail. The complement
can be replaced by the canonical graded complement at twice the
cost. A tail of one input passes to the corresponding extreme
output (hot to high, cold to low), and a common tail passes to
both. We verify the uniformity in \cite[Lemma~E.9]{Adelic}.
Apply the swap test with a fresh tail. An output test lifts
through fixed-coordinate grading to the inputs with no increase
of the displacement bound. For the high output choose as kernel
coordinate the input with hot tail. For the low output predict
the borrow into the hot part of $X-Y$ with a buffer of
$\lfloor i/2\rfloor$ digits immediately below it. Both buffers
split hot with exponentially small error. The error in adding
the predicted hot digits to a fresh hot target is a vector of
$0,\pm1$ corrections, nonzero with probability
$q\le m\ell^{-\lfloor i/2\rfloor}$. The two conditional entropies
are bounded by $H_2(q)+qm\log3$, so \eqref{h:entropy} from
the cold target bounds the error independently of the length
of the hot block. The reverse shear follows from the upper cap,
and three shears give the signed swap.

For the cold tail test an adjacent transposition at position
$j-i'$ for $i'>i$, controlled by one fresh cold digit, lifts on
the difference with fixed $Y$ to a matching of difference
$(\ell^{j-i'},0)$. For the high output with fixed difference
it lifts to a matching of difference
$(\ell^{j-i'},\ell^{j-i'})$. For the former choose the input
with cold tail as $X$, and for the latter use both cold tails.
Off a fraction $O(\ell^{-\lfloor i'/2\rfloor})$ the changes
remain in the cold block below $j-\lfloor i'/2\rfloor$, where
lower control applies. On the exceptional pairs use the
\emph{fixed-difference} bound in \eqref{h:rare}, with no
power of the total number of digits. A bounded number depending
on $\ell$ of transpositions gives addition of a fresh cold
digit modulo $\ell$. The reverse subtraction is a lower control.
Sum the signed-swap errors over all $i'>i$ and apply the swap
test once. In particular a high output with a localized point,
followed by a low output with another localized point, has both
tails uniformly, independently of the remaining input.

Write
\[
 D_s(a,b)=\lim_n D(\rho_n a-s,\rho_n b)
         =\sup_I D(\rho_I a-s,\rho_I b),\qquad s\ge0 .
\]
Indeed for any converging capped representatives the fixed-band
defect is bounded by the lower limit of the representative
defects by the induced shear rule. Taking the supremum and using
canonical representatives proves both equalities. It follows as
in \cite[Proposition~E.10]{Adelic} that $D_s$ is lower semicontinuous,
convex, $W$-submean and additive on products. We have
$D_{s+t}(a,c)\le D_s(a,b)+D_t(b,c)$. Grading, comparison and
slicing bound the sum of output defects by the sum on inputs at
the same shift. For localized inputs the finite comparison and
the $O(\sqrt n)$ reading speed give
\begin{equation}\label{h:low}
 D_0(a,b)=\mathcal L(a)-\mathcal L(a_-)
         =\mathcal L(a_+)-\mathcal L(b)
\end{equation}
for the ordinary low and high outputs. The defect is invariant
under simultaneous real changes. Use integral matrices and shifts,
then lower semicontinuity for the dense subgroup and its inverses.
Balancing shows that the defect change for any determinant is a
constant independent of the localized pair. Positive and negative
iterations and nonnegativity force it to vanish. Balance a general
pair against a localized pair to conclude.

A real (respectively complex) state is called \emph{Maxwell} when
every finite product of identical copies is invariant under
orthogonal (respectively unitary) mixing of the copies. In
particular the square of a real scalar state with this property
has the complex property. The condition is closed, convex and
stable under $W$, grading in coordinate blocks, comparison and
slicing, by equivariance and tensorization. Write
$g_t=\rho_{\rm lab}(e^t I_m)$. For a localized Maxwell state,
rotate the row $(e^t,-e^v)$ on two copies to a coordinate row
and use \eqref{h:det} and \eqref{h:low}. We obtain
\begin{align}
 D_0(g_t a,g_v a)&=\frac{mT}{2}\log(1+e^{2(v-t)}),\label{h:max}\\
 d(a,g_t a)&\ll T\sqrt m\min(|t|,\sqrt{|t|}).\notag
\end{align}
For the second bound, the square of the displacement of a shear
of coefficient $z$ between copies is at most
$mT^2\log(1+|z|^2)$ by \eqref{h:shear} after rescaling the source.
Take $z=2\sinh t$ and use its two singular values $e^{\pm t}$.
In particular identical tensor powers have locally Lipschitz
mixing orbits by singular value decomposition.

We use the \emph{normalized comparator}, applying
$g_{-\log\sqrt2},g_{\log\sqrt2}$ to the low and high outputs.
These are the quotient and kernel coordinates for
$((X-Y)/\sqrt2,(X+Y)/\sqrt2)$. Thus it returns two equal Maxwell
inputs exactly. The total length is unchanged and for its low
output $a'_-$,
\[
 D_0(a,b)=\mathcal L(a)-\mathcal L(a'_-)+mT\log\sqrt2 .
\]
At the order scale both comparators agree on Maxwell inputs by
\eqref{h:max}. If $a\ge b$ in that order, a bounded shear adding
a multiple of the first label to the second fixes their product
in order. For coefficient one use the row and column rules on
the shear and its inverse in finite restrictions. For coefficients
bounded above and away from zero conjugate by a bounded dilation
and phase on the first factor. Write any $|z|\le A$ as the sum
$(A+1)+(z-A-1)$. This proves uniformity, including near zero.
On wires this operation adds from colder to hotter.

\subsection{Rotation and the reference marker}\label{h:marker}

For a reading $v$ or point of the hull used at the start of
\Cref{h:action}, in real dimension one or complex dimension
one, let $w$ be its upper-cap projection in the band limit.
Project $w$ onto invariance under the compact group of rotations
of a growing prefix of the replica bits. As in
\cite[Theorem~E.13]{Adelic}, the result converges to a Maxwell
state $a$ satisfying
\begin{equation}\label{h:rotation}
 d(a,p_0)\le d(v,p_0)+O(1),\qquad
 \mathcal L(a)=\mathcal L(w)\le\mathcal L(v).
\end{equation}
There are uniform hot tails above $0$ and cold tails below $-2R$.
We include the estimates permitting arbitrarily many copies.

Refolding from \Cref{h:registers} is onto. Split the indicated
bit on the main registers and the bit $\max(j,b+1)$ on each
spectator born at $2^b$, working at a sufficiently late level.
A finite permutation on the split side acts within finitely
many spectator slots on the original side and hence fixes the
supported point. These identifications preserve the cap tests
and intertwine the rotation actions by repeating the same grid
implementation on each further copy. Exposing $q$ copies turns
$w$ into $w^{\otimes q}$, since readings, their convex and $W$
extensions and the cap projection tensorize. Squared distances,
lengths and entropies in this computation carry a factor $1/q$.

First fix $q$ and let the band radius $n$ tend to infinity.
Before averaging to impose the upper cap, condition on the hot
pool. Write $X$ for the original label on the box
$[0,\ell^n)^{mq}$ at mesh $\ell^{-n}$ and $Y$ for its image
under the pool translation followed by a grid rotation. Both
labels are uniform. In both directions the piecewise affine
model has bounded error in mesh units off the exceptional set.
The unit cubes touching piece boundaries have total probability
$O_q(\ell^{-n})$ because there are boundedly many cutting
hyperplanes at fixed $q$. Including these cubes in the exceptional
set, even resending all $O(qn)$ digits there costs vanishing
entropy. From the old
integer coordinates predict the new coordinates at resolution
$\ell^i$ using the unit box corner. The mean square error per
coordinate before rounding is bounded by orthogonality. On a
uniform coordinate the chance of crossing is $O(\ell^{-i/2})$
in the limit, by cutting at $\ell^{i/2}$ and using uniformity near
the boundaries. For an integer correction $Z$ with second moment
at most $A$ and nonzero probability $p'$,
\[
 \mathrm H(Z)\le H_2(p')+p'\big(C+\log(1+A/p')\big)
\]
by comparison to weights proportional to $(1+j^2)^{-1}$ on the
nonzero integers. Let $S$ comprise the pool and the generating
reading on $X$, in particular $\lfloor X\rfloor$. Write
$Y_{\ge i}=\lfloor\ell^{-i}Y\rfloor$ for the actual upper digits.
Subadditivity and concavity bound the entropy of the correction
vector by $mq$ times that of a uniformly chosen coordinate.
The prediction from $S$ therefore gives
\[
   q^{-1}\mathrm H(Y_{\ge i}\mid S)\le Ce^{-ci}+o_n(1)
   \qquad(i\ge0).
\]
The constants $C,c$ are independent of $q$ and the pool. At
$i=0$ use the two directions with just the integer parts and the
common pool to bound the motion of the step in \eqref{h:rotation}.

Swap digits below $-2R-i$ in the new coordinates with a fresh
cold block. Off exceptional pieces the root mean square change
per old coordinate is $O(\ell^{-2R-i})$. Cutting at
$\ell^{-R-(R+i)/2}$ gives a proportion
$O(\ell^{-(R+i)/2})$ crossing the $\ell^{-R}$ boundaries, again
after taking the band limit. Resend the $O(R)$ low digits of
each affected copy and the integer corrections. The entropy
per copy is still exponentially small in $i$, uniformly in $R$.
By \eqref{h:entropy} this controls the cold swap.

For the high tail use the joint reading $S'=(S,Y_{\ge i})$.
The prediction estimates only the cost of this refinement. Its
distance from the old reading in refolded units is at most
$T\sqrt{\mathrm H(Y_{\ge i}\mid S)/q}$ by \eqref{h:entropy}.
Although the fibers of $S'$ can have different sizes, the
balanced partitions following \eqref{h:entropy} recover the
actual block of high digits outside a vanishing fraction of
words. Hence the refined reading controls addition of those
digits to a fresh hot block exactly in the $B$ limit. The
displacement at the old reading is at most twice the refinement
distance. This argument takes the $B$ limit at each finite band
before the limit in $n$.

Both displacement bounds pass to the convex $W$ hull and the
hot-pool averages by comparison. On replacing the rotated
points by nearby capped representatives, the reverse addition
is free by the upper cap, since a translation on the high
block lifts to a multiple of $\ell^i$ on the whole label.
Three shears give the signed swap. The resulting tail and base
distance bounds pass to rotation barycenters by convexity and
are independent of $q$. The nested fixed-set projections converge
by the projection inequality,
preserving length by affinity and the uniform tails. Refold any
fixed dyadic number of copies at successively later positions.
Each rotation is then a prefix rotation and the refolded identical
product tends to the limit state. Its rotation displacement is
therefore zero. Pad to a power of two to get all copy counts.

Taking $R=0$ and $v=p_0$ on one real line gives the marker
$\mathfrak m$. Its distance from $p_0$ and absolute subtracted
length are $O(1)$. More generally a state with the two uniform
tails at $j$ differs from the step $p_j$ in length by $O(1)$
and in distance by $O(1)$, also on any prescribed finite band.
Indeed grade the tails digit by digit. At distance $i$ the anchor
length error is $O(e^{-ci}\sqrt{\log\ell})$. In the bounded
middle block use the cap bound, and for distance use the signed
swap with the cold anchor and \eqref{h:shear}. For a macroscopic
object the two graded parts are therefore cold and hot in order,
so the object is pure by \cite[\S D9, purity by flags]{Adelic}.
A point having just the same hot tail dominates the marker at
$j$ in order. Its low comparison output with that marker still
has the hot tail and hence length at least the step length minus
$O(1)$. Apply \eqref{h:low}. The cold-tail assertion is reversed.

\subsection{The full band and transport energy}\label{h:full}

Compute the order on localized families by taking an inner
exhaustion of symmetric bands separately at each $k$, followed
by the macroscopic limit. In particular all full-band defects
and length differences are computed before discarding the
reference terms, as in \cite[\S E8]{Adelic}. The two self
defects of a Maxwell point equal $mT\log(2)/2$ at fixed $k$,
so its family gives an object. Products, coordinate grading,
comparison, central shifts and slices are represented to exponential
accuracy in the inner radius. Replacing their outputs by canonical
restrictions therefore changes even the mixed defects by $o_n(1)$
at fixed $k$, since the Lipschitz constants of the readings grow
only as $O(\sqrt n)$. This proves applicability of
\eqref{h:defect} and \eqref{h:metricD} to the full band with the stated
locality requirement. The integral identity passes by monotone
Riemann bounds in the shift, uniformly for a local pair.
For $0<s<T$ one can compute $D_s(a,b)$ in $[l,u-s]$ by comparing
the high slice of $a-s$ at $l$ to the low slice of $b$ at $u-s$.
Indeed in the finite order joining the first input with $c_l$
does not change its join with $b$, and meeting the second with
$c_{u-s}$ then does not change the meet.

Any chosen finite band at each $k$ gives the corresponding residue
in order. Indeed for fixed $k$ contraction gives convergence to
its canonical restriction before taking the outer limit.
Nesting holds in order by the flag rule. On a length-preserving
interval the conclusions following \eqref{h:metricD} apply, also
to products and averages with common localization bounds at
each $k$, continuous boundary data or bounded barycentric
support and uniform macroscopic order hypotheses.

For the Smith estimate take two objects $x,y$ with the same
caps, and a \emph{common} band $I=[a,b)$ on all $m$ real
coordinates. Let $h\ge0$ be an integer, $I^+=[a-h,b+h)$ also
common, and $g\in\GL_m(\Z[1/\ell])$ with both
$\ell^h g,\ell^h g^{-1}$ integral. The matrix, $h$ and $I$
may vary with $k$. As in \cite[Lemma~E.14]{Adelic}, we have
\begin{equation}\label{h:smith}
 d(\rho_I gx,\rho_I gy)\le d(\rho_{I^+}x,\rho_{I^+}y),\qquad
 D(\rho_I gx,\rho_I gy)\le D(\rho_{I^+}x,\rho_{I^+}y)
\end{equation}
in the macroscopic convention. The cokernel of $\ell^h g$
is killed by $\ell^{2h}$, so its Smith factors divide this
number. Write $g=U\diag(\ell^{s_j})V$ with $U,V$ integral
unimodular and $|s_j|\le h$. In label coordinates $U$ commutes
with restriction to $I$, and $V$ with restriction to $I^+$.
Between them the shifts pull $I$ back to the possibly unequal
subbands $[a-s_j,b-s_j)$ of $I^+$. Use nesting in order and
contraction of distance and defect for this last restriction.
Order-equivalent representatives have zero macroscopic distance,
so the triangle inequality suffices even without a locality
assumption on $x,y$. The inverse transpose satisfies the same
denominator bounds, proving the wire version.

\begin{proposition}[Energy on the pad]\label{h:energy}
For a Lipschitz field $f$ on a closed Riemann surface or a
complete finite-area hyperbolic surface of finite type, with
integral unimodular monodromy in a fixed real frame, one has
\begin{equation}\label{h:energyformula}
 J(f)=\lim_n J(\rho_n f)=\sup_I J(\rho_I f)
\end{equation}
over common bands. At cusps a polynomial bound in distance on
local Lipschitz constants suffices. The local primitive giving
$J=\mathcal E+\mathfrak b$ may be taken invariant under the full
real linear group, where $\mathcal E$ denotes Dirichlet energy.
The energy is convex and $W$-submean for continuous families with
uniform such bounds, adds on independent products, and does not
increase in total under coordinate grading with preserved flag,
comparison with common monodromy or temperature slicing. Central
shifts to translated caps preserve it.
\end{proposition}

\begin{proof}
We verify the transfer argument of \cite[Theorem~E.15]{Adelic}.
On finite common bands the monodromy is finite. Use its fixed
point given by an orbit barycenter to cut off on a collar of width
one far into each cusp. The new Lipschitz bound grows by at most
one polynomial degree, since distance to the fixed point is
bounded by integrating the original growth bound. On the fixed
finite cover fill constantly beyond this collar. The cusp area
decays exponentially in depth, and
$0\le\mathcal E+\mathfrak b\le2\mathcal E$ on pieces by
\cite[Theorem~C.13 and Proposition~C.16]{Adelic}. Thus the finite
inequalities of \Cref{h:grading} hold also here. For the submean
inequality cut off the boundary fields first, taking centers
afterwards. Comparison preserves the uniform growth bounds.

For any sequence of capped fields $f_n$ on expanding bands with
the induced monodromy, converging on compact sets in local frames
with common Lipschitz and cusp bounds, we have
$J(\rho_I f)\le\liminf J(f_n)$ at each fixed common $I$, by
finite grading and lower semicontinuity
\cite[Proposition~C.17]{Adelic}. Taking $f_n=\rho_n f$ proves
ordinary convergence to the supremum. Applying the same argument
to the outputs establishes all claimed inequalities for this
supremum. The diagonal blocks of an integral unimodular block
triangular matrix are integral unimodular, and difference comparison
uses the same monodromy on both inputs. For slicing the finite
anchor is fixed. For disk comparison the restrictions of the
boundary data converge uniformly on compacta and we use the
lower bound on the centers.

To identify the local primitive, embed the pad by its canonical
representatives into a pointed ultralimit of band parallel sets
based at $p_0$. This is the $W$-embedding obtained by adding
tails on the ambient directed union. Average each finite primitive
over the finite group of label permutations. By strong approximation
and stability in \cite[\S C9, Proposition~C.17]{Adelic} these
give a limit primitive on the pad. Every fixed absolute
determinant-one action is realized there by label permutations
from \Cref{h:action}, with bounded base displacement as follows
by testing any one localized point. Hence the same primitive
is invariant under all these actions. On a compact triangle
canonical restrictions are strong approximations. Contraction
bounds their Dirichlet integrals from above, and adding the two
lower semicontinuity inequalities for opposite orientations gives
the reverse bound. Thus the primitive gives the computed supremum
after summing on compact pieces and using the uniform integrable
tail bound.

Scalar dilation leaves the total energy unchanged by balancing
on a constant partner of trivial monodromy. Average the primitive
over positive dilations by an invariant mean. For existence average
products of finitely many given scalars with independent exponents
uniform from $0$ to $N-1$. Translation by a listed scalar changes
the average of a bounded function by at most twice its supremum
norm divided by $N$. Take a weak-star cluster point as the sets
increase and $N\to\infty$. Additivity, reversal of orientation
and the area bound pass to the mean. Finite sums on triangles
commute with it, and the omitted tails are bounded uniformly
by twice the Dirichlet tails. The resulting primitive has the
claimed invariance and total energy.
\end{proof}

\section{The real and complex activations}\label{h:sec-activation}

Keep the prime $\ell\ge5$ fixed as $k$ increases. Fix caps
$[l,u]\subset[0,1]$, $T=u-l>0$. For a real label write
$x$ for its fractional part in the ordinary representative of a
symmetric band. For a complex label use two real fractional
parts $x,y$. The number of digits needed to record a real or a
complex linear query will turn out to have the same leading
term. It is essential to distinguish the two complex directions
even though their costs agree.

A fresh quantum register on $Y$ means the ordinary wire
$Q_{|Y|^B}(ku)$ at temperature $u$. For a complex query $z$
and a symmetric list $(w_y)_{y\in Y}$, counted with multiplicity,
write $\Delta_u(a;z,w)$ for the fixed-scale displacement at $a$
with this fresh wire of the diagonal operation
\[
                       \exp(k w_y z(X)).
\]
It acts independently on each letter and replica. We say $a$
passes the test for $z$ if this displacement is $o(\sqrt r)$ for
every uniformly bounded symmetric list of $\ell$-power size.
The list may vary with $k$. For linear queries in the fractional
parts on a pad state we take the ordinary limit on symmetric
restrictions at each $k$, keeping the row and list fixed, before
the scale ultralimit. We justify this order below and give
the details of the odd-radix version of
\cite[\S\S F1--F8]{Adelic}.

\begin{proposition}[Complementary directions]\label{h:diamond}
There are a real Maxwell point $R$ and complex Maxwell points
$A^+,A^-$ on the same sample, uniformly localized at scale $k$,
passing the tests for $x,x+iy,x-iy$, respectively. Put
$m=\mathfrak m^{\otimes2}$. In the macroscopic order
\[
 \mathfrak m\le R,\qquad
 A^+\wedge A^-=m,\qquad A^+\vee A^-=R^{\otimes2}.
\]
The points are pure. Each of the four edges of the square
and the edge $\mathfrak m\le R$ has length increment $T$ and
squared distance $T^2$. The real increment is retained on
$[-\lfloor\log_\ell k\rfloor,0)$ in digit positions.
Reflection in the second real coordinate interchanges $A^+,A^-$.
Clipping from $[0,1]$ gives the same order classes as constructing
them in the smaller interval. For $G$ in a compact family of
absolute determinant-one real matrices, $\rho_{\rm lab}(G)A^+$
passes the test for $(1,i)G^{-1}(x,y)^{\mathsf T}$ and lies
within $T\sqrt r+O(1)$ of the step, using the directly constructed
representatives.
\end{proposition}

\subsection{Operations on a fresh wire}\label{h:phase}

We record the needed consequences of
\cite[Lemmas~F.1--F.5]{Adelic} and \cite[Appendix~A.3]{Padic}.
At a finite replica level $n$ combine the $n$ letters into one.
Normalize each invertible gate by removing a scalar to make its
determinant have modulus one. Its drift is the standard deviation
of the one-letter log singular values times $\sqrt{2/n}/k$,
because the log singular values add over the $B$ letters.
Bounded drift gives a $W$-isometry. When the labels have a common
tap at the quantum temperature, conditional unitaries cancel at
that tap, including all varying imaginary powers of a positive
diagonal. Thus displacement is at most drift by the matched
estimate \cite[Lemma~F.2]{Adelic}. The gates on the indicated
fresh factors have bounded base displacement by choosing the
common upper anchor as reference. They commute with replication
and all unused-slot permutations.

Here are two variants for labels with a tap at $l$ and quantum
wire at $u$. For a diagonal gate of drift $b$ depending on the
quantum index only through $D$, or on the label only through $A$
when $S$ has already been read at $u$, the respective bounds are
\begin{equation}\label{h:cost}
 b+2T\sqrt{2\mathrm H(D)/n},\qquad
 b+2T\sqrt{\mathrm H(A\mid S)/n}.
\end{equation}
Indeed move the equal-cell coordinate coding $D$ down to $l$
and back, or refine $S$ by $A$ and return. Use the ordinary
wire law in the first case, \eqref{h:entropy} in the second.
One additional binary factor can be moved in full at cost
$\log2$ inside the entropy. On exceptional words of vanishing
proportion replace the diagonal entries by one. The normalized
logarithms have bounded second moment, so the mean changes by
$o(1)$ and the quotient has bounded second moment and rank
difference of vanishing proportion. The low-rank rule of
\cite[\S B3]{Adelic} applies after the negligible renormalization.

For $|z|\le e^{-ak}$, $a\ge a_0>0$, and bounded symmetric
frequencies the displacement at such a reading is $O(e^{-ca})$
uniformly in the list length for large $k$, and also for fixed
$k$ as $a\to\infty$. This estimate applies as well to a
determinant-one two-by-two block holomorphic in $z$, equal to
the identity at zero and uniformly bounded on a fixed disk,
allowing dependence on the other quantum indices. We verify
the hypotheses of the thermal bit argument. The only exterior
calculation in \cite[Lemma~F.3]{Adelic} uses binary quantum
occupation registers. The scored exterior estimate
\cite[Theorem~B.1]{ATG} is for an ordinary spectral system on
the entire Euclidean flat, with error at most
$s\Delta_x\log(n+1)$ for $s$ inputs at width $\Delta_x$ and
$n$ colors. This applies to the geometric functional of
\Cref{sec:prices} in natural-log units. Both binary wires have
the required Gaussian law by \Cref{h:templates} on the same
sample. To make the change of alphabet explicit, adjoin a binary
quantum factor at $l$ with $Z=\diag(1,-1)$. Using the binary
estimate with this control and two hot bits gives the shear
$1+e^{-ak/2}Z\otimes E_{12}$ with displacement $O(e^{-ca})$,
by isolating a pair with two half-coefficients, reversing the
sign on the unwanted pair. For $|b(X)|\le1$, $b(X)Z$ is a
bounded linear combination of conditional unitary conjugates
of $Z$. For the real part $s$, average the two involutions
with diagonal $(s,-s)$ and off-diagonal entries
$\pm\sqrt{1-s^2}$, and do the same for the imaginary part.
The conjugations are free at the common tap. Commuting this
shear with $1+e^{-ak/2}Z\otimes E_{23}$ gives
$1+e^{-ak}b(X)\,1\otimes E_{13}$. This isolates the needed
conditional shear, with the auxiliary control canceled.

For any fixed alphabet remove the conditional scalar first.
Unitary conjugates of off-diagonal matrix units span the traceless
matrices. The holomorphic inverse function theorem on a basis
of them factors the determinant-one part near identity into
shears with coefficients bounded by a constant times the
entrywise error. This gives strong continuity even for a sequence
of parameters varying with $B$, with constants independent of
the common bottom. Thus \cite[Lemma~F.1]{Adelic} applies to
holomorphic conditional gates of locally bounded drift on the
closed convex $W$ hull of these readings. Indeed the displacement
bounds pass to the hull by convexity and disk comparison. The
fixed-alphabet bounds pass through bottom limits on compact
parameter subsets by uniform approximation of disk data.
In particular $q^{Y_0\mu}$ on a fresh lower anchor $Y_0$ of size
$M$ and a quantum list $|\mu|\le B_1$, symmetric with integer
entries, is a continuous $W$ map on $\C^\times$. With a hot
anchor the displacement is at most
$\sqrt2 MB_1|\log|q||/k$.

For uniformity in the list length pair opposite frequencies.
An odd-dimensional quantum register can first be doubled by
one independent bit at the same temperature. Apply a shear
with half the coefficient twice, conjugating the second time
by signs killing the unwanted pairs. The desired operation
is identical on both copies, so the bit cancels. For the
two-by-two factors above the coefficient series has terms
$b_j(w)(kz)^j$, $j\ge1$, $|b_j(w)|\le C^j$ by Cauchy estimates.
Write $b_j(w)/C^j$ as a sum of two unit phases. Two conjugations
depending on the pair index on the hot wire thus implement each
term in parallel. Since $(Cke^{-ak})^j\le e^{-ajk/2}$, the
thermal estimate sums geometrically. At fixed alphabet continuity
then removes the truncation. The same proof uses $z$ in place of
$kz$ for the general holomorphic blocks.

\paragraph{Exhausting the band.}
Fix $k$, a frequency list and a linear query in the fractional
parts. Let $\Delta_n$ be the displacement on $\rho_n a$ for a
pad state $a$, and let $\varepsilon_n$ be the distance to $a$
after appending the two product tails in the ambient space.
Then $\varepsilon_n\to0$ by canonical approximation. For $m>n$
extend $\rho_n a$ to radius $m$ by those tails. At this product
the old gate still has displacement $\Delta_n$. The quotient of
the new gate by the old one uses just the independent added cold
digits and the same fresh quantum wire. These digits add less
than $\ell^{-n}$ per coordinate without a carry. The difference
query is therefore $O(\ell^{-n})$, so the small query estimate at the cold anchor
gives displacement $o_n(1)$ at fixed $k$, uniformly in $m$.
Replacing the product by $\rho_m a$ costs at most twice their
distance in the displacement comparison. Hence
\begin{equation}\label{h:phaselimit}
   |\Delta_m-\Delta_n|\le 2(\varepsilon_m+\varepsilon_n)+o_n(1).
\end{equation}
This proves ordinary convergence. The argument also allows an
additional query on finitely many fixed digit positions, since
it cancels from the quotient for large $n$. We have used the
appended tails only in the ambient metric.

\paragraph{Using only the lower cap.}
Let $F_t^A$ be the asymptotic flow to the $A$ reading at its
reading speed. For any lower-capped $x$, $\Delta_u(F_t^A x;z,w)$
is nonincreasing in $t\ge0$. For bounded $z,w$ with $z$ a
function of $A$, it is $O(1)$ for $t\ge T$, and the initial
bound is $O(1)+2T\sqrt{\mathrm H(A)}$. These assertions are
valid on the stabilized space. To see this, the lower cap gives
conditional special unitary operations at $l$. A fresh $X'$ at
$l$ controls the unitaries, as does $X'+X$ by conjugation. A
commutator supported at specified values of these two controls
isolates each pair. Special unitaries are commutators, by
diagonalizing and taking successive quotients against a cyclic
permutation. For paired frequencies the diagonal gate at $l$
is a product of three conditional special unitaries and two
unconditional diagonal matrices $D=\diag(e^{kC},e^{-kC})$ on
each pair, for $C\ge\max|wz|$. Indeed the largest log singular
value of $DUD$ varies continuously from $2kC$ to zero as $U$
runs from the identity to the signed swap. Leave unpaired zeros
alone. The cost of the two fixed matrices is bounded by matched
drift on the quantum wire.

Raise the reading and quantum temperature together. From $c_l$
their displacement stays bounded by the matching estimate, using
the equal-cell coding for $A$. The corresponding ray from $x$
stays at bounded distance. Thus its displacement, convex and
bounded above on a ray, cannot increase. After time $T$ hold
the quantum temperature fixed. For this second assertion start
a comparison ray at $c_u$, with all labels tapped at $u$, which
also proves monotonicity at fixed temperature for arbitrary $z$.
The lower cap persists by the same comparison with controlled
addition to a fresh $c_l$. This argument concerns the actual
ray from $x$ and uses no assumption on the birth of $x$.

Finally, translation by a label function $J(X)$ on a fresh hot
cyclic anchor costs at most the corresponding translation on its
quantum wire. Append both factors $C,Y$ at $u$ and translate
them simultaneously. In the first crossing of \Cref{h:bottom}
use $C,Y$ as the two coordinates, with moving top from $l$
through $u$. At $l$ the cost is just the quantum displacement
by lower control. On the entire branch above $u$, $Y-C$ does
not change, so the displacement is exactly the classical cost.
Convexity gives the claim. Fourier conjugation on the quantum
wire identifies its translation with the complete list of
characters.

\subsection{A sharp lower bound and near equality}\label{h:phasebound}

Take a fixed number $s$ of disjoint one- or two-register blocks
with queries
$x_i$ or $x_i+\tau_i y_i$, where the $\tau_i$ stay bounded.
For a lower-capped state $a$ passing all tests,
\begin{equation}\label{h:phaseboundeq}
                 d(a,p_0)^2\ge sT^2r-o(r).
\end{equation}
Two such states attaining this bound up to $o(r)$ are at
distance $o(\sqrt r)$. If the upper cap also holds, the
graded block of the first $\lfloor\log_\ell k\rfloor$
fractional digits of the first coordinate of each test has
length $us r+o(r)$ before subtracting the cold reference.

Indeed, write $K=\ell^{\lfloor\log_\ell k\rfloor}$ and
$J_i=\lfloor K x_i\rfloor$. Let $Q$ read the lower digits
of these first coordinates and all other coordinates. Flow $a$
and $p_0$ towards $Q$ for time $t\ge T$. The differences
$z_i-J_i/K$ depend only on $Q$. Taking
$w_\mu=2\pi i\mu/k$, $-(K-1)/2\le\mu\le(K-1)/2$, the preceding
estimates now give displacement $\delta=o(\sqrt r)$ for
translation by $J=(J_i)$ on $V=(\Z/K)^s$ at $u$, uniformly for
all these times. With $L=s\log K$, subadditivity on the
independent coordinates $(J+V,V)$ gives
\[
 h_{F_t^Q a}(J)\le h_{F_t^Q a\otimes c_u}(J+V)
                 \le -uL+\sqrt L\,\delta .
\]
For the flowed step the reading is $-lL$. Contraction and
\eqref{h:finite} give \eqref{h:phaseboundeq}. The midpoint of
two passing states passes by convexity. Midpoint comparison
then proves uniqueness up to the stated error. For grading,
projection onto the product in $Q$ and its kernel can only
decrease the $J$ height since its reading ray is split, and
translating $Q$ back leaves that height unchanged. Take
$t\to\infty$ at each fixed band and grade the kernel by its
quotient $J$. The preceding uniform inequality and upper cap
give the length assertion.

\subsection{Equal-fiber boundary readings}

We realize the lower bound by a $W$ center as in
\cite[Proposition~F.11]{Adelic}. The following choice of boundary
partition gives exact $\ell$-power sizes. Use depth
$R_0=\lceil4k\rceil$ and truncate $z=x$ or $x+iy$ there, obtaining
$z_0$. For each low letter $\alpha$ start a bounded holomorphic
disk at $\sqrt k\,z_0(\alpha)$ exiting near the square lattice,
using holes of radius $e^{-2k}$. By \cite[Lemma~F.10]{Adelic}
the radial exit law has tail $O(e^{-cA})$ for displacement
greater than $C A\sqrt k$, $A\ge1$. Use a constant disk for
a point already in a hole. Take a common parameter for all the
disks. At fixed $k$ there are finitely many, so choose a common
outer cutoff making the probability that any disk hits the outer
boundary at most $k^{-2}$. The mean square of the exit values
$\zeta_\alpha$ is $O(k)$. No independence among exits is required.

On a successful boundary parameter order the low letters by
their exit lattice points $J(\alpha)$, breaking ties in a fixed
order. Divide them into $K'=\ell^{\lceil\log_\ell k\rceil}$
consecutive equal blocks and read the block index $S$ and all
nonnegative digits at $u$, leaving the complement at $l$.
At failure use any fixed equal partition. These data are measurable
with finite range. If $p_j=\Pr_\alpha(J=j)$, at most $K'p_j+2$
block indices meet that fiber. Hence by Jensen's inequality
\begin{align*}
 \mathrm H(J\mid S)&\le\sum_{p_j>0}p_j\log(1+2/(K'p_j))\\
 &\le\mathbb E_\alpha |J|^2/k+
       \log\left(1+\frac2{K'}\sum_{j\in\Z^2}e^{-|j|^2/k}\right).
\end{align*}
The integral on the successful part is $O(1)$. Thus the $W$
center $v$ has lower cap, $\mathcal L(v)\le Tr+O(1)$ and
$d(v,p_0)^2\le T^2 r+O(1)$. Indeed at each boundary point only
a $K'$-cell factor changes from the step. Use harmonicity of
the length and comparison of distance, approximating finite-range
data in mean distance by continuous data in their convex hull
as after \cite[Lemma~F.10]{Adelic}.

For bounded lists vary the query along the disk as
$\zeta_\alpha/\sqrt k$ with the holomorphic value at the running
parameter. By \Cref{h:phase} the center displacement is bounded
by the boundary mean. At success replace the query by $J/\sqrt k$
using the exponentially small query bound. For the latter gate
the drift is bounded in mean by the second moment estimate,
and the refinement cost by \eqref{h:cost} and the entropy estimate.
At failure even sending the whole low letter costs $O(\sqrt k)$
in addition to drift. The discarded fractional tail costs $O(1)$
uniformly in all extensions by the same small query bound. This
proves $\Delta_u(v;z,w)=O(1)$. These comparisons can first be
made at fixed bottom. On the fixed finite list the boundary
distances to the step are uniformly bounded as the bottom tends
to $-\infty$, and the continuous approximations and comparison
give the same center in the limit. To allow lists of uniformly
bounded second moment, round opposite entries to opposite Gaussian
integers $V$. The integer part has bounded entropy by comparison
to weights $e^{-|V|^2}$, so costs $O(1)$ by the first estimate of
\eqref{h:cost}. The remainder is uniformly bounded.

\paragraph{Preserving the test under rotation.}
We detail the change to \cite[Proposition~F.12 and
Corollary~F.13]{Adelic}. On $q=2^b$ independent copies use the
joint gate with exponent $k w^{\mathsf T}L\{X\}$, where $L=1$
or $(1,i)$ acts on each copy, and divide distance by $\sqrt q$.
At fixed $k,q$ the displacement extends continuously to joint
symmetric frequency laws with finite second moment in quadratic
Wasserstein distance. Indeed repeat two lists to common $\ell$-power
length and choose a minimum-cost matching by doubly stochastic
decomposition. On $\ell^h$ repetitions take pairs of that matching
and its negative. In the last repetition match opposite pairs
to opposite pairs, with the leftover zeros matched. The excess
squared cost is at most $2\ell^{-h}$ times the sum of second
moments. Such symmetric lists are dense by truncation and
rounding masses in opposite pairs, putting the excess at zero.
Under any joint symmetric coupling the displacement difference
is bounded by the displacement of the difference list, since
repetitions and permutations of a quantum wire preserve the
metric. For a difference list of vanishing second moment round
on a fixed fine lattice. Its rounded value $D$ has vanishing
entropy, by
\[
 \mathrm H(D)\le\log\sum_{\xi}e^{-A|\xi|^2}+A\mathbb E|D|^2
\]
with the sum over lattice points, first taking the limit and then
$A\to\infty$. Apply \eqref{h:cost} to the rounded part and the
fixed-$k$ small query bound to each remaining coordinate as
the mesh tends to zero. This proves the extension and
subadditivity for jointly symmetric sums.

Independent standard circular Gaussian entries now give an
$O(1)$ displacement independent of $q$, by the one-copy bound
and the product metric. Their joint law is invariant under
$U^{\mathsf T}$ for the orthogonal or unitary mixing $U$.
Every bounded symmetric variable $b_0$ is a bounded sum of
differences with Gaussian marginals. Indeed choose uniformly
one of $m_0$ pairs, putting $\xi+b_0/2,\xi-b_0/2$ there with
independent smooth compactly supported symmetric noise $\xi$.
The common density $f$ satisfies $f/m_0\le\gamma$ for the
Gaussian density $\gamma$ and $m_0$ sufficiently large depending
only on the bound. In the other pairs use identical entries
of density $(\gamma-f/m_0)/(1-1/m_0)$. Repeat independently
in each coordinate. Thus the same uniform bound applies to
$U^{\mathsf T}w$ for independent entries from any bounded
symmetric list.

On the band of radius $n$, condition on the hot pool before
averaging and let $Y$ result from its translation followed by
the grid rotation of $X$. The error
$b'=L\{Y\}-UL\{X\}$ has norm $O(\sqrt q)$, so
$q^{-1}\mathbb E_w|w^{\mathsf T} b'|^2=O(1)$ by independence
and zero means. Given the pool and $\lfloor X\rfloor$ one can
specify $b'$ within $O_q(\ell^{-n})$ at entropy cost
$O(q)+o_n(1)$. Indeed the old unit cube determines the affine
piece except on $O_q(\ell^{-n})$ of the letters, where the
entire letter can be sent. Predict the new integer part from
the old corner. Its integer correction has squared norm
$O(q)+o_n(1)$ by orthogonality, so use the lattice entropy
bound. The real representation $G$ of the rotation satisfies
$LG=UL$, which cancels the fractional term in the prediction.
Apply \eqref{h:cost} since the old integer part and the pool
are read hot. The remaining small query costs $o_n(1)$ at
fixed $k,q$. The estimates are uniform in the pool and pass
to the convex $W$ hull, the hot projection and finite rotation
averages by comparison. For fixed $k,q$ first approximate the
orbit average by a finite barycenter. Use the same finitely
many rotations on every sufficiently large band. Their extended
representatives converge in the ambient metric, so the barycenters
converge by contraction. Replacing an input by a point at
distance $\delta$ changes the displacement by at most $2\delta$.
Thus the bound holds for the ordinary upper limit in $n$.
Let the finite barycenters approach the compact orbit average
and finally let the prefix grow as in \Cref{h:marker}.

The resulting Maxwell point has the distance and length bounds
of \eqref{h:rotation} and passes the test. By
\eqref{h:phaseboundeq} it is at distance $o(\sqrt r)$ from $v$
in the ambient space. For the final change of frame in
\Cref{h:diamond}, approximate on a band by $v$ and use the
same integer correction argument with no pool and query
$LG^{-1}\{Y\}$. The main term is $L\{X\}$. The correction has
bounded second moment in either direction for a fixed compact
family of $G$, also giving displacement $O(1)$ for the step
by \eqref{h:entropy}. This calculation uses the finite permutation
on the extended $v$, without requiring $v$ to be a pad point.

\begin{proof}[Proof of \Cref{h:diamond}]
Take $R,A^+$ to be the two Maxwell points just constructed and
$A^-$ the indicated reflection. Their high tails give the lower
marker bounds, including after reflection by order invariance.
For each point $a$ and corresponding marker $m_0$ we now have
in macroscopic units
\[
 T^2\le d(a,m_0)^2\le T D_0(a,m_0)\le T^2
\]
by \eqref{h:phaseboundeq}, \eqref{h:metricD} and \eqref{h:rotation}. This gives
saturation, purity and the length increment. The graded-block
assertion following \eqref{h:phaseboundeq} gives the real-band
claim since the marker is cold there in order.

Tests pass upwards in the order. Conjugate the test on the
smaller input by addition of the larger label, whose displacement
is $o(\sqrt r)$ by \eqref{h:shear}. Cancel the original phase.
The remaining query is the same one on the larger input up to
a bounded combination of finitely many carry bits, costing $O(1)$
by the lower-cap estimate. Hence $A^+\vee A^-$ passes both tests
and, by their sum and difference, the two independent real tests.
Its length gain over $m$ is at most $2T$ by modularity. The
two-test bound gives equality and saturation. The same applies
to $R^{\otimes2}$ by the product rule. The uniqueness assertion
gives zero macroscopic distance. To pass to order, for two such
pure points $a,b$ above $m$, zero distance implies $a-s\le b$
for each fixed $s>0$ by \cite[Theorem~D.12]{Adelic}. The point
$(a-s)\vee m$ lies below both and has deficit from $a$ equal to
$s D_0(a,m)/T$ for $0<s<T$, by saturation. Let $s\downarrow0$
and reverse the roles. Thus the join is $R^{\otimes2}$ in order,
and by length the meet is $m$.

Perform both clipping interpolations on each finite band, with
the constant anchors on that same band, before exhausting it.
For upper clipping of a unit-cap point use the geodesic from
the cold anchor, simultaneously interpolating the quantum wire
from cold to hot. At the cold end the gate is matched and its
displacement bounded. At the original end the test passes.
Convexity proves passage at the new temperature. For lower
clipping interpolate with the new upper anchor holding the
quantum temperature fixed. These are the clips in order by
purity. The marker keeps both tails under clipping, and the
length gains multiply by the new width. The same uniqueness
and order argument identifies the directly constructed points.
\end{proof}

\subsection{Detection at a moving exponent}

The following estimate will ensure that a nonzero part of each
edge survives a very small change in a wire coefficient.

\begin{lemma}\label{h:detection}
Let $\beta_k\to\beta\in(0,1)$ along the scale ultrafilter.
With $t_k=e^{-k^{\beta_k}}$ in wire coordinates, in fixed-scale
defect units,
\[
 \lim_k\frac{D_0(t_k\cdot R,\mathfrak m)}{Tr}\ge 1-\beta .
\]
\end{lemma}
\begin{proof}
Take $s=\ell^{-h}\in(t_k/\ell,t_k]$. This replacement costs
$O(1)$ in defect by \eqref{h:max}. Let $a$ be the high output
for $\mathfrak m,s\cdot R$. We show that the query $s\{v\}$
passes on $a$, where $v$ is the full label. On $s\cdot R$ the
query $\{sv\}$ passes by shifting the digits up by $h$.
Indeed $h$ is fixed at each $k$, so \eqref{h:phaselimit} allows
the radii $n+h$. The shifted representative on $[-n,n+2h)$
is at vanishing distance from the new radius-$n$ representative
with the extra hot tail, since both approach $s\cdot R$.
For $n>h$ the query ignores that tail and reads exactly the
original fractional part. On $\mathfrak m$ the query
$\{s\lfloor v\rfloor\}$ passes by its bounded distance to the
step and matching on the hot digits. Both tests pass upwards
as before, with the additional bounded fractional carry in the
integer-part calculation. Their difference is exactly $s\{v\}$
since $1/s$ is an integer.

Fix $0<c<1-\beta$ and $0<\delta<c$ with $c+\delta+\beta<1$.
Take a block of $d\le\lfloor\delta\log_\ell k\rfloor$ digits
ending at depth $j\le\lfloor c\log_\ell k\rfloor$. Write
$M=\ell^j$, $B_1=\ell^d$, $J=\lfloor M\{v\}\rfloor$. On a
sufficiently large finite band flow $\rho_n a$ toward the
quotient modulo $\ell^{-j}\Z$ for time $\tau\ge T$, obtaining
$x_\tau$. Adjoin a fresh cold $Y$ of size $M$ and a quantum
wire at $u$ indexed by the symmetric integer representatives
$\mu$ modulo $B_1$. At this product $P$ set
\[
 L_{n,\tau}(q)=d(q^{Y\mu}P,q^{[Y+J]_M\mu}P),\qquad q\in\C^\times .
\]
Here $[\,]_M$ takes the least nonnegative residue. The lower
cap fixes translation of $Y$ by $J$, so the second map is a
fixed permutation of the first. Hence $L_{n,\tau}$ is
subharmonic by \Cref{h:phase}. Moving the cold register to
the hot temperature and back gives
\[
 L_{n,\tau}(q)\le4T\sqrt{\log M}+C(MB_1/k)|\log|q|| .
\]
On $|q-1|\le b=s/(4MB_1)$ cancel the common phase. The remaining
exponent is $(J-M\mathbf{1}_{Y+J\ge M})\mu\log q$. With
$w_\mu=M\mu\log q/(ks)$, $|w_\mu|\le 1/(4k)$, this gives
\[
 L_{n,\tau}(q)\le\Delta_u(\rho_n a;s\{v\},w)+O(1).
\]
Indeed $\{v\}-J/M$ is read by the flowed quotient, and the
wrap costs only one bit. Use the lower-cap flow estimates.
For the supremum $E_n$ over $\tau\ge T$ and this disk we have
$\limsup_n E_n=o(\sqrt r)$ in the scale limit. Indeed at fixed
$k$ take a subsequence realizing the upper limit and pass to
a further subsequence on which near-maximizing parameters $q$
converge. The modulus of continuity in $q$ is bounded by twice
that of the fresh gate, independently of $n,\tau$. Substitute
the limiting parameter before applying the displayed estimate.
The list now depends only on $k$, and \eqref{h:phaselimit}
applies along the chosen subsequence.

Outside this disk compare with the harmonic majorant
\[
 E_n+C'\frac{MB_1}k
       \left(2\log\frac{2|q-1|}b-\log|q|\right),\qquad C'>C+1 .
\]
It dominates on the disk boundary and near zero and infinity
at fixed $k,n$. At $q=e^{2\pi i/B_1}$ this gives
$E_n+O((MB_1/k)\log(4/b))=E_n+o(1)$, since the exponent is
at most $c+\delta+\beta-1+o(1)$. Here $B_1\mid M$, so Fourier
inversion and the cyclic crossing give the same upper bound
for displacement by $J\bmod B_1$ into a fresh hot anchor.
The height and projection argument of \Cref{h:phasebound}
gives length at least $u\log B_1-o(r)$ on this block. The
kernel of the first quotient is $\ell^{-j}\Z/\ell^n\Z$
and the block is its quotient by
$\ell^{-(j-d)}\Z/\ell^n\Z$. The bound holds before taking
$\tau\to\infty$ uniformly in that time. The marker has length
$l\log B_1+O(\sqrt{\log B_1})$ here. Partition the first
$\lfloor c\log_\ell k\rfloor$ fractional digits into a bounded
number of these blocks. The remaining graded increments are
nonnegative by order. Thus the length gain is at least
$Tcr-o(r)$. Let $c\uparrow1-\beta$ and use \eqref{h:low}.
\end{proof}

\section{An elliptic comparison on the selected sample}\label{h:sec-theta}

The square of \Cref{h:diamond} will be extended by heat flow.
We need small energy at a time much shorter than $k\log k$,
starting with an arbitrary homogeneous field near the prescribed
activation. We prove the required extension of
\cite[Theorem~F.16]{Adelic} to the present labels. The alphabet
sizes below are fixed when taking the cloud limit, even when
they will later tend to infinity. The two-dimensional quantum
factor stays binary throughout.

Put $D_{\rm ref}=\diag(1,-1)$,
$L_\gamma=D_{\rm ref}\gamma D_{\rm ref}$ and
$Y=\Gamma(3)\backslash\mathbb H$ with curvature $-1$. Write
$\rho_{\rm lab}(L_\gamma)$ on each pair of labels. A homogeneous
field has lift equivariant for the full $\mathrm{SL}_2(\R)$
action. We use the energy heat flow of
\cite[Proposition~C.22, Theorem~C.25 and Corollary~C.26]{Adelic}
with the hypotheses verified in \Cref{h:energy}.

\begin{theorem}[Heat comparison]\label{h:heat}
In unit caps let $F$ be Lipschitz and homogeneous on $q$ real
pairs with $q$ fixed and
$d(F(i),(A^+)^{\otimes q})=o(\sqrt r)$ in fixed-scale units.
For any $0<t=o(kr)$ the heat flow satisfies
\[
 \sup_{\tau\in\mathbb H}d(F_t(\tau),F(\tau))=o(\sqrt r),
 \qquad J(F_t)=o(r/t).
\]
In particular one may take $q=2$ and $t=kr^{3/5}$. We require
no splitting of $F$.
\end{theorem}

The proof first makes a field of energy $O(1/k)$ on an enlarged
band. The quasi-periods of its theta functions will identify this
field by the phase test. At the end we use the variational
inequality on the enlarged band before removing the auxiliary
factors.

\subsection{The theta matrix and the mesh}\label{h:theta}

Set $P=\ell^{\lceil\log_\ell\sqrt k\rceil}$,
$M=\ell^n/P$, $N=P^2M$ for sufficiently large $n$ at fixed $k$.
For $s$ on the band $(\ell^{-n}\Z/\ell^n\Z)^2$ write
\[
 Ps+b=a+f\pmod N,\qquad b=(N/3,0),\quad
 a\in(\Z/N)^2,\quad f\in[0,1)^2 .
\]
The two coordinates $a,f$ are independent uniform on their
respective meshes since $1/(PM)=\ell^{-n}$ and $N/P=\ell^n$.
The shift is fixed modulo $N$ by $L_\gamma$ for $\gamma\in\Gamma(3)$.
In every cusp chart after an integral unimodular change, $2f$
is nonintegral with denominator dividing $3M$ because
$3\nmid 2MN$. Thus the distance to the half lattice is at
least $1/(6M)$ in the maximum norm. The transformed mesh is
still a translate of the full mesh of step $1/M$. Its proportion
within distance $u$ of the half lattice is $O(u^2)$, by counting
squares above this threshold. For nonzero frequencies
$\rho\in(N^{-1}\Z/\Z)^2$ the analogous assertion holds near zero.

Use $e(x)=\exp(2\pi i x)$, $[v,w]=v_1w_2-v_2w_1$ and
$z_v=v_1+\tau v_2$. As in \cite[Lemma~F.17]{Adelic}, put
\begin{align*}
 \theta(z)&=\sum_{d\in\Z+1/2} e(d^2\tau/2+d(z+1/2)),\\
 T_j(z)&=\sum_{d\in2\Z+j}e(d^2\tau/4+dz),\qquad j=0,1,\qquad
 \eta^3=-\theta'(0)/(2\pi).
\end{align*}
Use the branch of $\eta$ starting with $e(\tau/24)$.
Take output coordinates $(a,\sigma)$, $\sigma=\pm1$, Fourier
transforming $a$ so translation by $t$ multiplies frequency
$\rho'$ by $e(-[t,\rho'])$. In each block of the gate
$\mathcal G$ the row $\sigma$ uses $\rho'=\sigma\rho$ and
the columns are indexed by $j$. For $\rho\ne0$, choose a bounded
rational half lift $2w=\rho\bmod\Z^2$. The rows are
\begin{equation}\label{h:thetaG}
 G_\tau(f,\rho)_\sigma
    =\eta e(2\sigma w_2 z_f+w_2 z_w)
             \frac{(T_0,T_1)(z_f+\sigma z_w)}{\theta(z_f)^2}.
\end{equation}
Take the identity block at zero. In using the gate remove a
single global scalar to normalize the determinant.

The analytic identities in the proof of \cite[Lemma~F.17]{Adelic}
are independent of the meshes. We give their application here.
The quasi-periods $-1,-e(-z-\tau/2)$ for shifts $1,\tau$
give one simple zero of the odd theta function per period cell
by the argument principle. Half-sum and half-difference of
opposite-parity series indices run over $(\Z+1/2)^2$, giving
\[
 T_0(z+v)T_1(z-v)-T_1(z+v)T_0(z-v)=\theta(2z)\theta(2v).
\]
Thus \eqref{h:thetaG} is invertible. On any compact set of
parameters both log norms of a nonzero block and its inverse
are bounded above by
\[
 C\left(1+\log^+\frac1{\operatorname{dist}(2f,\Z^2)}
           +\log^+\frac1{\operatorname{dist}(\rho,\Z^2)}\right).
\]
The mesh bounds give uniform moments of every fixed order.

For the transformation law put
$S(f)=e(f_2z_f/2)\theta(z_f)/\eta$ and
$U(f)=e(f_2z_f)(T_0,T_1)(z_f)/\eta$.
The row is $e([f,\sigma w])U(f+\sigma w)/S(f)^2$.
Shifting $f$ by $t\in\Z^2$ multiplies it by $e([t,\sigma\rho])$.
Changing the half lift by $h\in\frac12\Z^2$ multiplies on the
right by $e([h,w])P_h$, with $P_h$ sending the row entry of
index $j+2h_2\bmod2$ to index $j$ with factor $e(jh_1+h_1h_2)$.
These follow by shifting the summation index. Under the modular
generators $\tau\mapsto\tau+1,-1/\tau$, with the simultaneous
label change $L_\gamma$, the factors on $S$ are respectively
$e(1/12),-i$ and those on $U$ are $e(-1/24)\diag(1,i)$ and
the normalized binary Fourier matrix, by the theta transformation
in \cite[\S F9]{Adelic}. The pairing is invariant.
On writing $L_\gamma f=f'+t$, the correction from $-t$
is exactly the Fourier phase for $a\mapsto L_\gamma a+t$.
Thus the output action is the permutation of the band labels
with $\sigma$ unchanged, and the input action permutes $f$
and acts unitarily on $(\rho,j)$ independently of $f$. Both
are finite. Indeed the two-by-two generators normalize the finite
Pauli group generated by the swap, the sign matrix and $iI$.
Its commutant is scalar and all determinant phases at fixed
levels have bounded order.

For the cusp correction let $d(x)=\operatorname{dist}(x,\Z)$
in this formula only. The column orders for $\rho\ne0$ are
\[
 v_j=\min_{\sigma=\pm1}d(f_2+\sigma w_2+j/2)^2
                      -d(f_2+1/2)^2+1/24 .
\]
Put $v_j=0$ at zero frequency. Completing the squares gives
these lower orders. The smaller of $d(f_2\pm w_2)$ gives
the minimum for column zero and the larger gives it for column
one, so they can occur on different rows even at ties.
In the determinant identity the change of indices preserves
the individual exponents. The two lowest theta coefficients
cannot cancel since neither $2f$ nor $2w$ is integral. The
determinant order is therefore exactly the sum of the two
column orders. After multiplying the columns by $e(-\tau v_j)$
the matrix extends holomorphically and invertibly at each cusp
on a finite normal cover trivializing the monodromies and
clearing the rational exponents. We use each chart's own column
basis. The orders are uniformly bounded and Lipschitz in $f$,
so zeroing fractional digit $i$ of that chart changes them by
$O_\ell(\ell^{-i})$.

\subsection{Cost at the cusps}

Give the label $f$ interval $[-D,0]$ and $(\rho,j)$ a quantum
wire at $1$, calling this input $I$. Raise the top of $f$ to
$1$ to obtain $I_*$. Write $O_*$ for the analogous matched
output with $(a,\sigma)$ at $1$. Then $d(I,I_*)^2=2\log M$.
The input action fixes both inputs, and the output permutation
fixes $O_*$ by the common tap. Work on the smooth compactification
of the finite normal cover and divide energy by its degree.
Fix $H$ large enough that the cusp regions $y=\Im\tau>H$
are disjoint. We construct a field $\psi_D$ equal to
$\mathcal G I$ on the core with
\begin{equation}\label{h:cusp}
 J(\psi_D)/\deg\le C_\ell/k+C_\ell(H)/k^2 .
\end{equation}
The constants are independent of $M,N,D$. The construction is
that of \cite[Proposition~F.18]{Adelic}. We check the uniform
estimate, which is essential when the band expands.

We use the gauge difference rule \cite[Proposition~C.20]{Adelic}.
On a region where two inputs and outputs differ only on a compact
subset and outputs are obtained by the same gate, the changes
in energy agree. Here input values on any such compact set lie
in the closed convex $W$ hull of $I,I_*$ and their transforms
by compact families of constant conditional gates. The relative
gate estimate in \Cref{h:phase}, also after conjugation by this
compact family, gives uniform local H\"older control, including
varying parameter sequences. The sampled hole solutions stay
in that hull by \cite[\S C6]{Adelic}. The holomorphic action
therefore sends them to $W$ maps continuous to the boundaries.
These are the two local requirements of the rule. We will cut
off the two input tails together outside the region of change,
keeping the common output extension there.

At each cusp the matched ray
$r_*(s)=\diag(\exp(2\pi s v_j))I_*$ has speed
$2\pi\sqrt2\,\operatorname{sd}(v)/k=O(1/k)$ by matched drift
and the real-power statement of \cite[\S F1]{Adelic}.
Define $\psi_*=\mathcal G I_*$ on the core and
$\psi_*=\mathcal G r_*(y-H)$ on the tails. The imaginary phases
fix $I_*$, so the preceding column correction makes the field a
$W$ map on the open tails including the filled cusps. It is
Lipschitz on the compactification at fixed levels. On
$H+1\le y\le H+2$ its distance from $O_*$ is $O_H(1/k)$ by
the uniform second moment and matched drift. Use the base
cusp period for this bound, since both matched states are invariant.
On this collar use the two opposite geodesic interpolations
between $\psi_*,O_*$ at weight $\sin^2\vartheta$, with
$\vartheta$ increasing linearly from $0$ to $\pi/2$ and constant
outside. By \cite[Propositions~C.18--C.19]{Adelic} the sum of
energies increases by at most
$\int d(\psi_*,O_*)^2|\nabla\vartheta|^2$. The field starting
at $\psi_*$ cannot lose energy by local minimality. Thus the
one starting at $O_*$ has normalized energy $O_H(k^{-2})$,
since the sum of the lifted cusp widths over the degree equals
the base width. Apply the gauge difference rule to this last
field and $\psi_*$. Their inputs agree beyond $H+2$ and
can both be stopped at $H+3$. The stopped reference input
costs $O(k^{-2})$ along a ray of speed $O(1/k)$, and the
other input has nonnegative energy. This proves
$J(\psi_*)/\deg=O_H(k^{-2})$.

Now put $L=\max(1,k\log M)$ and replace the reference input
by $I$ on the core, interpolating at constant speed to $r_*(L)$
over height $L$ and then following the original ray. This
defines $\psi_D$ by applying the gate. The gauge difference
rule, stopping both input rays at height $H+L+1$, gives as
energy change per unit cusp width
\[
 \frac{d(I,r_*(L))^2-d(I_*,r_*(L))^2}{2L}
 \le b_*(I)-b_*(I_*)+\frac{d(I,I_*)^2}{2L}.
\]
The inputs depend on one real variable and the area term vanishes.
Here $b_*$ is the speed-weighted Busemann reading and the
inequality is \eqref{h:finite}. The last term is at most $1/k$.
Lower the two coordinates of $f$ one digit at a time. For digit
$i$ compare with the ray using the array of orders with this
digit set to zero. Its reading does not change at this step,
since this digit then factors out. The two rays at time $s$
are at distance $O_\ell(s\ell^{-i}/k)$ by matched drift.
The four-point inequality applied to the two ray points and
the before and after inputs, at distance $\sqrt{\log\ell}$,
bounds the reading change by $O_\ell(\ell^{-i}/k)$ after
division by $2s$ and passage to infinity. Summing proves
\eqref{h:cusp}. The empty sum covers $M=1$. At fixed levels,
height and cover the input path has Lipschitz bound independent
of $D$, and the gate on the compact changing part has the uniform
H\"older bound above. The deep matched tails give the same
uniformity on the compactification.

\subsection{A single descent to classical readings}

On a compact set of $\tau$ use the exit disks of
\cite[Lemma~F.10]{Adelic} from $z_f$ to holes of radius
$e^{-2k}$ about $z_{n(f)+\alpha}$, with
$\alpha\notin\tfrac12\Z^2$, $n(f)\in\Z^2$. Fix the translate
$\alpha$ throughout. If $z_f$ already lies in a hole, use the
constant disk and that hole's index. Use a common parameter.
If any disk exits through the outer
boundary put all $n(f)=0$ there. Write $S=a+n(f)\bmod N$.
A central step of \cite[Lemma~F.19]{Adelic} here gives
\begin{equation}\label{h:quantum}
 d\left(\mathcal G I,\,
 W_0\big(f[-D,0]\otimes Q_S(k)\otimes Q_\sigma(k)\big)\right)=O(1),
\end{equation}
where $W_0$ denotes the center of the indicated boundary data.
We verify the approximation, in particular uniformity at small
nonzero frequencies.

View \eqref{h:thetaG} as a meromorphic matrix in $z=z_f$.
For nonzero $\rho$ multiply by $\theta(z)^2$. The determinant
then has simple zeros precisely at the half lattice, and the
kernel lines are periodic by the integral translation formula.
For each of the four classes $C$ choose a special unitary
matrix taking the first basis vector to the kernel. Express
it as a uniformly bounded product of elementary shears with
bounded coefficients, by elimination near identity and compact
connectedness of $\mathrm{SU}(2)$. With $U(z)=\theta(2z)$
multiply each coefficient for this class by
\[
 F_C(z)=U(z)\sum_{\xi\in C\bmod\Z}
                 \frac{\pi\cot(\pi(z-\xi))}{U'(\xi)} .
\]
The reciprocal derivatives decay as a Gaussian in the vertical
period by quasi-periodicity. Thus $F_C$ is entire, equals one
on this class and zero on the others, and
$\log^+|F_C(z)|=O(1+|z|^2)$ by the same quasi-periodicity and
the maximum principle on small circles. Right multiplication
by the four corrected products makes the first column vanish
at every such zero. Divide this column by $U(z)$. The resulting
matrix and inverse are entire. Keep the identity at $\rho=0$.

For arguments $\zeta(f)$ avoiding the half lattice set
\[
 B(f)=1+|\zeta(f)|^2+
      \log^+\big(1/\operatorname{dist}(\zeta(f),
                  \tfrac12(\Z+\tau\Z))\big).
\]
The cost of the modifications on $I$ is
$O(1+\sqrt{\mathbb E_f B(f)^2}/k)$. Indeed the scalar and
column corrections use only the bit and the zero-frequency
event in \eqref{h:cost}. For a shear of coefficient
$c(\rho)F_C(\zeta(f))$, write $c(\rho)$ as a sum of two numbers
of a common fixed modulus, also at zero. Their phases are
implemented by diagonal quantum unitaries. Only the bit has
to move down to the common tap, where log singular values
are $O(B(f))$ and matched drift applies.

At the center the mesh estimate bounds the second moment of
$B$. On successful exits the fourth moment of $|\zeta|$ is
$O(k^2)$ and there is uniform separation from the half lattice.
Period translation acts by $a\mapsto a-n(f)$ on output, so the
coordinate read after translation is $S$. At $z_\alpha$ the
remaining matrix is independent of $f$ and has bounded second
log moment as before. To control the perturbation of this
matrix by $|v|\le e^{-2k}$, the relative block
$G(z_\alpha,\rho)^{-1}G(z_\alpha+v,\rho)$ has determinant
independent of nonzero $\rho$ by the addition identity. It
is uniformly bounded on a fixed disk. Near $\rho=0$ use a
lift $w$ near zero, and in both blocks subtract the first
row from the second and divide the difference by $\|w\|$.
This common left operation preserves the relative block.
The entries are bounded by differentiation and at $v=0$
the new determinant is bounded away from zero by the simple
theta zero. Away from zero use compactness. Remove the
holomorphic square root of the relative determinant equal to
one at zero and use \Cref{h:phase} on the resulting special
linear block, with the zero-frequency correction handled by
\eqref{h:cost}. The outer cutoff can be taken with boundary
away from the half lattice. At fixed levels the failure
contribution is arbitrarily small by exponential exit tails,
since the log estimates grow only polynomially in the outer
radius, even allowing a round trip raising $f$ to one.
Now apply disk comparison to the entire invertible matrix
using the strong continuity of \Cref{h:phase}. This proves
\eqref{h:quantum} independently of $D$.

Replace $Q_S(k)$ by $S[-D,1]$ and drop the independent bit.
The center in the bottom limit will be denoted by $V_\tau$.
It has lower cap zero. The entropy difference between $S$
and $S_0=\lfloor s\rfloor$ is $2\log P=r+O(1)$, since $S$
is uniform independently of $f$ at each parameter. Predicting
$s$ by $(S-b)/P$ modulo $N/P$ has mean square error $O(1)$
in boundary and label average by the exit law. The integer
corrections have bounded mean entropy. Thus
$\mathbb E_\partial\mathrm H(S_0\mid S)=O(1)$ and
\eqref{h:entropy} gives
\[
 d(V_\tau,p_0)\le\sqrt r+O(1),\qquad
 \Delta_1(V_\tau;(1,\tau)\{s\},w)=O(1)
\]
for uniformly bounded symmetric lists. For the second estimate
vary the query holomorphically by adding $(\zeta(f)-z_f)/P$.
At success replace the exit by its hole center using the small
query bound. The new coefficient vector satisfies
\[
 \{s\}+(n(f)+\alpha-f)/P
                 \equiv (S+\alpha-b)/P\pmod{\Z^2}.
\]
Given $S$, only integer corrections of bounded mean entropy
remain. Apply \eqref{h:cost}, and make the failure contribution
small at the fixed levels by the cutoff choice. These estimates
are uniform on compact parameter sets.

It remains to implement this change of boundary values by
\emph{one} operation on the field. Adjoin a cold mask $b'$ in
$(\Z/N)^2$ of interval $[-D,0]$ and trivial monodromy. Use the
end obtained by sending the bottom of
$Z=a+\alpha'(f)-U'b'$ downwards, with $U'$ invertible modulo
$N$, all classical tops one and other bottoms $-D$. This end
is independent of the complement by \Cref{h:templates}. Set
$Y'=a+n(f)$ and $X'=U'b'+n(f)-\alpha'(f)$, so $Z=Y'-X'$.
Changing the mask is free since $f$ controls it. By the second
cyclic crossing of \Cref{h:bottom} with endpoints $-D,0,1$,
flow for time $1+D$ at speed $\sqrt{2\log N}$ changes the
quantum wire on $Y'$ to its classical interval. The subsequent
ray has precisely the stated end, since adjusting the fixed
endpoints costs bounded distance.

For the centers we need the opposite end to be common as well.
As in \cite[Lemma~F.20]{Adelic}, continue past the common
top in the cyclic Fourier basis. For $x=a_0\ell^{d-1}+b_0$
with a leading digit $a_0$ and frequency $\ell c_0+e_0$,
\[
 \frac{x(\ell c_0+e_0)}{\ell^d}
   \equiv\frac{a_0 e_0}{\ell}+
          \frac{b_0 e_0}{\ell^d}+\frac{b_0 c_0}{\ell^{d-1}}
                      \pmod1 .
\]
This factors the transformation into one Fourier matrix on
each digit, diagonal phases and a final reversal. Stagger the
crossing times slightly in the order of the Fourier factors
in the changing frame. At each meeting the single-digit
apartment applies, and between meetings all intervals have a
common tap at one, canceling the phases. These locally geodesic
paths are geodesic. Let the offsets tend to zero at fixed $d$.
On the extension, changing from the Fourier basis of $a+n(f)$
to that of $a$ introduces only phases controlled by $f$, with
displacement bounded independently of the extension time by
temporarily raising $f$ to one. Thus the opposite end is common.
All boundary values lie in the same parallel set, and translation
on it commutes with $W$ centers.

On the cover use $Z=a-b'$ in a fixed global frame. In every other
output frame this direction has the displayed form, since
$a'=L_\gamma a+t(f)$ and we can relabel $Z$ by $L_\gamma$.
Apply the same flow to $\psi_D$ with mask attached.
It does not increase energy, by convex comparison toward
constant points, with Lipschitz approximation for finite-energy
H\"older fields as in \cite[\S C9, filling holes]{Adelic}.
By \eqref{h:quantum} the result is within $O(1)$ on compacta
of the classical center with mask and bit. The latter is within
$\sqrt{2\log N}$ of the common anchor with bit at fixed levels.
The uniform H\"older bound on the compactification thus permits
the pointed $D$ limit. Use lower semicontinuity
\cite[\S C7, fixed disks and varying targets]{Adelic}, then
a Lipschitz approximation within one increasing normalized
energy by at most $1/k$. Average over deck transformations
with the output label action by the pointwise barycenter.
Convexity preserves the energy upper bound and the comparison
on every compact set, since all the transformed estimates refer
to the same center in that local frame. This yields a field
$\Psi$ with exactly the desired finite monodromy and trivial
action on the two auxiliary factors. No equivariance of the
cusp correction before averaging is required.

\subsection{From the enlarged bands to the heat flow}

\begin{proof}[Proof of \Cref{h:heat}]
Choose $H=H(k)$ tending to infinity sufficiently slowly that
$C_\ell(H)\le k$ in \eqref{h:cusp}. This choice is independent
of $n$. Let $G_n=\Psi^{\otimes q}$ on the enlarged band, and
let $\iota_n$ append the same constant mask and quantum bit on
each pair. We use the same bottom ultrafilter and disjoint auxiliary
pools. Append these factors before doubling. The resulting
embeddings of the principal parallel sets after stabilization are
equivariant $W$-isometries. We work with $G_n$ in the enlarged
space without requiring it to lie in the image. Then $J(G_n)=O_q(1/k)$. The real matrices
$g_\tau=L_{\gamma_\tau}$, $\gamma_\tau i=\tau$, satisfy
$(1,i)g_\tau^{-1}=c_\tau(1,\tau)$ for a nonzero factor bounded
above and away from zero on compacta. The field
$A(\tau)=\rho_{\rm lab}(g_\tau)A^+$ is well defined by rotation
invariance. For any compact $K\subset\mathbb H$ we claim
\[
 \limsup_{n\to\infty}\sup_{\tau\in K}
 d(V_\tau,\rho_n A(\tau))=o(\sqrt r)
\]
in the scale limit, where $V_\tau$ uses the radius $n$.
Otherwise at each offending $k$ choose a bad sequence of radii
and parameters and pass to a subsequence with $\tau_n\to\tau_k$
in $K$. Continuity of the action and contraction of restriction
allow replacement of $\rho_n A(\tau_n)$ by $\rho_n A(\tau_k)$
at cost $o_n(1)$. This last sequence passes the test with row
$(1,\tau_k)$ by \Cref{h:diamond} and the ordinary convergence
in \eqref{h:phaselimit}, dividing the list by $c_{\tau_k}$.
For $V_{\tau_n}$ the preceding bounds are uniform on $K$.
Changing its query to $(1,\tau_k)$ costs $o_n(1)$ by the
fixed-$k$ small query estimate on the hull, uniformly in
the band. Thus both sequences pass the same test and have
distance at most $\sqrt r+O(1)+o_n(1)$ from the step.
The near-equality conclusion of \Cref{h:phasebound} contradicts
the bad distances.

Write $f_n=\rho_n F$. Since $F$ and $A^{\otimes q}$ are
homogeneous, the same comparison holds on compact subsets of
$Y$ for $G_n,\iota_n f_n$. To obtain it on the whole surface,
let $B_n$ denote the correspondingly restricted and enlarged
homogeneous field through $m^{\otimes q}$. Its Lipschitz bound
is uniform by \eqref{h:max}, diagonalizing the relative action
as $e^{s/2},e^{-s/2}$ at distance $|s|$. Its energy is $O(1)$
and $d(B_n,\iota_n f_n)=O(\sqrt r)$ everywhere. The function
$v=d(B_n,G_n)$ descends to the fixed surface. The midpoint
inequality of \cite[Proposition~C.18]{Adelic} gives
$\mathcal E(v)\le2(J(B_n)+J(G_n))=O(1)$, using the cusp
cutoffs of \Cref{h:energy} on the finite cover. Subtract
the mean over a fixed connected compact core containing a unit
collar in each cusp. The compact Poincar\'e inequality controls
the resulting $L^2$ norm there. In the radial distance $s$
of each cusp the area density is proportional to $e^{-s}$.
Integrate the radial derivative from an initial point of the
collar. After multiplication by $e^{-s/2}$ this integral is
bounded in $L^2$ by convolution with the kernel
$e^{-s/2}\mathbf{1}_{s\ge0}$ of norm two in $L^1$.
Averaging the starting point over the collar gives a global
$O(1)$ bound about the core mean. The mean itself is $O(\sqrt r)$,
so on a deeper tail $E$ the squared comparison costs
$O(1)+O(r)\operatorname{area}(E)$. Exhaustion proves
$\limsup_n d_2(G_n,\iota_n f_n)=o(\sqrt r)$ in the outer limit,
where $d_2$ uses Riemannian area.

At fixed $k,t$, let $h_{n,t}$ be the heat flow from $f_n$.
The flow in the enlarged space from $\iota_n f_n$ is
$\iota_n h_{n,t}$, since these embeddings intertwine disks.
Its energy is unchanged by the constant factors, and $h_{n,t}$
remains capped by disk closure. By the evolution inequality
\cite[Proposition~C.22]{Adelic}, with
$\delta_n=d_2(G_n,\iota_n f_n)$,
\[
 d_2(h_{n,t},f_n)\le2\delta_n+\sqrt{2tJ(G_n)},\qquad
 J(h_{n,t})\le J(G_n)+\delta_n^2/(2t).
\]

For clarity, if $F$ has Lipschitz constant $L$ on the cover,
one disk-center operation of radius $\rho$ raises the bound
by at most $\cosh\rho$. Translate the centers along their
joining geodesic, using the metric $dy^2+\cosh^2 y\,dx^2$
about that geodesic. The matched boundary points move by at
most this factor times the center distance. For $j\rho^2=4t$
the iterates have Lipschitz bound $Le^{2t}$. The squared
approximation error to heat flow is $O_t(L^2\rho)$ by
\cite[Theorem~C.25]{Adelic}, uniformly in the band. For fixed
$j,\rho$ the iterations converge locally uniformly on the
universal cover by comparison in the ambient pad on compact
sets enlarged by $j\rho$. Hence $h_{n,t}\to F_t$ locally
uniformly, with the indicated common Lipschitz bound. This
uses only local frames for the ambient comparison. No extension
by tails was assumed to be equivariant or to lie in the pad.
Now use Fatou for distances and the fixed-band lower bound in
the proof of \Cref{h:energy} for energy. Since $t/k=o(r)$,
the resulting bounds are $o(\sqrt r)$ and $o(r/t)$. The
displacement is constant by homogeneity
\cite[Corollary~C.26]{Adelic}, finishing the proof.
\end{proof}

\section{One Hodge grid and its resolution}\label{h:sec-grid}

We now build the grid on the selected complex sample. The main
difficulty is simultaneous choice. The order forgets some
finite-scale information, whereas energy is computed on actual
representatives. In extending a path we will therefore keep
a representative at each vertex that works for every incident
edge. The argument follows \cite[\S\S G1--G8]{Adelic} with
the change of duality in \eqref{h:det} and the odd-radix
modifications below.

A node is a complex Maxwell point on one complex wire. Pairs
and longer lists of nodes denote their tensor products. We use
the real dot product throughout. A full orbit is under complex
linear changes of wire basis, with speeds measured at the
identity in fixed matrix coordinates. For a pair $a,b$ with
locally Lipschitz full orbit, write
\[
 L_{\alpha,\gamma}(z)=
  \begin{pmatrix}0&\alpha z\\ \gamma\bar z&0\end{pmatrix},
 \qquad
 M_{a,b}(\alpha,\gamma)=
 \tfrac12\big(p(L(1))^2+p(L(i))^2\big)+\mathfrak b(L(1),L(i))
\]
where $L=L_{\alpha,\gamma}$, $\alpha,\gamma$ are real and $p$
is orbit speed at $a\otimes b$ in the wire action.
The alternating form is that of the invariant primitive in
\Cref{h:energy} on the orbit \cite[Proposition~C.27]{Adelic}.
This is a nonnegative quadratic form. In this and the following
section $H=M(1,1)$, $X=M(1,0)$, $Y=M(0,1)$ denote energy
densities in fixed-scale units. We also define $H$ for a
locally Lipschitz $\mathrm{SU}(1,1)$ orbit by the disk integral
below. A macroscopic band $I=[a,b)$
means digit positions
$[\lfloor ar/\log\ell\rfloor,\lfloor br/\log\ell\rfloor)$.

\begin{theorem}[Simultaneous Hodge grid]\label{h:grid}
Fix the prime $\ell\ge5$ independently of $k$. For each $k$
take any sample as in \Cref{h:tests}, with one complex sequence
and its block ultrafilter. The sequence, sample and block
ultrafilter may vary with $k$. Fix the scale ultrafilter,
a positive integer $N_0$ and
$0<l<u<1$. There are actual nodes $W_{ij}$,
$-N_0\le i,j\le N_0$, with these properties.
\begin{enumerate}
\item They are uniformly localized at scale $k$. Any fixed
product has full orbit speeds at most $e^{O(k)}$. Whenever the
indices occur,
\[
 H(W_{i-1,j+1},W_{ij})=o(r/k),\qquad
 X(W_{i-1,-N_0},W_{i,-N_0})=O(1).
\]
The second assertion also holds for $H,Y$ in place of $X$.
\item In macroscopic order, meet and join are coordinatewise
minimum and maximum, and $\overline{W_{ij}}=W_{ji}$. We have
\[
 W_{01}=A^+,\quad W_{10}=A^-,\quad
 W_{00}=\mathfrak m^{\otimes2},\quad W_{11}=R^{\otimes2}.
\]
All entries are pure. Increasing one index by one increases
length by $T$ and gives squared distance $T^2$. Steps in $i$
are holomorphic and steps in $j$ antiholomorphic in the shear
test defined below.
\item On any fixed common band the lengths from the cold anchor
at weights $i+j=0,2$ are respectively
$2T|I\cap[0,\infty)|$ and $2T|I\cap[-1,\infty)|$ and the
restrictions there are pure. For every $1\le N\le N_0$ put
$L_N=2+12N$. The band $[-L_N,L_N)$ preserves the entire length
difference $4NT$ of $[W_{-N,-N},W_{N,N}]$. This holds also
on fixed products with the corresponding sum of differences.
The interval is cold on every bounded band to its left and hot
on every bounded band to its right.
\end{enumerate}
\end{theorem}

\subsection{The homogeneous fields and conservation of length}

For $X,Y$ take the orbits of the upper holomorphic and lower
antiholomorphic shears on the unit area Gaussian torus. For
$H$ use the disk of lines $\C(z,1)$ with metric
$|dz|/(1-|z|^2)$, acting on the pair by
\[
 U(z)=\frac1{\sqrt{1-|z|^2}}
         \begin{pmatrix}1&z\\\bar z&1\end{pmatrix},\qquad
 C=\frac1{\sqrt2}\begin{pmatrix}1&-i\\1&i\end{pmatrix}.
\]
Isotropy acts by phases and fixes the two nodes. Thus the
fields are homogeneous. In the frame $C^{-1}U(z)$, the group
$C\Gamma(d)C^{-1}$ gives integral monodromy. For a locally
Lipschitz disk orbit define $H(a,b)$ to be $J$ of this field
on the quotient divided by the area in the displayed disk
metric, as in \cite[Lemma~G.1]{Adelic}. Homogeneity makes the
density constant. If the full orbit is locally Lipschitz,
the derivatives of $U$ at zero in the two coordinate directions
are $L_{1,1}(1),L_{1,1}(i)$, so \cite[Proposition~C.27]{Adelic}
identifies this density with $M_{a,b}(1,1)$. The areas for
$d=3,4$ in this disk metric are $\pi,2\pi$ respectively.
Indeed reduction is onto by elementary elimination over prime
power rings, and the projective indices are $12,24$, by counting
a primitive first column and then $d$ possible second columns,
and dividing by two. The standard modular region has area
$\int_{-1/2}^{1/2}(4\sqrt{1-x^2})^{-1}dx=\pi/12$ in this
normalization. There is no elliptic isotropy, since for
$\gamma=1+dB$ the trace is $2-d^2\det B$. In curvature $-1$
units the disk density is $H/4$.

We recall the argument in \cite[Lemmas~G.1--G.3]{Adelic}
in the present coordinates. For $M(1,-1)$ use the compact
sphere of lines with the $\mathrm{SU}(2)$ action. Positive
diagonal conjugation and an overall change of speed realize
the other nonzero ratios $\alpha/\gamma$ by the disk and the
sphere. Thus $M$ is geodesically convex in the order of quadratic
forms by \Cref{h:energy}, and lower semicontinuous for common
orbit bounds by integration on compact patches. Conjugation
followed by interchange commutes with the disk action, so
$H(a,b)=H(\bar b,\bar a)$. Common scalar dilation and central
shift preserve $H$. Applying the comparator on corresponding
coordinates of two pairs cannot increase the sum of their $H$'s.
The same holds for slicing a pair, since comparison and slicing
intertwine the simultaneous group action. These comparisons
of $H$ use only disk orbits. Their Lipschitz bounds pass to
the outputs by contraction. For equal inputs with finite
dilation speed,
\[
 M_{a,a}(\alpha,\gamma)=\tfrac12(\alpha+\gamma)^2p(a)^2
\]
where $p(a)$ is the dilation speed. Indeed skew-Hermitian
generators have zero speed, the two Hermitian parts have
eigenvalues $\pm(\alpha+\gamma)/2$, and interchange of the
two coordinates reverses the alternating term.

Now assume $(a,b)$ has locally Lipschitz full orbit. For its
normalized low and high outputs $b_-,b_+$, comparison with
$(a,a)$ gives
\begin{equation}\label{h:diamondest}
 X(a,b_\pm)+Y(a,b_\pm)\ll H(a,b)+p(a)^2,\qquad
 Y(b_-,a)+X(b_+,a)\ll p(a)^2 .
\end{equation}
Indeed a label shear out of a diagonal kernel lifts through
either coordinate, one out of the quotient through their
difference. A shear into the quotient lifts into either
coordinate and one into the kernel lifts diagonally. Grade
the partner on the tested side. Contraction bounds the
induced speeds, up to fixed normalization factors. In particular
the upper wire shear for $(a,b_-)$ writes into the low label
and the lower one for $(a,b_+)$ reads the high label, so
their speeds are $O(p(a))$. Reversing orientation bounds
the other indicated shear densities by the area bound.
Comparison gives $H(a,b_\pm)\le H(a,b)+2p(a)^2$, and
$\sqrt X\le\sqrt H+\sqrt Y$ and its converse give
\eqref{h:diamondest}. The same lift rule preserves any common
bound on pairwise shear speeds through a fixed number of
comparisons. Local factorization into shears, phases and
dilations gives the full orbit bound.

\begin{lemma}[Sweep and comparison]\label{h:sweep}
Suppose the nodes $a,b$ are uniformly localized at scale $k$ with
locally Lipschitz full pair orbit, $H(a,b)=o(r/k)$ and $d(a,b)=o(r)$
in fixed-scale units. Then
$\mathcal L(a)-\mathcal L(b)=o(r)$. For a second pair
$a',b'$ with the same properties and any fixed $s\ge0$,
\[
                  D_s(a,a')-D_s(b,b')=o(r).
\]
\end{lemma}

\begin{proof}
We specify the transfer of \cite[Theorem~G.4 and
Corollary~G.5]{Adelic}. The first variation in
\cite[Lemma~G.3]{Adelic} uses the complex wire action and
its two skew-Hermitian symmetries. In our convention the
same identity holds for the segment $x_t$ from $(w_s,w_s)$
to $(a,b)$, $w_s=g_s w$, at points of differentiability in
$s$ and with Lipschitz endpoint orbits,
\begin{equation}\label{h:variation}
 \left.\partial_t^+(X-Y)(x_t)\right|_{t=0}
    =-\frac{d}{ds}\big(d(w_s,a)^2-d(w_s,b)^2\big).
\end{equation}
Indeed the argument there is intrinsic to the orbit flat and
invariant primitive. Its two inputs at a diagonal pair are
unitary isotropy and the action of $\diag(e^t,e^{-t})$
as $(g_{-t},g_t)$, both unchanged here. To check the sign,
write the upper shear generators at $1,i$ as $A_j+B_j$,
Hermitian plus skew-Hermitian. The opposite generators are
$A_j-B_j$ and $\sum_j[B_j,A_j]=\diag(1,-1)$.
The symmetric first variation is the squared-distance derivative
in this direction. For the alternating terms $A_1,B_2$ and
$A_2,B_1$ commute. In the metric blow-up at the diagonal the
corresponding cylinders have one translating direction in a
parallel set. For the cylinder
$(h,u)\mapsto\exp(htA_j)\exp(uB_{3-j})x_t$ use one period in
$u$ and $0\le h\le1$. In the metric rescaled by $1/t$ the energy
in the $h$ direction converges by projection to the orbit flat
and the matching interpolation upper bound in the symmetric
calculation of \cite[Lemma~G.3]{Adelic}. The transverse speeds
stay bounded. Apply local lower semicontinuity in both orientations
with Dirichlet weights $\epsilon^{-1},\epsilon$ in these directions.
At fixed $\epsilon$ the longitudinal energies cancel in the limit.
The transverse error is $O(\epsilon)$, so sending $\epsilon$ to zero
passes the signed integral to the limit. If longitudinal speed
vanishes the area bound suffices. Otherwise close the cylinder by
a geodesic cone and its longitudinal translate. The two caps have
opposite integrals. Collapsing the longitudinal coordinate preserves
$J$ minus Dirichlet energy on the closed surface by the parallel
splitting, since the real factor contributes just Dirichlet energy.
The caps still cancel and the remaining cylinder has rank at most
one, proving vanishing. The blow-up carries the
required primitive by \cite[Proposition~C.17]{Adelic} since
\Cref{h:energy} supplies invariance and the area bound before
rescaling. In particular no comparison of primitive values by
mere uniform convergence of maps is needed.

Average each point over simultaneous $g_s$ for $s$ uniform on
$[0,k]$. This preserves length differences and does not increase
$H$ or distance. The new speeds are $O(k^{-1/2})$, by coupling
the overlap of the shifted intervals identically and moving the
remaining mass through $O(\sqrt k)$ by \eqref{h:max}. Compare
the smoothed pair with the diagonal of the first node using
\eqref{h:diamondest}. Length differences add, so we can work
on either resulting pair, now with
\[
 X(a,b)+Y(a,b)=o(r/k),\qquad
              \min(X(b,a),Y(b,a))=o(r/k).
\]

Choose a common band of radius $C_0 k$ in digits giving
exponentially small errors in distance and subtracted length.
Choose $A>C_0\log\ell+2$ and put
\[
 \mu=\frac{\mathbf{1}_{[-A,A]}(v)\,dv+\delta_{-A}+\delta_A}{2A+2},
 \qquad f=\operatorname{bar}_{v\sim\mu}g_{kv}m.
\]
On the closed convex Maxwell set minimize
$p(z)^2+k^{-2}d(z,f)^2$, calling the minimizer $w$.
The first term is the increasing supremum of squared dyadic
secant speeds by the triangle inequality. The functional is
lower semicontinuous and strongly convex. The smoothed marker
bounds the minimum by $O(1/k)$, so $p(w)^2=O(1/k)$.
For $0\le s\le k$, $w_s$ is within $O(\sqrt k)$ of both inputs
by the common band bound and \eqref{h:max}. The same minimum
with $g_s f$ implies
$p(z)^2\ge p(w_s)^2-O(t/k)$ if $d(z,w_s)=O(t\sqrt k)$.

Along the segment in \eqref{h:variation} put
$Q_t=M_{x_t}-M_{x_0}$. By convexity
$Q_t\preceq t\epsilon_k I$ for $\epsilon_k=o(r/k)$.
On $(1,-1)$ it is nonnegative. For the coordinate vector
of the smaller reverse density, use the midpoint with the
swapped segment. It is diagonal within $O(t\sqrt k)$ of
$w_s$ in each component, so the corresponding diagonal density
decreases by at most $O(t/k)$. Convexity on the swapped segment
bounds the increase there by $t\epsilon_k$. This bounds the
original coordinate below by $-t\epsilon_k-O(t/k)$. The positive
form $t\epsilon_k I-Q_t$ is thus $t\,o(r/k)$ on two independent
vectors and hence in norm. Integrate \eqref{h:variation} over
$[0,k]$. We obtain
\[
 \langle w_k-w_0,a-b\rangle=o(r),\qquad
 2\langle y-x,a-b\rangle=
 d(y,b)^2+d(x,a)^2-d(y,a)^2-d(x,b)^2.
\]

The digit profile of the sweep is the only radix-dependent
part. For dyadic secant step $h$ the corresponding minimizer
$w^h$ is the barycenter of $g_h w^h,g_{-h}w^h,f$ with
weights $1,1,h^2/k^2$. Indeed the first variation of the
distance term at both moving endpoints is the sum of the two
separate variations, with quadratic mixed error by the four-point
inequality. Strong convexity and monotonicity of the minima
give $w^h\to w$. In the ambient flat of independent digit
temperatures, $g_s f$ is within $O(1)$ of
$F_s(j)=l+T\mu\{v:j\log\ell\ge s+kv\}$ by the marker estimate.
Take weights $K_d$ proportional to $e^{-\alpha|d|}$, $d\in\Z$,
where $2\cosh\alpha=2+h^2/k^2$. The profile
$\sum_d K_d F_{s+hd}$ solves the same barycenter recursion
with $F_s$ replacing $g_s f$, by
\[
 (2+h^2/k^2)K_d-K_{d-1}-K_{d+1}
                =(h^2/k^2)\mathbf{1}_{d=0}.
\]
The supremum $B$ of its distances to $g_s w^h$ is finite
by comparison with the step at $s$. Barycenter contraction
gives $(2+h^2/k^2)B\le2B+O(h^2/k^2)$. Thus $B=O(1)$
uniformly. Let $h\downarrow0$ at fixed $k$. Since
$\alpha\sim h/k$, the limiting profile is
$l+T F((j\log\ell-s)/k)$, where $F$ is the distribution
function of $\mu$ convolved with $\frac12e^{-|x|}dx$.
Exponential tails at fixed $k$ give convergence in the flat.
On $(-A,A)$ the density is exactly $1/(2A+2)$, the endpoint
atoms replacing the two missing exponential tails. On our band
the two profiles for $s=k,0$ therefore differ by
$-T/(2A+2)$. Replacing the sweep by these profiles in the
four-point pairing costs $O(d(a,b))=o(r)$. Replacing the inputs
by their band approximants costs $O(\sqrt k e^{-ck})$. The
common tails cancel, and \eqref{h:splitting} on the band gives
$-T(\mathcal L(a)-\mathcal L(b))/(2A+2)=o(r)$.

Finally compare the two pairs in parallel. The low output
pair has distance $o(r)$ and energy $o(r/k)$, so subtraction
using \eqref{h:low} proves the assertion at zero shift.
For $0<s<T$ use the two narrower slices described in
\Cref{h:full}. For $s\ge T$ the assertion follows from the caps.
\end{proof}

\subsection{Extending the weight-one path}\label{h:path}

We give the simultaneous representative argument of
\cite[\S\S G5--G6]{Adelic}. Use unit caps first. Take the
lower stop to be the barycenter of $g_s m$ for $s$ uniform on
$[Ck,(C+1)k]$, and use the reflected interval for the upper
stop. Choose $C$ large so the step estimates of \Cref{h:marker}
put $A^\pm,m$ between them in order. Indeed their cold and
hot tails are uniform beyond digit positions $\pm O(k)$,
and the individual translates past these positions bound
them in order. Average by convexity of the defects. First
retain the high output with the lower stop, then the low
output with the upper stop, both ordinary. This operation
fixes $A^\pm,m$ and is idempotent in the macroscopic order
on localized inputs. The one-sided tail estimates give
uniform localization at scale $k$ even for arbitrary inputs.
Between two outputs the shear lift rule allows the upper
stop for the target and the upper stop plus the first high
output for the source. Use the lower stop for the latter.
Since the stops differ by a dilation of log size $O(k)$,
\eqref{h:max} gives the full orbit bound $e^{O(k)}$ on any fixed
product of outputs, independently of the original orbit bounds.
The operation is nonexpansive and increases $D_s$ by at most
the two self-defects of the stops, which are $O(1)$. Each stop
has dilation speed $O(k^{-1/2})$ by the overlap coupling in
the proof of \Cref{h:sweep}. Thus for an input pair with locally
Lipschitz disk orbit the two comparisons increase $H$ by at most
$O(1/k)$, the sum of the densities of the diagonal stop pairs.

For a pair of outputs apply heat flow to its homogeneous disk
field at time $t=kr^{3/5}$ in curvature $-1$, then apply the
two stops again to each factor at the center. Call this map
$\mathcal R_{\rm heat}$. We justify that there are two factors
and establish the following estimates for two rows $x,y$ and
their images $x',y'$.
\begin{align}
 \sum_{i=1}^2 d(x_i',y_i')^2&\le\sum_{i=1}^2d(x_i,y_i)^2,\notag\\
 \sum_{i=1}^2D_s(x_i',y_i')&\le\sum_{i=1}^2D_s(x_i,y_i)+O(1),\label{h:rows}\\
 \sum_{i=1}^2H(x_i',y_i')&\le\sum_{i=1}^2H(x_i,y_i)+O(1/k).\notag
\end{align}
Use disk iterations from \cite[Theorem~C.25]{Adelic}. At fixed
$k$ each finite iterate has localized base value, since each
step takes a disk center from a compact part of a group orbit
with common localization estimates. At the center disk
isotropy and common phase give independent phases
on the two positions. On any power the simultaneous unitary
mixing of copies in both positions commutes with the disk
action and persists by tensorization of interpolation. Conjugate
the independent phases by these unitaries to obtain arbitrary
unitary mixing separately in each position. In particular one
can swap only the first positions of two copies. Apply the
swap test on finite restrictions. The split factors are capped
and parallel by the tests on independent products. Their
extended approximants converge separately by the product
metric. This proves splitting with Maxwell factors, also at
the heat limit by closedness.

Distance comparison and submean for $D_s$ give the first two
bounds before the final stops with no error, since both rows
undergo the same disk action. For the third, act vertically
on both columns by a common disk group. The horizontal
transporters for one iteration commute with this action,
preserve the vertical energies and intertwine interpolation.
Their boundary values have the same vertical Lipschitz bound,
which passes to the centers by comparison. Apply the $W$
submean of \Cref{h:energy} to the vertical fields. Lower
semicontinuity on compact pieces gives the bound at the heat
limit before adding the cost of the stops. The vertical energies
add since the columns split. At this stage we use $H$ as the
integrated energy per unit area of the disk field. The vertical
bound just proved and the horizontal bound $Le^{2t}$ from the
proof of \Cref{h:heat} ensure admissibility at fixed $k$ through
the heat limit. The final stops supply localization at scale $k$
and the full complex orbit bound.

\paragraph{The ordering of the initial pair.}
Let
$P=2^{-1/2}\left(\begin{smallmatrix}1&1\\-i&i\end{smallmatrix}\right)$,
so $C=P^*D_{\rm ref}$. In complexified real coordinates the change of
wire basis is $P^*$. It acts in the same way on labels by the
real dot product. For the real labels $x,y$ of two copies write
$z_j=x_j+i y_j$, $X=x_1+i x_2$, $Y=y_1+i y_2$. Then
\[
 (P^*z)_1=(X+iY)/\sqrt2,\qquad
 (P^*z)_2=\overline{(X-iY)}/\sqrt2 .
\]
Thus the tensor square in \Cref{h:heat} becomes $(A^+,A^-)$
by Maxwell invariance. The pairing in \cite[\S G1]{Adelic}
uses the real part of a complex bilinear pairing, reversing
the imaginary label coordinate and hence exchanging the names
of these two activations. The real wire action $L_\gamma^{-\mathsf T}$
moves $\C(1,\tau)$ to $\C(1,\gamma\tau)$, giving the holomorphic
disk coordinate $(1+i\tau)/(1-i\tau)$. In particular the group
is the same disk group, with the two orientations specified
above.

Let $S$ be this ordered pair after the stops. In the original
real frame its homogeneous field satisfies \Cref{h:heat} since
the stopped and initial pairs have macroscopic distance zero.
The lift determines the heat evolution by
\cite[Theorem~C.25]{Adelic}. Before the final stops, homogeneity
identifies the energy in \Cref{h:heat} with $H/4$ times the
curvature $-1$ area, using only disk regularity. Adding the
$O(1/k)$ cost of the stops gives
$d(\mathcal R_{\rm heat}S,S)=o(\sqrt r)$ and
$H(\mathcal R_{\rm heat}S)=o(r/k)$, using idempotence in order.
Call a stopped node slow if $d(x,m)=o(r^{3/4})$. The two entries
of $S$ and the stopped marker are slow. The image of any slow
pair is slow by comparison with $S$, and has $H=o(r/k)$.
Indeed use as variational test the heated field of $S$ before
the final stops. Its energy is $o(r/t)$ and the squared initial
distance to it is $o(r^{3/2})$ by homogeneity. Divide by $t$
in the evolution inequality, then add $O(1/k)$.

\paragraph{One representative at every vertex.}
For slow nodes define
\[
 \delta(x,y)=\sup_{s>0}\lim_k D_s(x,y)/r,\qquad
 \rho(x,y)=\delta(x,y)+\delta(y,x).
\]
The triangle inequality uses two half shifts. Take the component
of the stopped marker at finite distance and identify zero
distances. Denote this space by $\mathcal P$. Zero macroscopic
metric distance implies this identification by the positive-shift
conclusion of \cite[Theorem~D.12]{Adelic}. An assignment on
a finite directed graph is realizable if slow representatives
can be chosen simultaneously with $H=o(r/k)$ on every edge
in its directed order.

The realizable tuples are complete for the maximum metric.
Choose a Cauchy subsequence with each tuple $j$ within $2^{-j}$
of every subsequent tuple and choose simultaneous representatives
for each tuple. At stage $n$ require $d(x,m)/r^{3/4}\le1/n$
and $kH/r\le1/n$ at all vertices and edges respectively, and
require both shifted defects divided by $r$ against earlier
tuples $j<n$ to be at most $2^{-j}+1/n$ for $s=1/i$,
$1\le i\le n$. The conditions hold on a large set. Intersect
successive sets with $k\ge n$ and at $k$ use the deepest
available stage. Its index tends to infinity. Holding $i$
fixed before taking the supremum gives distance at most
$2^{1-j}$ to tuple $j$. This proves completeness, including
the one-vertex case.

By \Cref{h:sweep} the edge relation is a partial isometry
of $\mathcal P$, with both source and target unique given
the other, since neighboring slow points have distance $o(r)$.
By \eqref{h:rows}, $\mathcal R_{\rm heat}$ descends to pairs
in $\mathcal P$, fixes $S$ there and does not increase the sum
of coordinate distances. Use monotonicity as $s\downarrow0$
to take the suprema together. Its output is a realizable
edge, so the two coordinate distances between two outputs are
equal. Each coordinate map is therefore $1/2$-Lipschitz for
the sum metric.

Fix a realizable path $x_0,\ldots,x_d$ containing $S$ at
$i,i+1$. On the complete space of realizable paths of this
length apply $y_j\mapsto(\mathcal R_{\rm heat})_2(x_j,y_j)$
at all positions. The column comparison in \eqref{h:rows}
makes both output paths realizable with simultaneous
representatives also on the horizontal edges. The map is a
$1/2$ contraction in the maximum metric. At the fixed point
$y_i=x_{i+1}$ by uniqueness in that coordinate and the fixed
pair $S$. The first output agrees with $x$ at $i$ and hence
throughout by the partial isometry. Keep its representatives
and append the last horizontal edge. The map
$y_j\mapsto(\mathcal R_{\rm heat})_1(y_j,x_j)$ instead gives
a left extension, using position $i+1$. Starting with
$\mathcal R_{\rm heat}S$ gives a simultaneous path with
indices $-N_0\le j\le N_0+1$ and distinguished pair at $0,1$.

Now slice to the specified strict interior interval. The
distinguished vertices have both positive-shift inequalities
against their pure activations, so the clips agree in order
by \cite[Proposition~D.15]{Adelic}. Slicing preserves the
distance, orbit and energy upper bounds. By \Cref{h:sweep}
applied to consecutive edges, both directed defects across
each adjacent pair agree at every fixed shift with those
at the distinguished pair. In particular the two unshifted
defects are $T$ in macroscopic units. Their squared distance
is $2T^2$ by \eqref{h:metricD} and splitting at the meet.
Indeed $D_s(a,b)=D_s(a,a\wedge b)$ since $a-s\le a$, computing
on one finite band in an interval containing the translates.
The same applies in the other direction. Compare also to the
reversed conjugate path. It has the same energy bounds and
agrees in order at positions $0,1$. The zero-shift assertion
of \Cref{h:sweep} propagates that equality to all positions.

\subsection{Two orientations and a finite margin}\label{h:transverse}

For $p\le q$ let $G_{p,q}(z)$ denote the image of $(p,q)$
under the upper wire shear of coefficient $z$. The edge is
positive if for every continuous closed-disk parameter
$\phi$ holomorphic in the interior, with a fixed bound, the
$W$ center of the boundary of $G_{p,q}\circ\phi$ agrees
with $G_{p,q}(\phi(0))$ up to $o(\sqrt r)$ in fixed-scale
distance, uniformly for that bound. Negative means the same
for antiholomorphic parameters.

For an adjacent ordered pair in the path construction, written
$(b,c)$ in the direction of its small $H$, let $a,h$ be its
normalized low and high outputs. By \eqref{h:diamondest},
$X(b,h),Y(b,a)=o(r)$, using $p(b)=O(1)$.
The homogeneous disk estimate
\cite[Corollary~C.26]{Adelic} on the two flat tori thus gives
positive $b\to h$ and negative $a\to b$, interchanging
coordinates for the second assertion. Apply this also to
$(\bar c,\bar b)$ and conjugate back. We obtain positive
$a\to c$ and negative $c\to h$. Such tests pass to order-equal
endpoints by isometry and disk comparison.

We detail the transversality argument
\cite[Lemma~G.8]{Adelic}, \cite[Appendix~A.3]{Padic}.
Suppose $a\to b,a\to c$ are saturated edges of opposite
orientations, with the above orbit bound and uniform localization
at each $k$. Put
$B^2=d(a,b)^2+d(a,c)^2$ in macroscopic units.
Then $a=b\wedge c$. If a common band $I$ preserves both edge
increments, enlarging each end by $\lceil5r/\log\ell\rceil$
digits preserves the entire difference between meet and join.
The dual assertions hold for two edges directed into $a$.

Indeed, the line $\Re z=1/2$ has the wrong denominators for
\eqref{h:smith}. Put $P_0(z)=2z^2-z$, $q=\ell^{\lfloor
2\log_\ell k\rfloor}$ and take
$\xi_j=1/2+ij/q$ for $|j|\le q/2$. In a fixed disk of
large radius $R'$ remove the closed disks of radius
$\tfrac12 e^{-k^{3/2}}$ about these points. The harmonic
function $q^{-1}\sum_j\log|z-\xi_j|$ is bounded at zero,
at least $\log(R'-1)$ on the outer circle, and bounded below
uniformly on inner circles. Indeed the nearest term costs
$O(k^{3/2}/q)$ and the other negative parts cost at most
$2q^{-1}\sum_{j=1}^q\log(2q/j)$. Take the universal covering
disk based at zero, as in the exit proof of
\cite[Lemma~F.10]{Adelic}. Its radial limits are almost
everywhere on the boundary and have harmonic measure. Thus for
any $\eps>0$ one may first fix $R'$ large and then restrict
the covering map to a sufficiently large concentric subdisk
to obtain a continuous parameter $z$ sending all but an
$\eps$ fraction of the boundary within $e^{-k^{3/2}}$ of
some $\xi_j$. The parameters
$P_0(z),P_0(1-\bar z)$ have centers $0,1$ and on that good
boundary both lie within $O_{R'}(e^{-k^{3/2}})$ of
$-2j^2/q^2+ij/q$. The real and imaginary denominators of
this common shear and its inverse divide $q^2\le k^4$.
On the four real coordinates we use the same $I$ and the same
enlargement by $h=\lceil5r/\log\ell\rceil$ at each end. Since
$2\log_\ell q\le h$, both real matrices satisfy the hypotheses
of \eqref{h:smith} on these common bands.

Compare the two graphs with these parameters, in positive
then negative order. At the center use the integral basis
$(0,1),(1,1)$. The two positions of the hotter line now occupy
separate factors, since changing the colder complementary
column by the hotter one preserves order. The two products
are $(b,a),(a,c)$ up to order. For incoming edges they are
$(a,b),(c,a)$. Hence the center distance is $B$ also on $I$
when both edge lengths are preserved. On the good boundary
undo the common shear, at cost $O_{R'}(e^{O(k)-k^{3/2}})$,
to bound the distance by $d(b,c)$ on the full band or by
$d(\rho_{I^+}b,\rho_{I^+}c)$ on $I$, using \eqref{h:smith}
for the enlarged band. Elsewhere comparison through $(a,a)$
bounds it by $d(a,b)+d(a,c)+o(1)$, with limiting bound
independent of $R'$. For restriction each graph stays within
the product interval of its edge because bounded shears fix
the two doubled endpoints in order. Its length difference
is preserved on $I$ by product additivity. Hence the center
commutation of \Cref{h:full} applies. All bounds are uniform
over the relevant parameter choices at each scale. One can
otherwise select a violating sequence. Disk comparison and
then $\eps\downarrow0$ now give $B\le d(b,c)$, and also
$B\le d(\rho_{I^+}b,\rho_{I^+}c)$ in the restricted case.
By \eqref{h:metricD} and saturation this forces $b\wedge c=a$
for outgoing edges or $b\vee c=a$ for incoming edges. Neither
directional defect can increase on restriction, so both are
preserved. Their sum is the length difference from meet to
join after restriction. These two points are between the
restrictions of the original extremes, giving the claimed
preservation.

\subsection{Propagation of an extremal value in rank two}\label{h:ranktwo}

We give the finite-band argument underlying
\cite[Lemma~G.10 and \S H5]{Adelic} in the present model.
Let a pair have $H=o(r/k)$ and Lipschitz orbit bound $e^{O(k)}$,
and restrict to a common band of $b_k=O(r)$ digits. If one
factor is cold or hot in order, the other equals the same
anchor in order.

Work on the level-four modular curve. In the disk frame
$P^*\Gamma(4)P$ consists of Gaussian integral matrices with
integral inverses, since the denominator two is cleared at
level four. The upper unipotent of entry four gives
\[
 P^*\begin{pmatrix}1&4\\0&1\end{pmatrix}P=
 \begin{pmatrix}1-2i&2i\\-2i&1+2i\end{pmatrix}.
\]
Both off-diagonal real blocks have determinant four, also
in the inverse and in the inverse transpose label action.
Thus they are invertible modulo every $\ell^{b_k}$ without
discarding any digit. The curve is a punctured projective
line. Indeed its projective index is $24$, its cusp widths
are four by normality, hence there are six cusps, and
Gauss--Bonnet with area $8\pi$ at curvature $-1$ gives genus
zero. Place one cusp at infinity. The finite label monodromy
is trivialized by a connected finite Galois cover, algebraic
by \cite[Theorem~21.3]{wMilne}.

In this argument divide fixed-scale distances by $T\sqrt r$,
or raw distances by $R_0=TR_*/\sqrt2$. Set
$L_k=2b_k\log\ell/r$. For either component $y$, let $v_y$
be its length from cold divided by $Tr$ in fixed-scale units.
By \eqref{h:metricD}
\begin{equation}\label{h:anchorbounds}
 d(y,c_l)^2\le v_y+o(1),\qquad
 d(y,c_u)^2\le L_k-v_y+o(1).
\end{equation}
We translate caps to $[0,T]$ in the following transport
calculation. Take a fixed loop for the given matrix and its
reverse. Subdivide into a bounded number of short steps in
flat charts on a compact part, each with the closed disk
about the arrival point of radius at least four times the
step length in the chart. Distinct adjacent points have
fixed positive separations. By \Cref{h:energy} the
degree-normalized raw energy is $o(kr)$, and the local
Lipschitz bound in fixed-scale units is $e^{O(k)}$. Around
the vertices make the field constant on disks of radius
$e^{-C'k}$ by radial interpolation on double disks. This costs
$O(k^2 e^{O(k)-2C'k})$ in raw energy by the twice-Dirichlet
bound. Cut off in the cusps at each fixed $k$. Thus take
$C'$ large and bound each lifted hole tuple's degree-normalized
energy by $\epsilon_k kr$, $\epsilon_k\to0$, by
\cite[\S C7]{Adelic}. Apply \Cref{h:bottom,h:recovery} to
the entire finite diagram, keeping the base point as a product
and using it again at the end. Choose $\eta\to0$ with
$\epsilon_k/\eta\to0$. Use errors $R_*/k$ in raw distance
and $\eta r$ in raw energy after degree normalization.
This is a comparison of the realized boundary tuples.

At the common dyadic level $n_*$ take
$\lambda=(n_*B)^{-1/2}$ and a dyadic mode number
$\eta\sqrt r/\lambda\le D<2\eta\sqrt r/\lambda$ with modes
at the origin. We use the short-step and jet estimates
\cite[Lemmas~H.8--H.9 and \S H4d]{Adelic}. Their analytic
parts concern arbitrary finite permutation representations.
In fact the group-algebra frame $F$ of \cite[\S H4a]{Adelic}
exists since the coordinate ring of the punctured affine line
is a principal ideal domain. Its poles and compact norm bounds
are independent of representation multiplicities at fixed $k$.
The step from $p$ to $q$ on a mode polynomial $P_1$ is
\[
       P_1\longmapsto
   \big[\, [F[F^{-1}P_1]_{p,D}]_{q,C_1 D}\,\big]_{p,D},
\]
with Taylor truncations of order indicated. Its operator error
from parallel permutation is $O_k(e^{-cD})$. Its leak, the
normalized log volume gained by adjoining its output to the
target per input mode, divided by $R_*$, is at most
\[
 C\left(\frac{\epsilon_k kr+\eta r}{\lambda D R_*}
            +\frac{k\lambda D}{R_*}\right)
       \ll \epsilon_k/\eta+1/k+\eta .
\]
Indeed the first term is the meromorphic transport estimate
\cite[Theorem~C.29]{Adelic} on the realized tuple and the
second the $O(kD)$ log norm of the affine mode changes. The
mode dimension is polynomial at fixed $k,n_*$. Let $A,B'$
be the two loop maps. On doubled modes use
\[
 U=\begin{pmatrix}2A-AB'A&AB'-1\\1-B'A&B'\end{pmatrix}.
\]
The product of the upper, lower, upper elementary blocks
of entries $A,-B',A$ and the signed quarter-turn gives precisely
$U$. Its determinant is one. Subadditivity of leak yields a
vanishing normalized gap in both directions on the base point
and on either constant like-anchor product. The same argument
applies on the latter because the whole permutation fixes the
like-temperature template. At fixed $k,n_*$ both $U$ and its
inverse approximate the ideal opposite permutations in two
equal sectors to $O_k(e^{-c_k/\lambda})$. By
\cite[\S H3b, robustness under exponential errors]{Adelic}
the actions on the origin and its tangent cone are exact.
Indeed, if $V$ is the given operator composed with the inverse
ideal permutation, the norm bounds on $V-I$ and $V^{-1}-I$
give the comparison between sufficiently short opposite shifts of
the origin, independently of the alphabet.

Replace the known extremal factor by its anchor $x$ at
vanishing cost by \eqref{h:anchorbounds}. Let $c_{\rm opp}$ be the
anchor opposite to $x$. Put $b=(b_m,b_e)=(c_{\rm opp},c_{\rm opp})$,
$P_2=(y,x)$ and
$E=(b_m,x)$, with coordinates rearranged if needed.
Then $U$ fixes $P_2,b$ in gap and $d(P_2,b)$ is bounded.
For $E$ the hot reading and its ideal image are independent
uniform coordinates because the off-diagonal block is invertible.
At fraction $v$ of their two segments from the origin the
squared distance is exactly $2v^2 L_k$ by the product rule
and \Cref{h:templates}, in either sector and hence in their
equal direct sum. Thus $d(E,UE)^2\ge 2L_k$ by the tangent
cone comparison. The four points $b,E,Ub,UE$ have uniformly
vanishing quadratic tails by \Cref{h:clamp}, including common
spectators by cancellation. These are precisely the tail
requirements of the metric swap inequality
\cite[Lemma~H.6]{Adelic}. It gives $d(y,b_m)^2\ge L_k-o(1)$.
No quadratic tail bound on $P_2$ is used. By
\eqref{h:anchorbounds} the other component has the prescribed
extremal length and therefore the same order class. This
includes $L_k=o(1)$, when the two extremes coincide in order.

\begin{proof}[Proof of \Cref{h:grid}]
On weight one put $W_{j,1-j}$ equal to the path in \Cref{h:path}.
Below it take the actual normalized low output of the two upper
neighbors. Above it take the normalized high output of the two
lower neighbors. Each iteration shortens the path by one.
Starting at $-N_0,\ldots,N_0+1$ therefore covers the square.
Parallel comparison of adjacent edges propagates $H=o(r/k)$
along every antidiagonal in the increasing first index, and
the shear lift and tail bounds give the stated orbit and
localization bounds. In the bottom row put
$a=W_{i-1,-N_0+1}$, $b=W_{i,-N_0}$,
$c=W_{i-1,-N_0}$. The last is the actual normalized low
output of $a,b$. Comparing $(a,b)$ with $(b,b)$ gives
$H(c,b)\le H(a,b)+H(b,b)=O(1)$. In labels write
$Q=(A-B)/\sqrt2$ for the normalized difference. The shear
$Q\gets Q-zD'$ from a further copy of $b$ lifts as
$B\gets B+\sqrt2 zD'$. This controls $Y(c,b)$ by the
bounded self-shear speed of $b$, and then
$X(c,b)\le2H(c,b)+2Y(c,b)$.

On each square based at weight zero the two weight-one points
have both defects $T$ and squared distance $2T^2$. By
\eqref{h:metricD} and splitting at the meet, both edges
from it are saturated and have length increment $T$. The
same holds at the join. The orientations in
\Cref{h:transverse} apply. At the next lower weight the top
two edges of each square now have opposite orientations and
are saturated. Transversality forces their common top to be
the join, and the bottom is the meet by construction. The
equalities transfer across opposite sides by
\eqref{h:defect} and \eqref{h:metricD}. Induct downwards, and upwards
with outgoing edges. All these pairs are local because the
new nodes are joined to the path by finitely many comparable
steps of bounded increment. Rectangles follow by composing
the meet and join identities. Purity propagates along the
saturated edges. Conjugation and reversal of the path give
the conjugation symmetry throughout. The central meet and
join are those of \Cref{h:diamond}.

The marker gives the asserted band profile at $W_{00}$.
The entire increment $2T$ from there to $W_{11}$ is attained
on $[-1,0)$ by \Cref{h:diamond}, with at most one digit of
rounding error. On disjoint segments increments must vanish
by nonnegativity and additivity in a common larger band.
For any band on one side of the corresponding threshold
the two profiles are extremal. Apply \Cref{h:ranktwo}
successively along each of weights zero and two. Splitting a
band across the threshold now proves both profiles. Purity
follows by grading the two extremal parts, since the resulting
lower bound on the defect against an anchor is its chord.

Within $[-N,N]^2$ start with radius two. Each weight-one point
has a weight-zero predecessor and weight-two successor. The
two increments together are $2T$ on this band and each is at
most $T$, so both are preserved. For weight $w<0$ the square
immediately above each vertex is complete. Its two upper edges
are already preserved. By \Cref{h:transverse}, increasing the
radius by six preserves its entire difference. Repeat down to
$-2N$. Independently repeat upwards from weight three through
$2N$. Thus $2+12N$ suffices for both processes. Summing on any
increasing path gives $4NT$. All larger common bands preserve
this difference by nesting. The difference on disjoint outer
bands must vanish and the intervening marker fixes their
extremal values. Product additivity proves the last assertion.
This reasoning used the same representatives at all $N$.
\end{proof}

\begin{corollary}[Shifted intervals]\label{h:shift}
For fixed $s\in\R$ and $N\le N_0$ the band
$[s-L_N,s+L_N)$, or a larger fixed band, preserves length
differences, shifted defects for nonnegative shifts, lattice
operations and distances on the interval with endpoints
$k^{-s}\cdot W_{\pm N,\pm N}$ and on each fixed tensor power.
It reflects order there. Objects in the interval are cold
to its left and hot to its right, also on varying exterior
segments in a fixed bounded range.
\end{corollary}
\begin{proof}
The label dilation $k^s$ is a shift by
$\lfloor sr/\log\ell\rfloor$ digits followed by a bounded
dilation. The latter preserves both Maxwell endpoints in
order. The shifted endpoint rounding differs by at most
one digit from the prescribed band, costing at most
$2T\log\ell/r$ per complex digit in macroscopic length.
Apply \Cref{h:grid} and the interval rule in \Cref{h:full}.
A fixed exterior band containing any given varying exterior
segments transfers the claim by nesting.
\end{proof}

\section{Two weighted flags on the same band}\label{h:sec-flags}

We now use signal units, dividing macroscopic lengths, defects and
distances by $T$. Thus a grid step has length and squared distance
one. All operations below use the single grid and fixed prime
$\ell$ of \Cref{h:grid}.
A cut will split a length measurement into two contributions.
One can then move the two flags at very different rates. We
give the argument in detail because even the ordinary flag
need not admit a bounded common frame with its perturbation.

\subsection{Splitting at a continuity point}

Write $N=N_0$, $L_0=2+12N$, $A=W_{-N,-N}$, $B=W_{N,N}$,
$A_d=A^{\otimes d}$, $B_d=B^{\otimes d}$. In this section
matrices and positive scalars act on wires. Write
$\widehat D(x,y)=\lim_k D_0(x_k,y_k)/(Tr)$ with the numerator
in fixed-scale units. For complex dimension $d$ work in the
sublattice $\mathcal M_d$ of full-band objects satisfying
\[
 s\cdot x\le x\quad\text{whenever }0<s=s_k\le k^{o(1)} .
\]
The upper bound means $s_k\le k^\eps$ on a large set for every
fixed $\eps>0$. The same convention applies in real dimension
one. This class contains the localized Maxwell objects by
\eqref{h:max}, since
$D_0(s\cdot x,x)=\tfrac12 mT\log(1+s^2)$ in real dimension
$m$. It is preserved by products, meets and joins and arbitrary
invertible changes of complex coordinates, since scalars are
central. We restrict all intervals below to this class.

\begin{proposition}[The two factors of the interval]\label{h:active}
Outside a countable set of $\beta\in(0,1)$ the following hold
for all $\beta_k\to\beta$ in the ultrafilter. Set
$t=\exp(-k^{\beta_k})$,
\[
 I_d=A_d\vee tB_d,\qquad K_d=B_d\wedge t^{-1}A_d .
\]
Both are products of the corresponding single-wire objects
and depend only on $\beta$. There is a lattice isomorphism
\[
 [A_d,B_d]\longrightarrow [A_d,I_d]\times[A_d,K_d],
 \qquad x\longmapsto (x_a,x_o)=(x\wedge I_d,x\wedge K_d),
\]
with inverse given by join. The first, or active, coordinate is
$A_d\vee tx$ and $B_d\wedge t^{-1}x=x\vee K_d$.
On the grid each increasing horizontal or vertical step has
the same active length increment $\eta$, with
\begin{equation}\label{h:weight}
             1-\beta\le\eta=\widehat D(tR,\mathfrak m)\le1.
\end{equation}
For $0<s\le1$ with $\log(1/s)\le k^{o(1)}$ one has
$A_d\vee sx=x$ throughout this interval.
\end{proposition}

\begin{proof}
Write $|x|$ for length from $A_d$ in this proof. For $0<s\le1$
define $I_s,K_s$ by the displayed formulas with $s$ replacing
$t$ and suppress the dimension. Valuation and invariance of
length differences give
\[
 |A_d\vee sx|=\widehat D(sx,A_d)=|x|-|x\wedge K_s|.
\]
In particular $|I_s|+|K_s|=4Nd$. In dimension one the function
$b\mapsto|I_{\exp(-k^b)}|$ is bounded and nonincreasing.
Take a continuity point $\beta$. Comparison between
$\beta-\eps,\beta+\eps$ and strictness of length fix $I_t$
and $K_t$ independent of the approaching sequence. The same
holds for $t^b$ for any fixed $b>0$, since the exponent changes
by $\log b/r$. Products give these relations for every $d$.

Now $A_d\vee t I_t=I_{t^2}=I_t$. The rank formula gives
$I_t\wedge K_t=A_d$, and length gives $I_t\vee K_t=B_d$.
Since $A_d\vee tx\le x\wedge I_t$ and
$|x\wedge I_t|+|x\wedge K_t|\le|x|$, both inequalities
are equalities. This proves the first coordinate formula and
$x=x_a\vee x_o$. Modularity proves the converse for arbitrary
coordinates below the two complementary elements. The largest
$y$ with $A_d\vee ty\le x$ is both $B_d\wedge t^{-1}x$ and
$x\vee K_d$.

For $x\le y$ we now have
$\widehat D(ty,x)=|y_a|-|x_a|$. The grid squares and valuation
make the active increment along a fixed horizontal step
independent of the row. To compare successive steps translate
the two endpoints by $(1,-1)$ in the grid. Apply \Cref{h:sweep}
at zero shift to the two antidiagonal edges, dilating the
upper one by $t$. This is legitimate because
$k^{\beta_k}=o(k)$ preserves localization at scale $k$,
both endpoint distances on the edges are $O(\sqrt r)$, and
simultaneous dilation preserves the energy. This gives equality
of the two increments, using for example the top row and
the row below it. Conjugation gives the same increment on
vertical steps. From $W_{00}$ to $W_{11}$ the relative active
gain is both $2\eta$ and $2\widehat D(tR,\mathfrak m)$.
Apply \Cref{h:detection}. The upper bound follows from the
length of the full edge. Finally for the stated $s$ and any
fixed positive continuity point $\beta$ one has
$I_s\ge I_{\exp(-k^\beta)}$, so $|I_s|\ge4Nd(1-\beta)$.
Let such points decrease to zero. Then $K_s=A_d$, and the
rank formula gives $A_d\vee sx=x$.
\end{proof}

\subsection{Changing the metric and restricting coordinates}

For $M\ge0$ set
\[
 a_{d,M}=k^{-M}A_d,\qquad b_{d,M}=k^M B_d,\qquad
 E_{d,M}=[a_{d,M},b_{d,M}].
\]
Write $\lambda_I$ for the finite-band length from cold in
signal units on $I=[H,J)$.

\begin{proposition}[Restriction on a common band]\label{h:restriction}
A band containing $[-L_0-M,L_0+M)$ preserves the full length
difference on $E_{d,M}$ and therefore all the interval operations
of \Cref{h:full}. Outside that band the interval is cold on the
left and hot on the right. At $M=0$,
$\lambda_I(\rho_I W_{ij})=2J+i+j$. If
$\|D^{\pm1}\|\le k^C$ in complex dimension $d$, then
$DE_{d,M}\subset E_{d,M+C}$ and on a band containing the latter
central range
\begin{equation}\label{h:lengthD}
 \lambda_I(\rho_I DX)-\lambda_I(\rho_I X)
                 =\lim_k 2\log|\det_{\C} D|/r .
\end{equation}
Coordinate wire restriction and quotient commute in order with
the band restriction on $E_{d,M}$ in its indicated range.
If an integral wire shear from the first block to the second
fixes a product in order, its off-diagonal map gives an arrow
between the factors on every common band.
\end{proposition}

\begin{proof}
The marker and \Cref{h:grid} give the length at $M=0$.
On a single wire the two shifted lengths are
$2(J-M)-2N$ and $2(J+M)+2N$ by \Cref{h:shift}.
Their difference $4(N+M)$ agrees with the full-band length
difference by \eqref{h:det}. Use additivity and the interval rule.
For a product of copies of the \emph{same} Maxwell point $Z$,
singular value decomposition gives
\[
 \sigma_{\min}(D)Z^{\otimes d}\le D Z^{\otimes d}
                            \le\sigma_{\max}(D)Z^{\otimes d}
\]
since the two outer unitaries fix identical powers and their
common dilates. Apply this only to the two homogeneous endpoints
to obtain the containment. Subtract with respect to the common
larger lower endpoint, using
$|\det_{\R}D|=|\det_{\C}D|^2$, to get \eqref{h:lengthD}.

For a coordinate decomposition $d=d_1+d_2$ write $R_i,Q_i$
for wire restriction to and quotient onto block $i$. These
take respectively the label quotient and kernel, and hence
preserve meets and joins, respectively. This follows from
their universal properties in the finite order, hence in full
bands by \Cref{h:full}. They preserve the scalar contraction
condition and send $E_{d,M}$ into the corresponding intervals.
Write $a_i,b_i$ for the endpoints on block $i$, and
$P=b_1\otimes a_2$. For $Y\in E_{d,M}$,
\begin{equation}\label{h:split-coord}
 Y\wedge P=R_1Y\otimes a_2,\qquad
 Y\vee P=b_1\otimes Q_2Y .
\end{equation}
Indeed the two restrictions together lie below $Y$ and the
two quotients together above it by the row and column rules.
The first right side is thus below the left. Their $R_1$
parts agree by meet preservation, and their $Q_2$ parts are
both $a_2$ by order. Length conservation gives equality.
The other assertion is dual. Restrict \eqref{h:split-coord}
and use preservation of meet and join on the interval. Taking
the finite $R_1,Q_2$ gives the claimed commutation. Finally
an integral shear acts by the negative transpose in the opposite
label direction. By integral equivariance its finite restriction
fixes the product in order. Compose the resulting label arrow
with a coordinate inclusion and projection and remove the sign.
\end{proof}

\subsection{Flag assignments and changes of frame}

Use decreasing filtrations $F$ on $\C^d$ with $F^{-N}=\C^d$,
$F^{N+1}=0$, and put $h(F)=\sum_j j\dim\operatorname{gr}_F^j$.
The flags may vary with $k$, with types fixed along the
ultrafilter. In this section a frame is called moderate if
both its norm and its inverse norm are $\le k^{o(1)}$.
In any such adapted frame $g$ with column indices $i_j$ set
\[
 p(F)=g\cdot\bigotimes_j W_{i_j,-N},\qquad
 q(F)=g\cdot\bigotimes_j W_{-N,i_j}.
\]
There always is a unitary adapted frame. Define
\begin{equation}\label{h:assign}
 X(F,G)=p(F)_a\vee q(\bar F)_a\vee p(G)_o\vee q(\bar G)_o .
\end{equation}
We call $G$ the ordinary flag. The subscripts are the projections
of \Cref{h:active}.

\begin{lemma}[Frames and the two directions]\label{h:frames}
The assignments $p,q$ are well defined and equivariant for
moderate complex changes, with $\overline{p(F)}=q(\bar F)$.
The assignment $X$ takes direct sums to products and is
equivariant for moderate real changes. If $F,F'$ have a
common adapted frame with both norms $\le t^{-O(1)}$ and
$G,G'$ have one with both norms $\le k^{O(1)}$, then
\begin{align}
 X(F,G)\wedge X(F',G')&=X(F\cap F',G\cap G'),\notag\\
 X(F,G)\vee X(F',G')&=X(F+F',G+G')\label{h:flagjoin}
\end{align}
with levelwise operations. For a coordinate subspace and
either its restriction or quotient, the assignment commutes
with grading when the two common frame bounds hold for each
flag and that subspace.
\end{lemma}

\begin{proof}
A moderate stabilizer of the coordinate flag is block upper
triangular in decreasing order of indices. Its diagonal blocks
fix identical node products by the singular value bounds, and
its upper shears from lower to higher indices fix the product
by \Cref{h:compare}. A coefficient of modulus $k^{o(1)}$ is
allowed by conjugating a bounded shear by a moderate diagonal
dilation. Elimination uses a fixed number of such factors.
This proves the first assertions, since $A_d,B_d,I_d,K_d$
are fixed by moderate matrices. Wire conjugation is the real
integral involution $\diag(1,-1)^{\oplus d}$. It commutes
with real frame changes and with every common band restriction,
and preserves length, distance, $W$ and order.

Write $U_d=W_{N,-N}^{\otimes d}$, $V_d=W_{-N,N}^{\otimes d}$.
These are complementary in $[A_d,B_d]$. Join from
$[A_d,U_d]\times[A_d,V_d]$ preserves meets as well as joins.
Indeed it adds lengths from the common lower endpoint. The
join of the componentwise meets is bounded by the meet of the
images, with equality of lengths by valuation. This gives a
lattice embedding whose image suffices for the calculation. Combined with
\Cref{h:active} it permits separate calculation on the four
components of \eqref{h:assign}.

For the larger common frames we need two additional actions.
Use $s=t$ on $[A_d,I_d]$ or $s=k^{-1}$ on $[A_d,B_d]$.
In either case $A_d\vee s^b x=x$ for every fixed $b>0$ by
\Cref{h:active}. For $g$ with both norms at most $s^{-O(1)}$
choose a fixed integer $a\ge0$ with $\|s^a g\|\le k^{o(1)}$
and set
\[
                    g*x=A_d\vee(s^a g)x.
\]
The homogeneous endpoint bounds put the image in the interval,
using $I_d=A_d\vee t B_d$ in the first case. Increasing $a$
amounts to applying $A_d\vee s^b(\,\cdot\,)$ to the result
and thus changes nothing. Since $(s^a g)A_d\le A_d$, composition
works by distributing the action over join, giving lattice
automorphisms. This agrees with the usual action for moderate
matrices and respects block products by choosing a common $a$.

On a block of constant index, after further scaling all singular
values lie in $[s^b,1]$ for some fixed $b>0$. In the second
action the identical-power estimate followed by join with
$A_d$ proves invariance of that block. In the first action
apply it to both $A$ and the identical power $Z$ in
$Z_a=A\vee tZ$, writing $A$ for the block bottom.
The lower bound becomes $A\vee t^{1+b}Z=Z_a$ and the upper
bound is $Z_a$. For any upper off-diagonal block bounded by
$s^{-j}$ conjugate the bounded shear of coefficient $s^j$
times this block by dilation by $s^{-j}$ on the target block.
Thus the same stabilizer argument proves equivariance of
$p(F)_a,q(F)_a$ for the first action and $p(G),q(G)$ for the
second. The second action fixes $I_d$ since it fixes $B_d$
after joining with $A_d$ and $tA_d\le A_d$. It fixes $K_d$
as the unique complement in the product decomposition, hence
commutes with the ordinary projection.

Use the appropriate common frames to reduce to coordinate
flags, using conjugate frames for conjugate flags. Minimum and
maximum of each column index give \eqref{h:flagjoin}. For a
coordinate subspace use the test flag with index $N$ on it
and $-N$ on its complement, in both slots of $X$. Its value
is the element $P$ of \eqref{h:split-coord} for $M=0$.
Intersection yields the induced flags with bottom added on
the complement. Sum yields the quotient flags with top on
the subspace. Apply \eqref{h:split-coord}.
\end{proof}

\begin{corollary}[Uniform orbit constants]\label{h:orbit}
For the finitely many pairs of nodes choose a common constant
$C_*$ bounding the speeds of complex wire shears with coefficients
in the real and imaginary directions
at the identity by $e^{C_*k}$ in fixed-scale units. By local
factorization and \Cref{h:grid}, any fixed product $x_0$ on
orthogonal graded pieces has the complex linear orbit bound
$d(x_0,hx_0)\le e^{C_{\rm orb}k}\|h-1\|$ in a fixed
neighborhood of identity, increasing the exponent if needed.
For a smooth complex frame $g$ on a disk with $\|g^{\pm1}\|\le2$ and
$\|g^{-1}\partial_z g\|,\|g^{-1}\partial_{\bar z}g\|
 \le C_5\epsilon_k$, and any constant real change $D$,
\[
 d(Dg(z)x_0,Dg(z')x_0)
   \le8 C_5\epsilon_k e^{C_{\rm orb}k}|z-z'|.
\]
\end{corollary}
\begin{proof}
Integrate along the segment and subdivide into increments
within the orbit neighborhood. The real change is an isometry
and preserves the energy by \Cref{h:energy}.
\end{proof}

\subsection{The lattice formula and its range}

Let $\Lambda=\Z^d$ have norm $\|v\|=\|B_0v\|_2$ with $B_0$
real invertible, $\|B_0^{\pm1}\|\le k^C$. Give the complexified
lattice flags $F,G$ as above. Write
\[
       L(\Lambda;F,G)=B_0^{-1}\cdot X(B_0F,B_0G).
\]
For the band $I=[H,J)$ its wire is the pair of real copies
of $\Lambda/\ell^{b_I}\Lambda$, using the digit positions to
identify the dual, where $b_I$ is the integer width.

\begin{theorem}[Lattice measurement]\label{h:flags}
The assignment depends only on the norm and the two flags and
takes orthogonal direct sums to products. The following hold
for the same grid and cut.
\begin{enumerate}
\item On every $I\supset[-L_0-C,L_0+C)$,
\begin{equation}\label{h:lattice}
 \lambda_I(\rho_I L(\Lambda;F,G))
 =2\left(Jd-\lim_k\frac{\log\operatorname{covol}(\Lambda)}r
             +\eta h(F)+(1-\eta)h(G)\right).
\end{equation}
An integral map preserving both flags with operator norm
$\le k^{o(1)}$ in the given norms gives a wire arrow on
every common band.
\item Let $U\subset\Q^d$ be a rational subspace and let a
unimodular change $M$ with $\|M^{\pm1}\|\le k^{C'}$ send
it to the first coordinate block. With induced norms, flags
and integral bases on $\Lambda_U=\Lambda\cap U$ and the
quotient, on $I\supset[-L_0-C-C',L_0+C+C')$ one has
\[
 R_U\rho_I L(\Lambda;F,G)
       \ \ge\ \rho_I L(\Lambda_U;F|_U,G|_U).
\]
There is equality, and equality also for the corresponding
quotient assignments, if $B_0 U_{\C}$ has a common adapted
frame with $B_0F$ of norms $\le t^{-O(1)}$ and with $B_0G$
of norms $\le k^{O(1)}$. Here and below the two norms of
a frame refer to the matrix and its inverse.
\item For $W\subset\C^d$ put $E_i=F^i\ominus F^{i+1}$ and
let $P_i$ be its orthogonal projection. If the maps
$P_i:W\cap F^i\to P_i(W\cap F^i)$ have right inverses of
norm at most $H_0\ge1$, there is a common adapted frame
of norm at most $\sqrt{2N+1}$ and inverse norm at most
$(2N+1)^{N+2}H_0^{2N+1}$.
\item Keep the step dimensions fixed. Perturbations of $B_0G$
by at most $t^\eps$ for fixed $\eps>0$, and of $B_0F$ by at
most $e^{-(C_*+1)k}$, preserve the assignment in order.
Distances here are maximum operator norm differences of
orthogonal projectors on the individual steps.
\end{enumerate}
\end{theorem}

\begin{proof}
Any two choices of the isometric realization differ by an
orthogonal transformation on the left. Use \Cref{h:frames}.
The band length of $A_d$ is $2(J-N)d$. Relative to it,
$p(F)_a$ and $q(\bar F)_a$ each have length
$\eta(h(F)+Nd)$ by the equal edge increments of
\Cref{h:active}. The two ordinary components similarly
give $(1-\eta)(h(G)+Nd)$ each. Add these four lengths,
then apply \eqref{h:lengthD} to $B_0^{-1}$, using
$\operatorname{covol}(\Lambda)=|\det B_0|$.
For an integral $f$ as stated the real shear with entry
$B_2 f B_1^{-1}$, in the two norm realizations, is moderate
and preserves the two direct sum flags. Conjugate back and
apply \Cref{h:restriction}.

For the second assertion first change the integral marking
by $M$, replacing the norm matrix by $B_0M^{-1}$. This
amounts to $M$ on the wire and commutes with common restriction.
Take a real QR decomposition of the new matrix and drop the
left orthogonal factor. The upper triangular part $R$ and its
inverse have norm at most $k^{C+C'}$, as do the corresponding
diagonal blocks and their inverses. In these coordinates
$R_{11},R_{22}$ realize the subspace and quotient norms, since
for a fixed second block the first row block can be canceled
in computing the quotient norm. The inclusion is an integral
isometric flag map, proving the inequality by universality of
restriction. Under the common frame conditions
\Cref{h:frames} identifies the coordinate gradings of
$X(RF,RG)$ in the new coordinates. Since $R$ preserves the
first block, grading after $R^{-1}$ applies $R_{11}^{-1}$
and $R_{22}^{-1}$ on the corresponding graded parts by
equivariance in \Cref{h:compare}. The object is in
$E_{d,C+C'}$. Apply commutation in \Cref{h:restriction}.
These are precisely the two claimed induced assignments.

For the frame estimate put $W_i=(W\cap F^i)\ominus
(W\cap F^{i+1})$. In column block $i$ use an orthonormal
basis of $W_i$ and one of $E_i\ominus P_iW_i$. These columns
are orthonormal within the block and their matrix is block
upper triangular in graded coordinates, with diagonal inverse
norm bounded by $H_0$ after projecting the given right inverses
orthogonally to $W_i$. The columns span the required flags by
dimension. With $q_0=2N+1$ the matrix and its strictly upper
part each have norm at most $\sqrt{q_0}$. The finite geometric
series after removing the diagonal gives inverse norm at most
$q_0(\sqrt{q_0}H_0)^{q_0-1}H_0$, as required.

For an error $\delta$ on the steps the old and new graded
projectors $P_i,P'_i$ differ by at most $2\delta$. The matrix
$\sum_iP'_iP_i$ is within $2(2N+1)\delta$ of the identity and
takes each old graded subspace onto the new one for large $k$.
In an old unitary adapted basis, elimination writes it as a
fixed number of shears of size $O_d(\delta)$ and a diagonal
near identity. The diagonal fixes each column and its projections.
It suffices to check one shear on two columns.

On the ordinary factor the source and target $x,y$ lie in
$[A,K_1]$. Remove the phase of a nonzero coefficient and let
its modulus be $\sigma\le t^{\eps/2}$. By continuity of the cut,
$\sigma x\le t^{\eps/2}K_1\le A\le y$. The unit wire shear
from $\sigma x$ to $y$ fixes their product in order. Indeed the
unit label arrow goes in the opposite direction, and both the
triangular matrix and its inverse are arrows by the finite row
and column rules. This uses only the object tests, since the
projected factors need not themselves be Maxwell points at
fixed $k$. Conjugate back by the source scaling.

For the active factor use first the unprojected node product.
The displacement is at most $O_d(\delta)e^{C_*k}$ by integrating
the real and imaginary elementary shear speeds, hence is
$o(\sqrt r)$. Both points lie in $E_{d,0}$ since this change is
moderate. On $[-L_0,L_0)$ the finite reading speeds are
$O_d(\sqrt r)$ and the two self defects are $o(r)$. Thus the
two cross defects are $o(r)$ by Lipschitz comparison to a self
test. Order reflection gives equality on the full band. The
moderate shear fixes $I_d,K_d$ and so commutes with projection.
Apply the two arguments also to the conjugate flags, then join.
\end{proof}

\begin{corollary}[Extracting one antidiagonal]\label{h:extract}
For a moderate frame $g$ adapted to $B_0 F$ with indices $i_j$ put
\[
 x=g\cdot\bigotimes_j W_{i_j,-i_j},\qquad
 [y]=\rho_I(B_0^{-1}\cdot y),\qquad U_0=[U_d\wedge I_d].
\]
Use the band of \Cref{h:flags}(i) and put
\[
 P_+=[p(B_0F)_a],\quad P_-=[q(\overline{B_0F})_a],
 \qquad D=[p(B_0G)_o\vee q(\overline{B_0G})_o].
\]
Then
\begin{align*}
 [x]\wedge U_0&=P_+,\qquad \overline{P_+}=P_-,
       \qquad P_+\wedge P_-=[A_d],\\
 (P_+\vee P_-)\wedge D&=[A_d],\qquad
 P_+\vee P_-\vee D=\rho_I L(\Lambda;F,G).
\end{align*}
The two $P_\pm$ each have length $\eta(h(F)+Nd)$ relative to
$[A_d]$, and $D$ has relative length $2(1-\eta)(h(G)+Nd)$.
\end{corollary}
\begin{proof}
The moderate matrix $g$ fixes the identical-power endpoint $U_d$
in order by the singular value bounds, so
$x\wedge U_d=p(B_0F)$ by the grid law. Take the active
projection and use \Cref{h:restriction} after the real change
of frame. The other identities follow from the complementary
intervals and the conjugation rule. Lengths follow from the
calculation preceding \eqref{h:lattice} and preservation of
differences under simultaneous changes and restriction.
\end{proof}

\clearpage
\part{Measuring the moving filtrations}\label{part:windows}
\section{Relative paths and transverse jet filtrations}\label{w:pathsec}

To make an arithmetic comparison we need one integral system carrying
two filtrations. The ordinary Hodge filtration governs the polynomial
coefficients at a fixed point. The second filtration measures
vanishing to a prescribed order as that point moves. Introducing
a space of scalar coefficients makes the second filtration a
subbundle with constant ranks. We first describe the system, then
realize its second filtration by moving ordinary Hodge filtrations.

We use path-geometric systems in the sense of
\cite[Definitions~6.4, 6.5 and 6.7]{Pink}, with the unit anchor on a point.
In addition to the Betti variation with an invariant lattice and the
filtered algebraic connection, we keep \emph{both} the $2$-adic and
the $\ell$-adic lisse systems, with their comparisons. We use only
finite sums, tensor products, integral Tate twists and compatible
subquotients of the top cohomologies of smooth affine families.
We allow passage to a dense open, finite \'etale cover and fixed
finite extension of the field of definition. We write $\mathcal C_+$
for the resulting category at a geometric generic point, with
morphisms defined on some such model. These morphisms must respect
both arithmetic realizations. No closure under arbitrary duals will
be needed.

For clarity, the smooth-source construction of
\cite[Proposition~10.1]{Pink} applies with unit coefficients to
every degree on a smooth quasi-projective family with a smooth
projective relative compactification and relative simple normal
crossings boundary. The additional arithmetic realization uses
exactly the same finite-level comparison for $\ell^m$ as for $2^m$.
On a finite cellular model the extra torsion in the next cohomology
has transition given by multiplication by the prime and disappears
in the inverse limit. Finite comparison, including the comparison of
covers, is as in \cite[Theorems~21.3 and~21.5]{wMilne}. Thus all
algebraic pullbacks, exterior products, and residue maps with the
specified twists act compatibly. Strictness on the Hodge side follows
from \cite[Theorem~2.3.5 and (2.3.8)]{wDeligne}. Products of
generators are again generators, by affine vanishing and K\"unneth.
Each finite diagram can be put on a common model by taking a
component of the fiber product over a smaller open.

\subsection{The comparison matrix and the choice of sign}

Recall $J=G\times_A E(A)$ and the vector kernel $U(A)$ from
\Cref{a:local}. Let $x$ vary algebraically on $J$ or be pulled back
along a morphism from a smooth connected base. Write
\[
 Z=J\times\mathbb A^1,\quad
 D_x=\{(0,0),(x,1)\},\quad M_x=H^1(Z,D_x),\quad V_x=M_x^\vee .
\]
The extra affine coordinate keeps the sections distinct at $x=0$.
The path lattice is the integral relative homology in $V_x$. Denote
by $\Lambda_G$ the period lattice and choose a basis starting with
the torus periods. Put $\vartheta=2\pi\sqrt{-1}$, the comparison
for $\Q(1)$.

\begin{proposition}\label{w:paths}
The system $M_x$ belongs to $\mathcal C_+$. There is an algebraic
basis of invariant forms on $J$ for which the Betti to de Rham
matrix on $V_x$, in a path followed by the fixed period basis, is
\[
 c(x)=\begin{pmatrix}1&0\\ \log_J x&\Pi\end{pmatrix},
 \qquad \Pi\in\GL_D(\C),\qquad D=2g+t.
\]
Here $V_{x,\rm dR}=\C\oplus\Lie J_\C$,
$F^{-1}V_x=V_x$, $F^0V_x=\C\oplus\Lie U(A)_\C$ and $F^1V_x=0$.
In a local product chart over $A$ subtract the vector-fiber
coordinates times the boundary coordinate from the last $g$
components. This gives a frame of the canonical extension.
\end{proposition}

\begin{proof}
The split torus and vector torsors over $A$ are Zariski locally
trivial. Their changes of coordinates are multiplication and
translation, respectively, and extend to the factors of
$(\mathbb P^1)^t\times\mathbb P^g$ by linear homogeneous maps.
This gives a smooth projective compactification over $A$ with normal
crossings boundary. Compactify the extra affine line by
$\mathbb P^1$. Blow up the two sections and denote the resulting
open family by $X$, the union of the two exceptional divisors by
$H$. Pullback identifies $H^1(Z,D_x)$ with $H^1(X,H)$ by the
relative exact sequences. Indeed $H^1(Z)$ is unchanged, both
exceptional divisors are connected with zero $H^1$, and the
pullback on $H^0$ of the marked locus is an isomorphism.

We give the single-divisor version of the suspension in
\cite[(6.3)]{Pink}. For the canonical section $f$ of $\mathcal O(H)$
form $Y=\{uv=f\}$, with $u$ scalar and $v$ in this line bundle.
A good compactification is obtained by blowing up
$H\times\{0\}$ in $\bar X\times\mathbb P^1_u$ and taking as
boundary the strict transform of $u=0$, the divisor $u=\infty$
and the inverse image of $\bar X\setminus X$. Write $Y_H$ for the
inverse image of $H$ and $Y^\circ$ for $u\ne0$. A subscript $*$
denotes the kernel of the pullback resetting $(u,v)$ to $(1,f)$.
Then
\[
 H^2(Y)_* \longleftarrow H^2(Y,Y_H)_*
   \longrightarrow H^2(Y^\circ,Y_H^\circ)_*
   \simeq H^1(X,H)(-1)
\]
are isomorphisms. For the first arrow, $Y_H$ retracts to $H$ and
reset acts trivially on its cohomology. For the second, compare
direct images to $X$. Away from $H$ the spaces agree. At $H$ the
local equation is $uv=z_1$ and scaling $u,v$ towards zero, with
$z_1$ scaled quadratically, contracts the local pair to a point.
The other pair is a polydisk relative to a coordinate hyperplane,
times $\Gm$, and also has zero relative stalk. Finally on
$X\times\Gm$ the reset kernel selects $H^1(\Gm)$. The maps are
algebraic maps of pairs or exterior products. For the union $Y_H$
one uses the two smooth line bundles and their intersection, with
the difference of restrictions. This gives the same comparisons
and idempotent in the two arithmetic systems.

To put $H^2(Y)$ in the required form, first work on the geometric
generic fiber. Following the affine-space bundle construction after
\cite[(6.3)]{Pink}, choose homogeneous forms of equal degree cutting out
the complement in a projective closure. They give an affine map
to projective space, since inverse images of the standard charts are
principal affine opens. Pull back the complement of the incidence
divisor of points and hyperplanes. The resulting affine total space
has the same cohomology. Cut by general affine hyperplanes until
dimension two. Each restriction on $H^2$ is injective by
\cite[Theorem~1.1.3(ii)]{wHamm}, since the cells added to the
section have dimension at least the dimension before the cut.
Spread out the finite data, shrinking and taking a finite \'etale
cover to have good compactifications. The algebraic pullbacks are
injective in both arithmetic realizations as well. Hence $M_x$ is
a compatible subobject of a twisted surface generator.

Choose $g+t$ independent invariant forms from $G$, and $g$ from
$E(A)$ restricting to the coordinate differentials on the vector
kernel. Together these form a basis $\omega$ of invariant forms on
$J$. If a linear combination is zero in de Rham cohomology, it is
$df$ for a global regular function. This last implication in degree
one follows by writing a de Rham coboundary on an affine cover, whose
local primitives must agree. Normalize by $f(0)=0$. Translation
invariance makes $f$ additive. It kills $T$ and hence factors through
$E(A)$, which is anti-affine
\cite[\S5.1, p.~711]{BrionVector}. Thus the combination is zero.
The vector fibers are contractible, so $\dim H^1(J)=D$ and the
period matrix is invertible. Adjoining the differential of the extra
affine coordinate gives the relative basis. Integration yields $c(x)$.

The exact sequences for $H^1(A),H^1(J),H^1(T)$ and for the relative
pair show that $\dim F^1 M_x=g+t$. The first sequence follows
also by taking the period exact sequence and dualizing, with the
maps induced by projection and inclusion. The first $g+t$ forms
give these classes with zero extra-coordinate component. Indeed
they are logarithmic at the old boundary, and their pullbacks near
$H$ have terms $a(z_1\,db+b\,dz_1)$ since the old local functions
vanishing at the center pull back to $z_1 b$. Wedge with $du/u$.
On $uv=z_1$ the terms become
$a(v\,db\wedge du+b\,dv\wedge du)$, regular and zero on each
component of $Y_H$. In the other blow-up chart $u=z_1 w$ only the
logarithmic pole $dw/w$ can remain. These are therefore the
logarithmic $F^2$ classes of the suspension with the required
relative lifts. The twist gives $F^1$ and dualizing gives the
displayed filtration. If needed, $V_x$ itself is obtained as
$(\bigwedge^D M_x)(g+t)$ since $\det M_x=\Q(-g-t)$.

Finally $dc\,c^{-1}$ has only its lower left block $\omega$.
Locally the first forms consist of regular base forms and torus
logarithmic differentials. The last ones are $db$ plus regular base
forms for vector coordinates $b$. The indicated subtraction removes
$db$ and leaves logarithmic, square-zero residues. This identifies
the canonical lattice.
\end{proof}

\begin{lemma}[Markings]\label{w:mark}
At any finite level $N$ the boundary-one fiber of the path lattice
modulo $N$ identifies, compatibly with comparison and Galois action,
with $[N]^{-1}(\alpha x)$ in $G$. The identification respects
addition of endpoints and reduction of levels.
\end{lemma}
\begin{proof}
Lifting a path from zero through $[N]$ on $J$ gives a division
point $w$ of $x$. The period lattice modulo $N$ acts by translations
of $w$. To check arithmetic compatibility, a relative degree-one
class with coefficients $\Z/N$ is a torsor with specified elements
at the endpoints. The absolute torsor comes from a character
$\chi:J[N]\to\Z/N$ since the topological cover $[N]$ corresponds
to $N\Lambda_G$, and finite comparison applies. Write the pushout
using $[y+t,a]=[y,a-\chi(t)]$ and fix the initial element $[0,0]$.
If the final one is $[w,c]$, evaluation is $c$. This is additive
under the sum of torsors, gives one on the boundary generator, and
changes by $+\chi(t)$ on replacing $w$ by $w+t$. Equivalently it is
the final marking minus the transport of the initial marking. These
formulas are algebraic and commute with Galois action. Addition and
reduction follow by lifting paths, or by the addition law on the
pushouts. The vector kernel is uniquely divisible, so projection to
$G$ is a bijection of these division fibers.
\end{proof}

In the polynomial convention a point is written as the chosen root
\emph{minus} the marked period vector. Thus $W$ is minus the period
coordinate on the boundary-one hyperplane. Evaluating on the de Rham
vector $(1,-U)$, the inverse of $c(x)$ gives
\begin{equation}\label{w:sign}
 W=L+\Pi^{-1}U,\qquad L=\Pi^{-1}\log_J x .
\end{equation}
A change $L\mapsto L+m$ changes the polynomial expression by
$P(W)\mapsto P(W-m)$. This fixes the sign of the translation in
the finite-level tests as well.

\subsection{The two filtrations and support by columns}\label{w:flags}

Write $l=l_d$ and $E=\{1,\ldots,l\}$ for the independent columns, $d<l$ for
the degree bound and $R\ge1$ for the jet order. Each column has a
smooth parameter space with \'etale coordinates $q_j$ and a list of
maps to $J$. In the application the list has $s+1$ members. Use
$L_j$ for the corresponding list in \eqref{w:sign}, $W_j$ for the
period coordinates and $\Pi_*$ for the repeated block matrix.
For $I\subset E$ put
\[
 V_I=\Z[W_I]_{\le d}(-R),\qquad
 T_{I,0}=\bigoplus_{|\alpha|\le d,\ |\nu|<R}
       \Z(-R)e_{\alpha,\nu},\qquad
 A_I^{\rm top}=V_I\oplus T_{I,0}.
\]
All indices are supported in $I$, with $\alpha$ indexing $U$ and
$\nu$ indexing $q$. Polynomial degree is homogenized to $d$ using
the boundary variable shared by all the paths. Identifying the unit
subobjects in their degree-one systems and taking a symmetric power
gives precisely this polynomial system over $\Q$. Its displayed
integral lattice is preserved by integral changes of marking.
Thus $A_I^{\rm top}$ belongs to $\mathcal C_+$.

The second, or ordinary, flag $G_{\rm Hdg}$ is the Hodge filtration.
Its levels are $R$ on the auxiliary lines, and on a monomial of
adapted affine linear forms they are $R$ plus the number of factors
from $F^1$. The first, or active, flag $F$ is full at zero and zero
above $R$. At $1\le i\le R$ it is given at $b$ by
\begin{equation}\label{w:jet}
 \ord_b\left(\sum_\nu c_{\alpha,\nu}q^\nu+
 [U^\alpha]P(L(q)+\Pi_*^{-1}U)\right)\ge i
              \qquad (|\alpha|\le d).
\end{equation}
All orders are in the parameters of the included columns.

\begin{proposition}\label{w:jetflag}
The first flag is algebraic in the de Rham realization and satisfies
Griffiths transversality. On the quotient $V_I$ its sole jump is at
$R$. Both flags are compatible with the column inclusions and the
changes of marking. The alternating complex with terms
$\bigoplus_{|S|=p+1}A^{\rm top}_{E\setminus S}$, $0\le p<l$,
augmented to $V_E$ together with just the auxiliary lines supported
on proper subsets, is split exact over $\Z$ and exact on each step
of either flag.
\end{proposition}
\begin{proof}
In de Rham coordinates write
$P_b^{\rm dR}(U)=\vartheta^{-R}P(L(b)+\Pi_*^{-1}U)$.
After multiplying \eqref{w:jet} by $\vartheta^{-R}$, the polynomial
inside the coefficient extraction is
$P_b^{\rm dR}(U+\int_b^q\omega)$, where the forms are pulled back
along the column maps. All Taylor coefficients of the integral
are algebraic in $b$, by differentiation in \'etale coordinates.
The shifts of $L$ cancel by \eqref{w:sign}. For a varying section
in flat coordinates, differentiate the vanishing conditions for all
derivatives in $q$ of order at most $i-2$ at $q=q(b)$. The terms
from moving the evaluation point vanish by the conditions of order
at most $i-1$. The remaining terms say exactly that the covariant
derivative belongs to the preceding step.

For each monomial $P$ subtract as auxiliary coefficients the Taylor
polynomials of degree $<R$ in \eqref{w:jet}, expressed in the
original $q$ coordinates. This gives a lift of level $R$. Together
with the auxiliary vectors $(q-q(b))^\nu e_\alpha$ of level $|\nu|$
these form an adapted basis. Each lift uses only the columns of
its monomial. For the ordinary flag, in column $j$ split the period
coordinates orthogonally along
$\Pi_j^{-1}(\Lie U(A)_\C)^{s+1}$ and its orthogonal complement,
where $\Pi_j$ is the corresponding block of $\Pi_*$. Use products
of the resulting coordinates of $W_j-L_j(b)$. The complement
coordinates span $F^1$ by \Cref{w:paths}. In either basis both
change matrices have norm $O(H^C)$ if $H\ge2$ bounds $q(b)$ and
the Taylor coefficients of $L$ through order $R-1$. Indeed the
active matrix is block triangular with identity on polynomials and
binomial translation on auxiliary coordinates, and the ordinary
one uses a fixed unitary change and translations. The constants
depend on the fixed ranks, orders and period matrices.

Each of these bases, and the original integral monomial basis,
splits the complex by the support $B$ of its indices. Such $B$
is proper since $d<l$ and the augmentation omits full-support
auxiliary terms. The summand is the augmented simplex complex on
$E\setminus B$, contracted by adjoining its first vertex with
alternating sign if absent. This works integrally in the original
basis and at each filtration step in the respective adapted basis.
\end{proof}

We shall use this construction first on the full degree-$d$ spaces,
once for each $I$. The restrictions $|\alpha|+|\mu|\le d$ and
$\deg_W P+|\mu|\le d$ for coefficients of $S^\mu$ are imposed
afterwards. In particular \eqref{w:jet} describes a filtration of
outputs and does not prescribe the higher coefficients of any other
polynomial used to represent those outputs.

\section{Generation with two arithmetic realizations}\label{w:gensec}

The generation theorem of \cite[Theorem~10.11]{Pink} uses a
dyadic arithmetic realization in its definition of a morphism.
Restricting the allowable morphisms could change the flags it
generates. We give the argument for the category of
\Cref{w:pathsec}, including a version with prescribed source opens.
The reason for this last condition is that a rational frame on a
bridge will be chosen on its own parameter space before the
deforming arcs are selected.

\subsection{Sources with a constant marked fiber}

We use the terminology of \cite[Definition~10.7]{Pink}. A seed is a
polarized variation of weight zero with an integral lattice and
finitely many integral Hodge vectors at a specified algebraic point
(the checkpoint). They are fixed arithmetically over a number field,
and their translates by loops on finitely many punctured rational
lines through the checkpoint (the shuttles) span the fiber.
A bridge is a family of maps from punctured rational lines into the
seed base, with value the checkpoint at $1$ and unipotent monodromy at
$0$, where we take the tangential limit.

\begin{lemma}\label{w:seed}
For the systems of $\mathcal C_+$ one can use the seed construction
of \cite[Theorem~10.8]{Pink} with both arithmetic realizations. More
precisely, after the allowed changes of base the checkpoint and
shuttles are constant, the punctures are disjoint marked sections,
and in the limit a chain of rational flat subspaces
$U_0\subset U_1$ has quotient the given system. The chain is a
chain of sub-mixed Hodge structures preserved by inertia, which acts
trivially on the quotient. The maps respect the arithmetic actions
at both primes. The polarization on the seed can be taken arithmetic
at both primes.
\end{lemma}

\begin{proof}
We verify the change of arithmetic realizations in the construction.
In \cite[Lemma~10.6]{Pink} finitely many generators with the unit
anchor are obtained as a subquotient of
$H^{d'}(U)(i')$ on a single principal open $U\subset\mathbb A^{d'}$,
with prescribed parity of $d'$ and $d',2i'-d'$ arbitrarily large.
The reduction uses the products with $\Gm$ and
$(\mathbb P^1\times\mathbb P^1)\setminus\mathrm{diag}$, increasing
dimension and twist by $(1,1)$ and $(2,1)$, respectively. The
latter surface is an affine-line bundle over $\mathbb P^1$.
After equalizing dimensions and twists, take the disjoint union $Z$
and embed it in affine space in codimension $c\ge2$. Residue on
the exceptional divisor of the blow-up, followed by the top
projective-bundle component, surjects from cohomology of the
complement in degree $\dim Z+2c-1$ with twist increased by $c$.
Indeed the next term on the blow-up vanishes by the affine
vanishing bound for the ambient space and the bound $2c-2$ on the
positive fiber degrees supported on $Z$. For defining functions
$f_i$ of $Z$, the open $\sum y_i f_i\ne0$ is an affine-space
bundle over the complement times $\Gm$. Using or omitting the
degree-one class of $\Gm$ gives the parity choice. Add redundant
equations and cut by general affine hyperplanes, eliminating one
free coordinate at each step. For unit coefficients injectivity
is precisely the cell calculation used in \Cref{w:paths}.
These maps use only algebraic pullbacks, Chern classes, residues
and exterior products. Thus the very same presentation works at
both primes.

Choose $d'=2p'$ positive. The incidence argument and the spanning
argument in \cite[Theorem~10.8, proof]{Pink} now apply to the
middle cohomology with twist $p'$ of hypersurfaces in
$\mathbb P^{d'}\times\mathbb P^1$. Here the unit anchor is on
a point, so the hypersurfaces are projective. We use the
nonconstant part, the span of geometric monodromy differences.
It is preserved by each arithmetic action by normality of geometric
monodromy. The signed pairing from cup product and trace is
arithmetic at both primes. A high fixed bidegree suffices for the
whole family. Indeed the defining function of $U$ has a fixed
degree bound. Homogenize it leaving positive multiplicity at
infinity, and multiply in the last coordinate by a product of
distinct linear factors with roots $a_1,\ldots,a_q$, $q\ge2$.
The resulting member has support
\[
 ((\mathbb P^{d'}\setminus U)\times\mathbb P^1)
    \ \cup\ \bigcup_{i=1}^q \mathbb P^{d'}\times\{a_i\}.
\]
The checkpoint is a smooth member through two fixed copies of
$\mathbb P^{p'}$ at different values of the last coordinate.
The difference of cycle classes is fixed at both primes after one
finite extension. The incidence result gives its spanning orbit
on a general line through the checkpoint. Neither this line nor
the checkpoint varies with $U$. Clear the fixed denominators in
the monodromy lattice. Join the displayed member to the checkpoint,
take a power in the line parameter to ensure unipotence, then
shrink and pass to a finite \'etale cover marking the remaining
punctures.

In \cite[(10.1)]{Pink} the maps onto copies of $H^{d'}(U)(p')$
are differences of restrictions to the smooth open parts
$U\times\{a_i\}$. The Hodge assertion and surjectivity there are
unchanged. To check arithmetic compatibility, use the argument of
\cite[Lemma~10.5]{Pink} with $\Z/q_0^a$ for $q_0=2,\ell$.
Compactify over the curve, taking derived direct image from the
original open family, then restrict across the puncture on each
power cover and map to the given smooth open. At degree $r$,
on the cover of degree $m$, the two-term calculation for $m\Z$
has quotient $(V^r)^{m\Z}$ and kernel
$H^1(m\Z,V^{r-1})$ for the finite nearby cohomology groups $V^i$.
First take $m$ divisible by the orders of the two inertia actions.
This integer need not be a prime power. A further cover of relative
degree $q_0^a$ kills the kernel by multiplication. Proper base
change on the compactification and smooth base change on the open
give the arithmetic actions in the two limits, with compatible
formal roots at zero. Inverse limits over $a$ and inversion of
$q_0$ give the desired maps. They are flat by the local displacement
description of the restrictions in the cited proof. At an algebraic
parameter made rational by a fixed extension they commute with the
arithmetic section and with geometric monodromy, hence with the
whole fundamental group of the parameter base.

Taking $U=\Gm^2$ gives $\Q(-1)$ with the twist just used.
Annihilators in the arithmetic pairing give $\Q(1)$, so all twists
are available. Sums and products use the product of seed bases and
one shuttle at a time. A change of line parameter fixing $0,1$
changes the limit by an exponential of the monodromy logarithm,
preserving the chain and acting trivially on the quotient. Changing
the roots of its tangent multiplier acts by inertia at both primes.
This permits separation of punctures for a finite product. Further
subquotients are taken by inverse images.
\end{proof}

We use the flat graded polarizations of
\cite[Proposition~10.9]{Pink} on the underlying dyadic system.
On the presenting open the weight filtration is also respected at
$\ell$. Indeed the line of inertia logarithms is preserved, hence
so is the monodromy filtration centered at zero. Strictness passes
it to subquotients. The purity argument of that proposition
works at this additional prime on the same open. Indeed on the
incidence family the middle cohomology with the middle twist is
pure of weight zero at good reductions and the monodromy-difference
summand is stable there. Discard both residue characteristics and
the finitely many bad primes of the marked model. At level $q_0^a$
unipotent inertia is killed by a sufficiently high $q_0$-power
root. As in the proof of that proposition, purity of the branch
locus extends the finite sheaf across the residual codimension-two
locus on the regular model. The root covers are tame at the remaining
primes, so the tangential inertia and its filtration specialize.
The monodromy weight assertion there gives weight $j$ on the
$j$th graded piece. We only use this construction for fixed
systems and on their presenting opens.

\begin{lemma}[The integral comparison for the direct systems]\label{w:direct}
For the direct systems on $S_I$ in \Cref{a:scales} one may fix the
Betti presentations, including the rational maps to the specified
polynomial systems, before choosing the additional prime. Their
saturated lattice quotients give \eqref{a:direct}. For each prime
in the resulting list these maps intertwine the arithmetic
realizations over a fixed extension and on a common presenting
cover. They induce isomorphisms at every level $\ell^b$.
\end{lemma}

\begin{proof}
First omit the twist by $-|\mu|$. We need uniformity only for the
particular presentations of $V_I$. In \Cref{w:paths} fix the
relative pairs, the suspension with its reset, the affine-space
bundle and the hyperplane sections over the geometric generic
point. Spread these data once. The maps in the proof are induced by
the same maps of pairs and exterior products on Betti cohomology
at every prime. The common boundary generator, the identifications
of its copies and the symmetric power in \Cref{w:flags} are likewise
fixed over $\Q$. The prescribed lattice on the result uses
monomials in the marked paths. The marking comparison is
\Cref{w:mark} at every level.

In \Cref{w:seed} fix the principal open presentation, the incidence
family, its marked cycle, the line, the power making monodromy
unipotent and the rational maps of the limiting cohomology.
The span of monodromy differences is defined using Betti
monodromy. Its extension to each local field is the span for
geometric monodromy by density and finite dimension. The
$q_0^a$-dependent covers in the verification of the nearby
restriction change none of these choices. Indeed the map there
on the geometric nearby fiber is restriction to the same smooth
open by displacement along the marked tangent. On further pullback
the displacement along the pulled-back tangent induces the
same restriction, since on a sector it is the pullback of the
original displacement and the compatible roots identify the
nearby fibers.
The covers kill the kernel of the computation of invariants, hence
verify equivariance of this fixed restriction. The cycle classes,
residues and differences of restrictions therefore give the same
rational Betti maps with each of the required comparisons.
This argument uses the displayed geometric construction. An
arbitrary rational map of Betti systems would give no such
arithmetic assertion.

For the integral seed use the intersection of the rational
monodromy-difference space with torsion-free integral cohomology
with its twist. This lattice is stable at each prime by finite
comparison followed by passage to the inverse limit and removal
of torsion. Clear denominators of marked vectors and pairings
by fixed integers. Write $L$ for the resulting lattice at the
limit, allowing products, and $U_0\subset U_1$ for the rational
chain. Then
\[
             L'=(L\cap U_1)/(L\cap U_0)
\]
is free. In any flat integral marking clear a positive integer
denominator of the rational isomorphism $L'_\Q\to V_{I,\Q}$.
This gives an injective integral map of finite index. Parallel
transport preserves the map and its index on each connected
component. Saturation gives the free quotient but by itself gives
no bound on the primes dividing the index. For example, the
identity on $\Q^2$ from $\Z e_1+\ell\Z e_2$ to $\Z^2$ loses rank
modulo $\ell$, even for the chain from zero to the whole space.

For a Tate line rescale the rational comparison so the lattice
maps onto its prescribed generator. Tensor this presentation
with the preceding one for each $|\mu|$, using the lattice rule
in \Cref{w:charts}. This produces all maps of \eqref{a:direct}
with fixed indices. At a retained $\ell$ intersection with a
rational subspace and the free quotient commute with extension
to $\Z_\ell$, as is seen in an adapted integral basis. The
arithmetic action preserves these lattices and intertwines the
integral maps by the rational comparison. Their cokernels vanish
over $\Z_\ell$ by the exclusion in \Cref{a:scales}. Reduction gives
the asserted isomorphisms, compatibly for all $b$. The fixed
extensions required for the finite list can now be composed.
\end{proof}

\subsection{Two stages of subquotients}

Use $K'$ for an algebraic closure of the function field of the
parameter base and put $A'=K'[[s]]$, $L'=K'((s))$. We transport
Hodge flags along algebraic arcs in the $s$ direction to their
central de Rham spaces. The formal solution of the connection
equation with identity initial value is unique. Choose separating
base coordinates $z_i$ and write $\nabla_i$ for the connection
operators in them. On the constant extension put
$\nabla_s=\partial_s$.

\begin{proposition}\label{w:generate}
Every algebraic transverse flag on an object of $\mathcal C_+$ at
the geometric generic point can be obtained as follows.
\begin{enumerate}
\item Take sums, tensor products and induced flags on compatible
subquotients over $L'$ of horizontally transported Hodge flags.
\item On each required object $V$ specialize by
$\operatorname{sp}(F)^i=\operatorname{im}
(F^i\cap V_{A'}\to V_{K'})$.
\item Take sums and compatible subquotients over $K'$.
\end{enumerate}
It suffices to use constant arcs of the target and Tate systems,
Kummer arcs, and straight arcs in the suspension families below.
For each source, a nonempty open and a finite \'etale surjection
over it can be prescribed before choosing the center, with a lift
of the arc. Each subquotient stage can be combined into a single
subquotient of a sum, with tensor products moved to the sources.
\end{proposition}

The order is important. For example the lines $(1,s)$ and $(1,0)$
intersect trivially before specialization and coincide afterwards.
We include a proof to account for the extra realization and the
restriction on sources, following \cite[\S10.6]{Pink}.

\begin{proof}
All operations preserve transversality. For transport this follows
from flatness in the base and $s$ directions. At specialization
the base operators preserve $V_{A'}$ and $sV_{A'}$.
Diagonal inclusion and the addition quotient give stepwise
intersections and sums.

\par\medskip\noindent\textbf{Scalar graphs.}
The relative system $M_y=H^1(\Gm,\{1,y\})$ over
$\Gm\setminus\{1\}$ belongs to our category by the suspension
$uv=(z-1)(z-y)$, a smooth affine surface for $y\ne0,1$.
Select a primitive root $\zeta=\exp(2\pi\sqrt{-1}/N')$ of
prime order outside $\{2,\ell\}$ in its prescribed open.
Raising to $N'$ splits $M_\zeta$ rationally into the unit and a
Tate line $\Q(-1)$, compatibly at both primes. In flat coordinates
along $y=\zeta(1+u)$, $u\in sK'[s]$, the first Hodge step is the
graph from the Tate line to the unit of a fixed nonzero multiple
of $\log(1+u)$, by integration of $dz/z$. With $u=s$, restriction
to the Tate line has jump zero. Tensoring it with $\Q(1)$ gives
jump $-1$ on the unit. Projection of the original graph to the unit
gives jump $1$. Thus all integer shifts are available. Equating
the Tate inputs of two such graphs and projecting to their two
unit coordinates gives a flag with step one $L'(1,a)$, step zero
full, and step two zero, where
\[
 a=\log(1+u)/\log(1+s).
\]
Let $\mathcal S$ be these scalars for $u=cs$, $c\in K'$, and for
$u=s^2$. Their residues include all of $K'$ and the last choice
gives a uniformizer $\pi'$. Successively lifting residues shows
that $\Q[\mathcal S]$ is dense in $A'$.

\par\medskip\noindent\textbf{A single jump before specialization.}
For each generator $W$ and loss bound $r\ge0$ present
$W\oplus\mathbf1$ as a subquotient of $Z'=H^{d'}(U)(i')$ as
above, now with $d'\ge3$ odd and $2i'-d'$ sufficiently large.
Use \cite[Lemma~10.10]{Pink} with unit anchor. Specifically, vary
sections $f$ of a high multiple of an ample boundary divisor on
a good compactification of $U$, with general fixed reduced boundary
restriction, transverse to the boundary strata, and differences
separating second jets at two distinct interior points. Use the
open of smooth zero loci and the surjection
\begin{equation}\label{w:detect}
 E_f=H^{d'+1}(\{xy=f(u)\})(i'+1)\longrightarrow Z'.
\end{equation}
This is restriction to $x\ne0$, by the proof of that lemma.
The open is $U\times\Gm$, and localization is onto since the
obstruction is in degree $d'$ of an affine-line bundle over an
affine $(d'-1)$-fold. Hence the map is compatible with both
arithmetic actions. The cited detection conclusion is over a
small parameter ball in flat coordinates. There is one block,
with $h\le(d'-1)/2-i'$. The intersection of the varying steps
$h+1$ is zero, that of steps $h$ maps onto $F^h Z'$, and an
endomorphism inducing an endomorphism of $Z'$ and lowering
every moving step by at most $r$ acts on $F^{h+1+r}Z'$ by a
scalar on the quotient. We choose the presentation so that
$h+1+r$ is at most the lowest Hodge index of $W\oplus\mathbf1$.

Choose $t_0$ on the geometric generic fiber of the prescribed
source open and a lift. This is possible since that open is dense
in the family of parameters. The lines $t=t_0+\lambda' s$ with
rational vector $\lambda'$ lift on \'etale neighborhoods. The
detection assertion applies on the original parameter ball.
In horizontal coordinates a step is a kernel of holomorphic rows
$B(t-t_0)$ after embedding $K'$ into $\C$. Its Taylor terms $B_d$
are defined over $K'$ in the initial de Rham basis by the connection
equation. For a vector $\sum_{l\ge l_0}v_ls^l$ in that step along
every line,
\[
 \sum_{l+d=q} B_d(\lambda')v_l=0 .
\]
Distinct homogeneous degrees in the rational slopes separate, so
each coefficient satisfies the condition over the entire ball.
The converse is immediate by substitution. Only finitely many rows
determine the kernel, so extending scalars also preserves the
image under \eqref{w:detect}. Intersecting the line flags over $L'$
thus gives zero at $h+1$ and image $F^hZ'_{L'}$ at $h$.
There are finitely many steps and a finite intersection suffices.
Strictness at the center and the choice of $h$ give a single jump on
$W\oplus\mathbf1$. In particular every object has some generated
Laurent flag, using presentations by sums of generators.

\par\medskip\noindent\textbf{Operators of bounded loss.}
Consider families of $\Q$-linear maps $T_X:X_{A'}\to X_{A'}$
commuting with every morphism in our category. We require no
derivation rule for tensor products. Say the loss is at most $m$
if for every generated Laurent flag
\[
 T_X(F^j\cap X_{A'})\subset F^{j-m}\cap X_{A'} .
\]
Negative loss implies zero on each generator by the single-jump
construction, hence on sums and subquotients. If $m\ge0$, convolution
of a flag with a scalar graph gives at step $j$ the sum of
$F^j\oplus F^j$ and the vectors $(v,av)$ for $v\in F^{j-1}$.
Testing step $j+1$ on $(v,av)$ for $v\in F^j\cap X_{A'}$ shows
that $[T,a]$ has loss at most $m-1$. All $(m+1)$-fold commutators
with elements of $\mathcal S$ vanish. This extends to their ring
by the product rule. Moreover
\[
 T((\pi')^j v)=\sum_{i=0}^{m}\binom ji
       (\pi')^{j-i}(\operatorname{ad}_{\pi'}^i T)(v)
       \in(\pi')^{j-m}X_{A'}\qquad(j\ge m),
\]
where $\operatorname{ad}_{a}T=[T,a]$. Continuity and density
therefore give the same vanishing for elements of $A'$.

For any fixed loss bound $r\ge0$ an $A'$-linear natural family is
multiplication by a common scalar. Indeed, at the corresponding
$E_{t_0}$ write $T=\sum s^lT_l$. The loss condition over $L'$
follows by clearing powers of $s$. In flat coordinates express it
as $B_{j-r}(t)T C_j(t)=0$ where the columns of $C_j(t)$ span
the moving step. The same homogeneous separation, applied to this
linear system on matrices with both frames varying, gives loss at
most $r$ on the whole ball for each $T_l$. Naturality intertwines
each coefficient with the constant quotient. By detection its
induced action on $F^{h+1+r}Z'$ is scalar. This step of the
presenting subobject surjects onto $W\oplus\mathbf1$ by strictness.
The unit summand identifies the scalar, independently of $W$.
Pass to all sums and subquotients.

Induct now on differential order $p\le m$, with loss bound $m$
fixed. Each $p$-fold commutator is $A'$-linear with loss at most
$m$, hence multiplication by a common scalar. These scalars are a
continuous symmetric multiderivation of their arguments by the
commutator product rule. Its values are determined by multisets
of the $z_i,s$ since $K'$ is separable algebraic over the rational
function field and continuity permits power series. For
$|\alpha|=p$ the word $\nabla^\alpha$ has this top commutator
equal to $\prod_i\alpha_i!$ on the corresponding multiset and zero
on all others. Subtract common $A'$-multiples of these words.
They have loss at most $p$ by transversality and reduce the
differential order. This proves that $T$ is a common $A'$-linear
combination of words of length at most $m$.

\par\medskip\noindent\textbf{Forcing the steps.}
Let $J_m(v)$ denote the $K'$-span of the base covariant derivatives
of $v\in X_{K'}$ through order $m$, including $v$, and
$J_{-1}(v)=0$. We claim that
\[
 \bigcap_{F\ {\rm generated\ at\ the\ center},\ v\in F^j}
                F^{j-m}=J_m(v)\qquad(m\ge-1).
\]
Transversality gives one inclusion. For $w$ in the intersection,
ask for a natural family of loss at most $m$ with $T_X(v)=w$
modulo $s$, using the constant lift of $v$. On a small skeleton of
the category this is a system of finite-support linear equations
over $K'$ on the output coefficients for each input. For the loss
conditions test Laurent rows coefficient by coefficient. A solution
of every finite subsystem suffices, since the right sides then
define a linear functional on the span of the rows, which extends
to the full space of finite-support rows.

For a finite subsystem collect the inputs as a tuple $u$ on a direct
sum with $v$ first. Reinstate the full series relations in this
subsystem. The linearity and naturality relations are morphisms
$f_\nu$ killing the tuple, with the same requirement for the output.
Give their targets generated Laurent flags shifted to be zero at
$j,j-m$. For loss conditions use the relevant projections as
$f_\nu$, shifting the required flags to test input at $j$ and
output at $j-m$. Give the direct sum a generated flag full at both
steps. Restrict the sum of these flags to the graph of the $f_\nu$.
Its step $j$ contains $u$. Specialize and project onto the first
component. By the hypothesis this center flag contains $w$ at
$j-m$. Thus there is an integral tuple at that Laurent step whose
first component reduces to $w$. It solves the finite subsystem.
The operator conclusion now shows that $w\in J_m(v)$, since
$\partial_s$ kills the constant lift and commutes with the base
connection. This also covers $m=-1$.

For each adapted vector take $j$ its highest level, and realize
the intersections just proved by finitely many flags for
$-1\le m\le M$, down to a full step. Their joint intersection
places that vector at level $j$ and lies inside the desired flag.
Summing over the basis realizes the flag. Tensor products distribute
over sums and commute with induced flags, by choosing adapted bases.
Nested subquotients collapse by taking inverse images before and
after specialization separately. Only now need one retain a finite
list of sources and take a common base.
\end{proof}

\subsection{One fixed diagram of arcs}\label{w:charts}

For a fixed candidate prime prescribe the open and the finite
cover of each source using \Cref{w:seed,w:square}. Include also
the initial level of \Cref{w:framebound}. At the root divisor of
the initial normalization and at the checkpoint choose simple-root
charts on every branch over the generic point. Include their
discriminants, inverse Jacobians and all necessary denominators.
After shrinking, the charts cover the required fibers, since the
complement on these finite covers has closed image missing the
generic point. Do this on the source before choosing straight-line
centers or Kummer roots in \Cref{w:generate}. In particular no
later initial-level condition can delete the chosen generic lift
at $s=0$. The higher covers require no new shrinking of the
algebraic base. Spread only the finite diagram retained by
\Cref{w:generate} for \eqref{w:jet}. The diagram gives a lattice
$\Lambda_{I,0,\rm Lau}$ with a transported, induced flag on the
punctured disk and its specialization at the center, together with
a chain
\begin{equation}\label{w:chain}
 U_{I,0}^{\rm cen}\subset U_{I,1}^{\rm cen}
        \subset\Lambda_{I,0,\rm Lau},\qquad
 f_I:U_{I,1}^{\rm cen}/U_{I,0}^{\rm cen}\longrightarrow A_I^{\rm top}.
\end{equation}
Take all rational subspaces with their saturated lattices and
clear the fixed denominator in the rational isomorphism $f_I$,
giving an integral isogeny. Fix an integer $M_{\rm iso,I}$ killing
its cokernel. This map induces the required active flag and respects
the ordinary Hodge flags. The intermediate Laurent object itself
is a subquotient of a direct sum of tensor products of the central
objects of the arcs. The two subquotients are kept in the order
of \Cref{w:generate}.

\paragraph{Rank-one factors and products.}
For saturated chains $L_0\subset L_1\subset L$ and
$M_0\subset M_1\subset M$ the numerator in a tensor presentation is
$L_1\otimes M_1$ and its denominator is
$L_0\otimes M_1+L_1\otimes M_0$. Take integral bases by extending
first a basis of each bottom term to the middle term and then to
the ambient lattice. In the product basis both inclusions are
saturated, and the quotient is precisely
$(L_1/L_0)\otimes(M_1/M_0)$. The same proof applies to more
factors, including after reduction. For any rational identification
of a rank-one quotient with a marked line the image lattice is
$r_1\Z$ in units of the specified generator, with $r_1$ a fixed
positive rational number. Multiplying the map by $r_1^{-1}$
gives an integral isomorphism preserving the flags and the
cyclotomic action. We use this normalization on each Tate line
and on the following rank-one input for a shift. In the
Kummer system at $\zeta$ the pullback of $H^1(\Gm,\Z)$ under
raising to $N'$ is generated in the dual path and loop coordinates
by $e=(1,N')$. This vector is primitive and with the unit spans a
lattice of index $N'$, prime to $2\ell$. Write $\mathbf K_a$
for the $a$th tensor power of this line, $a\ge0$. In the seed
presentation of the moving Kummer system first take the inverse
image of the central rational line $\Q e$ in the numerator at
the center, then intersect with the seed lattice and take the
quotient by the saturated denominator. Normalize the comparison
with $\Z e$ as above. Primitivity in the path lattice alone would
not prove that this seed quotient maps onto $\Z e$. Use the
constant line in flat coordinates along $y=\zeta(1+s)$.
The transported first Hodge step is spanned by
\[
 e+\frac{N'\log(1+s)}{2\pi\sqrt{-1}}\,(1,0).
\]
Its intersection with the line of $e$ is zero for small nonzero
$s$. The active jump on $\mathbf K_a$ is therefore zero, including
after specialization, and its ordinary jump at the center is $a$.
The two displayed spanning vectors (the constant $e$ and the moving
one) have inverse frame of size $O(|s|^{-1})$ in the lattice
coordinates. Their tensor powers cost $O(|s|^{-a})$.
With unit graded norm the length is $k^a$ in the gauge below.
The arithmetic generator of $\Z(-1)$ at infinity becomes
$\chi_\infty^{-1}$ times the chosen generator, so the reverse change
of marking on this power has multiplier $\chi_\infty^a$.
\paragraph{The empty subset.}
Only for the Laurent presentation take the basis $(1,-1),(0,1)$
of the path and auxiliary constants of $A_\varnothing^{\rm top}$,
and use $\Z(-R),\mathbf K_R$ in that order. Both ordinary jumps
are $R$ and the active jumps are $R,0$. Thus at steps $1$ through
$R$ the active equation is $P_\varnothing+c_{\varnothing,0,0}=0$,
as in \eqref{w:jet}. The center kernel is zero and
$M_{\rm iso,\varnothing}=1$. Tensor by $\mathbf K_{|\mu|}$ for
the $S^\mu$ copy. For the direct Hodge presentation take instead
the coordinate basis $(1,0),(0,1)$ and two copies of $\Z(-R)$,
each tensored with $\Z(-|\mu|)$. Both flags of this second input
have their sole jump at $R+|\mu|$ before the output operation.
At the center the markings on the two constants have the same
Tate character, so the indicated unimodular change commutes with
the change of marking.

\begin{lemma}[Spreading the chosen diagram]\label{w:spread}
For each nonempty $I$ there is a nonempty principal open in its
column base $S_I$, a finite \'etale cover and an \'etale neighborhood
of the zero section of the covered base times the $s$-line on which
all the arcs lift to their specified source charts. After shrinking,
the ranks on the punctured disk are constant, and the ranks in the
specialized diagram on the zero section are constant separately.
One specializes the saturated steps before taking the central
subquotient. Raw intersections need not commute with evaluation
at zero.
Let $D_c\ge2$ bound logarithmic depth in fixed charts, including
the inverses of the required denominators. On
$|s|\le\exp(-C D_c)$ the Laurent flags in central flat coordinates
have holomorphic transverse extensions with adapted frames, their
inverses and first derivatives bounded by $\exp(O(D_c))$.
Simultaneous adaptation to a subquotient chain costs at most a
further $|s|^{-O(1)}$ on the punctured disk. At the center stage
the bound is $\exp(O(D_c))$.
\end{lemma}
\begin{proof}
We verify the estimates of \cite[Lemma~10.17]{Pink} for the diagram
just chosen. Spread its finitely many coefficients by shrinking and
taking a finite \'etale cover. Take the fiber product of the source
covers along the arcs and choose the connected component containing
a specified lift at zero. After a fixed field extension we can take
this component geometrically connected. In its zero fiber keep the
single connected component through the chosen lift and delete the
others from the neighborhood. The retained zero component is smooth
and irreducible, finite \'etale over the base. Choose a principal
affine chart meeting it in which the source charts, coordinate
Jacobians and separation of marked punctures hold. In taking
products, precompose the line parameters with
$\phi_c(x)=cx/(1+(c-1)x)$, choosing the fixed $c\ne0$ successively
at this lift. Inverse images of the other punctures, including the
poles, can avoid one another and $0,1,\infty$ by excluding finitely
many $c$. On the zero component the excluded set is proper, so its
finite image can be deleted downstairs. Shrink further to a principal
open. This construction controls all points of the retained cover.

In regular frames the Taylor coefficients of the lift and of both
transport matrices are regular on the same open, by formal \'etaleness
and the linear differential equation. The latter divides only by
positive integers at successive orders. At depth $D_c$ the fixed
polynomial data and the inverse coordinate Jacobian have size
$\exp(O(D_c))$. After multiplying by the inverse Jacobian the local
equation for increments has the form $y=Lx+O((|x|+|y|)^2)$, with
coefficients, term counts and degrees bounded by $H=\exp(O(D_c))$.
Taking $|y|\le1/(16H)$, $|x|\le1/(64H^2)$ gives a contraction
after increasing the fixed constant in $H$. Decrease the radius so
the connection norm times the radius is at most one. The integral
equations then bound transport and inverse, and Cauchy estimates
bound derivatives. In sector markings the logarithmic comparison
and its inverse have size $\exp(O(D_c))$ by
\cite[Lemma~10.3]{Pink}. For a subquotient, take diagonal blocks
in bases adapted to its flat chain.

All Laurent operations take place in the subfield of $L'$ generated
by the initial series, $s$ and $K'$. Its valuation ring has uniformizer
$s$. Intersections of the steps with a free lattice are saturated.
Lift successive bases of the free quotients to get an adapted matrix
invertible at zero. For simultaneous adaptation to a rational chain
on the punctured disk choose complements in the intersections of the
two flags over the field. These procedures use only finitely many
quotients of polynomial expressions in the series. A formal zero
has every coefficient zero on the common integral base. Make the
leading coefficients of all nonzero numerators and denominators
units by shrinking once more. Divide by their fixed powers of $s$.
On a smaller disk Cauchy estimates bound the resulting units and
their inverses by $\exp(O(D_c))$, since their values and inverse
values at zero obey this bound. This proves the two estimates,
including the possible poles in the simultaneous frame. The same
choice of finite minors at the center uses no Laurent powers.
Transversality extends to zero by the holomorphic identities.
\end{proof}

In this and subsequent sections we use the gauge of
\cite[(10.3), Lemmas~10.15--10.16]{Pink}. For the real splitting
$s_w$ of weights and fixed flat graded polarizations it is
\begin{equation}\label{w:gauge}
 \Big\|\sum_w s_w v_w\Big\|_k^2
        =\sum_w k^w\|v_w\|_{\rm Hdg}^2 .
\end{equation}
It induces the corresponding gauges on Hodge subquotients and
products. Changing fixed graded polarizations changes the norm by
bounded factors, by the fixed eigenvalues of their ratio. The
sector estimates apply to these fixed systems after forgetting the
extra arithmetic realization. Depth $O(1+\log k)$ gives matrices
and inverse matrices of size $k^{O(1)}$ in a sector basis, and
equivalence up to $k^{o(1)}$ with the diagonal weights $k^{w/2}$
in a weight-adapted integral basis. A polynomial lower bound on
distance from the boundary of a fixed smooth compactification gives
this depth bound on the charts just chosen, since all the functions
and required inverses have finite pole order. Conversely a depth
bound gives an inverse exponential bound on the distance, by
polynomial boundedness of the semialgebraic suprema on compact
chart pieces. Use slightly enlarged sectors for the radial paths,
and properness for a fixed finite cover. There are only finitely
many changes of flat marking on overlapping sectors.
By \Cref{w:spread} the Hodge flag changes by
$\exp(-k^\beta+O(D_c))$ for $|s|\le\exp(-k^\beta)$.
For $D_c\le k^\gamma$ with $\gamma<\beta_-$, use the precision
part of \cite[Lemma~10.16]{Pink} at depth $k^{\gamma'}$,
$\gamma<\gamma'<\beta_-$. The changes of the splitting and graded
metrics and inverses are smaller than any prescribed inverse power
of $k$. Thus under flat transport the gauges are uniformly equivalent
on these arcs, also for the fixed products used here.

\section{Algebraic frames for transport}\label{w:bridges}

A bridge has a fixed checkpoint and a moving puncture. We need
simultaneous expansions in the parameters of its base and in a root
of the line coordinate. There are two scales in the estimates. A
constant depending on $k$ and the algebraic center disappears in the
block limit when multiplied by $\lambda$. The coefficient of a jet
order, by contrast, must be controlled independently of the order,
the representation dimension and the replication level. We keep
these quantities separate.

\subsection{An equivariant square matrix}

Shrink a source base to a smooth affine $B_0$ as in \Cref{w:seed}.
The parameter $x$ on each bridge ranges over a principal open
$Y\subset B_0\times\mathbb A^1$, containing the section $x=1$.
Let $\mathcal F_k$ denote the pullback of the full torsor of frames
of the seed lattice modulo $\ell^\nu$, where $\nu=O(1+\log k)$
is at least one and suffices for all the bands used. Take a left
action convention and denote its group by $\Gamma$. In rank $d_0$
the kernel $H$ of reduction modulo $\ell$ has order dividing
$\ell^{d_0^2(\nu-1)}$, and $|\Gamma|\le\ell^{d_0^2\nu}$.
We can also use products of these groups, of bounded length.
The initial frame cover is fixed for each $\ell$.

\begin{lemma}\label{w:square}
For any fixed integer $m>\dim B_0+1$ there is, over a finite
extension depending on $k$, a regular matrix with regular inverse
\[
 F_k:\mathcal F_k\longrightarrow\GL_m(\gbar[\Gamma]),
 \qquad F_k(g\xi)=(g I_m)F_k(\xi).
\]
Its trivial component is $I_m$ and its value on a chosen constant
lift of $x=1$ is $I_m$. On a fixed shuttle one can take $m=1$.
\end{lemma}
\begin{proof}
The lift at $1$ exists over a finite extension because the restriction
of the torsor is the pullback of one finite fiber. Over $\gbar$
the map $K_0(B_0)\to K_0(Y)$ is onto. Indeed on the regular affines
we may use coherent $G_0$, homotopy invariance
\cite[Theorem~II.7.8]{wWeibel} and extension of coherent modules
from the principal open by a finite set of generators. Pullback by
the section is a left inverse, so this map is an isomorphism.
Every bundle associated to an irreducible representation $V_\chi$
restricts to the trivial bundle on the section and is therefore
stably free. More explicitly, a projective summand witnessing
equality in $K_0$ has a projective complement making it free.
The $m$-fold sum is free by cancellation
\cite[Theorem~I.2.3(b)]{wWeibel}, since $m\dim V_\chi>\dim Y$.
This replaces the curve-base argument of
\cite[Lemma~13.2]{Pink}. On a shuttle the coordinate ring is a
localization of a polynomial ring in one variable over a field.

A basis of this free bundle gives an equivariant matrix on the
torsor for $I_m\otimes\rho_\chi$. Multiply it on the right by
its inverse on the chosen section pulled back by the projection
to $B_0$. Choose the identity on the trivial representation.
Combining all components under the matrix decomposition of the
group algebra gives $F_k$ and its inverse. The finite lists of
regular coefficients descend to a finite extension.
\end{proof}

For a permutation representation $\rho$ and a matrix
$A=\sum_g A_g g$, its evaluated norm is at most
$\sum_g\|A_g\|_v$ at infinity and $\max_g\|A_g\|_v$ at finite
places. Here and below we take the Euclidean operator norm and
the maximum entry norm, respectively. We never estimate by the
number of labels in the representation.

\subsection{Radii at finite places}

We give the local estimate behind passage from the fixed initial
cover to the higher levels. All finite-place radii used for
closed subdisks and subpolydisks are in the value group of the
complete algebraically closed coefficient field.

\begin{lemma}\label{w:cover}
Over $0<|w|_v<r$ let a finite \'etale $H$-torsor, $H$ an
$\ell$-group, be identified with its inertia Kummer model near zero.
This identification extends over
\[
 0<|w|_v<r\,|\ell|_v^{2\log_\ell |H|}.
\]
The same conclusion holds for a disk with a marked splitting at the
center, including zero. At $v\mid p$, $p\ne\ell$, a finite
\'etale $H$-torsor on an open polydisk splits throughout, with
unique continuation of a chosen point above the center.
\end{lemma}
\begin{proof}
Take a central subgroup $Z$ of order $\ell$ and proceed by
induction on the order. Once the quotient identification is
extended, its equivariant lifts form a $Z$-torsor since after local
trivialization any two lifts differ by a unique central translation.
The given lift near zero glues this torsor to a split one across
zero. On a strictly smaller closed disk the algebra of the resulting
cover decomposes by the characters of $Z$. The primitive eigenspace
is an invertible module and its $\ell$th tensor power is trivial
by multiplication. Here we use the affinoid coherent module theorem
\cite[\S6.1, Theorem~4]{wBosch}, also for the glued algebra.
The one-variable Tate algebra is principal, and the several-variable
one factorial \cite[\S2.2, Corollary~10 and Proposition~15]{wBosch}.
In either case an invertible module is free (remove the valuations
at all height-one primes from a fractional ideal). After scaling
the coordinate and choosing the value at zero, the equation is
$y^\ell=1+g$, $g(0)=0$, with Gauss norm $\|g\|<1$ by
\cite[\S2.2, Corollary~4]{wBosch}.

If the residue characteristic differs from $\ell$,
$\binom{1/\ell}{j}$ is integral, so the binomial series gives
the required root without shrinking. This argument also applies
on closed polydisks, inductively pulling back to a section of the
quotient. At $v\mid\ell$ shrink the disk radius by $|\ell|_v^2$.
The norm of $g$ gains that factor, whereas the binomial coefficient
has norm at most $|\ell|_v^{-j\ell/(\ell-1)}$. As $\ell\ge5$
the series converges there. Sections with the same value at zero
agree on overlaps by connectedness, so exhaustion by closed disks
proves the claim.
\end{proof}

We write $Q$ for an increment of the independent parameters of a
proper subset and $s$ for the independent deformation of
\Cref{w:generate}. They are ordinary power series variables.
Use $x$ near the puncture and $x-1$ at the checkpoint.
The next assertion applies after the pullbacks of \Cref{w:spread},
including all changes $\phi_c$. The height of a center $b$ is
taken in the chosen fixed charts on the original base.

\begin{proposition}\label{w:framebound}
For a fixed finite product of the chosen frames there is a common
branch denominator $e$ with $\log e=O_\ell(1+\log k)$,
$\ord_p e=O(1)$. After choosing the lifts at the two ends the
frame and inverse have expansions over a number field depending on
$k,b$, independent of jet orders and replication. In every
permutation representation their coefficients at the puncture
satisfy
\begin{equation}\label{w:seriesbound}
 \log^+\|[Q^\alpha s^a x^j]F^{\pm1}\|_v
 \le B_v+A_v(|\alpha|+a+\max(j,0)),
 \quad a\ge0,\quad j\in e^{-1}\Z,\quad j\ge-m_k ,
\end{equation}
where $m_k=O_k(1)$ is a nonnegative integer. At the checkpoint
the same bound uses $x-1$ and integral $j\ge0$. The nonnegative
constants satisfy
\[
 \sum_v n_v B_v=O_{k,b}(1),\qquad
 \sum_v n_v A_v\ll_\ell 1+h(b)+\log k .
\]
For a torsion center in the fixed arc charts,
$\sum n_v A_v\ll_\ell 1+\log k$ and $A_v=O(1)$ over $p$.
The higher frame covers, including the tangential fibers, split
on the same initial polydisks over $p$.
\end{proposition}

\begin{proof}
\par\medskip\noindent\textbf{The initial cover.}
First use a single source with \'etale parameter increments $T$.
At $x=0$ write $x=w^{e_0}$ with $e_0$ a fixed multiple of the
initial inertia orders. The normalization is \'etale at the root
divisor by the local form of tame coverings
\cite[Tag~0EYG]{wAbhyankar}, applied to the smooth divisor after
excluding the other punctures. At $x=1$ use $w=x-1$.
Use the fixed shrinking of \Cref{w:charts}, made on the source
before selecting the arc. This supplies the simple-root systems
for the initial cover, local coordinates and open conditions
around the centers, for all the finitely many branches. Their values and inverse Jacobians
have height $O(1+h(b))$ because they satisfy monic equations over the
fixed finite chart, whose regular coefficients have this bound.
Include inverses of all required nonvanishing functions.

After translation and multiplication by the inverse Jacobian the
systems have the form $y=P(T,w,y)$ with zero constant term and no
pure linear term in $y$. Normalize the open conditions to have
constant term one. Let $M_v\ge1$ bound their coefficients, so
$\sum n_v\log M_v\ll1+h(b)$. At finite places the system splits
for $\max(|T|,|w|)<r_{0,v}=M_v^{-4}$. To see this, at radius
$r<r_{0,v}$ use
the ball $|y|\le M_v r$, with contraction constant at most
$M_v^2r<1$. The normalized open conditions differ from one by
less than one. At infinity use $r_{0,v}=c M_v^{-4}$ for a fixed
small $c$ and $|y|\le C M_v r$, absorbing the fixed numbers of
terms and degrees into $C,c^{-1}$. The same calculation applies
at a nonpunctured shuttle point.

\par\medskip\noindent\textbf{High covers.}
At zero take a further root $w=z^{|H|}$. The total inertia order
divides $e_0|H|$. The same tame local form gives \'etaleness of the
normalization, and above each initial sheet the high cover is an
$H$-torsor, also at the root divisor by \'etale continuation.
This proves the last assertion by \Cref{w:cover}. Only the
$\ell$-adic frame levels are being increased here, even at $p=2$.
Adjoin the finitely many normalization values at the centers.
Formal \'etaleness then determines all coefficients over this field.
On a normal compactification the frames and inverses have finite
pole orders. A single power $x^{m_k}$ clears the poles above
$x=0$ in the charts. Away from finitely many places depending on
$k,b$, every cleared coefficient is integral because solving the
normalized formal equations by degree uses no further divisions.

For the remaining finite places a one-variable estimate avoids
multiplying the slope by $|H|$. Extend the coefficient field by
units $u_i$ with algebraically independent residues over the original
residue field, for example by completing an algebraic closure of a
Gauss extension. Restrict to $T_i=u_i w^{e_0}$. On the initial
disk \Cref{w:cover} applies with
$r_v=r_{0,v}|\ell|_v^{2\log_\ell|H|}$. In the root coordinate
$z$ the cleared functions are analytic up to every radius
$\rho_v^{1/|H|}$ with $\rho_v<r_v$. The coefficient corresponding
to total exponent $t'=|\alpha|+j$ before clearing is
$\sum_{|\alpha|+j=t'}c_{\alpha,j}u^\alpha$.
This sum is finite as $j\ge-m_k$, and its norm is exactly the
largest coefficient norm, by reducing after division by a largest
coefficient. The maximum norm estimate at the indicated radius
therefore costs
$e_0\log(1/\rho_v)(|\alpha|+j+m_k)$ in log norm, apart from the
logarithm of the maximum. The term in $m_k$ can go into $B_v$.
At $1$ use $T_i=u_i w$ without ramification. Choose these finitely
many radii with $\log(r_v/\rho_v)\le1$ and total weighted loss
at most one. At infinity the initial punctured polydisk has cyclic
fundamental group, so the same root trivializes the high cover.
The cleared functions extend throughout by the identity theorem
on the negative Laurent coefficients. Cauchy estimates at half
radius give the corresponding bound. The sum over group elements
at infinity adds only $O_k(1)$ to the offset. Thus the extra
weighted slope from ramification is at most
$2e_0\log|H|+O(1)$, and above $p$ the slope is at most
$e_0(4\log M_v+1)$, up to fixed chart constants.

\par\medskip\noindent\textbf{Pullbacks.}
For the chart map $T=T(Q,s)$ the constant increment is zero.
Multiplication by the inverse Jacobian as above bounds coefficients
of total degree $r\ge1$ by $M^{2r-1}$ at finite places for an
enlarged coefficient bound $M\ge1$. Indeed a nonlinear term
in $a'$ parameters and $b'$ unknowns costs at most
$1+2(r-a')-b'\le2r-1$ in the exponent. At infinity use the
contraction and a Cauchy estimate. The added slopes have weighted
sum $O(1+h(b))$ by finiteness of the retained cover.
The change $x\mapsto\phi_c(x)$ at zero uses
\[
 \phi_c(x)^j=c^jx^j\sum_{r\ge0}\binom{-j}{r}(c-1)^r x^r .
\]
Adjoin the needed roots of $c$. At a finite place the binomial is
integral unless its residue characteristic divides the branch
denominator $e$. In the latter case it costs at most
$2r\log^+|e|_v^{-1}$ by the factorial valuation. At infinity its
modulus is at most $2^{\lceil |j|\rceil+r}$ by the binomial
series bound on radius $1/2$. Costs for negative starting powers
are absorbed in the offset. At the other end
$\phi_c(x)-1=(x-1)/(c+(c-1)(x-1))$ uses ordinary integer powers.
For products use the least common multiple of the denominators,
each dividing a fixed integer times an $\ell$-power
$\ell^{O(1+\log k)}$. At infinity the number of splittings of
a shifted nonnegative exponent $u$ contributes a bounded multiple
of $\log(1+e u)\le u+\log(1+e)$, and the composition in $Q,s$
has at most exponential multiplicity in total degree. At finite
places take maxima. This proves \eqref{w:seriesbound}.

Finally every needed initial coordinate and inverse at the
torsion center is integral over the fixed principal open after
the finite covers. Its monic equation has coefficients regular on
that open. The torsion separation estimate of \cite[Theorem~4.2]{DLS} used in
\Cref{a:graph} bounds the fixed denominators at the allowed
torsion points above $p$. Root bounds therefore give $M_v=O(1)$
there through all the fixed charts. The global height is bounded
as well. No bound uniform in $k$ is needed for the offsets.
\end{proof}

\subsection{Matrices on the actual labels}

For a sum of tensor products of seed lattices
$\Lambda=\bigoplus_\alpha\bigotimes_a\Lambda_{\alpha a}$ put
$d_\alpha=\prod_a\rank\Lambda_{\alpha a}$,
$Y_\alpha=(\Z/\ell^\nu)^{d_\alpha}$, and $Y=\prod_\alpha Y_\alpha$.
For each occurrence use its own frame torsor and line parameter
change. With $g=(g_{\alpha a})$, put
\begin{equation}\label{w:labelaction}
 G_\alpha=\bigotimes_a g_{\alpha a},\qquad
 \rho(g)e_{(y_\alpha)}
     =e_{(G_\alpha^{-\mathsf T}y_\alpha)_\alpha}.
\end{equation}
Use the corresponding tensor power for the two real copies and
the $nB$ positions. In line coordinates the matrix is
$\bigoplus_\alpha G_\alpha$. In label coordinates the space is
$\bigotimes_\alpha\C[Y_\alpha]$. Form the Kronecker product of
all frame matrices \emph{in the product group algebra}, and
evaluate using \eqref{w:labelaction}. Thus every copy carries
the complete representation. One may repeat the entire matrix a
fixed number of times. Write $m_{\rm cp}$ for the resulting copy
count and $F$ for the evaluated matrix. In particular
\[
 F(g\xi)=(I_{m_{\rm cp}}\otimes\rho(g))F(\xi).
\]
The inverse transpose in \eqref{w:labelaction} applies to the group
elements before linear extension. It is essential here that the
register for a tensor-product lattice of rank $d_\alpha$ has
$\ell^{\nu d_\alpha}$ labels. The order of the high-level groups
is bounded in terms of $k$ even when the number of replicas grows.

For the arc product take first the chains of \Cref{w:seed}, with
numerator the tensor product of the numerators and denominator
the sum of the terms having a denominator in one position.
These are saturated and the quotient is the integral tensor
product by the adapted bases of \Cref{w:charts}. For the direct
system keep this quotient with \eqref{a:direct}. For the moving
system take the preimage of the Laurent subquotient of
\Cref{w:generate} and saturate. Each monodromy logarithm individually preserves this
chain and is zero on the quotient. Thus the separate changes of
tangent coordinates at zero in \Cref{w:spread} are harmless,
including on the arithmetic side. The central chain
\eqref{w:chain} remains a further operation.

Let $D_s$ denote the jet order of the seed transport (elsewhere
$D_{\rm seed}$), and abbreviate $w=w_{\rm pt}$. In
$x=w+(1-w)z$, $u=z-1$, take the two maps on polynomials $L(z)$
of degree $<D_s$
\begin{align}
 J_0 L&=[F(w+(1-w)z)L(z)]_{z,<D_s},\notag\\
 J_1 L&=[F(1+(1-w)u)L(1+u)]_{u,<D_s},\qquad
 M=J_1J_0^{-1}.\label{w:jetbridge}
\end{align}
The inverse of each is truncated multiplication by the corresponding
inverse frame, followed for $J_1$ by $u=z-1$. The return is exactly
$J_0J_1^{-1}$. Endpoint changes therefore send $M$ to
$P_1MP_0^{-1}$, with $P_i$ the repeated endpoint label permutations.

Subdivide each fixed shuttle loop through its algebraic
checkpoint. Choose the intermediate vertices in $\Q(i)$, so
close to the original path that the homotopy class is unchanged
and each step from $p_1$ to $p_2$ lies in a flat chart extending
to more than four times its length about either endpoint. This is
possible by compactness off the punctures and density in the line
coordinate. Fix also the reverse subdivision. Every allowed
complex embedding sees the same steps, by the fixed-field choice
after \Cref{a:double}. At a given level take the same algebraic
lift on every visit to a vertex, including each return to the
checkpoint. First fix the extension of the embedding and hence
the conjugate of the high-level frame. For this frame, changing
the lifts changes a step by its two endpoint permutations, which
cancel at each internal vertex in a composition. Use the
single-copy frame of \Cref{w:square}, the normalized coordinate
$z=(x-p_1)/(p_2-p_1)$, and form
\[
 \Phi(V)=F[F^{-1}V]_{0,D_s},\qquad
 T_{21}V=[[\Phi(V)]_{1,C_1D_s}]_{0,D_s}.
\]
Here the brackets denote Taylor polynomials in the common variable
$z$ at the indicated point. The last truncation retains the flat
coordinates at the second endpoint. A stationary step is identity.
For a fixed large $C_1$ the complex error from flat transport is
$O_k(e^{-cD_s})$ uniformly in replication. Indeed on the disk of
radius four at $1$ the section for a unit input is bounded by
$C_k e^{C D_s}$ by the first truncation and the frame bounds.
The tail on radius two gains $2^{-C_1D_s}$, and reading back at
zero costs at most a fixed exponential in $D_s$. This is the
short-step estimate of \cite[\S13.3, equation (13.3) and preceding
construction]{Pink}. One can subdivide to work simultaneously in
the fixed finite chart list. Apply this estimate separately to
each conjugate frame and take the maximum of the finitely many
constants at fixed $k$. No permutation identity between distinct
conjugate frames is needed.

For a composed checkpoint permutation, take the ordered products
$\mathcal L_+,\mathcal L_-$ of the forward and reverse short steps.
For tensor factors take the restriction of the full representation
to that factor and compose the matrices on the \emph{same} space,
in reverse order on returning. Insert the prescribed external shear
between the inverse path and the forward path. The basic shears
add an integral checkpoint Hodge vector times an external coordinate,
or apply a checkpoint covector to the main coordinate. For the
latter take the polarization against the vector and clear a fixed
denominator. These original shears are defined in both arithmetic
realizations. Monodromy translates $u_j=\gamma_j v_j$ of the
vectors give a rational basis by the spanning property, also for
the tensor product by varying the paths separately. The matrices
of columns $u_j$ and of rows
$\varphi_j\gamma_j^{-1}=c_{\rm pol}\langle u_j,\cdot\rangle$
are full rank, with fixed integral entries after clearing.
The translated vectors themselves need not be Hodge vectors.

For the resulting desired path and its reverse use the doubled
matrix of \cite[(13.3)]{Pink}
\begin{align}
 U_c&=\begin{pmatrix}I&\mathcal L_+\\0&I\end{pmatrix}
       \begin{pmatrix}I&0\\-\mathcal L_-&I\end{pmatrix}
       \begin{pmatrix}I&\mathcal L_+\\0&I\end{pmatrix}
       \begin{pmatrix}0&-I\\I&0\end{pmatrix},\notag\\
 U&=(M^{-1}\oplus M^{-1})\,\tau(I_{m_{\rm cp}}\otimes U_c)\tau^{-1}
                                  (M\oplus M),\label{w:conjugate}
\end{align}
where $\tau$ moves the two-copy index outside the frame-copy index.
Extend by the identity on untouched registers. The determinants
are one exactly, without any inverse identity for the two
approximations. For inverse permutations as inputs the first line
is their diagonal pair. The exponential accuracy is used at the
checkpoint before conjugation. Intermediate endpoint permutations
cancel, and the checkpoint permutation cancels in the second
line. Only conjugation by $P_0\oplus P_0$ remains.

\subsection{Jet coefficients and the common choice of sheet}

\begin{proposition}[Bounds on the bridge matrices]\label{w:budget}
The matrices $M^{\pm1}$ of \eqref{w:jetbridge} have common
coefficients in a field independent of $D_s,n,B$. With
$m_*=m_k+3(D_s-1)$ one has, for $j\ge-m_*$,
\begin{align}
 \log^+\|[Q^\alpha s^a w^j]M^{\pm1}\|_v
  &\le B'_v+A'_v(|\alpha|+a+j+m_*),\label{w:jetslope}\\
 A'_v&\ll A_v+\mathbf1_{v\mid\infty}+\log^+|e|_v^{-1},\qquad
 \sum_v n_v B'_v=O_{k,b}(1).\notag
\end{align}
There are no negative powers of $Q,s$ and the exponents of $w$
belong to $e^{-1}\Z$. The fixed shuttle matrices and their doubled
inverses have log norms bounded by $B_{c,v}+A_{c,v}D_s$, with
$\sum n_v B_{c,v}=O_k(1)$,
$\sum n_v A_{c,v}\ll_\ell1+\log k$ and $A_{c,v}=O(1)$ above $p$.
All these bounds are independent of the permutation multiplicity.
\end{proposition}
\begin{proof}
At the two ends the Taylor multipliers of order $r<D_s$ use,
respectively,
\[
 (1-w)^r\binom{j_0}{r}w^{j_0-r}\quad(j_0\ge-m_k),
 \qquad (1-w)^r
\]
times the original coefficient of $x^{j_0}$ or $(x-1)^r$.
The other matrix is the integral Pascal change or its inverse.
A product with end orders $r,t$ thus has
$j=j_0-r+u$ for $0\le u\le r+t$. On its support
$j+m_*\ge2(D_s-1)$ and
$\max(0,j_0)+t\le j+m_*$. At finite places use
$\log^+|\binom{j_0}{r}|_v\le2r\log^+|e|_v^{-1}$.
At infinity use $2^{\lceil|j_0|\rceil+r}$ for the binomial modulus,
$2^{2D_s}$ for the other binomials individually, and
$2^{|\alpha|+a}$ for the number of decompositions of the parameter
index. The remaining sums and block norm cost at most a fixed
power of $D_s$, as $j_0$ is determined by $j,r,u$. Absorb
$D_s-1$ into $j+m_*$, the fixed constants and $m_k$ into $B'_v$.
This works also for $D_s=1$. For a shuttle apply the unpunctured
calculation of \Cref{w:framebound} at its finitely many vertices.
The coefficients of order $\le C_1 D_s$ cost a constant offset
and a linear term of the stated size. The powers of vertex
differences and translation binomials cost another such term.
Finite sums and products, including the reverse triangular factors
of \eqref{w:conjugate}, preserve the estimates.

For later use, on the specified good domains for the frame and
its inverse, triangularity gives the sharper determinant estimate.
If the two endpoint log norms in both directions are at most
$H_{k,v}$ there, then
\begin{equation}\label{w:detM}
 \frac{\theta_v}{R_*\dim M}|\log|\det M|_v|
      \le 2\theta_v H_{k,v}/R_*=o_B(1).
\end{equation}
Indeed $J_0,J_1$ have $D_s$ identical diagonal blocks in their
own polynomial coordinates and the Pascal determinant is one.
Here $H_{k,v}$ can depend on the fixed algebraic data and the
strict radii at the given scale. Compact smaller disks, after
clearing the pole at zero, give such bounds at infinity. At finite
places use the convergent majorants and the fixed nonzero radius
of $w$. The evaluation estimate before \Cref{w:cover} is
independent of multiplicity.
\end{proof}

\begin{lemma}[Matched sheets]\label{w:sheets}
Use the fixed charts of \Cref{w:spread} and the good arithmetic
data of \Cref{a:graph,a:transport}. For every receiving embedding
the branches, bases and induced quotient data in the common
presentation can be transported to those of the arc presentation
by a measure-preserving bijection of the respective choices. At the
matched finite-place specialization the resulting internal matrices
agree, including \eqref{w:conjugate}, for every finite jet order.
If $g_{\rm comm,I}$ and $g_{\rm arc,I}$ are the matrices of
\eqref{w:chain} from induced internal bases to the respective
external markings, then
\begin{equation}\label{w:intertwine}
 R_{W,\nu,I}\,g_{\rm comm,I}=g_{\rm arc,I}
\end{equation}
at the common modulus and every smaller one, even when
$\ell\mid M_{\rm iso,I}$. For the direct system on the $S^\mu$
copy, use instead the matrices
\begin{equation}\label{w:directmark}
       g_x=\epsilon_x^{-1}u_{I,\mu}\bar\iota_x,\qquad
       R_{W,\nu,I}g_{\rm comm}=g_{\rm arc}.
\end{equation}
Here $\bar\iota_x$ is the chosen internal quotient basis,
$\epsilon_x$ the external polynomial basis, each viewed as a map
from coordinates to the lattice modulo the indicated power.
In \eqref{w:directmark} all matrices are invertible. This formula
precedes the separate change of the torus variables $S$.
\end{lemma}
\begin{proof}
All chart restrictions used here are fixed before selecting the
auxiliary prime from its finite list, by carrying out the fixed
initial constructions for each candidate prime. The open conditions
on the arc tuples remain dense since for each proper subset the missing
column can solve the sum constraint, so projection to the indicated
columns is dominant. Intersect the finitely many such opens.
At the common end the corresponding projections are translated
by the chosen common point. The candidate precedes the draw of
the torsion tuple. We estimate chart failure on the tuple fiber
for each candidate by \Cref{a:torus}, without resampling the candidate.

At the arc torsion centers the initial radii, inverse Jacobians and
translation losses above $p$ have a common fixed bound by
\Cref{w:framebound}. Take the affine multipliers
$1+p^{c_{\rm aff}}a$ of \Cref{a:graph} with $c_{\rm aff}$ large
enough for $v_p(p^{c_{\rm aff}}a)\ge1$ at all these centers,
using $v_p(p)=1$ even at ramified places. Take the digit slope
large enough to cover the inverse affine changes, the simple-root
radii and all the finitely many $A'_v$ there, before fixing the
common pushing power $a_0$. The convergent substitutions in
\Cref{a:germs,a:graph} then keep the common center and the arc
center inside one strictly smaller polydisk, together with the
required deformation increments. The arc error coefficients account
for the difference from the actual point at $t=\theta$, whose
embedding is fixed by \eqref{a:theta} and the field choice. In
particular the actual common point and the specialized arc point
agree exactly. For the last column the section difference is
$B_i' -\iota(z_i/z_i^0,v_i-v_i^0)\in S_J$ by \Cref{a:transport},
and the others do not vary. The fixed analytic chart radii can
be chosen so the corresponding section increments on the disk
remain in $S_J$, by the same Taylor bound at the zero center.
This does not shrink the original subgroup.

By \Cref{w:cover,w:framebound} continuation on this disk is unique
through every lift at each $\ell$-power level. Reduction, tensor
products, subgroups and the maps of \eqref{w:chain} and
\eqref{a:direct} commute with it by flatness. Choose the covers, the frame bases and the bases
adapted to the nested saturated chains in their fixed order, then
the indicated cyclic decompositions of quotients with lifts.
Saturation makes the successive lattice quotients free. At a
finite quotient use ordered generators of its cyclic direct
summands, with the section obtained by representatives between
zero and the order minus one. Transport bijects each allowed set
given the previous choices, including the singleton choice for
a zero group. Therefore it preserves the successive conditional
uniform laws. Make identical choices for repeated occurrences of
a common instruction. On unavailable charts assign a trivial
choice and count a failure, without conditioning either law on
success. With corresponding lifts the expansion of $F$ is that
of the same regular frame. The same roots of $w$ and branch
indices therefore give the same matrices, including the constants
of the shuttles and all their inverses.

To identify the external action, use a modulus $N=\ell^{m_t}$ and
the torsion basis $\sigma_\nu F_{\rm tor}$, where $F_{\rm tor}$
is the reduction of the single torus-first basis $F$ of
\Cref{a:eval} to level $N$. The separate basis $F_m^*$ adapted to
$H$ enters only through the change of coordinates in
\eqref{a:lowcoordinates}. The root of a
section $Y_{rj}(z)$ continued from the arc center $b^0$ is
\[
 \sigma_\nu r^0_{rj}+s_N(Y_{rj}(z)-Y_{rj}(b^0)),
\]
where $s_N$ is the inverse of multiplication on the small subgroup.
It is unique by \Cref{a:transport} and is the path continuation
by \Cref{w:mark}. At the actual common point call this root
$r'_{rj}$ and set
$d_{rj}=(\sigma_\nu F_{\rm tor})^{-1}
\alpha(r'_{rj}-\sigma_\nu r_{rj})$.
The coordinate of the same division point satisfies
$W^{\rm arc}_{rj}=W^{\rm comm}_{rj}+d_{rj}$.
Thus the polynomial action is
$P^{\rm arc}(W)=P^{\rm comm}(W-d)$ as a formal substitution
over $\Z/N$, with the Tate and auxiliary lines unchanged in the
common cyclotomic basis. This is $R_{W,\nu,I}$. In terms of the
external marking $\epsilon$ and the induced quotient basis
$\bar\iota$, the matrix is $g=\epsilon^{-1} f_I\bar\iota$.
Transport carries $\bar\iota$ to its namesake and commutes with
$f_I$, which proves \eqref{w:intertwine} by composition. This
calculation never inverts $f_I$ modulo $\ell$. For the empty set
it is the constant unimodular calculation of \Cref{w:charts}.

For the direct quotient use the same continuation, now with
$u_{I,\mu}$ in place of $f_I$. Its arithmetic comparison in
\Cref{w:direct} gives \eqref{w:directmark} by the same composition.
The extra Tate generator is common to both markings at this place.
By \eqref{a:direct} the line change $g_x$ induces the label
permutation $g_x^{-\mathsf T}$ on each of the two real copies.
All these formulas are reductions from one high level, so they
also identify the subgroups of multiples of $\ell^j$ and their
successive quotients. The equality for $f_I$ concerns maps on
lines and requires no corresponding permutation for $f_I$.
\end{proof}

\section{Comparing a window at two places}\label{w:windowsec}

A germ in an extra variable will be evaluated on a small circle. Its
value at the center is accessible through a long block of Fourier modes
conditioned on the vanishing of the preceding modes. We call this
subquotient an \emph{innovation}. Taking a tensor product of $b$ such
subquotients separately would use only a fraction $P^{-b}$ of the
available output, where $P$ is the number of blocks. Our comparison of
volumes can afford a loss of order $P$. We therefore measure a whole
antichain of blocks. This section proves the algebraic part of the
argument. The analytic estimate required at infinity will only concern
two innovations of each individual factor.

\subsection{Order before passing to the metric completion}

Use the format of \Cref{a:sample}, on one common
replication level $n=2^j$ and the same sequence of block lengths $B$.
At a fixed scale $k$ and with the retained exponent $a'$ put
\[
 R_*=k\sqrt{\log k},\qquad \lambda=(nB)^{-1/2},\qquad
 \theta_\infty=\lambda,\quad \theta_p=k^{a'}\lambda,\qquad
 d=\sqrt{2}\,d_{\rm raw}/R_* .
\]
All row constructions below are prescribed before sampling. The final
transfer only assumes that their stated tests have succeeded.
All distances in this section are in these units unless otherwise
indicated. A superscript $[q]$ on a point means an equal-block direct
sum of $q$ copies. A shift $X[t]$ has scaled log modulus $t$.

Here are details on using the presentation calculus even for
intermediate equations whose separate volumes may have no finite
limit. On a sum of independent generators write $f(U)$ for the total
log volume of an independent system of rows $U$, including its row
multiplicity, with $f(\varnothing)=0$. A presentation $X$ with equations
$E$ and output $S$ has $E$ independent and $S$ onto on $\ker E$.
Write
\[
 V(X)=f(E,S)-f(E),\qquad v(X)=V(X)/\dim X,\qquad
 \Delta(X,Y)=V(X\vee Y)-V(Y).
\]
We take the hub limit first, form differences at fixed $B$, then work
modulo $o(D)$ in total volume for a common dimension scale $D$.
The sum of variable dimensions must be $O(D)$, the number of tags
polynomial in $B$, the log dimensions $O(B)$ and the number and
range of temperatures bounded. Constants here can depend on $k,n$
and the fixed comparison. We use $V=0$ for an empty output and never
divide by its dimension. A join adds independent outputs, and a meet
equates them and keeps the common output. Write $X\le Y$ if
$\Delta(X,Y)=0$, and $X\equiv Y$ for the two inequalities.

\begin{lemma}\label{w:surjection}
At either place $\Delta\ge0$. A solution map preserving the output
and given by scalar combinations among copies of the same generator
with $\theta_v\log^+|c|_v=o(1)$ uniformly implies order. If $A$ is
any surjection and $K=\ker A$, then
\[
 \Delta(AX,AY)+\Delta(X|_K,Y|_K)\le\Delta(X,Y).
\]
There is no bound on the norm of $A$ in this assertion.
\end{lemma}

\begin{proof}
At infinity use \cite[Lemma~B.2 and Proposition~B.4]{Adelic}.
We spell out the extension at $p$ of the row argument in
\cite[Proposition~7.2, proof]{Padic}. A change of row basis $g$
adds $\theta_p\log|\det g|_p$ to $f$. Reordering independent sums
makes an entropy error at most $O(D\lambda\log(2B))=o(D)$.
To compare a join with $Y$, put a coefficient $z$ on the contribution
of $X$ to the output. For a unit $z$ the change can be made on a cloud
tag with an inverse change on the equation rows of $X$. Its value is
constant. Setting $z=0$ can only decrease the value. Indeed at fixed
hub position the $r$-fold tensor power is polynomial of degree at most
$r$, and its value at zero is a linear combination at $r+1$ units with
distinct residues. The inverse Vandermonde matrix is integral. The
direct sum rule and contraction on each leg give an excess at most the
width of the fixed placement times $\log(r+1)$. Divide by $r$ and
let $r$ tend to infinity before the hub limit. At zero the unused
system disappears in the difference defining $V$.

For the solution map $y=Wx$, substitute $(x,y-Wx)$ for $(x,y)$
in the join. On the tagged generators each scalar block $cI$ of
the shear is obtained by projecting onto one tag and relabeling
it at every cloud point, multiplying at one by $c$. The sum has
polynomially many terms. Dividing out the largest coefficient in
absolute value, including the diagonal $1$, gives integral operations.
The bound for sums of restrictions in the cited proof costs
$O(\lambda\log(2B))$ per row, apart from the $o(1)$ cost of the
coefficient. This holds after arbitrary hub rows and for the inverse
shear. Since $E_YW$ and $S_X-S_YW$ factor through $E_X$, row
additions now leave only $Y$ in the output. This proves the assertion
on solution maps.

Finally split output coordinates as $(A,A')$, with $A'|_K$ a choice
of coordinates on $K$. The determinant cancels in the difference.
Inserting the rows $AS$ before $A'S$ telescopes $V$ exactly into
image volume and conditional volume on $K$. The image commutes with
join. The join of the two restrictions maps literally into the
restriction of the join by keeping the variables. The result follows.
\end{proof}

Thus a fixed subquotient preserves equivalence. Taking the image of
a sum map or restricting to the kernel of a difference map gives
contraction of $\Delta$ under join or meet with a fixed point.
Splitting a pair of outputs into the difference followed by the
common value on the kernel proves
$V(X\vee Y)+V(X\wedge Y)=V(X)+V(Y)$, since a sign change is free.
In particular a comparable pair of equal total volume is equivalent.
These arguments use the common scale, also for a small intermediate
kernel. We shall use the interchange of subquotients on small
presentations in the precise form
\begin{equation}\label{w:interchange}
 V(X\otimes Y)=(\dim Y)V(X)+(\dim X)V(Y)
 \pmod {o(D_XD_Y)} .
\end{equation}
One can process either factor last. This follows from
\cite[Proposition~B.11 and the paragraph following it]{Adelic} and
\cite[Proposition~7.2, complementary rows]{Padic}. In particular,
subsequent subquotients in one factor can be taken simultaneously at
all indices of the other.

In the component of the origin we use
\begin{equation}\label{w:calls}
 F_{XY}(s)=\frac{v(X\vee Y[-sR_*])-v(X)}{R_*}
 =\mathbb E(\xi_{XY}/R_*-s)_+,\qquad
 d(X,Y)^2=4\int_0^\infty(F_{XY}+F_{YX})(s)\,ds .
\end{equation}
These are \cite[(7.3)--(7.4)]{Padic}. The increment is decreasing
in the first argument, increasing in the second and $1$-Lipschitz
in $s$. For the first assertion adjoin the larger first argument to
both entries in the directed gap. On an ordered chain the distance
between any two points is at most the distance between the endpoints.
A fixed tensor factor preserves the law and the distance. An equal
direct sum gives the mean of the increments and hence of squared
distances, including a polynomial number of identical copies by
the entropy estimate above.

\subsection{Cyclic presentations and their innovations}

Let $P\ge2$ be a power of two fixed as $B$ varies,
$N_B=P m_B$ with $m_B\ge1$ polynomially bounded. Coordinates
$0,\ldots,N_B-1$ are grouped into consecutive windows of length
$m_B$. Given a presentation $A$ with these outputs, define
\[
 I_q(A)=\Pi_q(A|_{\ker\Pi_{<q}}),\qquad 0\le q<P .
\]
We use $G$ for a single-mode product of ordinary wires and origins
and assume the conclusions of \Cref{h:templates} for these wires.
A finite tree of joins and meets has independent copies at its
leaves. Each leaf is an invertible row image of $G^{[N_B]}$ with a
scalar shift. The input arrangements, prior to row action, agree.
Write $Z$ for the tree and clip it by
\begin{equation}\label{w:modeclip}
 A=(Z\wedge G^{[N_B]}[H R_*])\vee G^{[N_B]}[-H R_*],
 \qquad H\ge0 .
\end{equation}
All leaves of $Z$ commute with cyclic shift through one window and
their shifts are constant across modes. The number of leaves can
depend on the required accuracy.

\begin{lemma}\label{w:monotone}
The presentation $A$ and all its innovations are in the component
of the origin at both places. With $G'=G^{[m_B]}$ one has
\[
 G'[-H R_*]\le I_{P-1}(A)\le\dots\le I_0(A)\le G'[H R_*].
\]
\end{lemma}
\begin{proof}
Independence of the equation rows and surjectivity on solutions
follow inductively since both child outputs can be specified freely.
For the lower bound use the lower clipping leaf, setting its other
windows and all other variables to zero. For the upper bound take
the specified window of the upper clipping leaf and add the
corresponding lower variables multiplied by the ratio of the
two scaling factors, of modulus at most one. The same maps work
for all windows together. In a solution for $I_{q+1}$ shift all
input modes cyclically to the left by one window. The new output
is $w_i=z_{(i+m_B)\bmod N_B}$. Its first $q$ windows and its last
window vanish, and its $q$th window is the old $(q+1)$st window.
Dropping the last constraint gives a solution for $I_q$ with the
same retained output. Apply \Cref{w:surjection}. The change
of dimension scale costs only the fixed factor $P$ here. The bounding
points are in the origin component. The two increments relative to
the origin are bounded by the corresponding ones of the upper and
lower points, respectively, and the volume difference is bounded.
The component criterion of \cite[Proposition~7.2]{Padic} applies.
\end{proof}

\subsection{The antichain and the rows to be measured}

We construct one matrix with no conditional equations and specify
the volumes to subtract from its row volume. This construction
keeps the number of columns of blocks bounded. Each subtraction will
involve just one position, even if the two sides are related by a
matrix acting jointly on all the positions.

Let $j=0,1$ denote the sides and $1\le i\le b$ the factors on
each side. Write $A_{ji}$ for \eqref{w:modeclip}, $I_{ji,t}$ for
its innovations, $n_{ji}=P m_{ji}$ for its output dimension,
$m_{ji}$ for the dimension of one window (including its register),
$e_{ji}$ for its equation count and $d_{ji}=e_{ji}+n_{ji}$.
Thus $e_{ji}/n_{ji}$ is a bounded nonnegative integer. We require
that $N=\prod_i n_{ji}$ be the same on the two sides and the full
product of the ordinary input bases be the same $G_{\rm all}$ in a
specified ordering. We explain below how to arrange this. Put
$D_j=\prod_i d_{ji}$, $m_\circ=N/P^b$. A hat over $i$ omits
that factor in a product, as in $N_{j,\widehat i}=N/n_{ji}$.

Take a down-set $L_j$ in $\{0,\ldots,P-1\}^b$ and a nonempty
antichain $U_j$ disjoint from it such that $L_j\cup U_j$ is a
down-set. Suppose $|U_0|=|U_1|$ and identify their outputs, of
dimension $d_0=m_\circ|U_0|$, by the prescribed block order.
Define
\[
 Z_j=\bigoplus_{z\in U_j}\bigotimes_i I_{ji,z_i},\qquad
 D=D_0+D_1 .
\]
Here $d_0$ is the dimension of the selected output, whereas $D_0$
includes all internal rows of side zero. For single-factor tests
we select one window on each side. For products put
$a=\lceil P/3\rceil$, $c=P-a$, $h=P/2$ and use
\begin{equation}\label{w:middle}
 L=\{z:\textstyle\sum_i z_i<bh\},\qquad
 U=\{z\in[a,c]^b\cap\Z^b:\textstyle\sum_i z_i=bh\}.
\end{equation}
Choosing the first $b-1$ entries within $\lfloor P/(6b)\rfloor$
of $h$ and completing the sum shows that
$P^b/|U|\le (6b)^{b-1}P$, including $b=1$. The two down-set
conditions follow by decreasing any one coordinate. In either
application $D/d_0=O_{b,\mathrm{tree}}(P)$.

\begin{proposition}[Full rows for an antichain]\label{w:pivots}
For any prescribed invertible map $T$ on the selected output and
$s\ge0$, the row volumes after the hub limit satisfy
\begin{equation}\label{w:mainformula}
 \frac{\Delta((TZ_1)[-sR_*],Z_0)}{d_0R_*}=
 \frac{D}{d_0 R_*}(v_{\rm piv}-\delta_{\det})
 +\frac{D_{\rm act}}{d_0}s
 -\frac{\mathscr B_0+\mathscr B_1}{d_0R_*}+o_B(1).
\end{equation}
All differences are taken at fixed $B$. When $Z_0,TZ_1$ belong to
the origin component, the block limit of the left side is
$F_{Z_0,TZ_1}(s)$ of \eqref{w:calls}.
Here $v_{\rm piv}$ is the per-row volume of a surjection from a
bounded number of shifted copies of $G_{\rm all}$ to $D$ rows,
with an identity minor in unshifted full blocks. The term
$\delta_{\det}$ is the per-row determinant correction and
$0\le D_{\rm act}\le D$. Each $\mathscr B_j$ is a nonnegative
linear combination of total volumes of full row rank matrices
of one factor and of known upper shifts. Written in per-row units,
their coefficients for side $j$ sum to $b D_j$. All ratios of
input to row dimensions in nonempty single-factor terms are bounded
by a constant depending only on the trees.
\end{proposition}

\begin{proof}
\par\medskip\noindent\textbf{The single-factor terms.}
Temporarily suppress $j,i$ and write $(E,S)$ for the equations
and output of $A_{ji}$. Denote by $H_{ji}$ its upper clipping
point and by $g_{ji}$ the corresponding shift in raw units.
Using an independent $y$ of type $H_{ji}$, take the full row systems
\begin{align*}
 f_{ji}&=f(E,S),& f^E_{ji}&=f(E),\\
 f_{ji,t}&=f(E,\Pi_{\le t}Sx,\Pi_{>t}(Sx+y)),&
 f_{ji,-1}&=f^E_{ji}+n_{ji}g_{ji}.
\end{align*}
In this notation $E$ in a row list denotes $Ex$. Splitting at $t$
conditions the tail on a zero prefix. Its contribution is exactly
the upper tail volume, since the independent $y$ supplies that tail
and $A_{ji}\le H_{ji}$. Indeed projection and restriction preserve
order by \Cref{w:surjection}. As $v$ of the unshifted ordinary
base is zero, subtraction of successive prefix volumes gives
\begin{equation}\label{w:single}
 V(I_{ji,t})=f_{ji,t}-f_{ji,t-1}+m_{ji}g_{ji}.
\end{equation}

\par\medskip\noindent\textbf{Products of equations.}
Output all rows, including $E$, and call the result $\Gamma_{ji}$.
Put $\Gamma_j=\bigotimes_i\Gamma_{ji}$ and
$C_j=\bigotimes_i A_{ji}$. The equation coordinates of $\Gamma_j$
are all those having at least one equation index. Conditioning on their
vanishing gives $C_j$ by \eqref{w:interchange}, processing one factor
at a time. Thus the projected equation coordinates have total volume
\[
 V_{E,j}=\sum_i\bigl(D_{j,\widehat i}f_{ji}
             -N_{j,\widehat i}(f_{ji}-f^E_{ji})\bigr).
\]

For $z$ in the cube, condition the projection to its lower rectangle
on the vanishing of all entries other than $z$. This yields
$J_{j,z}=\bigotimes_i I_{ji,z_i}$. Indeed first project each factor
to its prefix, then kill the strict prefix in each respective
factor at all remaining indices. In a linear extension of the
product order, the output at $z$ conditioned on \emph{all} preceding
positions is therefore $\le J_{j,z}$. The sum of the conditional
volumes is $V(C_j)$ by telescoping. By \eqref{w:interchange} the sum
of the upper bounds is also $V(C_j)$, so equality holds at each
position. The number of positions is fixed as $B$ varies. Starting
the extension with a down-set $D'$ proves
\[
 V(\Pi_{D'}C_j)=\sum_{z\in D'}V(J_{j,z}).
\]
Copying a solution with the coordinates of $L_j$ zero to each of the
rectangles for $z\in U_j$ proves
$\Pi_{U_j}(C_j|_{\ker\Pi_{L_j}})\le Z_j$.
The formula for $L_j\cup U_j$ and $L_j$ shows that these two
presentations have equal volume. They are equivalent.

\par\medskip\noindent\textbf{A single surjection.}
Put $D'_0=L_0\cup U_0$, $D'_1=L_1$. Take independent inputs
$\xi_j=(\xi_j^E,x_j)$ of type $\Gamma_j$,
$y_j$ of type $\bigotimes_i H_{ji}$, and $u$ of the product
of the lower clipping points on side zero. With $\bar D'_j$ denoting
the complementary set of positions, take as successive rows
\begin{align}
 &\xi_j^E\ (j=0,1),\qquad \Pi_{L_j}x_j\ (j=0,1),\notag\\
 &\Pi_{U_0}x_0+T\Pi_{U_1}x_1+\Pi_{U_0}u,\notag\\
 &\Pi_{\bar D'_j}(x_j+y_j)\ (j=0,1).\label{w:coupled}
\end{align}
The last group includes $U_1$. The rows are independent by free
choice of $u,y_0,y_1$ and surjectivity of $\Gamma_j$. After
conditioning on the preceding groups, the second group contributes
$V(\Pi_{L_j}C_j)$ on each side. The third contributes the volume
of $Z_0\vee TZ_1$, since the projection of the lower product lies
below $Z_0$. Each remaining output is bounded below by the indicated
upper product projected onto its coordinates, which is freely supplied
by $y_j$. Dropping the third group of conditions bounds the remaining
outputs above by the sum of this same product and the projections of
$C_j$, absorbed by the upper product. This argument applies jointly
to both complementary sets.

Consequently the total volume of \eqref{w:coupled} equals
$V(Z_0\vee TZ_1)-V(Z_0)+\mathscr B_0+\mathscr B_1$, where
\[
 \mathscr B_j=V_{E,j}+\sum_{z\in D'_j} V(J_{j,z})
      +(P^b-|D'_j|)m_\circ\sum_i g_{ji}.
\]
For clarity, let $w_{ji,t}=\#\{z\in D'_j:z_i=t\}$, $w_{ji,P}=0$,
and $c_{ji}=N_{j,\widehat i}-m_{j,\widehat i}w_{ji,0}$, with
$m_{j,\widehat i}=m_\circ/m_{ji}$. Inserting \eqref{w:single} and
summing by parts yields
\begin{align}
 \mathscr B_j=\sum_i\Big(&
 (D_{j,\widehat i}-N_{j,\widehat i})f_{ji}
 +c_{ji} f^E_{ji}+c_{ji}n_{ji}g_{ji}\notag\\
 &+m_{j,\widehat i}\sum_{t=0}^{P-1}
 (w_{ji,t}-w_{ji,t+1})f_{ji,t}\Big).\label{w:weights}
\end{align}
All coefficients are nonnegative by downward closure. Weighting
the $f$ terms by their respective row counts $d_{ji},e_{ji},d_{ji}$
and adding the weight of $g_{ji}$ gives $D_j$ for each $i$.

\par\medskip\noindent\textbf{Pivots and shifts.}
Before scoring the input columns, both $(E,S)$ and $E$ alone are
of the form
\[
 (Q\otimes I_{n_{ji}})\diag(V_1,\ldots,V_K)
\]
with a fixed full row rank rational matrix $Q$ and the individual
invertible leaf matrices $V_\alpha$. This follows inductively by
using the sum, or the difference and one child output. For
$f_{ji,t}$ the extra column for $y$ leaves the full minor from
$(E,S)$ available. Thus each nonzero single-factor system has between
one and $K$ whole blocks of rows, from at most $K+1$ input blocks.
Choose the first nonsingular scalar minor in a fixed order.

In \eqref{w:coupled} subtract $T$ times the $U_1$ rows of the last
group from the third. This kills the off-diagonal leaf term, leaving
a term in $y_1$. After reordering, the leaf submatrix is the direct
sum over $j$ of the products of the original full row systems.
Invert their chosen whole minors on the left, using only fixed
rational inverses and whole $V_\alpha^{-1}$. No compressed matrix
is inverted. The first operation has determinant one. The second
has per-row log determinant, with $\mathbf a$ ranging over the
selected tuples of leaf columns,
\begin{equation}\label{w:pivdet}
 \delta_{\det}=-\frac{N}{D}
  \sum_{j,\mathbf a}\sum_{i=1}^b
   \frac{\theta_v}{n_{ji}}\log|\det V_{ji,a_i}|_v+o_B(1).
\end{equation}
The scalar minors cost $O(\theta_v)$ and there are $D/N$ tuples.
All operations so far are row operations on unscored blocks.

Now shift only the leaf columns of side one by $-sR_*$, leaving
$y_1$ unchanged. The equation and prefix contributions on that side
change by $-D_{\rm act}sR_*$, with
$D_{\rm act}=D_1-N+m_\circ|L_1|$. The complementary output is
unchanged in volume since the shifted $C_1$ is still below its upper
product. The third group now gives $Z_0\vee (TZ_1)[-sR_*]$.
Adding back the active shift and removing the determinant correction
proves \eqref{w:mainformula}. The same pivot operation works with
these scores since it acts on the left. The errors $o(D)$ become
$o_B(1)$ because $D/d_0$ is bounded at fixed $P,b$ and tree sizes.
\end{proof}

\subsection{Uniform tails and a common product of wires}\label{w:padding}

Here a bound is called uniform if it is independent of $k,n,B$, for
the fixed comparison and accuracy. Suppose each ordinary base has a
bounded number of wires at temperatures $O(k)$ and total rate
$\lim_B\lambda^2\log\dim G=O(\log k)$. Nonzero temperatures use
$\ell$-power dimensions as in \Cref{h:templates}. A final invertible
matrix $T$, or a leaf matrix when we request a geometric approximation,
satisfies
\begin{equation}\label{w:regularrow}
 \theta_v\log^+\|T^{\pm1}\|_v\le C R_*+o_B(1).
\end{equation}

\begin{lemma}\label{w:tail}
For the antichain of \eqref{w:middle}, let $T$ repeat a final
matrix satisfying \eqref{w:regularrow} once in each position.
Then $Z_0,TZ_1$ belong to the origin component, and the two
tails in \eqref{w:calls} have uniformly vanishing integral beyond
$M$ as $M\to\infty$, provided the clipping constants are bounded.
The same holds between any two bounded products of ordinary wires
acted on by matrices satisfying \eqref{w:regularrow}.
\end{lemma}
\begin{proof}
The $Z_j$ are in the component by \Cref{w:monotone} and the
product and direct sum rules. The bound \eqref{w:regularrow}
puts $TO$ in the same component by the singular values at infinity
and elementary divisors at $p$. At fixed $B$ the two directed gaps
for $TO,TZ_1$ agree with those for $O,Z_1$ at every threshold
since the two determinant terms cancel. For a chain
$X_0,\ldots,X_l$, joining with the intermediate points and applying
gap contraction with cumulative shifts gives, in the notation of
\eqref{h:call},
\[
 \frac{F^B_{X_0X_l}(sR_*)}{R_*}
 \le\sum_{j=1}^l\frac{F^B_{X_{j-1}X_j}(sR_*/l)}{R_*}+o_B(1).
\]
Applied in both directions through $TO$, this gives the component
criterion for $TZ_1$. Taking the block limit in the component gives
$F_{X_0X_l}(s)\le\sum_j F_{X_{j-1}X_j}(s/l)$ in \eqref{w:calls}.
Go from $Z_0$ to its product of upper bases with the
shifts removed, to the origin one wire at a time, then to $TO$,
and reverse these steps on the other side with $T$ applied. The
first and last steps have relative laws supported in
$[-bH,bH]$ in units of $R_*$ by the order bounds. The step across
$T$ has support in $[-C,C]$ by the elementary divisors or singular
values in \cite[Proposition~7.2, proof]{Padic}. The other steps
have centered Gaussian laws of uniformly bounded variance in these
units, by \Cref{h:templates} and separate isometry. Integrating the
chain inequality in both directions proves the claim. For two
matrix images of products take the same path through the two
images of the origin, using the quotient of the matrices there.
\end{proof}

We record two consequences for producing finite trees with prescribed
columns. For two points $X,Y$, clipping $X$ between $Y[\pm HR_*]$
costs a distance tending uniformly to zero whenever the preceding
two tails vanish uniformly. Indeed in the two-chain description of
\cite[Lemma~B.6]{Adelic} and \cite[Proposition~7.2, proof]{Padic}
the operation clips the relative variable. The squared error is
$2\mathbb E(|\xi_{YX}|/R_*-H)_+^2$. Within a common such interval,
a geodesic fraction $u$ from $X$ to $Y$ can be approximated by
\begin{equation}\label{w:mesh}
 \bigvee_{t\in\mathcal N}
       \left(X[utR_*]\wedge Y[-(1-u)tR_*]\right),
 \qquad \mathcal N\subset[-2H,2H] .
\end{equation}
Take a rational mesh including zero and both endpoints, enlarging
$H$ to an integer. The two-chain heights relative to $X$ are
$0,\xi_{XY}$. The largest of the displayed minima differs from
$u\xi_{XY}$ by at most $R_*\operatorname{mesh}(\mathcal N)$, by
taking $t$ near $\xi_{XY}/R_*$. The result stays in the interval
by the term at zero and the sign of $t$. Hence one may also round
$u$ to a rational number at a cost at most $2\sqrt2 H$ times the
rounding error.

\begin{lemma}[One base for a finite tree]\label{w:tree}
On a fixed register consider finitely many matrices $V_j$ acting on
products $A_j$ of templates $R(0,t)$, $0\le t\le Ck$, and origins,
with prescribed permutations. Assume the preceding wire count and
rate bounds, and \eqref{w:regularrow} for $V_j$ at each place where
approximation is requested. Products have the auxiliary origins of
\Cref{h:templates}. A fixed expression in geodesic fractions of
$V_jA_j$ can be approximated, after adjoining common origins, to
any fixed accuracy by a clipped finite tree on one product of
ordinary wires. Its leaves use permutations, a whole $V_j$ extended
by the identity where needed, and scores that are rational multiples
of $R_*$. The same tree can be prescribed before sampling. It is
defined at both places even if approximation is requested only at
infinity.
\end{lemma}
\begin{proof}
For each indexed template, with coordinate $X$, prepare $h'$ pairs
of auxiliary coordinates $Y,Z$ of its dimension. The common base is
cold on the original register and has $Q_Y(4t),Q_Z(2t)$ in the first
pair for each index, with origins elsewhere. Permute all these pairs
to position $i$ to obtain $E_i$. For just the indices of $A_j$
modify those pairs by the invertible relabeling
\[
 Q_X(0)Q_Y(4t)Q_Z(2t)\longmapsto
 Q_X(0)Q_{X+Y}(2t)Q_Z(4t)
\]
and denote the result by $E'_{ji}$, using juxtaposition for product.
Here $X+Y$ is addition in the temporary finite-field coordinates
of \Cref{h:templates}. This relabeling needs no compatibility
with the cyclic group law on the register.
For $X,Y$ take top basis $(X+Y,Y)$ and bottom basis $(X,X+Y)$.
The two top weights go from $(0,4t)$ to $(2t,0)$ and the bottom
weights from $(0,4t)$ to $(0,2t)$. At the midpoint the weights
$(t,2t)$ and $(0,3t)$ admit the common adapted basis $(X,Y)$.
The apartment formula of \Cref{h:templates} gives the midpoint
$A_j\otimes B_{ji}$, with $R_Y(3t,2t)Q_Z(3t)$ on the modified
auxiliaries and all nontrivial auxiliary factors in position $i$.

Take successive means with fractions $1/i$ for $1\le i\le h'$.
On the centered product this leaves $A_j$ and the fraction $1/h'$
of each auxiliary segment from its origin. The error is
$O(1/\sqrt{h'})$ by the apartment metric. Choose $h'$ first, push
each whole $V_j$ through its means by isometry, then clip the
resulting leaves relative to the common base by \Cref{w:tail}.
Use \eqref{w:mesh} at every remaining geodesic operation. Convexity
of distance bounds the error by the sum of the tolerances.
All choices use only the indexed list, bounds and requested accuracy.
In particular a conjugate $M^{-1}U M$ here acts as a single matrix.
The construction uses the same auxiliary positions on two occurrences
of the same indexed list.
\end{proof}

In a comparison of products one more distinction matters. Allowing an
increasing number of factors in \eqref{w:middle} would multiply the
innovation errors by that number. The following device increases the
size of the trees alone.

\begin{lemma}[Two factors per original position]\label{w:two}
Let the two operands have, altogether, $r\ge1$ original positions,
with middle-window products of equal dimension. For any $\eta>0$
one can arrange a common full-mode base as required in
\Cref{w:pivots}, with $b=2r$ factors on \emph{each} side. The
original nonconstant windows are preserved and all other factors
are constant across modes. After the prescribed permutations and
identity extensions of the final matrices, the middle-window
distance changes by at most $\eta$ at either place.
\end{lemma}
\begin{proof}
For a position with single-mode base $G$ of dimension $D'$, put
$G'=G\otimes O_{D'}^{\otimes(h'-1)}$. First produce a constant
tree on $G'$ within $\eta/r$ of $O_{(D')^{h'}}$. Move $G$ to
each of the $h'$ slots by permutations. Its distance to $O_{D'}$
is bounded by the centered product formula and the Gaussian wire
law. Successive means with fractions $1/i$ therefore have final
distance $O(1/\sqrt{h'})$ from the origin. Taking $h'$ large,
clipping the leaves relative to $G'$ and using \eqref{w:mesh}
gives the required tree simultaneously at both places. The necessary
bounds follow from \Cref{w:tail} and depend only on the uniform
bounds, $r$ and $\eta$.

Use disjoint slots even for repeated positions. The two single-mode
factors for this position are given by
\[
\begin{array}{c|cc}
 &\text{first}&\text{second}\\ \hline
 \text{original side}&\text{original presentation}&O_{(D')^{h'-1}}\\
 \text{opposite side}&\text{constant tree on }G'&O_1 .
\end{array}
\]
Each factor carries all $N_B$ modes. In the arithmetic rows we use
one zero-temperature wire of dimension $N_B$ per factor. The
joint base on both sides is $O_{N_B^2}\otimes G'$, in the same
order, and each middle product has dimension $m_B^2(D')^{h'}$.
The cloud restrictions in the proof of \Cref{w:rows} identify
these wires with the mode tags of repeated sums even for rows
mixing the modes. For a constant tree the equations act separately
on each mode, so its innovation is its $m_B$-fold sum.

Replace each opposite tree temporarily by the origin. There is then
an empty slot of dimension $m_B D'$ opposite the original window
and the same extra origin of dimension $m_B(D')^{h'-1}$ on both
sides. Once all positions are treated, interchange the two equal
total window registers on the second side as part of its final
matrix. All additional origins now cancel by separate isometry.
Restoring the trees costs in total at most $r(\eta/r)$. If both
operands were empty one could first adjoin the same trivial position.
\end{proof}

\subsection{Transfer of the two endpoint bounds}

We make precise the accuracy needed from the arithmetic comparisons.
Suppose $P=\kappa P_0$ with
$P_0=2^{\lceil\log_2 k^{1-\beta}\rceil}$ and $1\le\kappa=O_m(1)$,
where $m\ge2$ is the outer accuracy. All limits first take $B$ at
fixed $k,n$, then $k$ along $\mathcal U$ at fixed $m$. A fixed
comparison has a bounded number of original positions independent
of $m$. All tree sizes, clipping constants, rates in units of
$\log k$ and bounds in \eqref{w:regularrow} may depend on $m$.
At each place use the same specified matrices and the appropriate
specializations. In particular no analytic auxiliary point used to
prove a complex distance estimate enters a column.

\begin{proposition}[Middle-window comparison]\label{w:windows}
Assume for each factor of either side that
$d_\infty(I_c,I_a)\le2\sqrt3\,\varepsilon$ on a
$\mathcal U$-large set, with $\varepsilon=O(1/m)$, and use
\Cref{w:two} with $\eta\le1/m$ if necessary. Assume the following
tests hold on the same level for the finite meshes specified in
the proof.
\begin{enumerate}
\item The main row in \Cref{w:pivots} satisfies
$P_0(v_{{\rm piv},p}-v_{{\rm piv},\infty})_+/R_*=o_{\mathcal U}(1)$.
Use absolute difference in the common case.
\item For the nonzero per-row terms of \eqref{w:weights}, with their
coefficients divided by $d_0$ and then by a common $C_m P_0$ making
the weight sum at most one, the weighted absolute differences times
$P_0/R_*$ are $o_{\mathcal U}(1)$. At either place
$|\delta_{\det}|/R_*=o(P_0^{-2})$ after the block limit.
\end{enumerate}
Let $x_j$ be the product of the original innovations of index $h$
on side $j$, with its prescribed final matrix applied. Then
\[
 d_p(x_0,x_1)\le d_\infty(x_0,x_1)+O_b(\varepsilon+1/m)
                         +o_{\mathcal U}(1).
\]
The reverse inequality holds with the same errors in the common case.
\end{proposition}

\begin{proof}
For a fixed finite list count, with multiplicity, all elementary
shifts in any intermediate or final column, including the clipping
and threshold shifts. Let $Q$ bound this count, absorbing fixed
rational multipliers into the shifts. For a nonnegative elementary
size $t$ use a scalar of scaled log modulus $-tR_*$ at infinity,
and $p^{q}$ with
\[
 0\le \theta_p q\log p/R_*-t\le
 \min(B^{-2},e^{-k^2}/(2Q)),\qquad q\in\Q_{\ge0}
\]
at $p$. Take one for zero, use inverses for opposite signs and reuse
each choice throughout. Every complete column differs in its score
by at most $e^{-k^2}R_*$ and by $o_B(1)$, and the threshold is rounded
up. Thus \eqref{w:mainformula} and the hypotheses give, on each
of the finite meshes,
\begin{equation}\label{w:transfercalls}
 F^{(p)}_{X,TY}(s)\le F^{(\infty)}_{X,TY}(s)+o_{\mathcal U}(1).
\end{equation}
Indeed the positive main coefficient is $O_m(P_0)$, the weights of
the subtractions were chosen from their actual dimensions, and
\eqref{w:pivdet} costs $O_m(P_0)o(P_0^{-2})$. A change to the
exact mesh point is allowed by the Lipschitz bound.

First take $b=1$, the two singleton windows $c,a$ with their strict
prefixes and $T=I$. By \Cref{w:monotone} only $F_{I_cI_a}$ can
be nonzero on the positive axis and it vanishes beyond $2H$,
where $H\ge1$ is a common rational clipping bound. Use
$K=\lceil32H^2/\varepsilon^2\rceil$ equal intervals on $[0,2H]$.
Left endpoints, \eqref{w:transfercalls} and the Lipschitz bound at
infinity give
\[
 d_p(I_c,I_a)^2\le12\varepsilon^2+16H^2/K
                       +o_{\mathcal U}(1).
\]
Hence every central innovation is within
$\sqrt{13}\,\varepsilon+o_{\mathcal U}(1)$ of the middle one at
either place. Coincident windows and constant factors require no test.

Next use \eqref{w:middle}, and test both $(Z_0,TZ_1)$ and
$(Z_1,T^{-1}Z_0)$, where $T$ repeats the quotient of the final
matrices in every selected position. Simultaneous application of
$T$ preserves increments. Take an integer $M$ making the tail
contribution at most $m^{-2}$ by \Cref{w:tail}, and equal intervals
on $[0,M]$ of mesh $\mu$ with $8M\mu\le m^{-2}$. Now
\[
 d_p(Z_0,TZ_1)^2\le d_\infty(Z_0,TZ_1)^2+2m^{-2}
                          +o_{\mathcal U}(1).
\]
For each side, replacing the selected product in each position by
its middle product costs at most
$b\sqrt{13}\,\varepsilon+o_{\mathcal U}(1)$ by successive replacement
of individual factors and the direct sum formula. The resulting
repetition preserves distance. Taking square roots and allowing
the error of \Cref{w:two} finishes the proof. In the common case
one may interchange places throughout.
\end{proof}

\section{Arithmetic of the transport matrices}\label{w:rowsec}

We check the tests of \Cref{a:law} before selecting the simultaneous
realization. The bridge matrices have a pole order comparable to
the number of their jet modes. The scalar transition matrices have
much shorter jets, but their entries include polylogarithmic
monodromy. We treat these two estimates separately. In applying the
volume theorem we use its statement for a full row matrix with
pivots. In particular an arc-dependent bridge inside an innovation
will occur in a row, and need not be an independent input of a
final transition.

\subsection{Deformation variables and cyclic shifts}\label{w:cyclic}

Keep the depths of \eqref{a:box} and the notation of
\eqref{a:rowbound}--\eqref{a:arcerror}. In a fixed finite list,
$k^{\beta-s_0}$ is eventually an integer by \Cref{a:scales}.
Use an independent variable $u_{\rm disk}$ of depth $k^{s_0}$
and take $s=u_{\rm disk}^{k^{\beta-s_0}}$ in
\eqref{w:jetslope}. This gives exactly the sampling radius
$e^{-k^\beta}$ and multiplies an $s$ exponent by
$k^{\beta-s_0}$. Thus the ratio of the new slope to depth is
$A'_v/k^\beta$. This choice also implements a prescription in
which $s=u^{M_s}$ with $M_s=\lfloor k^{\beta-(1-5a_+/2)}\rfloor$
and depth $S_u=k^\beta/M_s$. Only multiples of $M_s$ occur in
the exponent of $u$, so one replaces $u^{M_s j}$ directly by
$u_{\rm disk}^{j k^{\beta-s_0}}$. At infinity powers preserve
uniform angular measure. At $p$ one may choose the units for each
variable successively so that all required powers have distinct
residues by avoiding, at each stage, the finitely many preimages of
the previous residues. The residue field is infinite even when
some powers are divisible by $p$. Use the prescribed ordering of
the iterated generic phases and a common root when roots must be
compatible. Round all depths into the value group so that the
error, also after the largest prescribed power or pole shift, is
at most $B^{-2}e^{-k^2}$. The finite list permits one common
precision for each variable.

In each matrix retain all branches of $w^{1/e}$. With $S_N$
the cyclic shift reading entry $i-1$ at $i$, make the replacement
\begin{equation}\label{w:fourier}
 s^a w^j\longmapsto
 u_{\rm disk}^{a k^{\beta-s_0}} w^j S_{N_B}^a\otimes
                   \diag(\xi^{ej})_{\xi\in\mu_e}.
\end{equation}
This is multiplicative and each new coefficient multiplier has
norm one at every place. There is no extension by $N_B$th roots
of unity in these coefficients. To see the Fourier identity at
infinity, conjugate the diagonal of $\zeta^{la}$ by the Fourier
matrix of \Cref{w:arrays}. Its $(i,r)$ entry is one if
$r=i-a\bmod N_B$ and zero otherwise. Apply the same change to
inputs, equations and outputs. The constant base is preserved in
both directions by \Cref{w:surjection}. All internal permutations
and constant shuttle matrices act identically in each mode,
and the scores also repeat. Thus the clipped cyclic presentation
is equivalent at infinity to the Fourier image of the sampled
direct sum. At $p$ we only use similarity for determinants and
the cyclic shift for order. In particular no norm estimate of a
finite-place Fourier matrix is used. Projections onto selected
windows, external permutations and complementary columns are
applied after the cyclic presentation is formed.

To clear poles for an auxiliary holomorphic calculation one may
multiply all leaves by $w^{m_*}$ with a common integer bound on
the pole orders. The branch factors in \eqref{w:fourier} do not
change. The tree undergoes just a common shift by
$m_*\theta_v\log|w|_v$, provided its clipping leaves are shifted
as well. We use the original unscaled entries for the row tests.

Take $S_w=C_{\rm pt}k$ and the positive amplitudes of
\eqref{w:modewidth}. Here we use only
$\lambda D_s\ll\sqrt{\log k}$.
By \Cref{w:budget} the pole term
$\lambda S_w m_*/R_*$ is bounded up to $o_B(1)$, whereas the
determinant term is $o_B(1)$ by \eqref{w:detM} on every branch,
hence on the cyclic sum. At a common center use $Q=0$ in
\eqref{w:jetslope}. At the arc center only the last column, if
included, has a nonzero increment. By \eqref{a:sub} and
\eqref{a:match} that increment has zero constant term in
$(t,e_{Q'})$. For instance for an affinely shifted coordinate it
is
\[
 p^{-c_{\rm aff}} A_{Q'}\left(
       \sum_{i=1}^{\lfloor k^2\rfloor} q_i t^i+e_{Q'}\right).
\]
Its coefficient of $t^i e^\alpha$ has log modulus at most
$P_v(i+|\alpha|)$ with $\sum n_v P_v\ll1+\log k$, and at a
place above $p$ at most $-c i+C|\alpha|$ for a preassigned
$c>\max_{v\mid p} A'_v$. In total degree $r$ only powers of
$Q$ of degree $\le r$ contribute. The number of ordered
splittings at infinity is at most exponential in $r$, using the
fixed number of coordinates. The extra weighted slope is thus
$O(1+\log k)$. At $p$ the excess
$A'_v(i+|\alpha|)-ci+C|\alpha|$ is absorbed by the error slope
alone. Thus $m_t=m_{e_{Q'}}=h_{t,v}=0$ there.

The contribution of $w$ and $u_{\rm disk}$ to \eqref{a:rowdelta}
is
\[
 O\big((1+\log k+h_b)(k^{-1}+k^{-\beta})+k^{-s_0}\big).
\]
Omit $h_b$ for a torsion center. The arc contributes at most
$O((1+\log k)k^{-a_-})$ more. In \eqref{a:arcerror} these
matrices cost $O(k^{a_+-\beta}+k^{-1+a_+})+o_B(1)$.
A fixed shuttle has linear offset $A_{c,v}D_s$, so its contribution
to the weighted offset is $O((1+\log k)/k)+o_B(1)$. At the
receiver it is $O(k^{-1+a_+})+o_B(1)$ since $A_{c,v}=O(1)$
there. This latter bound uses the fixed shuttle vertices and the
unpunctured expansion, separately from the zero arc slope.

\subsection{Scalar entries and their expansions}

We give bounds for the matrices of \Cref{f:spectral} in a form
that applies to the sum of all output rows at once. Denote the
marking modulus by $M_{\rm tor}=\ell^{b'}$, write
$M_{\rm pow}=\lceil k^{\beta-s_0}\rceil$ and
$K_{\rm cut}=\lceil k^{4a_+}\rceil$. The last two integers are
unrelated to the number of window modes. The interpolation
coordinate is denoted by $u$, with endpoints $u_0,u_1$ of
depths $C_{\rm deep}k,k^{s_0}$. In this paragraph $B$ in a
monomial denotes the auxiliary scalar evaluated at $b_0\ge2$,
a $p$-unit, and is independent of the block length.

\begin{lemma}[Decay of the encoded terms]\label{w:encoding}
Suppose a scalar table has polynomially many terms $cX^a t^j$,
$|a|_1\le k^{o(1)}$, $0\le j\ll k^2$ on the arc, with $t$
fixed algebraic of bounded height and $j\le k^{o(1)}$ in a
common expression. Suppose $D_k c$ is integral and
$\log(2+|D_k c|)\ll k^{5a_+}+j k^{a_-/3}$.
The terms from \Cref{a:polylog} with
$T=u^{M_{\rm pow}}X^a t^j$ are
\[
 m=T^i b_0^f=u^{l_1}b_0^f X^\mu t^{j'},\qquad
 l_1=M_{\rm pow}i,\quad \mu=ia,\quad j'=ij,
\]
where $1\le i\le K_{\rm cut}$,
$f\ll l_1 k^{6a_+}+j' k^{a_-/2}$. At the good centers of
\Cref{a:law} one has
\begin{align*}
 \log|m(u_1)|_\infty&\le-\tfrac12 l_1 k^{s_0}
                       \le-\tfrac12 i k^\beta,\qquad
 \log|m(u_0)|_\infty\le-\tfrac12 l_1 C_{\rm deep}k,\\
 \log|m(u_1)|_p&\le-\tfrac12 l_1 k^{s_0-a'} .
\end{align*}
The terms of the polylogarithms with $i b_2>K_{\rm cut}$,
where $b_2$ is the summation index in the polylogarithm, and
their derivatives of order $<R$ at $u_1$ are $O(e^{-Ck})$ in
the complex embedding for every fixed $C$.
\end{lemma}

\begin{proof}
The bound for $f$ follows from the support in \Cref{a:polylog}.
At the common complex end the coordinate logs in absolute value
are at most $k^{1-100a_+}$, and all other costs are
$o(l_1 k^{s_0})$ by the exponent gaps. At the arc end the good
charts give $|\log |X_a||=O(1+\log k)$ since the constant and inverse
are polynomially bounded and the positive-degree tail of
\eqref{a:sub} is exponentially small in $k^{a_-}$, as are the
errors. Absorb the $j' k^{a_-/2}$ cost into
$-c_*^{\rm arc}j' k^{a'}$ before bounding the other terms.
This works also at $u_0$. At $p$ use \Cref{a:roots} and the
exact match of \eqref{a:match}. In the complex tail, at degree
$n'=ib_2$ every fixed-order logarithmic derivative costs at most
$k^{O(1)}(1+n')^{O(1)}$ and ordinary derivatives at $u_1$
cost only a further $e^{o(k)}$. Summing gives at most
$\exp(-K_{\rm cut} k^\beta/3)$ since $4a_++\beta_->1$.
Only the product $i b_2$ is used to truncate this sum.
\end{proof}

For an order dividing $M_{\rm tor}$ permutation $G$, use
$z^{[G]}=\sum_{j=0}^{M_{\rm tor}-1} P_j(G) z^{j/M_{\rm tor}}$
with the projectors of \Cref{a:roots}. Here $G$ denotes the
actual permutation of the dual labels. The two kinds of frames
are
\begin{equation}\label{w:scalarframes}
 z^{[T_z]},\qquad
 F(u)=\left(\prod_m\prod_{b\bmod M_{\rm tor}}
       (1-\zeta^{-b}m^{1/M_{\rm tor}})^{[G_{m,b}]}\right)
           u^{[T_u]} .
\end{equation}
In each factor of the product the powers with exponent
$j/M_{\rm tor}$ are the binomial series with constant term one
at $m^{1/M_{\rm tor}}=0$. At infinity \Cref{w:encoding} places
both endpoints in their common disk of convergence on the root
cover. The compatibility of these germs with transport is proved
at \eqref{f:spectral}.
The $G_{m,b}$ are commuting integral shears modulo $M_{\rm tor}$,
with entries polynomial in $b$ of degree $\le R-1$. This includes
the shared-input matrices of \Cref{f:spectral}. At an endpoint
$a$ let $\widetilde U_a$ denote multiplication by the frame on
the first $D_*$ coefficients in relative coordinate $(z-a)/a$.
In the column convention the row $i$, column $j$ entry of the
polynomial coordinate change $M_{\rm chg}(a,b)$ is
\[
 \binom ji(b/a-1)^{j-i}(b/a)^i\quad(0\le i\le j<D_*),
\]
and zero for $i>j$. Thus the transition is
$T_{ab}=\widetilde U_b M_{\rm chg}(a,b)\widetilde U_a^{-1}$.
Its inverse uses the reverse endpoints. We take
$\lambda D_*/R_*\asymp k^{-9}$.

\begin{lemma}\label{w:scalarbound}
The two kinds of transitions, including the initial translation
from $1$ to $u_0$, and their inverses satisfy
\eqref{a:rowbound}--\eqref{a:arcerror} and the three bounds on
$\delta$ in \Cref{a:law}. Their normalized pole cost is
$O(k^{-8})+o_B(1)$. Excluding a set of probability
$o(P_0^{-2})+o_B(1)$ under the stated sampling laws, the
determinant correction in units of $R_*$ is
$o(P_0^{-2})+o_B(1)$. These assertions hold for each fixed
formula before the simultaneous selection.
\end{lemma}
\begin{proof}
Write $N'=M_{\rm tor}$ in the proof. At fixed $k$ all coefficients
lie in the compositum of the initial fields, the chosen roots of
the algebraic centers and $\mu_{N'}$. This field is independent
of $n,B$. In a simultaneous eigenspace of the shears, the exponents
$\alpha_b$ of the factor for $m$ have integral $R$th cyclic
difference. Indeed the character evaluated on a shear is an
additive character on a fixed-rank module of matrices, and its
exponent modulo one is a polynomial in $b$ divided by $N'$.
By \Cref{a:cyclic}, at a place over $\ell$ degree $h$ in
$m^{1/N'}$ costs $O(h\log N'/N')$ in log norm. At other finite
places it costs zero. At infinity Cauchy's estimate on radius
$e^{-1/N'}$ gives $N'\log(2N')+h/N'$, for either sign. The
simultaneous projectors are group averages over a group of size
at most $(N')^{O(1)}$ even on all replicas, because the same
shear acts on every copy. They cost only an offset at primes
above $\ell$ and have norm at most one at infinity. This avoids
a factor depending on the total label dimension.

Put $H(z)=\sum n_v h_{z,v}$. In the common case distribute the
constant log costs of $X^\mu b_0^f t^{j'}$ over the exponent
$l_1 h/N'$ of $u$. Since $\sum n_v|\log|X_i|_v|=2h(X_i)$,
\Cref{w:encoding} gives
\[
 H(u_0)+H(u_1)\ll (1+h_b)k^{o(1)}+k^{6a_+}+\log N' .
\]
In Common 2 omit $h_b$. In the arc case expand the shifted units
of \eqref{a:match} as $X_i=A_i(1+V_i(t)+e_i)$, allowing a fixed
normalization of the error by $A_i^{-1}$. Charge the two parts
of $f$ separately to the exponents of $u,t$. Each binomial
series of exponent $\gamma\in (N')^{-1}\Z$ has integral
coefficients over $p$, costs at most $\log N'+\log\ell/(\ell-1)$
per degree over $\ell$, and on $|V_i|+|e_i|\le1/2$ at infinity
costs $O(|\gamma|)$ in log norm. The latter is absorbed into
the $u$ slope using $|\mu|_1/l_1\le k^{o(1)}$. The unit series
use \eqref{a:sub}. The polynomial number of factors does not
multiply a slope. At a finite place use maxima and at infinity
shrink the common coefficient polydisk once by $e^{-1}$
and charge the logarithm of the resulting product bound to the
fixed-$k$ offset. This gives
\begin{align*}
 H(u_0)+H(u_1)&\ll k^{6a_+}+(1+\log k)^{O(1)},\\
 H(t)&\ll k^{a_-/2}+(1+\log k)^{O(1)},\qquad
 \sum_i H(e_i)\ll(1+\log k)^{O(1)}.
\end{align*}
Over $p$ the $t$ slope is zero since $b_0$ is a unit and the
$V_i$ have integral coefficients. The error slopes are $O(1)$
and the $u$ slopes are $k^{o(1)}$.

Relative Taylor expansion through $D_*-1$ costs at most
$O(D_*\log N')$ above $\ell$ by the binomial bound, zero at
the other finite places, and $O(D_*)$ plus a bounded slope at
infinity by Cauchy's estimate on radius $1/2$. The Pascal
matrices contribute integer combinations of powers $(b/a)^q$,
$0\le q<D_*$, with coefficient sums bounded by $4^{D_*}$.
For the pure translations the only additional terms are
endpoint powers with exponents $\pm q+j/N'$ or $\pm q-j/N'$.
For algebraic endpoints charge their log moduli to the linear
offset. For arc units expand their unit part as above, with the
$O(D_*)$ cost at infinity and $O(D_*)|\log|A_i|_v|$ for the
constant part in the offset. A bare $t$ gives a pole of order at
most $O(D_*)$. For the translation from $1$ to $u_0$ only the
power of $u_0$ can give a pole and one can take $m_{u_0}=D_*$.
In all cases there is no pole in an error coordinate.

Thus $\lambda S\cdot m/R_*=O(k^{-8})+o_B(1)$ and the weighted
offset before multiplying by $\lambda/R_*$ is at most
\[
 O_k(1)+O\left(D_*
  \big((1+h_b)k^{o(1)}+k^{6a_+}+(1+\log k)^{O(1)}\big)
       +\log(2D_*)\right).
\]
At receiving arc places it is $O_k(1)+O(D_*)$, including the
possible nonunit constant on a torus coordinate. Dividing the
slopes by the depths in \eqref{a:box}, with
$S_t=c_*^{\rm arc}k^{a'}$, gives exactly the three required
bounds and \eqref{a:arcerror}.

At matched radii remove the places with
$A(h_{z,v}+\mathbf1_{v\mid\infty})/S_z\ge1/2$ for some $z$ or
$A\lambda b_v/R_*>k^{-1}$, with $A=1$ or $k^{a'}$ as applicable.
Before restriction of the law these sets have measures at most
$O(A\delta)$ and
$k^{-8+7a_++o(1)}(1+h_b)+o_B(1)$, respectively.
Use \eqref{a:budget} and \eqref{a:density} in Common 1, the
bounded-indicator estimate \eqref{a:mart} in Common 2, and
the complex marginal in the arc case. Since $P_0^2\ll k^{a_-/5}$
the claimed exceptional bound follows. On the remaining matched
set, summation after removing the poles gives
\[
 \frac{\theta_v}{R_*}\log^+\|T_{ab}^{\pm1}\|_v
   \le O(k^{-1})+o_B(1).
\]
Indeed the offset costs at most $k^{-1}$ and the poles cost
$O(k^{-8})+o_B(1)$. Take maxima at finite places and at infinity
sum geometric series on the common root mesh, whose denominators
are fixed with $k$.

At the specified arc place we have $h_{t,v}=0$, and the remaining
slopes in \eqref{a:arcerror} are strictly below the respective
decay rates for large $k$. Thus the shifted exponents $I_z+m_z$
cost nothing in the maximum norm, even with smaller error
coordinates. Write $T_*=-\log|\theta|_p$. Retaining the pointwise
bounds $b_v=O_k(1)+O(D_*)$ and $m_t=O(D_*)$ above gives
\begin{align*}
 \frac{\theta_p}{R_*}\log^+\|T_{ab}^{\pm1}\|_p
 &\le \frac{\lambda S\cdot m}{R_*}
     +\frac{k^{a'}\lambda}{R_*}
             \bigl(b_v+(T_*-c_*^{\rm arc})m_t\bigr)+o_B(1)\\
 &=O(k^{-8}+k^{-9+a'})+o_B(1).
\end{align*}
Here $T_*$ is fixed by \eqref{a:theta} and
$\lambda D_*/R_*\asymp k^{-9}$. This
also gives the stated $O(k^{-1})$ bound, uniformly in the allowed
errors, after the block limit.
Elementary divisors or singular values bound the per-row determinant
by the same expression.
\end{proof}

\subsection{The volume target and specialization at the arc}

\begin{proposition}\label{w:rows}
The main rows and single-factor rows of \Cref{w:pivots}, including
both orders of comparison and the two endpoint tests, are admissible
for the estimates of \Cref{a:law} when the matrices of a row
belong to the same comparison class. In the arc case, if $v_{\rm row}$
denotes the per-row volume of the pivoted matrix and $E_\infty$
the deterministic target of \cite[(8.7)]{Padic}, then
\[
 (v_{{\rm row},p}-E_\infty)/R_*
   \ll k^{-1+4a_++o(1)}+o_B(1)
\]
for every allowed specialization of the errors. The determinant
adjustments incurred in returning to the original rows are separately
$o(P_0^{-2})+o_B(1)$ on the required good sets.
\end{proposition}
\begin{proof}
\par\medskip\noindent\textbf{Column format.}
In \Cref{w:two,w:pivots} a block column contains all its modes.
To justify this for arbitrary hub rows, include a cloud point at
temperature zero, adding a trivial wire if needed. For $M$ identical
copies of one input, keep the mode index on that leg and on the
register. This is the ordinary product with $O_M$. The tagged
direct sum also records the mode at every other cloud point.
To pass between the two descriptions, sum $M$ tensor restrictions.
The term for mode $i$ projects to that mode at zero and, at each
other cloud point, inserts tag $i$ or projects to it and erases it,
according to the direction. Each leg map has norm at most one.
These operations leave the column tags and scores intact
and commute with every hub map, including one mixing registers
and modes. By the restriction estimate in \Cref{w:surjection}
and \cite[\S\S B1, C2]{Adelic}, the change in either direction
is $O_{k,n}(\lambda\log(2M))$ per row at both places.
For a fixed number of mode sets take $M$ to be the product of
their cardinalities. It is polynomial in $B$ at fixed $k,n$, so the
error vanishes in the block limit for the main row, the equations
and each full system before subtraction.

We test the zero-temperature wire realization. At fixed accuracy
the full block column count, the ratio of hub to ordinary base
dimension and the number of temperature groups are bounded. The
hub contains a positive integer number of copies of the base.
Each input column has its tag at all cloud points. The branch
degrees are fixed at $k$ and $\lambda^2\log\dim G_{\rm all}
=O(\log k)$. The unscored pivots are identity blocks. The other
blocks use fixed rational matrices, whole leaf inverses, bounded
products, permutations, projections and sums. For a product on
mesh $e_z^{-1}\Z$, offsets and pole orders add and each slope is
bounded by the larger one, up to convolution at infinity. For
$r$ factors, the number of terms at exponent $I$ is at most
$\prod_z(1+e_z(I_z+\sum m_z))^r$. Since
$\log(1+e_z x)\le x+\log(1+e_z)$ for $x\ge0$, this costs
a fixed slope and a fixed-$k$ offset. This argument applies
also to tensor products in operator norm. Add the unit slope in
\cite[\S8.2, before Proposition~8.2]{Padic} for powers. Scores
are retained on the complete columns as in \Cref{w:windows}.
The bounds in \Cref{w:cyclic,w:scalarbound} now give
\eqref{a:rowbound}--\eqref{a:arcerror}. Formula \eqref{w:pivdet}
and the same calculation for the single-factor minors give the
determinant assertion. In particular the large pole budget is used
only for seed jets, for which \eqref{w:detM} is independent of
the pole estimate.

At the matched radii use \cite[Proposition~8.2]{Padic}. Its row
statement uses ordinary identity wires and the local and geometric
laws of \Cref{sec:prices}. It does not require any special alphabet
size. The parameters and the strict upper endpoint condition in
\cite[\S8.1]{Padic} were fixed in \Cref{a:scales}. In particular
the shifted homogeneous polynomials of the arc enter actual
coefficients of pivoted rows. They are independent of the candidate
and request except for the eventual specialization of error
coordinates. The stationary input of any separate last transition
uses prescribed templates, permutations and ordinary bases, or fixed
shuttles with their own Common 1 bound. A varying arc bridge inside
a tree was expanded into full rows above. This avoids applying the
statement for an independent preceding seed to such a bridge.

\par\medskip\noindent\textbf{A uniform one-sided estimate.}
We give the rate in the arc assertion because the tests use
$P_0$-fold accuracy. Let $d_*=q d_b$ be the row count, $r$ the
number of columns, and $h\ge2R_*$ the hub height. In the $l$th
tensor power group words with the same column counts $\nu$,
and let $C_{l,I,\nu}$ denote the coefficient of exponent $I$ in
that sector before scoring. With total score $s_\nu$, write
\[
 E_{h,l}=\max_{I,\nu}
 \left(\frac{H_h(C_{l,I,\nu})+s_\nu-\lambda S\cdot I}{l}
                 -h\log d_*\right),\qquad
 E_\infty=\lim_{h\to\infty}\limsup_{l\to\infty}E_{h,l}.
\]
Only the deterministic functional is used to define this target.
As in the proof of \cite[(8.8)]{Padic}, moving the hub to $R_*$
and realizing a coefficient as a restriction of the $l$-fold
product with column flags gives
\[
 \frac{H_h(C_{l,I,\nu})+s_\nu}{l}-h\log d_*
 \le \sum_\alpha\frac{\lambda^2 t_\alpha^2}{2R_*}\log d_\alpha
      +W_h'\log r+\max_i|s_i|\le C_1R_* .
\]
Here $d_\alpha,t_\alpha$ are wire dimensions and temperatures
and $W_h'$ is the width with the moved hub, $O(R_*)$.
Indeed each two-point distance is at most
$R_*+\lambda^2 t_\alpha^2/(2R_*)$ and the hub map may assign
the coefficient matrix separately to each word. For the lower
bound take the $q$ pivot flags with counts as equal as possible,
$I=0$. The words are separated at every cloud point and the hub,
and the shared flag width is at least $h$. The multinomial count
has logarithm $l\log q-O_q(\log(l+1))$. Thus
$E_{h,l}\ge-C_2R_*-O_q(h\log(l+1)/l)$.

Set $L_I=\lambda S\cdot |I|/l$ and denote the left side of
\eqref{a:arcerror} by $\mathcal E_v$.
The finite-place upper bound of \Cref{sec:prices} for the coefficient
costs at most
$\theta_p(lb_v+\sum_z h_{z,v}(I_z+lm_z))$ above $H_h$,
by the maximum norm. For $L_I\le A_0 R_*$ the contribution per
copy after radius, scores and hub subtraction is bounded by
\[
 E_{h,l}+(A_0+C_{\rm pole}+3)R_*
              (\mathcal E_v+O(e^{-k^2})).
\]
The $t$ slope is zero, the negative exponents of $t$ cost at most
$\theta_p(T_*-c_*^{\rm arc})m_t$, and smaller error coordinates
can only help since their powers are nonnegative. For larger
$L_I$ use $I_z=|I_z|-2(I_z)_-$, $(I_z)_-\le lm_z$.
The first bound on $H_h$ and $k^{a'}h_{z,v}/S_z\le1/4$
for $z\ne t$ give the upper bound
\[
 (C_1+3C_{\rm pole}+1)R_*+2R_*\mathcal E_v-L_I/2 .
\]
Taking $A_0=8(C_1+C_2+3C_{\rm pole}+3)$ bounds this by
$E_{h,l}+2R_*\mathcal E_v-L_I/4$ for fixed $h$ and large $l$.
At this stage $k,n,B,h$ and the denominator mesh are fixed.
The inner region has polynomially many terms in $l$, including
the sectors. In the outer region the exponential factor
$\exp(-\lambda S\cdot|I|/(4W_h))$ is summable on the mesh,
where $W_h$ is the original width. Thus in the local direct sum
rule the excess from summing the coefficients is $o(l)$, using
the contraction of the sum map at $p$. Apply first to finite
partial sums and then use convergence. Divide by $l$, take the
upper limit and then take the hub limit. This proves the stated
uniform bound. Since $P_0^2\ll k^{a_-/5}$ it is sufficient for
all the indicated tests.
\end{proof}

\subsection{Continuity before the choice of torsion order}

The row estimate needed in \Cref{a:torus} concerns the
\emph{unpivoted} full rows, including the equation rows as outputs.
A direct continuity estimate on a matrix of high-order jets could
depend exponentially on the order. We isolate the varying part in
a small subspace of the scalar modes.

\begin{lemma}\label{w:continuity}
At fixed $k$ and fixed finite list, on the compact chart regions
with slack in \Cref{a:torus}, the clipped single-factor volume
averages of \Cref{a:law} have a common modulus of continuity
independent of the torsion order, $n$, the local sample and the
block ultrafilter, whenever the fixed template tests hold in that
limit. This includes bounded products of the bridge and inverse
with the constant shuttle matrices of that position. For
template inputs of uniformly vanishing quadratic tails the
corresponding complex leaf distances tend to zero along every
converging sequence of deformation parameters, with markings
continued on the chart.
\end{lemma}

\begin{proof}
The compact chart margins and \Cref{w:spread} allow disks of
a common radius $r_0(k)>0$ in each unit parameter direction.
The pullbacks, inverses, distinct punctures, and endpoint lifts
extend on these disks and on fixed-$k$ disks about both endpoints.
Use a complex parameter $\tau$ in such a direction. For the
outer sampling circle the variable $w_{\rm pt}$ is fixed, and
the same argument applies to variation of $s$. In the normalized
bridge coordinate $z$ first take the regular representation of
the product group $\Gamma$, writing $m=m_{\rm cp}$, $D'=D_s$.
Cauchy estimates for the endpoint jets and the two Pascal matrices
give
$\|M_{\rm reg}(\tau)^{\pm1}\|\le\exp(C_k D'+C'_k)$ on these disks.
A group coefficient is a compression at the identity input and
a specified group output. The same bound with factor $|\Gamma|$
therefore works in every permutation representation.

For a fixed input polynomial $V$ form
$S(\tau,\xi)=F_{\rm reg}(\tau,\xi)J_{0,{\rm reg}}(\tau)^{-1}V$
on the finite cover of the bridge. Over $z=0$ all sheets have
initial jet $gV$ with $g$ constant by equivariance. Hence
$\partial_\tau^l(z^{-D'}S)$, $l\ge1$, is regular there, with
$z$ held fixed. At infinity the polynomial times $z^{-D'}$
has no pole. All remaining pole orders for $l\le L$ are bounded
by a divisor of degree $O_k(1+L)$. Indeed, at a moving puncture
$z-z_i(\tau)=v^e$ differentiation at fixed $z$ is
$\partial_\tau-z_i'(\tau)v^{1-e}\partial_v/e$,
raising the pole order by at most $e$. Use the inverse coordinate
at infinity. These local models follow from the disjoint
puncture sections and the cyclic cover of a punctured disk.
Initial pole bounds are fixed with $k$. Restrict to $\tau=0$.
A space of meromorphic functions with these poles has dimension
at most the divisor degree plus the number of components, by
taking principal parts. Multiplication by $z^{D'}$ and the jet
at $1$ therefore give
\[
 \dim\sum_{l=1}^L\operatorname{im}\partial_\tau^l M_{\rm reg}(0)
     \le C_k(1+L)m|\Gamma|.
\]

Write $M(0)^{-1}M(\tau)=I+\sum_g(U_g+E_g)\otimes\rho(g)$,
using terms of orders one through $L=\lfloor\delta D'\rfloor$
in $U_g$. Projecting the preceding estimate onto group entries
gives a common scalar image $W_{\rm sc}=\sum_g\operatorname{im}U_g$
of dimension at most $C'_k mD'(\delta+1/D')$. The omitted
coefficients for $|\tau|\le q r_0(k)$, $q<1/4$, have
\[
 \|E_g\|\le2 e^{2C_kD'+2C'_k}(2q)^{L+1},
 \qquad \|U_g\|\le3 e^{2C_kD'+2C'_k}.
\]
The radius is halved here to allow the two centers to be interchanged.
At fixed $k$ the list in \Cref{a:tests} contains only finitely
many positive amplitudes. By \eqref{w:modewidth} its smallest
amplitude gives $\inf_n\liminf_B\lambda D'>0$, and its largest
gives a finite upper bound, for all choices on that list. These
bounds may depend on $k$. For a prescribed clipping radius $T$ and
$\delta>0$, choose $q$ so that each of the $|\Gamma|$ remainders has
norm at most $e^{-2T/\lambda}/|\Gamma|$ for all large $B$.
This is possible since $k$ and hence the group have been fixed.

For $O[-T]\le X\le O[T]$ these remainders contribute outputs
below $O[-T]$. More explicitly normalize each scalar matrix by
$|\Gamma| e^{2T/\lambda}$ to have norm at most one. A contraction
is the mean of two unitaries by replacing each singular value
$\sigma$ in a singular value decomposition by
$\sigma\pm\sqrt{-1}\sqrt{1-\sigma^2}$. Each label permutation
preserves the origin. The scalar operations mix polynomially many
identical copies, as permitted in \Cref{w:surjection}. When the
image has deficient rank one only adjoins it to an already
surjective output, using the full sum map for contraction.
For the first $L$ orders rotate the scalar coordinates so that
$W_{\rm sc}$ occupies the first $r_{\rm sc}=\dim W_{\rm sc}$ slots.
Their images on $O[T]$ are bounded by $O[T']$ in these slots with
$T'=T+2\lambda(C_kD'+C'_k)+2$. Fill the remaining coordinates
with $O[-T]$. The sum with $X$ dominates the image of $X$ under
$M(0)^{-1}M(\tau)$, by copying the input. Comparing to the
lower bound $O[-T]$ and using join contraction gives
\[
 \frac{\Delta(M(\tau)X,M(0)X)}{mD'\dim\rho}
     \le |\Gamma|(T'+T)\frac{r_{\rm sc}}{mD'} .
\]
The reverse estimate follows by interchanging centers. The input
size at each step is a bounded multiple of the output at fixed
$k$, independently of $D'$ and the multiplicity. For cyclic
matrices use the same unitary Fourier transform at both parameters,
and take the direct sum of the scalar image spaces over all modes
and branches. The rank fraction is unchanged, and the remainder
norm is the maximum. This argument imposes no decomposition on $X$.

For inputs with $d_{\rm raw}(X,O)\le C(k)R_*$ clipping between
$O[\pm T]$ costs at most $C(k)^2 R_*^2/(4T)$ in the sum of the
two gaps per dimension by $(|x|-T)_+\le x^2/(4T)$. Choose $T$
first, then $\delta$ and finally $q$. For the inverse use
$M(\tau)^{-1}X$ as input and multiply both results on the left
by $M(0)$. The requisite origin bound increases only by a
fixed-$k$ constant. One can now replace a single matrix at a time
in any bounded product since the preceding matrices preserve the type
of origin bound, and common following matrices preserve gaps.
The original inputs obey it by \Cref{h:templates}. For
$U=\Psi\diag(V_1,\ldots,V_a,1)$ as in \Cref{a:law}, the
difference of row volumes divided by the output dimension is
bounded by the symmetric gap per input dimension times the
bounded input to output ratio, by \Cref{w:surjection}.
Clipping the readings and averaging over the identified finite
choices preserve this modulus.

For distance convergence on bounded inputs the two images lie
between finite origin shifts, by the same norm bound for the
matrix and its inverse. The relative law then has bounded support,
so its first absolute moment controls its second moment.
For the indicated template inputs first clip with small distance
error using \Cref{w:tail}, then use isometry to remove the clips.
The same conclusion holds after finitely many meets and joins by
\cite[Proposition~B.9]{Adelic}. In particular it holds for
parameters varying with $B$ on the sampling circle.
\end{proof}

\section{Recovering a center from a circle of samples}\label{w:centresec}

We now work at infinity, on a single replication level. We use the
window idea of \cite[\S13.5]{Pink}. Two issues require explicit
control here. The reference for an entire disk is allowed to move
with the scale, and the analytic approximation may use a common
passive factor absent from the arithmetic matrices. We prove the
needed estimate directly in the amplified small space of
\cite[\S C2]{Adelic}, with $nB$ as physical block length.
This is legitimate for each fixed $n$ by pushing the block
ultrafilter forward under $B\mapsto nB$. Amplification in this
section adjoins polynomial-dimensional origins and takes the
completion of the directed union. Its index slots, including any
new jet slots, are kept disjoint.

\subsection{Sampled arrays}

For this section write $\mathcal I_q(A)=I_q(\mathcal F A)$, with
$A$ a time-domain direct sum and $\mathcal F$ the unitary Fourier
matrix $N_B^{-1/2}(\zeta^{-i l})_{i,l}$,
$\zeta=\exp(2\pi\sqrt{-1}/N_B)$. In addition to the conditions of
\Cref{w:monotone}, suppose $N_B\to\infty$ and
$\sup_B\lambda m_B<\infty$. For a continuous function $g$ on a
circle let $A_g$ denote its equispaced sample array, with arbitrary
common starting phase.

\begin{lemma}\label{w:arrays}
Arrays of continuous functions exist in the closure of the direct
sum arrays. Their volumes are circle averages and
\[
 d(A_g,A_{g'})^2=\int d(g,g')^2\,d\omega ,
\]
where $\omega$ is normalized angular measure. The same upper bound
$d(A,A_g)\le u$ holds for a presented array $A$ if, along every
choice of an entry at each $B$, that entry is within $u$ of the value
of $g$ at the limiting argument. Here each such sequence must be a
legal presentation in the origin component with a uniform bound
on its distance to the origin.

For two arrays in this closure and a point $D$ on one window,
\begin{align}
 \frac1P\sum_q v(\mathcal I_q(A))&=v(A),\notag\\
 \frac1P\sum_q d(\mathcal I_q(A),\mathcal I_q(A'))^2
   &\le d(A,A')^2,\label{w:rms}\\
 d(\mathcal I_q(A),D)^2
 &\le\max\{P/(q+1),P/(P-q)\}
         \frac1P\sum_j d(\mathcal I_j(A),D)^2.\label{w:one}
\end{align}
An independent point $W_{\rm aux}$ repeated unchanged in all samples
satisfies
\begin{equation}\label{w:passiveidentity}
 \mathcal I_q(A\otimes W_{\rm aux})=\mathcal I_q(A)\otimes W_{\rm aux} .
\end{equation}
\end{lemma}

\begin{proof}
First use actual small presentations. The direct sum rule for
$f(E,S)$ and $f(E)$, and for the row systems of joins, gives
entrywise averages of $v$ and of each increment up to $o_B(1)$.
Only polynomially many tags are involved, so their cost is
$O_{k,n}(\lambda\log(2B))$. For two arrays whose every selected
pair of entries has distance at most $u$ in the limit, first bound
each increment at zero by choosing a maximizing index at each $B$.
The limit is finite by \eqref{w:calls}. On a fixed finite partition
of $[0,M]$ choose a single index maximizing the \emph{whole} right
Riemann sum of the two increments in \eqref{w:calls} before the
block limit. Its limit bounds the sum for the arrays and is at most
$u^2/4$, by monotonicity of the limiting increments for that index
sequence. Refine and then let $M$ increase. Applying this argument
first against the origin gives the component criterion (the volume
difference is the difference of the two increments at zero times
$R_*$). It then gives the asserted distance bound. The same maximum
argument at zero transfers order.

For a step function with finitely many arcs the proportions of
samples in the arcs tend to their angular measures. The direct sum
formula therefore gives exactly the stated laws, first for presented
values, then for their limits in a common amplification. Pass to
continuous functions by uniform approximation. For comparison with
$A$, approximate $g$ on each arc by a bounded presentation within
$\delta$ of its value at a representative. A selected index belongs
to one fixed arc on a large set, with limit in the closed arc.
The preceding argument costs at most $u+\delta$ plus the maximum
oscillation on the arcs. Refining proves the asserted comparison.

The Fourier matrix and its inverse have entries of modulus at most
one. On a constant array they give mutual solution maps, hence
$\mathcal I_q(D_0^{[N_B]})=D_0^{[m_B]}$.
The first equality follows by telescoping along the Fourier flag,
since the determinant of $\mathcal F$ has modulus one. Apply this
to $A\vee A'[-sR_*]$ and use
\[
 \mathcal I_q(A)\vee\mathcal I_q(A')[-sR_*]
       \le \mathcal I_q(A\vee A'[-sR_*]).
\]
Averaging the increments and integrating in both directions proves
\eqref{w:rms}, first against the origin to ensure membership and
then in general. In particular each operation extends with
Lipschitz constant $\sqrt P$. Multiplying sample $l$ by
$\zeta^{-lm_B}$ preserves its presentation and shifts the Fourier
modes left by one window. Dropping the final zero constraint gives
$\mathcal I_{q+1}(A)\le\mathcal I_q(A)$. Thus the increment with
$D$ first is bounded by the mean over $0,\ldots,q$ and the one
with $D$ second by the mean over $q,\ldots,P-1$. Integration proves
\eqref{w:one}. The order is closed.

Finally distribute the product over the sample sum. The Fourier
matrix, prefix kernel and window projection act on the first
factor only. Process this factor last by \eqref{w:interchange}.
The variable to output ratio has grown by just $P$, fixed here.
Approximate $A$ by direct sum arrays and $W_{\rm aux}$ by small presentations,
with all added origins on disjoint slots. Separate isometry,
\eqref{w:rms} and fixed $P$ pass the identity to the completion.
\end{proof}

\subsection{Bounded holomorphic outputs}

A $W$ disk is the interpolation of continuous boundary values in
\cite[Theorem~C.5]{Adelic}. We record precisely how its approximation
by holomorphic outputs will be used. The order interval here may be
centered on a point having unbounded relative law with the origin.

\begin{lemma}\label{w:holomorphic}
The $W$ interpolation of continuous boundary values preserves order
on the whole closed disk. Its normalized volume is harmonic. Let
$G$ be a $W$ disk on $|z|\le2$ with
$D[-LR_*]\le G\le D[LR_*]$, $L\ge1$. For each $\tau>0$ there
are a presentation $D'$ bounded between finite shifts of the origin
and presentations $\mathcal M_B(z)$ on a neighborhood of the closed
unit disk, with fixed variables and equations and holomorphic
surjective outputs, satisfying the following conditions. Set
$D^\pm=D'[\pm3LR_*/2]$. The output includes an independent constant
summand $D^-$. For every sequence $z_B$ in the closed unit disk with
ultralimit $z$ we have
\[
 D^-\le\mathcal M(z_\bullet)\le D^+,\qquad
 d(\mathcal M(z_\bullet),G(z))\le\tau .
\]
\end{lemma}

\begin{proof}
For bounded constant data on the boundary circles of a surface with
holes, the directed gap between the two interpolations per dimension
is subharmonic by \cite[Proposition~C.4]{Adelic}. It extends
continuously to the boundary by contraction of gaps and the first
moment bound. Ordered boundary values give zero gap throughout.
For arbitrary points clip both sets of data between the same shifts
of the origin. The clips converge by the second moment of the
relative law. The distance comparison for hole maps gives uniform
convergence and the order is closed.

Use the sphere with holes of radius $\sigma/10$ centered at
$(1+\sigma)\xi_i$, $|\xi_i|=1$, with successive angular spacings
between $\sigma$ and $2\sigma$. Use the values at $\xi_i$ as
constant boundary values. The hole maps converge uniformly on the
unit circle to the original data. Indeed for $z_0$ on that circle
a closest center $p_i$ lies within $3\sigma$. For $3\sigma<b<1/4$,
the harmonic measure at $z_0$ of the holes outside the $b$-disk
about $p_i$ is bounded by
$\log(30)/\log(10b/\sigma)$, using the logarithmic barrier on the
annulus about $p_i$. Holes meeting this disk have angles at chordal
distance at most $10b$ from $z_0$. Compare with the constant value
there and use uniform continuity, first sending $\sigma$ and then
$b$ to zero. Distance comparison with a $W$ disk gives convergence
throughout. Order and harmonicity of volume follow by limits from
the hole maps of \cite[Proposition~C.3]{Adelic}.

For the second assertion take $D'$ within $\tau/12$ of $D$ and
approximate the values $G(\xi_i)$ by bounded presentations to the
same accuracy. Clip these approximations to $D'[\pm LR_*]$. By
joint contraction of meet and join
\cite[Proposition~B.9]{Adelic}, each error is at most $\tau/4$.
Choose $\sigma$ small so that the resulting hole map is within
$\tau/2$ of $G$ on the unit disk. All the data are now bounded
relative to the origin, with a bound allowed to depend on this
disk.

Apply \cite[Lemma~C.2 and Proposition~C.3, including the varying
evaluation argument]{Adelic} to these holes. The cutoff is chosen
large, then the jet proportion $\delta>0$ small depending on the
cutoff. The jet index $\lceil\delta/\lambda\rceil$ is a fresh
amplification. The constrained section equations are independent of
$z$ and the holomorphic outputs span the register. Along every
sequence on the hole boundaries the outputs lie below $D^+$, and
along every sequence on the unit disk they are within $\tau/4$ of
the limiting hole map at the limiting point. For the upper bound on
the entire unit disk, maximize the finite-$B$ gap to $D^+$ over
the surface. This maximum occurs on a boundary by subharmonicity of
the joined row volume with fixed equations
\cite[\S C2]{Adelic}. Choosing the maximizing sequence proves the
bound. Join the outputs with $D^-$, which preserves the upper bound.
As $D[-3LR_*/2]\le G$, this costs at most the additional
$d(D',D)$ in the approximation by join contraction. This proves
the lemma after common amplification.
\end{proof}

\subsection{A triangular matrix inside the cyclic array}

We compare two radii using the same lower triangular presentation.
Keeping a surjective constant summand throughout permits the use of
subharmonicity also when a remainder matrix loses rank.

\begin{lemma}\label{w:triangular}
Use $\mathcal M$ from \Cref{w:holomorphic}. For $0<|z|<1$ let
$A(z)$ be its sampled array at $z\zeta^l$, and put
$u=-\log |z|$, $B_z=\diag(z^{-i})_{0\le i<m_B}$ acting on
the window index. There is one point $P_\triangle$ independent of
$z,q$ with
\[
 v(P_\triangle)\ge v(\mathcal M(0)),\qquad
 P_\triangle\le B_z\mathcal I_q(A(z))
\]
whenever $\lim_B\lambda(N_B-(q+1)m_B+1)u\ge4LR_*$.
Here and below $\lim_B$ denotes the chosen block ultralimit.
\end{lemma}
\begin{proof}
Write $N=N_B$, $m'=m_B$ within the proof. On the fixed solution
space let $J(z)=\sum_{r\ge0}J_rz^r$ be the output, with $J_r=0$
for $r<0$. Conjugating the sampled output by Fourier matrices on
the output and input indices gives
\[
 M(z)_{ij}=z^{i-j}T(z)_{ij},\qquad
 T(z)_{ij}=\sum_{a\ge0}J_{i-j+aN}z^{aN},
 \qquad 0\le i,j<N .
\]
Both matrices extend holomorphically across zero. The Fourier change
on the variables gives mutual solution maps because the equations
are identical across samples. Thus $M(z)\equiv\mathcal F A(z)$.
The constant floor gives a diagonal independent copy of $D^-$
in both $M$ and $T$. The two matrices and their outputs are denoted
by the same letters here.

By \Cref{w:arrays,w:holomorphic} the output $M$ lies below
$(D^+)^{[N]}$ throughout. On the unit circle $T$ is obtained
from $M$ by phases on input and output copies, preserving this
upper bound. By the maximum principle applied to the gap with the
same upper bound, $T$ satisfies it throughout. For
$U(z)=z^{-N}(T(z)-T(0))$ add an independent $(D^-)^{[N]}$ to
the output and call the augmented presentation $\widetilde U(z)$.
It is onto even at zero. On the unit circle its variable maps to
the two inputs of $T(z),T(0)$ by multiplication by $z^{-N}$ and
$-z^{-N}$. Thus the same upper bound holds for $\widetilde U$
on the boundary and again throughout. Each maximum principle here
uses a maximizing boundary sequence at finite $B$.

Let $P_\triangle$ have output $(J_{i-j})_{0\le i,j<m'}$ on $m'$
independent copies. The floor makes this triangular system onto.
It lies above $(D^-)^{[m']}$ and below $(D^+)^{[m']}$ by projection
of $T(0)$ to the first window. To see the volume bound replace
$J_{i-j}$ by $w^{i-j}J_{i-j}$ for $i\ge j$. The volume is
subharmonic in $w$ and constant on $|w|=1$, since the phases can
be applied on the input tags with compensating equation phases
and on the outputs. At zero one obtains $m'$ copies of
$\mathcal M(0)$. The direct sum entropy is $o_B(1)$ per dimension,
proving the first assertion.

For the inclusion, the inequality in the statement implies on a
large set that $\lambda(N-(q+1)m'+1)u>3LR_*$. In particular
\[
 \diag(-z^{N+i-qm'})_i\,\widetilde U(z)\le(D^-)^{[N]}\le M(z).
\]
Indeed apply this invertible diagonal to the upper bound for
$\widetilde U$. Its determinant cancels from the gap, and every
entry has modulus at most $\exp(-3LR_*/\lambda)$, transporting
the upper bound below the floor. For $qm'\le j<(q+1)m'$,
\[
 z^{i-qm'}T(0)_{ij}
   =M(z)_{ij}z^{j-qm'}-z^{N+i-qm'}U(z)_{ij}.
\]
Take just the window variables on the left and add independent floor
variables before and after the window. This is an onto presentation,
triangular with diagonal $z^{i-qm'}J_0$ inside the window. The
identity maps it into the join of $M(z)$, the scaled augmented
remainder and the floor by copying these variables, with coefficients
of modulus at most one. Its prefix can be set to zero freely, since
$T(0)_{ij}=0$ there. The retained window is $B_z^{-1}P_\triangle$.
By \Cref{w:surjection} the inclusion survives the innovation and
common left multiplication by $B_z$.
\end{proof}

\subsection{Scale choice and the common passive factor}

\begin{proposition}[Recovery on one level]\label{w:recover}
Fix $0<\beta_-\le\beta_+<1$, $L\ge1$, $C_{\rm disk}>0$ and
$\eps_{\rm win}>0$. There are an integer $H_0\ge1$, a dyadic
$0<\theta_0\le1$, and $k_0$ such that the following holds for
$k\ge k_0$, $\beta\in[\beta_-,\beta_+]$ and every dyadic level $n$.
With $S=k^\beta$ use
\begin{equation}\label{w:round}
 P=2^{\lceil\log_2((H_0/\theta_0)k^{1-\beta})\rceil},
 \qquad m_B=2^{\lceil\log_2(\theta_0 R_*/(\lambda k))\rceil},
 \qquad N_B=P m_B .
\end{equation}
If $G$ is a continuous $W$ disk on $|s|\le e^{-4S/5}$ between
$D[\pm LR_*]$ and $A_1$ is its sample array on $|s|=e^{-S}$, then
\begin{align*}
 &\left(P^{-1}\sum_q
 d(\mathcal I_q(A_1),G(0)^{[m_B]})^2\right)^{1/2}\\
 &\qquad\le
 \left(\int d(G(e^{-C_{\rm disk}k+it}),G(0))^2
                       \,\frac{dt}{2\pi}\right)^{1/2}
             +\eps_{\rm win}.
\end{align*}
The integral is over a full circle. The reference $D$ can depend on
$k,n$.
\end{proposition}
\begin{proof}
Put $\rho=e^{-4S/5}/2$ and apply \Cref{w:holomorphic} to $G(\rho z)$.
The two rescaled circles have depths $u_1=S/5-\log 2$ and
$u_2=C_{\rm disk}k-4S/5-\log 2$, so that eventually
$S/10\le u_1\le u_2<C_{\rm disk}k$. For $a=1,2$ take $z_a$
on the corresponding circle with the desired initial phase. Write
$A_a$ for the true sample arrays and put
\[
 X_{a,q}=B_{z_a}\mathcal I_q(A(z_a)),\qquad
 b_a=\lim_B\lambda(m_B-1)u_a/R_*,\qquad b=\max_a b_a .
\]
The approximating arrays are within $\tau$ of $A_a$ by
\Cref{w:arrays}. The diagonal action is isometric and increases
volume by $b_a R_*/2$ per dimension. On a constant sum it lies
between shifts by zero and $b_a R_*$ of that sum. Consequently
all $X_{a,q}$ are between shifts of $(D')^{[m_B]}$ by
$-3LR_*/2$ and $(3L/2+b)R_*$, including the windows for which
\Cref{w:triangular} does not apply.

The exceptional fraction is at most
\[
 f=\frac{4LR_*}{(\lim_B\lambda N_B)\min_a u_a}+\frac1P
       \le\frac{40L}{H_0}+\frac1P .
\]
For the other windows $v(X_{1,q}\wedge X_{2,q})\ge v_0$ with
$v_0=v(\mathcal M(0))$. For the exceptional ones the same bound
holds with $v_0-3LR_*$. Harmonicity of normalized volume on the
true disk, its raw $1$-Lipschitz property, and \Cref{w:arrays}
give
$P^{-1}\sum_q v(X_{a,q})=v_0+b_aR_*/2+O(\tau R_*)$.
By the valuation identity the mean first absolute moment of the
relative laws of $X_{1,q},X_{2,q}$ divided by $R_*$ is at most
$b+6Lf+O(\tau)$. Their supports in these units lie in
$[-3L-b,3L+b]$. Bound the second moments by the product of
these two bounds.

For fixed $k,n$, let $\tau\downarrow0$ using \eqref{w:rms}.
Both diagonal actions move the repeated center by at most
$\sqrt2 b$. The triangle inequality in the mean square metric,
and \eqref{w:rms} for $A_2$ against the constant array, give
the claim with additional error
\[
 \sqrt2\left(2b+\sqrt{(3L+b)(b+6Lf)}\right).
\]
Since $b\le2C_{\rm disk}\theta_0$, choose $\theta_0$ small, then
$H_0$ large and finally $k_0$ large to make this less than
$\eps_{\rm win}$ uniformly. Here $P\ge(H_0/\theta_0)k^{1-\beta_+}$
and $N_B\ge H_0R_*/(\lambda S)$. In particular $P$ is fixed
before $B$ varies.
\end{proof}

\begin{corollary}[Two windows with an unchanged auxiliary point]\label{w:disc}
On the same level let $G,\widetilde G$ be $W$ disks as above with
$\widetilde G$ between $D[\pm LR_*]$ and
$\sup d(G,\widetilde G)\le\delta/2$. Let $A$ be a direct sum
array in the unextended space. Adjoin an independent point
$W_{\rm aux}$ in the amplified origin component, the same at every
sample. It may depend on $k,n$. Take $C$ in the resulting space
of one sample, and assume that
\begin{align*}
 d(A\otimes W_{\rm aux},A_G)&\le u+\eta,&
 d(G(0),C)&\le v+\delta/4,\\
 \left(\int d(G(e^{-C_{\rm disk}k+it}),G(0))^2
                         \,\frac{dt}{2\pi}\right)^{1/2}
 &\le b+\delta/4 .
\end{align*}
Use the same starting phase for both disks on the outer sampling
circle $|s|=e^{-S}$. Put
$\Delta_*=u+\eta+v+b+3\delta+\eps_{\rm win}$. For all
$a\le q,q'\le c$ as in \eqref{w:middle},
\begin{align}
 d(\mathcal I_q(A)\otimes W_{\rm aux},C^{[m_B]})&\le\sqrt3\,\Delta_*,
                    \label{w:withreference}\\
 d(\mathcal I_q(A),\mathcal I_{q'}(A))&\le2\sqrt3\,\Delta_* .
                    \label{w:withoutreference}
\end{align}
\end{corollary}
\begin{proof}
Using $\widetilde G$ instead of $G$ gives bounds $u+\eta+\delta/2$
on the sampled distance, $v+3\delta/4$ at the center and
$b+5\delta/4$ on the inner oscillation. By \eqref{w:rms} and
\Cref{w:recover}, the root mean square of the left side of
\eqref{w:withreference} over all $q$ is at most $\Delta_*$.
Use \eqref{w:passiveidentity} and \eqref{w:one}, whose factor on the
central third is at most three. For \eqref{w:withoutreference}
first compare the two extended windows by going through
$C^{[m_B]}$, then use separate isometry to cancel $W_{\rm aux}$
between those windows. This last step is an equality of distances.
The comparison with $C^{[m_B]}$ in \eqref{w:withreference} retains
the factor and requires no factorization of the disks or of $C$.
\end{proof}

\section{Energy and disks for moving filtrations}\label{w:geometry}

In this section all comparisons at infinity use one actual grid
from \Cref{h:grid}. Put $r=\log k$, $l_c=1/4$, $T=1/2$, and write
$d_{\rm D}$ for the fixed-scale distance,
$d_{\rm mac}=d_{\rm D}/\sqrt r=\sqrt2\,d_{\rm raw}/R_*$ and
$d_{\rm sig}=d_{\rm mac}/T$. An energy is scaled by the square of
the distance multiplier. We denote energy by $J$ with a subscript
when necessary. We first show that variation along a transverse
arc gives the $W$ disk needed in \Cref{w:disc}. We then estimate
the two different costs of transport, along a bridge and along a
logarithmic coordinate.

All ranks, numbers of variables and degree bounds on the
polynomial spaces are fixed. Take the grid large enough for
every index used, including shifted indices, as in \Cref{f:bands}.
Whenever we use the lattice assignment, the real norm matrices
and their inverses in the specified integral coordinates are
bounded by a common power of $k$. We use hyperbolic metrics only
on spheres with at least three punctures. If necessary add points
of trivial monodromy off the endpoint disks, in particular one
more point for a pure Kummer motion on $\Gm$.

\subsection{An orbit estimate and its local consequence}

For an integral polarized variation of weight zero of bounded rank
on a punctured sphere, put $W_{i,-i}$ on the Hodge-orthonormal
vectors of type $(i,-i)$ and transform to a flat marking. Call the
field $y$. It is well defined because the node product is fixed by
the block unitary group, and its monodromy is integral. The
calculation of \cite[Theorem~G.12]{Adelic} gives, with the current
choice of representatives,
\begin{equation}\label{w:hodgeenergy}
 \operatorname{Lip}_{\rm hyp,D}(y)\le e^{C_{\rm orb}k},\qquad
 J_{\rm D}(\rho_I y)\le J_{\rm D}(y)
       \le o_{\mathcal U}(r/k)\operatorname{area}_{\rm hyp}.
\end{equation}
We include the verification, since the same sign in the connection
will govern a transverse flag that need not be a period map.
For the matrix $g$ of frame columns, write
$g^{-1}dg=D_H+\Theta+\Theta^*$ in local coordinates (with
$D_H$ denoting the block unitary part). The horizontal Schwarz
bound \cite[Lemma~S]{Adelic} controls the last two terms by a
constant in the curvature $-1$ metric. The orbit bound in
\Cref{h:grid} gives the Lipschitz estimate. By \Cref{h:energy}
and \cite[Proposition~C.27]{Adelic}, the density is a positive
semidefinite quadratic form on the pair of real tangent matrices.
The block unitary term has speed zero and does not contribute.
For $\Theta=A\,dz$, each lowering entry and its positive adjoint
give precisely the real pair $L_{1,1}(1),L_{1,1}(\sqrt{-1})$
from \Cref{h:sec-grid}, with the modulus of that entry as multiplier.
Equivalently both real matrices change sign on passing to the
dual label action. Independent coordinate phases eliminate all
mixed terms between distinct entries since the characters are distinct
and their opposites cannot both lower the index. The density in
fixed-scale units is therefore
\begin{equation}\label{w:orbitdensity}
 \sum_i\|A_{i-1,i}\|_{\rm HS}^2 H(W_{i-1,-i+1},W_{i,-i}).
\end{equation}
Stationary product factors contribute zero. This proves
\eqref{w:hodgeenergy} by the simultaneous bound of \Cref{h:grid}
and the restriction inequality of \Cref{h:energy}. The number of
punctures of a bridge or shuttle is bounded, so its hyperbolic area
is bounded independently of their separation.

Here is the quantitative estimate for replacing a field by a $W$
disk. Use any one fixed normalization for distance and energy.
\begin{lemma}\label{w:diskerror}
Let $f$ be $M$-Lipschitz on the closed unit disk in the pad, and
let $y$ be the $W$ disk with the same boundary data. For
$0<\rho<1/4$,
\[
 \sup_{|z|\le1/2}d(f(z),y(z))
 \le 68 M\rho+
       \sqrt{\pi^{-1}\log(2/\rho)J(f)} .
\]
\end{lemma}
\begin{proof}
Let $d_0=d(f,y)$. Comparing the boundary values pulled back by
$(\zeta+a)/(1+\bar a\zeta)$ for two parameters $|a|\le r_1<1$
bounds the Lipschitz constant of $y$ there by
$4M/(1-r_1)^2$. On $1-2\delta\le |z|\le1-\delta$,
$0<\delta\le1/8$, comparison with the constant boundary value at
$z/|z|$ gives $d_0\ll M\delta\log(1/\delta)$. Indeed with
$h=1-|z|$ the Poisson integral is bounded by the integral of
$2Mh|t|/(h^2+t^2/4)$ on $[-\pi,\pi]$ with normalized measure.

Take $\psi$ radial, $\pi/2$ on $|z|\le1-2\delta$, zero on
$|z|\ge1-\delta$ and linear between. Move both maps towards one
another by the fraction $u=\sin^2\psi$. On the disk of radius
$1-\delta/2$ they are Lipschitz. Extend each to a flat torus by
interpolating to a constant on an exterior annulus, so changes
are compactly supported in the original interior. Symmetric
comparison and local minimality
\cite[Propositions~C.18--C.19]{Adelic}, with the nonnegative local
density $\mathcal E+\mathfrak b$ from \Cref{h:energy}, give
\[
 \mathcal E(u d_0)\le J(f)+\int d_0^2 |\nabla\psi|^2
          \le J(f)+O(M^2\delta\log^2(1/\delta)).
\]
Here $\mathcal E$ includes the factor $1/2$. Indeed the increase
for the disk $y$ dominates the scalar energy and the new energy of
$f$ on the changed disk is nonnegative. Extend $u d_0$ by zero.
For $|z|\le1/2$ the mean at radius $\rho$ differs from $d_0(z)$
by at most $68M\rho$ for small $\delta$, by the interior Lipschitz
bound at $r_1=3/4$. The mean at radius two is zero. Radial integration
and Cauchy--Schwarz bound the difference of means by
$\sqrt{\log(2/\rho)\mathcal E(u d_0)/\pi}$. Send $\delta$ to zero
at fixed $k$.
\end{proof}

\subsection{A disk before the central subquotient}

Use the allowed cut $\beta_*$ and $\beta_k\to\beta_*$ with
$S_k=k^{\beta_k}$, and let $C_{\rm disk}>C_{\rm orb}+1$.
A block here consists of a fixed-rank lattice with real norm
$\|Bv\|_2$, $\|B^{\pm1}\|\le k^C$, a holomorphic transverse
flag $F(s)$ and a constant ordinary flag $G$. In this subsection
$B$ denotes the norm matrix. Suppose there is a disk of radius
$k^{-O(1)}$ in which the steps have constant ranks and admit
holomorphic adapted frames bounded with inverses and first
derivatives by $k^{O(1)}$ on a half disk. This is exactly what
\Cref{w:spread} gives at depth $O(1+\log k)$, including for the
Laurent flag after saturation. For a step spanned by columns $A$
the orthogonal projection is $A(A^*A)^{-1}A^*$, so these assumptions
bound its derivative polynomially as well.

\begin{proposition}\label{w:banddisk}
On any common band $I$ containing $[-L_0-C-3,L_0+C+3)$ with
$L_0=2+12N_0$ there are continuous capped $W$ disks $Y_k$ on
$|s|\le e^{-4S_k/5}$ with
\begin{align*}
 \sup_{|s|\le e^{-4S_k/5}}d_{\rm mac}
  (Y_k(s),L_{I,k}(B;F(s),G))&=o_{\mathcal U}(1),\\
 \sup_{|s|\le e^{-C_{\rm disk}k}}d_{\rm mac}(Y_k(s),Y_k(0))
  &=o_{\mathcal U}(1).
\end{align*}
Here $L_{I,k}$ denotes the representatives of the flag construction
of \Cref{h:flags} specified below. This holds on the stabilized
finite band before choosing representatives at any one level.
\end{proposition}
\begin{proof}
\par\medskip\noindent\textbf{A signed frame.}
Consider $\widehat F(z)=BF(e^{-S_k/2}z)$ for $|z|\le1$.
The orthogonal projections $P_i$ onto its steps have derivative
and variation $O(\delta_k)$ for
$\delta_k=k^{O(1)}e^{-S_k/2}$. Indeed applying an invertible matrix
to two subspaces increases the maximum of their two directed gaps
by at most its condition number, by transporting nearest vectors.
Choose orthonormal columns $E_i$ for the orthogonal graded pieces
at zero. Put $E=(E_i)_i$ and $\Sigma_0=\diag((-1)^i I_{\dim E_i})_i$,
where $\dim E_i$ denotes the column count. In ambient coordinates
the signed Hermitian form is $H_0=E\Sigma_0 E^*$. Its restriction
to every moving step remains
nondegenerate. More explicitly with $B_i=P_i(E_i,E_{i+1},\ldots)$
the signed projection
$Q_i=B_i(B_i^*H_0 B_i)^{-1}B_i^*H_0$ is within $O(\delta_k)$
of its central value in $C^1$. For an empty step put $Q_i=0$.
Use the columns $U_i=(1-Q_{i+1})P_i E_i$ and normalize by
the inverse square root of $(-1)^i U_i^*H_0U_i$. This matrix is
$I+O(\delta_k)$ in $C^1$ by its convergent binomial expansion.

The resulting matrix $g$ of normalized columns has $g(0)=E$,
$g^*H_0g=E^*H_0E=\Sigma_0$ and
$g^{-1}dg=A\,dz+B'\,d\bar z=O(\delta_k)$.
Holomorphicity gives $B'_{ji}=0$ for $j<i$ and transversality
gives $A_{ji}=0$ for $j<i-1$. Differentiating the metric identity
gives $(B')^*\Sigma_0+\Sigma_0 A=0$, hence
$B'_{ji}=-(-1)^{i-j}A_{ij}^*$. The only off-diagonal
blocks are thus $A_{i-1,i}$ and its \emph{positive} adjoint
$B'_{i,i-1}$. The block diagonal is unitary infinitesimally.
With $x_0$ the product of $W_{i,-i}$ on the central graded
coordinates, put $f(z)=B^{-1}\cdot(g(z)\cdot x_0)$, using
\eqref{h:det}. The fixed linear action preserves the primitive.
By \eqref{w:orbitdensity},
\[
 J_{\rm mac}(f)\ll
 \delta_k^2\max_i H(W_{i-1,-i+1},W_{i,-i})/r
       =o_{\mathcal U}(1/k),\qquad
 \operatorname{Lip}_{\rm mac} f\le e^{C_{\rm orb}k}.
\]
Enlarge the common orbit exponent once if needed.
By \Cref{w:diskerror} with $\rho=e^{-(C_{\rm orb}+1)k}$, the
$W$ disk of this boundary is uniformly within $o_{\mathcal U}(1)$
of $f$ on the half disk.

\par\medskip\noindent\textbf{Restriction and the two components.}
For any sequence on this disk or its unit boundary the bounded
frame $g$ preserves the standard grid interval in macroscopic
order, by singular value decomposition and the endpoint
dilation estimates of \Cref{h:restriction,h:flags}.
The factor $B^{-1}$ places it in the interval for exponent $C$.
Uniform localization holds by \Cref{h:action}. The given band
preserves its length difference. Thus solving the $W$ problem
on the restricted boundary gives a disk $\widetilde y$
approximating $\rho_I f$ uniformly on $|z|\le1/2$.
Indeed the center rule following \eqref{h:metricD} commutes
with this restriction in order. Apply it after the disk
automorphism taking zero to any chosen $z_k$ in the half disk.
All the required boundary bounds hold uniformly, since a
violating sequence would contradict the interval assertion.
Equality in order gives vanishing macroscopic distance and
$\rho_I$ is nonexpansive. The caps themselves persist under
interpolation by the two control tests with constant anchors.

For clarity write $[x]=\rho_I(B^{-1}\cdot x)$, $p$ and $q$ for
the first- and second-index flag constructions of \Cref{h:flags},
and $I_d,K_d$ for the active and ordinary cuts of the standard
$d$-dimensional interval as in \Cref{h:active}. The fixed representatives needed are
\[
 U_0=[W_{N_0,-N_0}^{\otimes d}\wedge I_d],\qquad
 D_0=[(p(BG)\wedge K_d)\vee(q(\overline{BG})\wedge K_d)] .
\]
Take the low output of $\rho_I f(z)$ against $U_0$, denoted $P_+$,
the high output of $P_+$ and its wire conjugate $P_-$, then the
high output against $D_0$. This is our representative $L_{I,k}$.
In order the first output is $[p(\widehat F)\wedge I_d]$.
Indeed $W_{i,-i}=W_{i,-N_0}\vee W_{-N_0,-i}$ and the latter
component meets the first-index interval at its bottom. Modularity
removes it on meeting the upper endpoint of that interval.
The frame $g$ is a bounded adapted frame. The meet of $P_+,P_-$
and the meet of their join with $D_0$ are both the common bottom,
by \Cref{h:extract}. The three output lengths are therefore constant
in order, determined by the ranks and the two flag types.

For each low output interpolate on the boundary of the half disk
after the comparison. At any interior point, the resulting center
lies below the meet of the two input centers by the arrow rule,
using again a disk automorphism. Its length agrees with that meet
by harmonicity and the constant limiting boundary length. This
forces equality in order by strictness. The same argument with
arrows reversed applies to high outputs. At the boundary use
nonexpansion. All approximations are uniform by the test on arbitrary
point sequences, since a distance $o(\sqrt r)$ changes any relevant
reading by $o(r)$ by the $O(\sqrt r)$ speed of its ray. Wire
conjugation preserves interpolation and the metric. Iterating
with $\widetilde y$ and the two constants gives the asserted disk
after restricting to $s=e^{-S_k/2}z$, $|s|\le e^{-4S_k/5}$.
For the inner circle the displacement of $f$ is at most
$\exp((C_{\rm orb}-C_{\rm disk})k+S_k/2)=o(1)$.
The bounded number of comparisons and the restriction increase
this by at most a constant factor. This proves the second assertion
as well. Fixed products are treated with disjoint slots.
\end{proof}

\subsection{Logarithmic transport without a separation hypothesis}

For a finite set of nonzero punctures $\Sigma$ write
$\Sigma'=\Sigma\cup\{0,\infty\}$. In the following lemma the
constant $q_0\ge1$ bounds counts and sums of absolute residues
by $C k^{q_0}$ and $E\ge2q_0+1$. The exponent can be fixed before
the level offsets of \Cref{f:bands}.

\begin{lemma}\label{w:damping}
For $m=\exp(\vartheta a_m Y)$ with $a_m$ an integral row, write
$L_m=a_mY$, $Z_m=a_m Z$, and let $\operatorname{Tay}_{<R}$ denote
Taylor expansion in $Z$ around $Y$ with total order $<R$. Then
\[
 d_Y\operatorname{Tay}_{<R}
        (c\vartheta^{-R}\operatorname{Li}_R(m))
   =-\frac{c}{\vartheta(R-1)!}(Z_m-L_m)^{R-1}\,d\log(1-m).
\]
Use the spherical metric $|dz|/(1+|z|^2)$ and chordal distance
$\delta(z,v)$. For $s_v=-\log\delta(z,v)$ put
\[
 f_H(s)=\left(1+(s-k^3)_+/H\right)^{-1},\quad
 f=f_{k^{50}}(|\log|z||),\qquad
 f'=f_{k^{q_0+50}}(\max_{v\in\Sigma'}s_v).
\]
Here $f'$ is a second function. If
$\omega=\sum_{v\in\Sigma} c_v\,d\log(z-v)$, then
\begin{align*}
 \int\big(&|d\log f|^2+k^{-400} f^2|d\log z|^2+
 |d\log f'|^2
  +k^{-400-2E} f^2(f')^2|\omega|^2\big)\,dA
       \ll k^{-50}.
\end{align*}
The constant is independent of the minimum distance between
punctures. On the doubled disks of radius $2e^{-k^4}$ about
points $a$ with $|\log|a||\le k^2$ and
$\min_{v\in\Sigma'}\delta(a,v)\ge e^{-k^2}$, both functions
are one.
\end{lemma}
\begin{proof}
Differentiate the Taylor sum at fixed $Z$. Differentiation of
the coefficient cancels differentiation of the next power, leaving
only the derivative of the last coefficient. Use
$\operatorname{Li}_1(m)=-\log(1-m)$ to obtain the formula.
For the integrals one has
\[
 \int_0^\infty |(\log f_H)'|^2=H^{-1},\qquad
 \int_0^\infty f_H^2=k^3+H .
\]
In polar log coordinates the two terms involving $f$ alone are
therefore $O(k^{-50}+k^{-400}(k^3+k^{50}))$.
A spherical rotation taking $v$ to zero gives
$\delta(z,v)^{-2}dA=|ds_v|\,d\theta$ and
$|ds_v|_{\rm sph}^2dA\le|ds_v|\,d\theta$.
Partition according to a maximizing puncture. The third integral
is at most $2\pi|\Sigma'|/k^{q_0+50}$. The spherical norm of
$d\log(z-v)$ is bounded by
$\delta(z,v)^{-1}+\delta(z,\infty)^{-1}$, by
$\sqrt{1+|z|^2}\le \sqrt{1+|v|^2}+|z-v|$.
The last integral is thus
$O(k^{-400-2E+3q_0}(k^3+k^{q_0+50}))$.
On the stated disks every relevant depth is below $k^3$ for
large $k$ by the triangle inequality.
\end{proof}

\begin{proposition}[Translation of the polynomial factor]\label{w:passive}
Let $V$ have real inverse norm frame $D_V$ and flags $F,G$, with
the indices of $F$ in the grid and those of $G$ in
$[-N_0,N_0-d]$. For the monomials $S^\alpha$ of degree at most $d$
let the inverse norm weights satisfy
$D_W(\alpha)/D_W(\alpha-e_j)\ll k^{-200}$ when $\alpha_j>0$.
Require $D_V,D_W$ and their inverses to be polynomially bounded.
For the version with both flags shifted, both sets of shifted
indices must lie in the grid.
The Kummer translation $P(S)\mapsto P(S-L)$,
$L=\log z/\vartheta$, one variable at a time, is realized at
safe endpoints on the determinations $|L_j|\le k^2$ by an
equivariant field of fixed-scale energy
$O(k^{-50})$ with flags
\[
 F^i\otimes\C[S]_{\le d},\qquad
 \bigoplus_\alpha G^{i-|\alpha|}(S-L)^\alpha .
\]
The same estimate holds with both flags given by the latter formula.
\end{proposition}

\begin{proof}
For a unitary adapted frame $B_1$ in norm coordinates use
\[
 g_{B_1}=(D_V B_1)\otimes
 \big(T_L D_W\diag(f^{|\alpha|})\big),\qquad
 T_L P(S)=P(S-L).
\]
All monodromy is the same integral $1\otimes T_{e_j}$.
The logarithmic derivative has diagonal
$|\alpha|\,d\log f$ and the entry from $\alpha$ to
$\alpha-e_j$ is
\[
 -\alpha_j\frac{D_W(\alpha)}{D_W(\alpha-e_j)}
                       f\frac{dz_j}{\vartheta z_j}.
\]
Use $W_{i,-N_0}$ in an adapted frame of $F$ with the same
index $i$ in each coefficient, and separately in a frame of $G$
with index $i+|\alpha|$. In both cases take the high comparison
with the wire conjugate. Denote these fields by $X_F,X_G$.
Also transport the bottom and top products
$W_{-N_0,-N_0}^{\otimes d'}$ and $W_{N_0,N_0}^{\otimes d'}$
in the same frame ($d'$ is the total rank) and combine with
their conjugates using low and high comparison, respectively.
Call the latter fields $A,B_0$. They are independent of $B_1$
by unitary invariance.

For a degree-lowering entry the first construction has equal
node indices, and the second has adjacent indices. In the latter
case the two real tangent directions give the density $X$ of
\Cref{h:grid} or its dual $Y$, both $O(1)$, by holomorphicity
of the off-diagonal differential times a real factor. For equal
indices and the real diagonal entries use the bounded shear and
dilation speeds in \Cref{h:compare}. The same computation applies
to both endpoint fields. A positive semidefinite quadratic form
on a sum of finitely many terms is at most their number times the
sum of its values. By \Cref{w:damping} all four energies are
$O(k^{-50})$. The same argument permits additional entries
$O(k^{-200-E})ff'\omega$ lowering the level by one and diagonal
terms in $d\log f'$ with bounded coefficients. At cusps the
damped logarithmic terms are $O_k(1/y)$ in cylindrical height $y$,
so these fields satisfy the growth bounds of \Cref{h:energy}.

For $t_{\rm cut}=e^{-k^{\beta_k}}$ form
\begin{equation}\label{w:fourfields}
 (X_F\wedge(A\vee t_{\rm cut} B_0))
   \vee (X_G\wedge(B_0\wedge t_{\rm cut}^{-1} A)).
\end{equation}
Here each meet and join is performed by the corresponding
comparator. All inputs have the same real integral monodromy.
Scalar dilation is a constant isometry and commutes with the
monodromy. Thus the energy is bounded by
$J(X_F)+J(X_G)+2J(A)+2J(B_0)$.
At a safe endpoint damping is one. The frame $g=g_1$ for
$B_1=I$ has
\[
 g^{-1}\bar g=I\otimes D_W^{-1} T_{\bar L-L}D_W .
\]
Its strictly triangular entries at degree drop $h$ are
$O(k^{-198h})$ because $|\bar L-L|\ll k^2$, independently
of the sheet. The inverse has the same bound. Hence the endpoint
products and their conjugates agree in order, by the bounded
dilation and unitary rules. To identify the prescribed norm use
the determinations in \Cref{f:exactarc}. The bound on $L_j$
gives $D_W^{-1}T_LD_W=I+O(k^{-198})$, with the same estimate
for the inverse. Thus the adapted frames are moderate in norm
coordinates as required by \Cref{h:frames}. Other determinations
act by integral monodromy. The two cut factors in
\eqref{w:fourfields} are precisely the complementary projections
in this moving interval by \Cref{h:flags}. They give the displayed
flags, since translation acts invertibly on the whole coefficient
factor of $F$. When both flags have the second description use just
$X_G$. If there are no polynomial variables no such transport
is necessary.
\end{proof}

\section{From small energy to distances of arithmetic matrices}\label{w:propsec}

The analytic transport estimate controls a first moment, the gain in
log volume on adjoining an image. Distances use second moments.
For the short scalar transitions the cap symmetries recover the
required tails. On the long bridges we use a comparison of differences
of squared distances, which requires tails only for explicit
points. All realizations in this section can be requested as
parts of one finite diagram at fixed $k$.

\subsection{Finite representatives and quadratic tails}

We apply \Cref{h:bottom} to states with caps
$[J_{\rm sh},J_{\rm sh}+T]\subset[0,U_*]$, on fixed bands of
bounded rank and log size $O(r)$. In the finite-bottom register
the literal anchor at $t$ is $R_X(0,kt)$, tensored with a common
reference. A recentered point can share this reference without
being its tensor product with another state. In the next statement
and its applications we use actual center-zero representatives and
keep this distinction.

\begin{lemma}\label{w:reset}
At fixed $k$ take a finite diagram as in \Cref{h:recovery}, including
any finite list of the recentered endpoints above, at bounded
macroscopic distance from the cold anchor. One may include tests
moving their auxiliary positions to disjoint copies with arbitrarily
small displacement. At all sufficiently high dyadic levels choose
representatives satisfying these tests and the given distance and
hole-energy tolerances. Write $C,L$ for the realized anchors at
$0,J_{\rm sh}+T$. For each specified endpoint $X$, one may
simultaneously ensure
\begin{equation}\label{w:recoveredtail}
 I_H(X,C)\le 72 I_{H/18}(C,L)+O(k^{-1}),\qquad
 I_H(A,B)=\int_H^\infty(F_{AB}+F_{BA})(s)\,ds ,
\end{equation}
uniformly for $H\ge0$ and $k$ large. The $F$ here are as in
\eqref{w:calls}. In particular the left hand tails vanish uniformly
in the scale limit as $H\to\infty$.
\end{lemma}
\begin{proof}
For a swap of an old register add a fresh copy at the top of
the recentering interval. At flow time $s\ge U_*$ its explicit
point is the old reference $X(U_*-s)$ and the top finite-bottom
template. Swapping the old slots with the finite-bottom registers
held fixed has zero displacement in the recentered limit by
\Cref{h:bottom}. Test it before choosing the finite flow time,
then carry the swap as a coordinate permutation through replication
and the finite lower-temperature choice of \Cref{h:recovery}.
The extra common finite-bottom template cancels. For the additional
spectator registers the stabilized point is fixed under permutation
of slots of the same type and birth level. Approximating to
$\delta$ gives displacement at most $2\delta$ under any such
swap, so the fresh slots can be assigned after choosing finite
support. Now only finitely many tests remain at the common bottom.
Polynomial-dimensional origins are treated by the same disjoint
amplification rule. The total tolerance can be split among the
finitely many permutations. In particular these swaps do not move
the active labels.

For an $l$-step chain,
\begin{equation}\label{w:tailchain}
 I_H(A_0,A_l)\le l\sum_{j=1}^l I_{H/l}(A_{j-1},A_j).
\end{equation}
This follows by integrating the increment inequality in
\Cref{w:tail}. Each $I_H$ is convex along geodesics in one
argument. To see this for bounded points use hole interpolation
on $e^{-1}\le |z|\le1$ with constant data at each end. Comparison
with those constants forces the fraction $1+\log|z|$ of the
geodesic. Compare each increment against a constant by
\cite[Proposition~C.4]{Adelic}, then integrate. Approximation
extends the inequality by second-moment continuity.

Set $m=\lceil k\rceil$ and take $Y=X\otimes C^{\otimes m}$.
In $Y'_i$ replace the $i$th extra $C$ by $L$. On the active label
of the first and this extra slot put
\[
 A_i(x,y)=(x,y+x),\quad B_i(x,y)=(x-y,y),\quad
 P_i=B_i A_i B_i,\qquad P_i(x,y)=(-y,x).
\]
The caps give zero ideal displacement of $A_i$ on $Y$ and $B_i$
on $Y'_i$. The ideal $P_iY$ moves $X$ to the $i$th position since
the negative sign fixes $C$ and the spectator swap is free in the
limit. The successive geodesic mean $Z_m$ with fractions $1/i$
of $P_iY$ has distance $d_{\rm mac}(X,C)/\sqrt m$ from the full
$C$ product, by the centered product formula. Include the two shear
tests and the mean-distance test in the common diagram to error
$1/k$. Here $m$ may grow with $k$ because these are geometric
distance tests at fixed scale, with no growth in the arithmetic
row format.

In the actual realization $I_0=d_{\rm mac}^2/4$.
Apply \eqref{w:tailchain} along $Y,Y'_i,B_iY'_i,B_iY$ and then
along $Y,B_iY,B_iA_iY,P_iY$. Using preservation of relative laws
by simultaneous row action gives
\[
 I_H(Y,B_iY)\le6I_{H/3}(C,L)+O(k^{-2}),\quad
 I_H(Y,P_iY)\le36I_{H/9}(C,L)+O(k^{-2}).
\]
Convexity bounds $I_{H/2}(Y,Z_m)$ by the mean of the corresponding
terms. Using the two-step chain through $Z_m$ and canceling
the repeated $C$ proves \eqref{w:recoveredtail}.
The anchor tails are uniform by \Cref{h:clamp}, canceling their
common factor. This proves the final assertion.
\end{proof}

\subsection{Transport between two disks}

We use the total leakage
$\mathscr L(V;A,D)=V_{\rm tot}(D\vee VA)-V_{\rm tot}(D)$,
where the join may use a nonsurjective added image. In this
paragraph $V_{\rm tot}$ denotes total volume. By
\cite[Lemma~C.28, the following scalar mode bound, and
Theorem~C.29]{Adelic}, leakage is additive on direct sums and
subadditive under sums and composition. A scalar matrix on copies
of one datum costs at most $\lambda\log^+\|V\|$ per output
dimension. For an equivariant meromorphic transfer from the
$D$ negative modes at $a$ to the first $D'$ Taylor modes at $b$,
the cost per register dimension and input mode is at most
\begin{equation}\label{w:leak}
                 J_{\rm holes}^{\rm raw}/(2\pi\lambda D)
\end{equation}
in the block limit. Here one works on a fixed finite cover at fixed
$k,n$ with the induced data at every lift and energy divided by
the covering degree. Its flat unitary representation and register
dimension may vary with $B$. The poles off $a$ must be bounded
by a fixed divisor away from slightly larger disks,
$\lambda D,\lambda D'$ must stay in a compact subinterval of
$(0,\infty)$ and the scaled positive log norm must be bounded.
The fixed frame-copy index is part of the register. The mode
and sheet indices are excluded from its dimension. Polynomial
mode repetitions are identified with a common origin by
\cite[\S C2]{Adelic}, with $o_B(1)$ cost per dimension. The
identification is made before applying a matrix mixing the modes
and register, by gap contraction and continuity of leakage.
Likewise the statements extend to amplified completions by
approximating the boundary data in a common finite supply.

Here are the hole-energy bounds used in \eqref{w:leak}.
Take the lifted endpoint values on each of the closed disks
of radius $\rho$ around two separated endpoints, using their
chosen markings. We need two different bounds.
\begin{enumerate}
\item On a bridge or shuttle take $\rho=e^{-C' k}$ with
$C'>C_{\rm orb}+C_{\rm pt}+2$. The moving bridge starts at
$|w_{\rm pt}|=e^{-C_{\rm pt}k}$. The other punctures are
polynomially separated from zero and one on the fixed good
charts. By \eqref{w:hodgeenergy} and disk comparison the field
has Euclidean Lipschitz constant at most
$e^{(C_{\rm orb}+C_{\rm pt}+1)k}$ on the doubled disks.
On a shuttle vary one factor and freeze the others, obtaining one
pure variation of the same bounded total rank. Thus at all these
steps
\begin{equation}\label{w:seedcost}
 J_{\rm holes}^{\rm raw}\le\epsilon'_k k r,\qquad
                         \epsilon'_k=o_{\mathcal U}(1).
\end{equation}
\item For \Cref{w:passive} and the damped logarithmic fields
of \Cref{f:gatebounds}, take $\rho=e^{-k^4}$ at the safe
endpoints of \Cref{w:damping}. The Euclidean Lipschitz constant
there is at most $e^{O(k^2)}$, by the connection and orbit bounds.
The resulting estimate is
\begin{equation}\label{w:scalarcost}
 J_{\rm holes}^{\rm raw}\ll k^{-20}R_*^2.
\end{equation}
\end{enumerate}
Indeed make the field constant on each disk, interpolating to
the center value linearly in radius on the annulus between $\rho$
and $2\rho$. The new Lipschitz bound is at most three times the
old one, so the cost is $O(\rho^2\operatorname{Lip}^2)$ in the
same distance units by $0\le J\le2\mathcal E$ on pieces.
Restrict to the band, and on the finite trivializing cover cut
off the cusps using the fraction $\log(y/y_0)$ on
$y_0\le y\le e y_0$ in the upper half-plane. At fixed $k$ the
extra cost is $O_k((1+\log y_0)^2/y_0)$ by the cusp area and
the bounded hyperbolic speeds. Thus one obtains a field on the
compactified cover. The energy of the fixed holes is at most
its energy by \cite[\S C7, fixed disks]{Adelic}. Division by
the covering degree removes the number of lifts. Translation and
recentering preserve the bounds by \Cref{h:energy,h:bottom}.
In particular \eqref{w:seedcost} follows from $o(r/k)$ in
fixed-scale units by multiplying by $k^2/2$. All estimates are
uniform along the moving points of the specified compact charts.
A further common cover does not change normalized hole energy,
by pulling back the interpolation.

\begin{proposition}[A scalar transition on the common diagram]\label{w:transition}
Use safe endpoints as in \Cref{w:damping}, including a safe
intermediate point if $|a-b|<10\rho$, $\rho=e^{-k^4}$. At every
one of these points take data as in \Cref{w:reset}, recentered
from the same cap $[J_{\rm sh},J_{\rm sh}+T]\subset[0,U_*]$,
at uniformly bounded macroscopic distance from the common cold
anchor. Include their lifts by the label monodromy in the same
diagram and assume \eqref{w:scalarcost} for each separated pair
used below. On the finite cover suppose the equivariant meromorphic
frame $F$ and its inverse have poles bounded by a fixed divisor
off the doubled disks and log norms bounded on those disks,
independently of $n,B$ at fixed $k$.

For the actual scalar transition $T_{ab}$ of \eqref{w:scalarframes}
with $\lambda D_*/R_*\asymp k^{-9}$, one can choose representatives
$X_a,X_b$, including a mode origin, at every sufficiently high
dyadic level so that
\begin{gather*}
 \frac{\lambda}{R_*}\log^+\|T_{ab}^{\pm1}\|\ll k^{-5}+o_B(1),
 \qquad d_{\rm mac}(T_{ab}X_a,X_b)=o_{\mathcal U}(1),\\
 F_{X_b,T_{ab}X_a}(0)+F_{T_{ab}X_a,X_b}(0)\ll k^{-5}.
\end{gather*}
The conclusion holds jointly for any prescribed finite diagram
with the indicated bounds.
\end{proposition}

\begin{proof}
If $|a-b|<10\rho$, take a safe intermediate point $c$ on the circle
of radius two separated by at least $10\rho$ from both. Among
$|\Sigma'|+3$ equally spaced candidates each excluded chordal ball
and each excluded endpoint disk eliminates at most one, since
$|\Sigma'|$ is polynomial. Keep the prescribed endpoint germs at
$a,b$. For both steps use one lift of $c$ on the same connected
cover with a single frame and a single representative. In the
applications the same capped field supplies this value, and the
hole estimate just proved applies there as well. The point $c$
is used only in the geometric comparison. It may lie outside
the disk $|m|<1$ used for the endpoint series in \eqref{f:spectral}.
We use the meromorphic frame at its chosen lift, with no series
normalization there. On the common polynomial space the jet maps
defined below give
\[
 T_{cb}T_{ac}
 =\mathcal J_b\mathcal J_c^{-1}\mathcal J_c\mathcal J_a^{-1}
 =T_{ab}.
\]
We first prove the bounds for a separated pair.

Put $D=D_*$, and let $\mathcal J_a$ take polynomials $P$ of
degree $<D$ to the jet of $FP$ in $(z-a)/a$. For input
$V=\sum_{j<D}V_j((z-a)/a)^j$ take $P=\mathcal J_a^{-1}V$.
On the cover use the section
\[
                      (z-a)^{-D}F(z)P(z).
\]
Its only additional poles are from $F$ since the polynomial
quotient has no pole at infinity. In the source coordinate
$\xi_a=(z-a)/\rho$, its negative modes are
$\rho^{j-D}a^{-j}V_j$ in increasing exponent order. Read the
first $D$ Taylor terms at $b$ in $\xi_b=(z-b)/\rho$,
multiply by $((b-a)+\rho\xi_b)^D$ truncated to those terms,
and rescale coefficient $j$ by $(b/\rho)^j$. This gives exactly
$T_{ab}=\mathcal J_b\mathcal J_a^{-1}$.
Both scalar changes and their inverses have log norms $O(k^4D)$
by $10\rho\le|b-a|\le2e^{k^2}$ and
$|\binom{\pm D}j|\le4^D$. Directly in relative coordinates,
the endpoint Taylor matrices and inverses have log norm at most
$O(k^4D)+O_k(1)$ by Cauchy's estimate on the doubled disks,
and the center change has the same bound by its binomial formula.
This proves the asserted norm bound and also the scaled log norm
bound for the middle transfer by composition with the inverse
scalar changes.

Take actual representatives by \Cref{w:reset}, including the
shear and mean tests for each endpoint and intermediate value,
all lifts and raw energy errors $\le k^{-30}R_*^2$. Apply \eqref{w:leak}
in both directions, using $T_{ba}=T_{ab}^{-1}$ and invariance
of the two gaps under a common row action. The costs per dimension
in units of $R_*$ are
\[
 O\left(\frac{k^{-20}R_*^2}{\lambda D R_*}
                      +\frac{k^4\lambda D}{R_*}\right)=O(k^{-5}).
\]
The two leaks bound the integral in \eqref{w:calls} over $[0,H]$
by $O(Hk^{-5})$. For the remaining integral let $C,L$ be the
anchors of \Cref{w:reset} with the same mode origin. In $C$ the
active register is cold and the spectator factor is unchanged
by the matrix. The singular value bound gives
$d_{\rm mac}(T_{ab}C,C)=O(k^{-5})$. By \eqref{w:tailchain}
and invariance under simultaneous row action,
\begin{align*}
 I_H(T_{ab}X_a,X_b)
 &\le 3\bigl(I_{H/3}(X_a,C)+I_{H/3}(T_{ab}C,C)
                              +I_{H/3}(C,X_b)\bigr)\\
 &\ll I_{H/54}(C,L)+k^{-1}+k^{-10},
\end{align*}
where the outer terms use the two directions of
\eqref{w:recoveredtail}. Taking the scale limit at each fixed $H$
and then letting $H$ tend to infinity proves the distance bound.
For two steps add the directed gaps at zero by the triangle
inequality through $T_{cb}X_c$, using invariance under $T_{cb}$
on the first step. The distances combine in the same way and the
norm bound follows by multiplication. If one also normalizes the determinant
to modulus one, the change is a scalar shift of macroscopic size
$o_{\mathcal U}(1)$ by \Cref{w:scalarbound}.
\end{proof}

\begin{corollary}[Zero input]\label{w:zero}
Fix $M_{\rm rec},t'>0$. If the monodromy on labels permutes
output labels and, conditionally on the output, permutes input
labels, then $T_{ab}$ has macroscopic displacement
$o_{\mathcal U}(1)$ on
\[
 R'=R_{\rm out}(0,k(M_{\rm rec}+t'))\otimes
 R_{\rm in}(0,kM_{\rm rec})\otimes O_{\rm aux}\otimes O_{D_*}.
\]
All auxiliary labels are unchanged by the monodromy.
\end{corollary}
\begin{proof}
The output controls the input by \Cref{h:templates}. A wire
shear $o\gets o+Bi$ gives
$i^\vee\gets i^\vee-B^{\mathsf T}o^\vee$ on labels, the required
direction. All lifts therefore have the same data, of zero hole
energy. The preceding two leak estimates apply. For the tails use
\eqref{w:tailchain} along $T_{ab}R',T_{ab}O,O,R'$.
The outer terms reduce to the tails of $R'$ against the origin,
uniform by \Cref{h:clamp}. The middle relative law in units of
$R_*$ has support of size $O(k^{-5})$. Integrating as before gives
the assertion without assuming a displacement estimate for $R'$.
\end{proof}

\subsection{The diagonal estimate on the checkpoint register}

The ordinary baseline is an origin on every coordinate. A reading
heats a balanced quotient of its labels. To use both signs in
\eqref{w:conjugate} we need an estimate valid separately on both
halves of the doubled modes.

\begin{lemma}[Entropy in the tangent cone]\label{w:tangent}
At fixed $k,n$, let $S,S'$ be balanced readings of a uniform
$\ell$-power alphabet, each with an $\ell$-power alphabet of
values. Repeat them on the same $nB$ independent positions. Heat
the read coordinates to $R(0,kT)$ and leave their complements at
the origin $Q$. Denote the resulting points by $a_S,a_{S'}$.
In $d_{\rm sig}$ units one has
\[
 d(\log_Q a_S,\log_Q a_{S'})^2
       \ge (H(S\mid S')+H(S'\mid S))/r.
\]
Here the left side uses the metric tangent cone, equivalently the
limit of the squared distances at a common fraction $t$ divided by
$t^2$ as $t\downarrow0$.
\end{lemma}

\begin{proof}
We verify the alphabet change in \cite[Lemma~H.4]{Adelic}.
At a common fraction $t$ the squared length for an equal-fiber
reading with $M$ values on words of length $l=nB$ is
$t^2\lim_B(\log M)/(lr)$. Nested readings use the same
complementary coordinates and independent readings have orthogonal
squared lengths by \Cref{h:templates}. A change of complement
is controlled by the read coordinates. Two balanced readings
differing on a vanishing fraction of words agree in the cloud
limit. Indeed, keep their common part fixed and match the remaining
fibers, giving a permutation whose difference from the identity
has negligible rank fraction. Apply the row action rule in
\cite[\S B3]{Adelic}.

For $0<R_1<H(S\mid S')$ take
$M=\ell^{\lfloor l R_1/\log\ell\rfloor}$ and assign each possible
word of $S$ independently to a uniform bin. Conditional on the $S'$
word, retain only atoms of conditional probability
$\le e^{-l(H(S\mid S')-\delta)}$, where
$0<\delta<H(S\mid S')-R_1$. The discarded mass tends to zero
on average by the law of large numbers for the conditional
information. If the retained masses are $p_i$, the expected total
absolute deviations of the bin masses from their means are at
most $\sqrt{M\sum p_i^2}$ by variance and Cauchy--Schwarz.
Hence some deterministic assignment is asymptotically uniform and
independent of $S'$ in total variation. Move the surplus words of
$S$ into deficient bins, giving an exactly balanced coarsening
$C$ of $S$. Next rebalance within each fiber of $S'$ on the
original input alphabet. This changes only a vanishing fraction
of inputs and gives exact independence there. Both operations
are possible because $M$ divides both the number of $S$ words
and the size of a fiber of the $S'$ word, by the entropy inequalities
and the common prime base. For zero rate use one bin.

Construct $C'$ in reverse at rate $R_2$. The rebalanced version
of $C$ is independent also of $C'$ as the latter is a coarsening
of $S'$. Thus all needed pairwise distances satisfy the nested
or independent formulas in the limit. With $A,A',B,B'$ the
readings of $S,S',C,C'$ at fraction $t$, respectively,
\[
 d(A,B')^2+d(A',B)^2-d(A,B)^2-d(A',B')^2=2d(B,B')^2 .
\]
The left hand side is bounded by $d(A,A')^2+d(B,B')^2$ by
the quadrilateral inequality, obtained by applying midpoint
convexity twice. This proves the desired bound at each $t>0$
with $R_1+R_2$ in the numerator. Take the tangent limit and
then increase the rates to their bounds.
\end{proof}

We shall use the following elementary form of the calibration
argument of \cite[Lemma~H.6]{Adelic}. If $U$ is an isometric row
action preserving volume, $d(Uo,o)=o(1)$, $P$ is at bounded
distance from $o$, $E$ is an explicit point at bounded distance
from $o$, $v=UE$, and
\[
 F_{P,UP}(0)=o(1),\qquad
 \lim_{H\to\infty}\limsup I_H(o,v)=0 ,
\]
then
\begin{equation}\label{w:calibration}
                     d(P,v)^2=d(P,E)^2+o(1).
\end{equation}
It suffices to replace $P$ by $UP$ in
$d(P,v)^2-d(P,o)^2$. Both directed gaps between $P,UP$
vanish by equality of volumes, which justifies this replacement
on each bounded interval of \eqref{w:calls}. For $Z=P,UP$ and
$0<\gamma<1/2$ use
\[
 F_{Z,v}(s)\le F_{Z,o}((1-\gamma)s)+F_{o,v}(\gamma s)
\]
and the versions with the directions and endpoints exchanged.
On $[H,\infty)$ the integrated difference between an increment
and its rescaling by $1-\gamma$ is at most $\gamma/(1-\gamma)$
times its integral over the positive axis, which is bounded.
The other terms cost at most a constant times
$\gamma^{-1} I_{\gamma H}(o,v)$. Let $H$ tend to infinity and
then $\gamma$ to zero. This proves \eqref{w:calibration} without
a tail assumption on $P$.

\subsection{Transport of a seed and its two anchor distances}

On a fixed common band straddling zero let $\nu_-,\nu_+$ be the
numbers of low and high digits per real coordinate. For the seed
of complex rank $d_0$ put
\[
 L_-=2d_0\nu_-\log\ell/r,\qquad L_+=2d_0\nu_+\log\ell/r.
\]
We recenter the cap $[l_c,l_c+T]$ first at $[0,T]$ and subsequently
at $[J_{\rm sh},J_{\rm sh}+T]$ with $J_{\rm sh}>0$ fixed.
Let $x$ be the external template at the first position, cold on
the low digits and hot on the high digits. In both comparisons
use the \emph{same} field of \eqref{w:hodgeenergy}. We record
the leakage calculation for both uses.

For each positive dyadic seed amplitude $\eta\le1$ in
\Cref{a:tests}, prescribe the mode order
\begin{equation}\label{w:modewidth}
 D_s=\max\bigl(1,2^{\lceil\log_2(\eta\sqrt r/\lambda)\rceil}\bigr),
 \qquad \eta\sqrt r\le\lambda D_s<2\eta\sqrt r
 \quad\text{for large }B.
\end{equation}
At fixed $k$ the finite list therefore leaves $\lambda D_s$ in a
compact subinterval of $(0,\infty)$ independently of $n$.
Use a retained amplitude $\eta=\eta_k$ tending to zero sufficiently
slowly that $\epsilon'_k/\eta_k\to0$ along $\mathcal U$ in
\eqref{w:seedcost}. The chart margin denoted by $\eta_k$ in
\Cref{a:law} was fixed separately. Include all lifted endpoint tuples and the
stationary external positions in the finite diagram, with raw
energy tolerances $\eta_k r$ and raw distance tolerances at most
$R_*/k$. For the long matrix \eqref{w:jetbridge} the Cauchy
bound at both endpoints, with $|1-w_{\rm pt}|\asymp1$, gives
\begin{equation}\label{w:longnorm}
 \log^+\|M^{\pm1}\|\le C k D_s+O_k(1),\qquad
 \lambda\log^+\|U^{\pm1}\|/R_*\ll\eta_k+o_B(1).
\end{equation}
The fixed-$k$ norms on endpoint circles are bounded for all lifts
and representations by the group-algebra estimate. In the second
bound use \eqref{w:conjugate}. Its middle matrix and inverse
are bounded for large $B$ at fixed $k$ by the short-step
approximation to permutations. The two remaining factors cost
$O(k\lambda D_s/R_*)+o_B(1)=O(\eta_k)+o_B(1)$ together.
For the corresponding transfer of a principal part, use
$(x-a)^{-D_s}F(x)P((x-w_{\rm pt})/(1-w_{\rm pt}))$
with $a$ the source and $P$ determined by its jet. In the
coordinate $(x-a)/\rho$ the negative modes are
$\rho^{j-D_s}(1-w_{\rm pt})^{-j}V_j$ for $0\le j<D_s$.
At the target $b$ multiply by $((b-a)+\rho\xi_b)^{D_s}$
and rescale by $((1-w_{\rm pt})/\rho)^j$.
This gives $M$ or $M^{-1}$, with both scalar conversion costs
$O(k D_s)$ in log norm. For a short step use $C_1D_s$ Taylor
terms and include the final translation and truncation back to
the source polynomial basis, with the same cost by the binomial
bound. Thus \eqref{w:leak} gives, per dimension in units of
$R_*$, a leakage of at most
\begin{equation}\label{w:jetleak}
 O\left(\frac{\epsilon'_k k r+\eta_k r}{\lambda D_sR_*}
                  +\frac{k\lambda D_s}{R_*}\right)
        =O(\epsilon'_k/\eta_k+1/k+\eta_k).
\end{equation}
This verifies the hypotheses of the meromorphic estimate on the
actual finite representation of each curve. A shear between two
mode copies costs at most the leakage of the off-diagonal term
by allowing an independent summand and projecting. In
\eqref{w:conjugate} the last matrix is a signed interchange of
identical copies. Consequently the same vanishing bound, plus the
sum of the displacements at the prescribed permutation steps,
holds for the whole loop, by subadditivity. Its determinant is one,
so both gaps at the initial point agree. This is the argument of
\cite[Lemma~H.9 and \S H4d, determinant-one operator]{Adelic}
with the two different cutoff orders made explicit.

\begin{proposition}\label{w:profile}
After translation by $-l_c$, the squared $d_{\rm sig}$ distances
of the finite-band seed at the checkpoint and at $w_{\rm pt}$
to the cold and hot anchors are $L_++o_{\mathcal U}(1)$ and
$L_-+o_{\mathcal U}(1)$, respectively.
\end{proposition}
\begin{proof}
By \Cref{h:grid,h:marker,h:bottom}, $W_{00}^{\otimes d_0}$
on the external positions, restricted and recentered, is within
$o_{\mathcal U}(1)$ of $x$. Indeed the fixed real marker has
bounded fixed-scale distance from a step. The cost per fixed
number of cyclic coordinates of replacing recentered subtraction
by separate digit subtraction is also bounded in those units.
At the checkpoint the original vector and covector shears in
\Cref{w:bridges} preserve the product with that external system
up to $o_{\mathcal U}(1)$ in $d_{\rm sig}$. In an adapted orthonormal
frame they act only on the $(0,0)$ block and the external copies
of the same node. Bounded equal-node shear displacements are
$O(1)$ in fixed-scale units. In the original markings these are
integral changes and commute with restriction. Recentering
intertwines their action on the finite-bottom coordinates.

Write $y_c$ for the recentered checkpoint value and
$P=y_c\otimes x$. For a baseline $b$, all cold or all hot,
write $o=b_m\otimes b_e$, $E=b_m\otimes x$ with main and
external copies of the baseline. Put $a=d(E,o)$ and $D=d(P,E)$
in signal units. Use the checkpoint matrix $U_c$ (with the
fixed copy order understood) in the vector direction for the
cold test and the covector direction for the hot test.
For each $j$ the original shear of sign $\pm$ is conjugated
using the same forward and reverse path approximations. Multiply
over $j$ in order for the positive sign and reverse order for the
negative sign. The two ideal permutations have inverse actions,
the integral wire shears with full rank blocks $H_{\rm cold}$
and $H_{\rm hot}$ described after \eqref{w:jetbridge}.
All stationary factors use their assigned values throughout.
The preceding estimate gives vanishing gaps for $P$ and $o$, since
the inserted shears preserve $P$ up to vanishing displacement
and preserve $o$ exactly. Moreover the actual doubled matrix and
its inverse are within $O_k(e^{-cD_s})$ of the ideal permutations
by the short-step estimate. At fixed $k,n$ this is at most
$e^{-c_k/\lambda}$ eventually for some $c_k>0$.
Thus the actions agree at the origin and on its tangent cone by
\cite[\S H3b, robustness under exponential errors]{Adelic}.
For clarity, after composing with the inverse permutation the
error sends $Q[\rho]$ below $Q[-\rho]$ for $2\rho<c_k$,
and the inverse has the same property by the Neumann series.
This fixes all such bounded points. Short initial segments to
any bounded point lie in this interval by the two-chain formula,
and clipping gives density in the tangent cone.

Compute the two diagonal estimates at the \emph{cold} origin
even for the hot test. Let $y,z$ now denote the uniform main and
external labels and $z_+$ the upper digits. In the cold test the
two readings are $z_+$ and $(z\pm H_{\rm cold}^{\mathsf T}y)_+$.
Conditionally on $z$ the second label before truncation has entropy
at least $2d_0(\nu_-+\nu_+)\log\ell-O(1)$ by Smith form.
Deleting the lower digits loses at most $2d_0\nu_-\log\ell$.
In the hot test the readings are
$(y,z_+)$ and $(y\pm H_{\rm hot}^{\mathsf T}z,z_+)$.
Given the former, the low digits of $z$ are uniform, and each
fiber of the change has size at most
$\ell^{2\ord_\ell(\det H_{\rm hot})}$, counting the two real
copies. The two conditional entropies in each test are equal
because the individual readings have the same distribution.
In either direction they are at least $a^2r-O(1)$.
Here $a^2=L_+$ or $L_-$ by the template metric. Repetition multiplies
the entropies and the rate denominator by the same factor.
By \Cref{w:tangent} and the direct sum mean formula for the two
signs,
\[
                     d(E,U_c E)^2\ge2a^2-o_{\mathcal U}(1).
\]
One may cancel the common reference before this explicit comparison.
The tangent argument only requires a positive initial segment
at fixed $k,n$.

The explicit points $o,E$ and their images have uniformly
vanishing tails by \Cref{h:clamp}. Thus the two gaps at $o$
give $d(o,U_c o)=o_{\mathcal U}(1)$. Formula \eqref{w:calibration}
gives $d(P,U_cE)^2=D^2+o_{\mathcal U}(1)$, with the fixed rescaling
to signal units. The centered product rule gives
$d(o,P)^2=D^2+a^2$. Apply the quadrilateral inequality to
$o,E,P,U_cE$ to obtain
\[
  D^2+a^2+2a^2\le 2a^2+2D^2+o_{\mathcal U}(1).
\]
Hence $D^2\ge a^2-o_{\mathcal U}(1)$. For the two baselines
the sum of the squared distances of $y_c$ is at most $L_-+L_+$
up to a vanishing error, by \eqref{h:metricD} on the two comparable
pairs with the anchors. The self tests hold since the repeated
shears commute with simultaneous frame change and the fixed-node
displacements are bounded before restriction. This proves equality
for each baseline.

Finally use the two endpoint holes of the bridge. Compare the lifted
data with a constant anchor by the symmetric hole inequality
\cite[Proposition~C.11]{Adelic} at fraction $1/2$.
Nonnegativity of the two new energies bounds the minimum scalar
Dirichlet energy of the boundary distances by twice the hole
energy. Since the anchor is monodromy invariant, the harmonic
extension is pulled back from the base sphere with the two holes,
and the degree cancels. Its energy in signal units is
$o_{\mathcal U}(1/k)$. Extend by constants inside the holes.
The coordinate $(x-w_{\rm pt})/(x-1)$ puts the endpoint values
on the circles of radii $c\rho$ and $(c\rho)^{-1}$ for a fixed
small $c>0$. Radial Cauchy--Schwarz bounds their squared difference
by $O(\log(1/\rho))o_{\mathcal U}(1/k)=o_{\mathcal U}(1)$.
Thus the profile holds also at the puncture sample.
\end{proof}

\section{One level for the moving and constant blocks}\label{w:jointsec}

We now combine the preceding results. The seed value first has to
be approximated using actual matrices and ordinary templates.
Next we must realize a subquotient in this same language. A
subquotient of the moving flags is needed on the sampling circle,
whereas a second subquotient is applied only to the final center.
The disk sits between these two operations.

\subsection{A finite-time formula for a grading}

We use macroscopic distance, and length and defect divided by
$r=\log k$, before division by $T$. Write
$L_X=\log\#X/r$ for the speed squared, and translate the original
caps to $[0,T]$. For a label sequence
$0\to K\to X\to Q\to0$ use section coordinates
$X=Q\times K$ and the quotient reading $r_Q(a)=c_a^Q c_0^K$.
Here and below juxtaposition of independent points denotes
their product. Let $x_Q,x_K$ be the grades of $x$ in
\Cref{h:grading}.

\begin{lemma}\label{w:splitting}
Suppose these groups have bounded numbers of generators and
$L_X=O(1)$. For capped objects with the prescribed joint controls
and self tests and for fixed $A\ge h\ge T$,
\begin{equation}\label{w:fixedtime}
 d_{\rm mac}\big([x,r_Q(A)]_{h/A},(x_Q+h)x_K\big)
       \le (h/A)d_{\rm mac}(x,c_0^X)+o_{\mathcal U}(1).
\end{equation}
The product on the right is capped in $[0,h+T]$ for both the
original and product group laws, using the chosen section.
\end{lemma}
\begin{proof}
We use the following consequence of the controls. Independent
labels of lower cap $b$ may translate a target of upper cap $b$
by a function of those labels. Translate a fresh $c_b$ by that
function, add the fresh coordinate to the target, undo the
translation on the fresh coordinate, and subtract it from the
target. Each operation is a cap control. Only a bounded number
of steps is needed and the functions may vary with the groups.

Write $y=(x_Q+h)x_K$, and let $\sigma:Q\to X$ be the section.
In two copies of $y$ the original self shears differ from those
in product coordinates by a kernel translation
$\sigma(a)\pm\sigma(b)-\sigma(a\pm b)$. Both quotient labels
have lower cap $h\ge T$, so this correction is allowed before
the quotient shear. For a translation controlled by a fresh
$h+T$ anchor first update the kernel, using the fresh and old
quotient labels jointly, then the quotient. The lower control
depends only on the set of labels. This proves the cap and self
tests under the two laws. The grades themselves have the
necessary controls by \Cref{h:grading}.

In the original law $x\le y\le x+h$. For the first inequality
shear from $y$ into $x$, first with the kernel inclusion and then
by the lifted quotient label, which controls the translation.
For the second shear from $x+h$ into $y$ update the kernel first
with a function of the source and target quotient, then use the
translated quotient arrow. By length additivity and the definition
of the quotient reading,
\[
 \mathcal L(y)-\mathcal L(x)=hL_Q,\qquad
                  h_y(Q)-h_x(Q)=-hL_Q
\]
in the macroscopic limit. The normalized defects are bounded
by the common enlarged caps. For $0\le t\le h$ convexity gives
$D(y-t,x)\le(h-t)L_Q$ and beyond $h$ it vanishes.
The reverse defect $D(x-t,y)$ vanishes throughout. Thus
\eqref{h:metricD} gives $d_{\rm mac}(x,y)^2\le h^2L_Q$ in the limit.

At fixed scale let $F_hx$ be the time-$h$ point of the asymptotic
ray from $x$ towards the quotient end, at speed $\sqrt{L_Q}$.
By squared-distance convexity at fraction $h/v$ towards $r_Q(v)$,
using \eqref{h:finite} and letting $v\to\infty$,
\[
 d_{\rm mac}(F_hx,y)^2\le
 d_{\rm mac}(x,y)^2+h^2L_Q+2h(h_y(Q)-h_x(Q)).
\]
The right side tends to zero by the preceding computation.
At time $A$ the two asymptotic rays are within $d_{\rm mac}(x,c_0^X)$.
Interpolating towards their respective endpoints at this time
proves \eqref{w:fixedtime}. Zero speed gives the same conclusion
with the identity flow.
\end{proof}

\paragraph{Using the two group laws after recentering.}
Use a cyclic decomposition of $Q$ with lifts of the generators
as in \Cref{w:sheets}. If there are $m_c$ generators then
$\sigma(a-b)-\sigma(a)+\sigma(b)$ is a sum of at most $m_c$
order multiples of these lifts with coefficients in $\{0,1\}$,
by reduction to the least nonnegative representatives.
Consequently the two differences $P_1=Y-_{X}X$ and
$P_2=Y-_{Q\times K}X$ on a pair of uniform labels have
conditional entropies at most $m_c\log2$ in either direction.
Here $X$ also denotes the original label variable, and $Y$ an
independent copy.

For $w=r_Q(A)$ or $w=(x_Q+T)x_K$ translate by $J_{\rm sh}$,
where $J_{\rm sh}\ge A$ and $U_*\ge J_{\rm sh}+A+T$.
Use this translated point in both versions of the construction
of \Cref{h:bottom}. It is capped in $[0,U_*]$ for both laws by
\Cref{w:splitting}, or by the same calculation on two anchors.
The paths $wP_i[0,t]$ agree at $t=0$ since the difference of
complements is a permutation controlled by the old label.
They differ at $t=U_*$ by at most
\begin{equation}\label{w:borrow}
                2U_*\sqrt{m_c\log2/r}+o_{\mathcal U}(1).
\end{equation}
Indeed approximate $w$ on a finite supply and at lower temperature
$-M'$. For large $t$ change $w$ to the reference and give the
$P_i$ coordinates the common bottom $-M'$, at bounded cost for
fixed $M'$ independent of $t$. The two readings from this bottom
at time $t+M'$ differ by at most
$2(t+M')\sqrt{m_c\log2/r}$ by \eqref{h:entropy}.
At $U_*$ convexity bounds the discrepancy by the starting
discrepancy plus $U_*/t$ times the far bound including that
bounded cost. First let $t$ tend to infinity, then pass to the
bottom limit and remove the finite-supply approximation.
The starting discrepancy vanishes by the lower cap.
The common flow along the old negative end preserves the bound,
proving \eqref{w:borrow} after recentering. The same proof gives
this bound for an external two-temperature digit step after
translation by $J_{\rm sh}$.

\paragraph{Retaining one factor.}
For a recentered product $x_1 x_2$ with $x_2$ at distance at most
$K$ from a template $c$, append $a-1$ copies of $c$. Move the
second position in turn to each of the $a$ slots and take successive
geodesic means with fractions $1/i$. The result is within
$K/\sqrt a$ of $x_1 c^{\otimes a}$ by the centered product rule.
The required permutations act on finite-bottom labels, with old
and other spectator permutations included as in \Cref{w:reset}.
When retaining $x_Q+T$, take the fraction $T/A$ towards the
anchor $c^Q_{T-A}$, before the common translation in notation.
If this target were $x_Q+T-A$ the result would be $x_Q$.
The additional error is at most $(T/A)d_{\rm mac}(x_Q,c_0^Q)$.
This operation uses only anchors in the enlarged interval.
For a wire subquotient $U_1/U_0\subseteq M/U_0$ the two label
sequences are
\[
 0\to(M/U_1)^\vee\to M^\vee\to U_1^\vee\to0,
 \qquad 0\to(U_1/U_0)^\vee\to U_1^\vee\to U_0^\vee\to0 ,
\]
on the finite groups of the band. Retain the quotient of labels
first, then the kernel. Zero factors require no operation.
This explains why at most two grading steps are needed, independent
of the original number of subquotients.

\subsection{Recovering the source at the puncture sample}

Use $J_{\rm sh}=M+l_c$, $U_*=2M+2$, where $M$ is a fixed
positive integer chosen below. Translate the caps from
$[l_c,l_c+T]$ by $M$ and recenter over $[0,U_*]$. Use
$d=d_{\rm mac}$ here. Let $y$ be the resulting seed point at
$w_{\rm pt}$ and $x$ the external template with its lower digits
at $kJ_{\rm sh}$ and upper digits at $k(J_{\rm sh}+T)$, bottom
zero. Include the comparison \eqref{w:borrow} for this step.
On the full main and external register put
\[
 o=O_m O_e,\quad E=O_m x,\quad P=yx,\qquad a=d(o,E),
                         \quad D_0=d(P,E).
\]
All these formulas include common reference positions at the
appropriate level. Write $x(Z)$ for the same step with both top
temperatures multiplied by $Z\ge1$ and $E(Z)=O_m x(Z)$.
The metric isometry of \Cref{h:bottom}, \Cref{w:profile}, and
the parallel splitting \eqref{h:splitting} give
\begin{align}
 D_0^2&=J_{\rm sh}^2 L_-+(J_{\rm sh}+T)^2 L_++o_{\mathcal U}(1)
                 =a^2+o_{\mathcal U}(1),\notag\\
 d(P,E(Z))^2&=D_0^2+(Z-1)^2 a^2+o_{\mathcal U}(1).
                                                    \label{w:shiftprofile}
\end{align}
Indeed, before translation from $[0,T]$, subtracting the two
squared distances determines the normalized length as
$T L_++o(1)$. Measuring against $c_{-J_{\rm sh}}$ gives the
first formula. The second uses centered independent positions.

Use the cold matrix $U$ of \eqref{w:conjugate} and put $v=UE$.
The vector shears at the translated checkpoint still have vanishing
displacement, since simultaneous translation commutes with the
integral shear, and the translated external step incurs only
\eqref{w:borrow}. Thus \eqref{w:jetleak} gives vanishing gaps for
$P$ on the full outward and return journey. The spectral norm
estimate \eqref{w:longnorm} gives $d(Uo,o)=O(\eta_k)$.
Indeed the common reference cancels on these explicit inputs.
The same estimate gives distance $O(\eta_k)$ from the
outward image of $E$ to its checkpoint version, since $M$ in
\eqref{w:jetbridge} acts on the main origin with its modes and
acts identically on $x$. Here the symbol $M$ in that formula
denotes a matrix, independent of the integer recentering depth.

For the diagonal at the checkpoint remove the lowest
$b_\ell=\ord_\ell\det H_{\rm cold}$ digits of every external
coordinate by cooling them to zero. This costs squared distance
$O((J_{\rm sh}+T)^2 b_\ell/r)$ at fixed rank. The image of
$H_{\rm cold}^{\mathsf T}$ contains all $\ell^{b_\ell}$ multiples,
by the adjugate identity. Thus given the entire external label,
each of the two signs of the shear gives uniform independent
retained digits, since on each coset of these multiples its high
digits range once through all values. The same holds on every
copy. The retained nested coordinates, with their two different
temperatures, therefore give orthogonal readings in the two
systems. One can use their joint product coordinates, choosing
the remaining complementary coordinates freely by template control.
This holds also on each common fraction from the cold origin.
Hence in the two tangent sectors the squared distance is twice
the squared length of the retained reading. The exponential
approximation argument in \Cref{w:profile} transfers the lower
bound to the actual checkpoint matrix. Restore the deleted digits
and use the isometric conjugation and the $O(\eta_k)$ comparison
with the checkpoint to get
\[
 d(E,v)^2\ge 2a^2-o_{\mathcal U}(1).
\]
The explicit pair $o,v$ has uniformly vanishing tails by
\Cref{h:clamp} or \eqref{w:tailchain} through $Uo$. Consequently
\eqref{w:calibration} yields $d(P,v)^2=D_0^2+o_{\mathcal U}(1)$.

For any fixed integer $Z>1$ set $t=1/Z$. Then $E=[o,E(Z)]_t$.
Apply squared-distance convexity twice to get
\begin{align*}
 d(P,[v,E(Z)]_t)^2
 &\le (1-t)d(P,v)^2+t d(P,E(Z))^2-t(1-t)d(v,E(Z))^2\\
 &\le (1-t)d(P,v)^2+t d(P,E(Z))^2-(1-t)d(v,E)^2\\
 &\qquad +(1-t)^2d(v,o)^2-t(1-t)^2 Z^2 a^2\\
 &\le a^2/Z^2+o_{\mathcal U}(1).
\end{align*}
Here the two terms with $t(Z-1)^2a^2$ cancel and
\eqref{w:shiftprofile} applies. This gives the desired explicit
geodesic expression. Its only varying matrix is the whole
conjugate on $E$. Remove the external template by the preceding
averaging argument, retaining its reference origins. The value
$Z$ is chosen after $J_{\rm sh}$ has been fixed. In particular the
extension of $x$ to $x(Z)$ does not require a wider cap on the
original seed data.

\subsection{The joint realization theorem}

Here is the version that we use for specialization. The global
norms and band widths are as in \Cref{f:bands}. The depth constants
can be chosen after the grid exponent is known from the preassigned
finite lists. The prescribed formulas and source opens are chosen
before sampling. The two steps use different information.

\begin{theorem}\label{w:transport}
Take the common and arc calculations of \Cref{a:tests} with the
matched sheets of \Cref{w:sheets}, the good chart and coefficient
conditions of \Cref{a:law}, and one grid of \Cref{h:grid} on the
same base samples. Use a continuity point of \Cref{h:active}
and a retained sequence $\beta_k$ converging to it. The following
three types of original factors admit simultaneous realization.
\begin{enumerate}
\item a Tate line $\Z(-j)$ with both levels $j$ and norm $k^a$,
using the source band translated left by $a-j$,
\item the ordinary system $V_I(-|\mu|)$ with both Hodge flags,
using the source band translated left by $m_0-R+199|\mu|$,
\item $\Lambda_{I,0,\rm Lau}\otimes\mathbf K_{|\mu|}$ before
the central subquotient \eqref{w:chain}, on the band translated
left by $199|\mu|$. On identification with the desired band the
active flag is the specialized Laurent flag, the ordinary flag
has been shifted up by $|\mu|$, and the norm is the central
gauge multiplied by $k^{200|\mu|}$.
\end{enumerate}
All translations here preserve the integer width. Omit rank-zero
blocks.

More precisely, there is a constant $C_s\ge1$ depending on the
fixed ranks and bands only. Give each original factor an
outer-circle tolerance $u_1>0$ and put
$A_{\rm sub}=\max(1,\lceil C_s/u_1\rceil)$.
Take $M\ge\max(2,A_{\rm sub}+1)$ and use the common recentering
just described. For each fixed $\delta>0$ there are a uniform
$L\ge1$ and a rational clipping bound for the arithmetic trees,
chosen before the window parameters \eqref{w:round}. At all
sufficiently high dyadic levels for the given $k$ there are
representatives on one finite diagram as follows, with errors in
$d_{\rm mac}$.
\begin{enumerate}
\item For each original factor take its prescribed time-domain
tree array $A$ and a common independent passive factor $W_{\rm aux}$ at
infinity. There are two $W$ disks in the sense of
\cite[Theorem~C.5]{Adelic}, a reference $D$ and a center $C$
satisfying \Cref{w:disc} with $u=u_1$ and
$\eta,v,b=o_{\mathcal U}(1)$. The point $C$ represents the
specified central block in the recentered diagram with the
explicit auxiliary templates and origin modes included.
\item The same representatives may be used for the transitions
of \Cref{w:transition,w:zero}, the changes of marking, independent
copies, products, and any prescribed finite set of distances
between their indicated endpoints. Their distance tests agree with
the recentered diagram to the requested tolerance, apart from
the displayed approximation errors. Disjoint placements of the
passive slots can be used to the same tolerance.
\item At every receiving embedding the internal clipped cyclic
presentations on the two matched sheets and their middle
innovations agree already before the block limit. The external
markings satisfy \eqref{w:intertwine} and \eqref{w:directmark}.
\end{enumerate}
All geometric assertions as $k$ varies are on $\mathcal U$-large
sets for each fixed accuracy. If the actual arithmetic comparisons
are required as well, the one level may be taken from the unbounded
set of \Cref{a:sample}.
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{From the puncture to the first subquotient.}
At a good complex center the inverse denominators for the fixed
seed and column charts of \Cref{w:spread} have size $k^{O(1)}$.
This follows from the chart margin of \Cref{a:torus}, also on the
lifted charts by the monic equation bounds. General primary
coordinates and nonzero jet minors at the common point are subject
to the weaker exponential bound of \eqref{a:minor}. We do not use
those coordinates to estimate the depth of the seed charts. Depth is $O(1+\log k)$ throughout the
required $s$ disk by \Cref{w:spread}. Apply the analytic part of
\cite[Lemma~10.15]{Pink} to the fixed seed bridge, with
$|w_{\rm pt}|=e^{-C_{\rm pt} k}$ and bounded argument.
The base depth is $o(k)$. The smooth Hodge norm is comparable
within bounded factors to \eqref{w:gauge} on the limit,
and the Hodge flag differs from
$\exp(\tau N)F_\infty$ by $e^{-c C_{\rm pt} k}$ in flat
coordinates, where $\tau=\log(w_{\rm pt})/\vartheta$ and the
sign of the logarithm $N$ is for flags. The constant $c>0$ and
the polynomial exponent of the norm bounds are independent of
the fixed $C_{\rm pt}$. Choose it with
$c C_{\rm pt}>C_*+2$, using a common exponent $C_*$ for all
orbit and shear bounds. The change to norm coordinates costs a
polynomial factor, so \Cref{h:flags}(iv) permits this replacement
in both flags. The seed field on $W_{i,-i}$ is the ordinary
double Hodge assignment here since in a Hodge-orthonormal frame the
two conjugate Hodge indices are $i,-i$ and their join gives
$W_{i,-i}$ by the grid law.

The chain in the limit of \Cref{w:seed} has a simultaneous adapted
basis with this nilpotent-orbit flag bounded in both directions in
the gauge by \cite[Lemma~10.15(iii)]{Pink}. On the quotient $N$
is zero, so \Cref{h:flags}(ii) gives the source Hodge flag
transported along $s$ for each of the two flags. The same
calculation works on every root sheet since a change of sheet acts by
integral monodromy, preserving the chain and inducing identity on
the quotient. Thus we use a bounded-argument estimate in the
corresponding flat marking, without estimating a large power of
monodromy as a small perturbation.

On $|s|=t_k=e^{-S_k}$ identify the source gauge with the central
one up to bounded factors by \Cref{w:spread} and
\eqref{w:gauge}. The distance between moving and central
ordinary Hodge flags in these coordinates is bounded by
$k^{O(1)} t_k\le t_k^{1/2}$. Replace just the ordinary flag by
its central value using \Cref{h:flags}(iv). The active flag is
still moving. The Laurent subquotient has simultaneous frames of
norms at most $t_k^{-O(1)}$ for the active flag and $k^{O(1)}$
for the ordinary one by \Cref{w:spread}. The additional Kummer
line has the explicit bounds of \Cref{w:charts}. Thus each
restriction and quotient gives its prescribed induced flags and
norm by \Cref{h:flags}(ii). Collapse the nested preimages
using \Cref{h:grading}. All rational chains in fixed flat
markings use saturated lattices and fixed integral completions on
the finite sectors. The resulting quotient is the Laurent object
on the circle. The active flag extends by saturation to zero.
Only at this center do we use the second chain \eqref{w:chain},
whose simultaneous frames with the two center flags have norms
and inverse norms $k^{O(1)}$.

\par\medskip\noindent\textbf{The direct system on the full band.}
Take a constant arc and apply the first grading calculation to
the quotient $L'=L'_{I,\mu}$ of \Cref{w:direct}. Its two flags
are the same Hodge flag. Write $V'=V_I(-|\mu|)$ and $u=u_{I,\mu}$.
First give $V'_\R$ the norm transported by $u_\R$ from the quotient.
It is a gauge of the form \eqref{w:gauge} by functoriality of
real splitting, with the transported graded polarizations.
Replacing them by the chosen fixed ones costs a bounded factor
in both directions. Indeed on each grade their ratio is flat
and positive self-adjoint in the Hodge metric, with fixed spectrum.
All the matrices and inverse matrices of the resulting real norms
in the fixed flat charts are polynomially bounded.

Work on the common wide source band prescribed in
\Cref{f:bands,f:restrictions} before taking any of its segments.
The map $u$ preserves both filtrations and is an isometry for
the transported norm. Thus it gives an arrow by \Cref{h:flags}(i).
The covolumes satisfy
\[
 \operatorname{covol}(L')=d_{I,\mu}\operatorname{covol}(V')
\]
in these norms. The two lengths agree by \eqref{h:lattice}
because $\log d_{I,\mu}/\log k\to0$. On the finite wires $u$ is
an isomorphism by the choice of prime, so its transported object
has the full source length and lies below the target. Strictness
in \Cref{sec:length} gives equality. Identity arrows in both
directions permit the preceding bounded change of norm.

To identify the monomial norm, take a weight-adapted period
basis with the torus first in homology and its dual in cohomology.
The boundary, abelian and toric contributions to the weight of
a degree-one variable are $0,1,2$, respectively.
Thus a monomial with exponents $\nu_A,\nu_T$ in $V_I(-|\mu|)$
has weight
$2R+2|\mu|+|\nu_A|+2|\nu_T|$ in the adapted basis.
By \eqref{w:gauge} and the sector estimate the norm in these
coordinates is equivalent in both directions, up to $k^{o(1)}$,
to the diagonal norm with exponent half this weight. Here we
use the finitely many sector markings and bounded-winding paths
of \Cref{f:exactarc}. The added periods for the sum condition
have coefficients $O(1+\log k)$. The corresponding translations
and their inverses in fixed degree are polynomial in $1+\log k$
and only lower the weights, so the normalized matrices have the
same bound. An arbitrary basis modulo $\ell^{b'}$ is used only
as a labeling of the wire, never in this real norm comparison.
Apply the two identity arrows of \Cref{h:flags}(i) once more.
Translation of the band to the left by $m_0-R+199|\mu|$ now
gives the exponent $m_0+|\nu_A|/2+|\nu_T|+200|\mu|$ of
\eqref{f:weights}. The identification on the wide band induces
the one on each shorter segment by restriction to multiples of
$\ell^j$ and passage to the quotient by multiples of
$\ell^{j+m'}$, using \Cref{sec:length}. We need no wide-band
length formula on a short segment.

\par\medskip\noindent\textbf{Other norm shifts.}
For a Tate line the original norm is $k^j$. For the Laurent
object the Kummer norm is already $k^{|\mu|}$ before moving
the band. Multiplication of a norm by $\ell^c$ acts on labels
by $\ell^c$, by \eqref{h:det} applied to the inverse norm frame.
It therefore reads the source band $c$ digits to the left.
Rounding the shift changes the norm by at most $\ell$, which
gives arrows in both directions by \Cref{h:flags}(i).
The band margins in \Cref{f:bands} apply to the actual source
norms and the identified ones. In particular the Laurent block
uses only one such shift. At the empty subset the Laurent
pair $\Z(-R),\mathbf K_R$ and the direct pair of Tate lines
are tensored separately as in \Cref{w:charts}. For a central
sublattice of fixed weight
multiplicities $d_w$ the normalized log covolume of the unshifted
central gauge is $\frac12\sum w d_w+o(1)$. To see this lift bases in
successive weight quotients. Their wedge has a nonzero component
of that total weight and every remaining component has no greater
weight. A fixed finite index in choosing these lifts has no effect.

We have now identified the subquotient of the sampled seed with
the moving lattice assignment at every point of the circle in
macroscopic order. Apply \Cref{w:banddisk} to it in the central
real norm frame, using the active extension just proved and
the fixed ordinary flag. This gives a disk in the stabilized
finite band. Its discrepancy on the circle, its center error
$v(k)$ and its inner oscillation $b(k)$ tend to zero. Uniformity
over the circle follows by applying the argument to any sequence
of points where a fixed error is exceeded.

\par\medskip\noindent\textbf{Geodesic formulas at the sampling points.}
A common $K_{\rm cap}\ge1$ bounds the original capped objects
and both successive grades in distance from their own cold anchors
before the translation by $J_{\rm sh}$. It is independent of
$M,u_1$ because their unshifted widths and band capacities are
fixed. Apply the signed swap of \Cref{w:reset} to a product with
a cold anchor. One shear has zero displacement and
the other is bounded by twice the distance between the anchors,
by changing the second input to the hot one. The product formula
after the swap gives the bound on the original object.

Take $C_s\ge 160 T K_{\rm cap}+1$ and an integer
$a_1\ge\max(1,(80K_{\rm cap}/u_1)^2)$. For the two label gradings
use \eqref{w:fixedtime} at $h=T$, $A=A_{\rm sub}$, the
permutation of cyclic section coordinates and the mean on $a_1$
slots. For the removed factor choose as template its own cold
anchor, translated by the same amount as that factor. The total
error of the two steps, including moving a retained quotient back
by $T$, is at most
\[
 4T K_{\rm cap}/A_{\rm sub}+2 K_{\rm cap}/\sqrt{a_1}
       +o_{\mathcal U}(1)\le u_1/20+o_{\mathcal U}(1).
\]
The change of group law costs \eqref{w:borrow} at each step. The
assumptions for this comparison hold since
$J_{\rm sh}=M+l_c\ge A_{\rm sub}$ and
$J_{\rm sh}+A_{\rm sub}+T\le U_*$. Thus all split approximations
can be performed in the recentered space by its isometry on the
expanded interval.

At this point $M$ has been fixed, so choose $a_{\max}$ bounding
the external distance $a$ in \eqref{w:shiftprofile}. Choose
$Z>\max(1,20a_{\max}/u_1)$ integral and
$a_2\ge 1+(40a_{\max}/u_1)^2$ integral. In the preceding
recovery formula use the fraction $1/Z$ and remove the external
factor by the $a_2$-slot mean with origin references.
This adds at most $u_1/20+u_1/40+o_{\mathcal U}(1)$.
Use this approximation to the seed as input to the two grading
operations. The errors are not multiplied by $a_1$ or $a_2$ because
each use of the varying factor in such an average is accompanied
by fixed templates, and a geodesic mean is nonexpansive for
the maximum of the input errors.

All leaves are now explicit products of $R(0,kt)$ with bounded
nonnegative $t$ at this accuracy, and origins, acted on by
permutations and by the entire conjugates \eqref{w:conjugate}.
A template retained from a removed position belongs to the
explicit register. In expressions with independent products push
unchanged factors through each geodesic operation, which is
legitimate by separate isometry. This yields a tree on the same
register with identity extensions and the same indexed list of
auxiliaries for all leaves. Apply \Cref{w:tree} to accuracy
$u_1/10$ at infinity. Its norm condition follows from
\eqref{w:longnorm} and the constant permutations.
The algebraic formula at the finite place uses the very same tree.
The single-mode clipping width can be further increased to a
fixed rational bound by \Cref{h:clamp}. For example the tree
of \eqref{w:mesh} already lies between the two shifts of its
ordinary base, so an outer clip at any larger width leaves its
value unchanged. Use all $e$ branches in direct sum. The branch
and seed-mode multiplicities are origins of polynomial dimension
in $B$ at fixed $k,n$. These constructions determine only
arithmetic choices from the lists of \Cref{a:tests}. In particular
the selected depths and amplitudes can be used with all comparisons
in which that occurrence of the matrix is shared.

\par\medskip\noindent\textbf{Recovering the disks at a single level.}
Fix $k$ and put $\delta_0=\min(\delta,u_1,1/k)/256$.
Approximate the boundary $|s|=e^{-4S_k/5}$ of each stabilized
disk by a finite piecewise geodesic loop within $\delta_0$, then
interpolate again. Distance comparison gives the same accuracy
on the whole disk. Translation and recentering commute with this
operation on the capped data by \Cref{h:bottom}.
List the finitely many vertices, the desired centers, the
intermediate products and means, every endpoint with all its
lifts, the readings and any distances requested in the statement.
Include also the tests of \Cref{w:reset} for the vertices.
For the inner and sampling circles use finite angle meshes. At
fixed $k$ the number of edges and a bound on their speeds are
fixed. Rotation comparison gives a common angular continuity
modulus for the disks at all radii. For the other endpoint of
each comparison on the sampling circle use \Cref{w:continuity}
on each of the finitely many branches, with fixed $w_{\rm pt}$.
Choose the meshes so each of these errors is below $\delta_0$.

Realize this whole finite diagram by \Cref{h:recovery,w:reset}.
For piecewise geodesic boundary values one can include the distances
of the interpolated disks at the specified interior points. Indeed
in a directed union approximate the finitely many vertices and
use boundary comparison. In the metric ultralimits use the
equicontinuous-boundary result of \cite[\S C6, target
operations]{Adelic} for these fixed disks. This proves the
assertion at each of the successive limits. Take all distance
tolerances small enough for their combined contribution to be
at most $\delta_0$, decreasing them further for any specified
swaps. Independently impose the raw energy tolerances of
\eqref{w:jetleak} and \Cref{w:transition}. One common finite
flow time $s_{\rm rec}\ge U_*$ suffices, followed by one
finite spectator supply and a common bottom depth greater than
$k(s_{\rm rec}-U_*)+1$ in raw temperature. We obtain one threshold
$n_0(k)$ and can use any dyadic $n\ge n_0(k)$. As in
\Cref{h:recovery}, the actual operations with variable jet orders
are performed at that level. Only the geometric data and tests
were approximated by lower levels.

Interpolate the realized boundary to obtain a disk $G$. Its
distance to the represented center at zero is at most
$v(k)+\delta/4$, and its inner mean square oscillation in root
units is at most $b(k)+\delta/4$ by the meshes. By
\eqref{w:recoveredtail} the boundary vertices have uniformly
vanishing tails relative to the realized cold reference $D$.
Choose a common $L$ large enough to clip those vertices between
$D[\pm LR_*]$ within $\delta/2$, using the two-chain error
formula. The bound depends on the accuracy and widths but is
independent of the mesh sizes, $k$ and the window parameters.
Join the clipped vertices by geodesics, which stay in this interval
by convexity of increments, and interpolate this new boundary.
By \Cref{w:holomorphic} the resulting disk $\widetilde G$ stays
in that interval. By comparison $d(G,\widetilde G)\le\delta/2$
everywhere. This step clips boundary vertices before interpolation.
It uses no commutation of pointwise clipping and interpolation.

Append the explicit remaining templates and branch origins to
both disks, their center and their reference. The genuinely passive
slots, comprising the old registers and the extra supply of
\Cref{h:recovery}, have one common independent reference
$W_{\rm aux}$ on the arithmetic side. Use that same
$W_{\rm aux}$ at every sample. At the angle mesh points the
preceding recovery and grading bounds give
the outer comparison to $G$ with total error at most
$u_1+o_{\mathcal U}(1)$. Every ideal choice used in this assertion
is approximated by a distance or a fixed boundary energy in the
same diagram. In particular \eqref{w:jetleak} is used with
the represented data, and the product of a constant template with
a point in the diagram is taken on its actual disjoint copy.
The circle estimate extends to every sequence of sampled indices
by the continuity moduli just given. For a passive factor specified
only in the completion, first approximate it and a finite step
approximation to the circle data in a common finite amplification.
This adds at most the sum of their approximation errors by
separate isometry. Apply \Cref{w:arrays}, then remove both
approximations. It follows that
\[
             d_{\rm mac}(A\otimes W_{\rm aux},A_G)
                      \le u_1+o_{\mathcal U}(1).
\]
The same estimate holds after any additional common origin
multiplicity. We now have all hypotheses of \Cref{w:disc} with
the \emph{same} reference, and $L$ can be fixed before
$H_0,\theta_0$ of \eqref{w:round} are chosen.

\par\medskip\noindent\textbf{The common diagram and the two places.}
For a product comparison take all factors at once and supplement
a shorter list of slots with the corresponding reference states.
The passive reference then consists of the references for the
individual factors and any remaining references for the
transitions. Extra origins or templates used in the arithmetic
formulas stay in those formulas. For a block with branch multiplicity
$e_i$ the window multiplicity is $m_B e_i$. The short jet order
$D_*$ is dyadic and divides $m_B$ eventually, by
\eqref{w:round} and $\lambda D_*/R_*\asymp k^{-9}$. Extend the
transition by the identity on the remaining multiplicity and
unused labels. These are polynomial origin amplifications at each
fixed $k,n$. If necessary add a trivial block to both operands.

For example, let $x_i$ be the ideal center of block $i$,
$C_i$ its representative including its explicit templates, $L_e$
a prescribed change of labels on the product, and $x_a,X_a$
the ideal and represented first input to a transition. Suppressing
identical templates on the right and writing $W'$ for the
remaining references, our distance tests give
\[
 d_{\rm mac}\left(\widehat L_e\left(\bigotimes_i C_i^{[m_B]}\right)
                \otimes W',X_a\right)
 \le d_{\rm mac}^{\rm stab}
    \left(L_e\left(\bigotimes_i x_i\right),x_a\right)
                      +\delta_{\rm sw}.
\]
Here $X_a$ includes the matching templates and full multiplicity,
and $\delta_{\rm sw}$ is the prescribed diagram tolerance.
For two successive endpoints $b,a'$ the analogous bound is
$d_{\rm mac}(X_b,X_{a'})\le d_{\rm mac}^{\rm stab}(x_b,x_{a'})
+\delta_{\rm sw}$. In both formulas the ideal points are already
recentered and labels act on the finite-bottom registers. These
inequalities compare numerical distances. No representative at
a finite bottom is regarded as an isometric image in the pointed
limit. The transition costs are then those of \Cref{w:transition}.
The two placements of an operand can be included from the start
using disjoint auxiliaries, with vanishing displacement to the
prescribed tolerance.

At a receiving embedding \Cref{w:sheets} identifies the internal
matrices literally, through their common convergent substitutions
and identical sheets. The coefficient operation \eqref{w:fourier},
all scores with the same rounding, complementary positions and
window masks are identical as well. Thus the two clipped cyclic
trees and each innovation agree before any metric limit. This
uses neither a passive factor at $p$ nor a central isogeny inverse.
Only the matched internal blocks are identified in this way.
For the subsequent external changes use \eqref{w:intertwine}
on the center chain and the permutation of \eqref{w:directmark}
on the direct block, before the specified changes for the
polynomial and scalar matrices.
Each comparison is drawn from the appropriate class of
\Cref{a:tests}. The finite diagram can be enlarged by any fixed
finite list of these comparisons and all their reversed orders.
Finally take a successful level above the common finite threshold
at this $k$. All tests use its one underlying block sequence.
\end{proof}

\clearpage
\part{Specialization and the length inequality}\label{part:final}
\section{One logarithmic system for several outputs}\label{f:multi}

At the end of the transport we must record both $f-f^c$ and $f^c$
on a single scalar input. We also need two sorts of polynomial
outputs for the paths. Here we verify the transport with these
shared inputs, including the action on the finite labels. We use
the transition estimates of \Cref{w:transition} on one direct sum.

Use $\vartheta=2\pi i$ and $q=(u,B,X,t)$ for the nonzero coordinates
in this section. The letter $u$ here is the moving scalar coordinate.
The list $X$ includes all ordinary affine coordinates after the
nonzero shifts of \Cref{a:graph}, including the stationary torus
coordinates $z$. Put $Y=\log q/\vartheta$. A column $\lambda$ has
input $P_\lambda\in\Z[S]_{\le d_\lambda}$, $0\le d_\lambda\le d$.
An output row $b$ has $Q_b\in\Z[Z_{q_b}]_{\le D_O}$,
$D_O=R-1+d$, where $q_b$ includes $u,B$ and the coordinates needed
by the row. All nonconstant inputs use the same coordinates $Z_z$
in every row in which they occur. Variables $Z$ are polynomial
arguments, distinct from the dependent variables of \Cref{a:graph}.
Give the monomials in the input and output respectively the norms
\[
     k^{m_0+\delta_\lambda+200|\mu|},\qquad k^{200|\xi|},
    \qquad 0\le\delta_\lambda=O(1).
\]
Here $m_0$ is specified in \Cref{f:bands}. Unused columns are split
factors. The ordinary flag $G$ has levels $R+|\mu|$ on
$(S-Y_z)^\mu$ and $|\xi|$ on $(Z_{q_b}-Y_{q_b})^\xi$.

Let $f_{b\lambda}$ be coefficient functions of the kind used in
\Cref{a:polylog,w:scalarbound}, independent of $u,B$. With
$M_{\rm enc}=\lceil k^{\beta_k-s_{0,k}}\rceil$ and common denominator
$D_k$ set
\begin{equation}\label{f:multiplier}
   \Lambda=\vartheta^{-R}R!D_k U_{\rm dig}\,u^{M_{\rm enc}} .
\end{equation}
At the terminal point the active flag $F^i$ imposes the input
condition of $G^i$ and, on every row, the equation
\begin{equation}\label{f:flagrow}
 \ord_{Y_{q_b}}\left(Q_b(Z)+\Lambda(Z)
         \sum_\lambda f_{b\lambda}(Z)P_\lambda(Z_z)\right)\ge i ,
\end{equation}
where multiplicative coordinates in functions of $Z$ are read as
$\exp(\vartheta Z)$. At the initial point the two flags are split
and equal. We show how these descriptions arise.

\subsection{Monodromy and the spectral frame}

For each term $cX^\alpha t^j$ use \Cref{a:polylog} with
$K'=\lceil k^{4a_+}\rceil$, integer $D_kc$, $r=R$, and argument
$T=u^{M_{\rm enc}}X^\alpha t^j$. Use one integer $b_0\ge2$ prime
to $p$ as the center of $B$. Combine coefficients of equal
monomials $m=T^i B^h$ in each entry as $c_{m,b\lambda}$. Write
$m=q^{a_m}$, $L_m=a_mY$, $Z_m=a_m Z$. On the initial sheet put
\[
   F_{b\lambda}^{\rm Li}
      =\vartheta^{-R}R!\sum_m c_{m,b\lambda}\operatorname{Li}_R(m).
\]
Let $\mathcal U$ multiply inputs row by row by the Taylor polynomials
of these functions of degree $<R$ at $Y$, and sum, substituting
$Z_z$ in $P_\lambda$. The outputs have degree $\le D_O$. With
$g_I,g_O$ the centered monomial frames take
\[
             g=\begin{pmatrix}g_O&-\mathcal U g_I\\0&g_I\end{pmatrix}.
\]
For a level $i$ the input already vanishes to order
$(i-R)_+$. Consequently replacing the Taylor polynomial by the
function in the order test leaves it unchanged, also for $i>R$.

Continuation of $-\vartheta^{-R}\operatorname{Li}_R(m)$ around
$m=1$ on sheet $L_m=s$ adds $(L_m-s)^{R-1}/(R-1)!$.
This follows first from $-\operatorname{Li}_1(m)=\log(1-m)$,
then by differentiation and integration, the constant being zero
since an integral around a radius $\rho$ is
$O(\rho(1+|\log\rho|))$ locally. Taylor expansion replaces
$L_m$ by $Z_m$. The integral wire transformation is therefore
\[
  G_{m,s}(Q,P)=(Q+\Phi_{m,s}P,P),\qquad
  (\Phi_{m,s}P)_b=\sum_\lambda R c_{m,b\lambda}
                         (Z_m-s)^{R-1}P_\lambda(Z_z).
\]
All off-diagonal parts have pairwise zero product, including when
punctures coincide. We form the integer matrices before reducing
modulo $N=\ell^{b'}$ or the width in use. The translation
$T_vP(Z)=P(Z-v)$ acts on the respective coordinate lists.
A cyclotomic change uses $S_\chi P(Z)=\chi^{-D'}P(Z/\chi)$,
$D'=R$ on inputs and $0$ on outputs. Direct substitution gives
\begin{equation}\label{f:conj}
 \begin{split}
 T_vG_{m,s}T_v^{-1}&=G_{m,s+a_mv},\\
 S_\chi G_{m,s} S_\chi^{-1}&=G_{m,\chi s}^{\chi},\qquad
 S_\chi T_v S_\chi^{-1}=T_{\chi v}.
 \end{split}
\end{equation}
Indeed the input factor $\chi^R$ cancels all but a factor $\chi$
from degree $R-1$, and the same stationary arguments occur in
input and output. On labels each wire automorphism $A$ acts by
$A^{-\mathsf T}$, in the same composition order. In particular
$(o,i)\mapsto(o,i-\Phi_{m,s}^{\mathsf T}o)$ on labels.

Fix a primitive root $\zeta$, initially $e^{\vartheta/N}$ in the
complex calculation. For the label permutation $H$ of order
dividing $N$ use
\[
     z^{[H]}=\sum_{j=0}^{N-1}z^{j/N}
                    \frac1N\sum_{a\bmod N}\zeta^{-aj}H^a .
\]
With wire names in the brackets denoting the corresponding label
permutations, the frame is
\begin{equation}\label{f:spectral}
    \mathcal E(u)=
       \left(\prod_m\prod_{s\bmod N}
               (1-\zeta^{-s}m^{1/N})^{[G_{m,s}]}\right)
                        u^{[T_{e_u}]} .
\end{equation}
Form $m^{1/N}$ as the monomial in the marked coordinate roots.
As in \cite[Lemma~10.1]{Padic}, take each
$(1-\zeta^{-s}m^{1/N})^{j/N}$ on its binomial branch with value
one at $m^{1/N}=0$. With stationary coordinates fixed, all $m$
have positive degree in $u$. By \Cref{w:encoding} both endpoints
therefore lie in a common punctured disk about zero on which
every $|m(u)|<1$. On its connected $u^{1/N}$ cover the binomial
series are single valued. We join the two prescribed
moving roots there and use the resulting germs on a common
component of the radical cover. In particular we allow no
independent continuation at one end around a puncture $m=1$.
For the flags first use logarithms with the bounds of
\Cref{f:exactarc} and analytic roots $\exp(\vartheta Y/N)$.
Differences from the arithmetic roots are then changes of marking
as described below.

On a sheet with $L_m=s$ at a puncture $m=1$, the argument of the
matching factor has a simple zero. A positive turn multiplies the
frame on the left by the label action of $G_{m,s}$, taking the
product for coincident punctures. A circuit about zero sends
$m^{1/N}$ to $\zeta^{a_m e_u}m^{1/N}$. Reindexing and
\eqref{f:conj} conjugate the product by $T_{e_u}$, while the last
factor is left multiplied by $T_{e_u}$. These are the required
left monodromies. The radicals give a finite cover on which frame
and inverse are meromorphic. For a pure Kummer move retain just
the last factor in its moving coordinate.

Let $U_x$ be multiplication by the frame on jets at $x$ in the
coordinate $(u-x)/x$ through degree $D_*-1$. For column vectors the
transition is
\[
 T_{ab}=U_b M_{\rm chg}(a,b) U_a^{-1},\qquad
 (M_{\rm chg})_{ij}=\binom ji(b/a-1)^{j-i}(b/a)^i
                      \quad(0\le i\le j<D_*)
\]
with zeros below the diagonal. The entry expands the $j$-th source
monomial in target degree $i$.

\paragraph{Change of markings.}\label{f:marks}
Suppose endpoint roots change by $\zeta^{v_x}$ and the generator
becomes $\zeta^\chi$. Require the same stationary part $v_{\rm stat}$
at both ends. For unchanged generator the new factor at $s$ uses
the old binomial germ at $s-a_m v_x$, since the argument and its
normalization agree. Thus \eqref{f:conj} conjugates the product by
$T_{v_x}$. The moving part of the translation multiplies the last
factor on the left and the stationary part commutes with it.
This leaves the label actions of $T_{v_x}$ on the left and
$T_{-v_{\rm stat}}$ on the right of the frame.

For the generator change alone the new projector is $P_{\chi j}(H)$
in the old notation. Conjugating by the label action of $S_\chi$
changes $H$ to $(H')^\chi$ by \eqref{f:conj}, with sheet index
$\chi s$ for the shear and unchanged translation for the last
factor. Now $P_{\chi j}((H')^\chi)=P_j(H')$ by \Cref{a:roots},
and reindexing by $\chi s$ restores the old frame. Combining the
two changes gives the wire factors $C_x=S_\chi^{-1}T_{v_x}$ and
$T_{-v_{\rm stat}}S_\chi$. The latter is common, and commutes with
changing jet centers, so
\begin{equation}\label{f:marklaw}
                 T'_{ab}=C_b^{-\mathsf T}T_{ab}
                                 (C_a^{-\mathsf T})^{-1}.
\end{equation}
Here each inverse transpose denotes the induced permutation of
the labels, acting on every replica and jet mode.
This applies to the normalized germs at infinity and the convergent
binomial series at $p$ by \Cref{a:roots}. If stationary markings
are prescribed separately, first use a common choice in the
transition and apply the prescribed label permutations externally.
A separate change of a stationary root inside just one endpoint
frame would leave a middle factor.

The use of dual labels introduces no multiplicity loss in
\Cref{w:scalarbound}. The finite Fourier pairing intertwines the
wire and inverse transpose representations. For estimates we use
only averages over the shear subgroup of
$\Hom(\text{input},\text{output})$ and the cyclic translation,
in the diagonal representation on arbitrary replicas. Their orders
are bounded by $N^{O(1)}$ since the ranks are fixed, independently
of replication. The projectors have norm at most one at infinity
and logarithmic cost $O(\log N)$ only over $\ell$ at finite places.
On a common eigenspace the sheet exponent modulo one is a polynomial
of degree $\le R-1$ in $s$ divided by $N$. This is precisely the
cyclic difference condition of \Cref{a:cyclic}. In particular
one never charges the size of the whole replicated Fourier matrix.
\subsection{Energy and identification of the end flags}\label{f:gatebounds}

Only $u$ moves. For fixed $Z$, differentiating the Taylor polynomial
as in \Cref{w:damping} gives
\[
 d_Y\operatorname{Tay}_{<R}F_{b\lambda}^{\rm Li}
    =-\sum_m \frac{R c_{m,b\lambda}}{\vartheta}
                         (Z_m-L_m)^{R-1}\,d\log(1-m).
\]
The neighboring Taylor terms cancel. Thus in $g^{-1}dg$ the
off-diagonal block is $-g_O^{-1}(d\mathcal U)g_I$, and an input
of level $R+h$ goes only to output degree $R+h-1$ since $Y_z$
is fixed. An output translation also lowers the degree by one.
There are no products of two output corrections. The number of
terms, exponent sizes and integer multiplicities have fixed
polynomial bounds by \Cref{a:polylog}. Each $m=T^iB^h$ has at
most $M_{\rm enc}i$ punctures in $u$. Thus one may take $q_{\rm punc}$
in \Cref{f:bands} before fixing $m_0$, summing absolute residues
over all rows and punctures.

Use the damping functions $f,f'$ of \Cref{w:damping}, and let
$B_{\rm met}$ be the diagonal norm matrix. Apply
\[
             g B_{\rm met}^{-1}\diag(f^j(f')^{\mathbf1_{\rm in}})
\]
to the product of $W_{j,-N_0}$ indexed by the columns of level $j$,
then combine with its wire conjugate by the upper comparison.
An output translation gains $k^{-200}f$ and the input correction
gains
\[
        k^{200(R+h-1)-(m_0+\delta_\lambda+200h)}ff'
                 \le k^{-201-E}ff' .
\]
The diagonal connection is $j\,d\log f+\mathbf1_{\rm in}d\log f'$.
In a complex tangent direction and its quarter turn the holomorphic
entries are $a,ia$. Dual labels take the negative conjugate
transpose, so the two-column energy bound is exactly the one for
the adjacent levels in \Cref{h:grid}. On a sum of finitely many
entries a positive semidefinite quadratic form is bounded by the
number of entries times the sum of its values. The estimates of
\Cref{w:damping,w:passive} therefore give energy $O(k^{-50})$.
At a cusp the damped coefficients and logarithmic derivatives are
$O_k(1/y)$ in cylindrical height $y$. On the trivializing cover
one can cut off to a constant over $[y_0,e y_0]$ with additional
energy $O_k((1+\log y_0)^2/y_0)$, using geodesic interpolation
linear in $\log y$. Extra trivial punctures can be put outside
the endpoint disks.

Both endpoints are safe for \Cref{w:transition}. The monomials
are exponentially small there by \Cref{w:encoding}, and for a root
$m(v)=1$ one has $\log|v/x|=-\log|m(x)|/(M_{\rm enc}i)$.
Thus at either endpoint $x$ the chordal distance to these punctures
is $\gg |x|$ and $|\log|x||<k^2/2$. Moreover
$|u_1-u_0|\ge e^{-k^{s_{0,k}}}-e^{-C_{\rm deep}k}>10e^{-k^4}$
for large $k$, so this step needs no intermediate point.
Damping is one on the
disks. There the scalar derivatives are $O(k^{O(1)}e^{k^2})$
and elementary orbit speeds at most $e^{O(k)}$. Making the inner
halves constant and interpolating radially with Lipschitz constant
two on the annuli costs $O(e^{-k^4})$ by the area bound.
Restricting the common band, translating and recentering gives
\eqref{w:scalarcost} by \Cref{h:bottom,h:recovery}. The restricted
values have the same cap, translated to
$[J_{\rm sh},J_{\rm sh}+T]\subset[0,U_*]$. In the unscaled
register metric the distance to the lower anchor is
$O(\sqrt{\log k})$. Indeed the two control shears on the lower and upper
anchors give the signed swap of \Cref{w:reset}, of displacement at
most four times the anchor distance. At fixed $J_{\rm sh}$ this
also gives a bounded macroscopic distance to the common cold
anchor after recentering, as required in \Cref{w:transition}.

For fixed $k$ the finite group algebra in \eqref{f:spectral}
bounds the orders of poles and the two endpoint frame norms and
inverses independently of the replica multiplicities. Consequently
\Cref{w:transition} applies to the total register, with
$\lambda D_*/R_*\asymp k^{-9}$. The identification with fresh
mode multiplicity costs $O(\lambda\log D_*)$ for fixed $k,n_*$.
The same finite graph can include the template with hotter
output and cooler input and a mode origin. Its output controls
the input permutations in the dual shear. Each separate translation
permutes an equal-temperature block. Thus \Cref{w:zero} gives
vanishing displacement on this template as well. This argument
needs no decomposition of a shared column into independent columns.

Finally at the endpoints $B_{\rm met}gB_{\rm met}^{-1}$ has
bounded diagonal blocks and inverses since the centers are
$O(k^2)$ and each degree drop costs $k^{-200}$.
The lifting block is bounded by a polynomial times
$e^{-k^{\beta_k}/2}$ at the terminal point and
$e^{-C_{\rm deep}k/2}$ at the initial point, by
\Cref{w:encoding} and $\sum_{n\ge1}n^j|m|^n=O_j(|m|)$ there.
The field with its conjugate therefore represents the identical
pair of flags given by $g$ in the valuation of \Cref{h:flags}.
The change of a subspace under $1+O(\delta)$ changes its
orthogonal projector by $O(\delta)$ by estimating the two directed
gaps. The perturbation rule of \Cref{h:flags} deletes the lift
from both flags at the deep point and from the ordinary flag at
the terminal point. For the active flag there, the congruence in
\Cref{a:polylog} through degree $K'$ gives precisely
$\Lambda f_{b\lambda}$ in jets of order $<R$ at $B=b_0$,
including mixed derivatives, since it holds coefficientwise modulo
$(B-b_0)^R$. The omitted powers have jets smaller than $e^{-Ck}$
for every fixed $C$ by $4a_++\beta_->1$ and the monomial decay.
The triangular presentation preserves the dimensions under this
replacement. Applying the active perturbation bound proves
\eqref{f:flagrow} with the same $\Lambda$ in every row.

\section{The common polynomial lattice}\label{f:lattices}

We now describe the computations to be made in the comparison
spaces. We start with the complex end, where lengths can be
calculated from two flags. The realization of the required comparisons
and the passage to the receiving place will follow. The notation
$b$ refers to the common complex center, and $a$ to the center
on the exact analytic arc. A superscript $(\nu)$ will refer to the
receiving system for one index $\nu\in\mathcal N$ of
\Cref{a:scales}. All of these systems will use the same $k$-sequence
and the same two flag weights $\eta,1-\eta$.

\subsection{Widths and coordinates}\label{f:bands}

Put $w=2\eta$ and use $D=2g+t$, $1\le r<h\le D$,
$l_d=d+1$, $R>d$, $Q_h=\binom{d+h}{h}$ as in
\Cref{a:rank,a:scales}. In this part we use $J$ for a band
half-width when it occurs in a digit interval. For a lattice $M$
a band $I=[H,J)$ means the digits
$[\lfloor H\log_\ell k\rfloor,\lfloor J\log_\ell k\rfloor)$.
The corresponding wire $G_I(M)$ is two copies of $M/\ell^{b_I}M$
for the integer width $b_I$, with the endpoints recording the
position of those digits. Recall the calculation of \Cref{h:flags}.
On a sufficiently wide band, the intrinsic length for a rank $n$
Euclidean lattice with decreasing active and ordinary flags $F,G$
is
\begin{equation}\label{f:intrinsic}
  \mathcal L_I(M)=2\left(J n-
         \lim\frac{\log\operatorname{covol}(M)}{\log k}
               +\eta h(F)+(1-\eta)h(G)\right).
\end{equation}
Here $h(F)=\sum_i i\dim\operatorname{gr}^i_F$, the limit is on the
selected ultrafilter, and covolume uses the real norm on the
integer lattice. The factor two accounts for the two real copies.
For a saturated sublattice the length of the restriction is
\emph{at least} its intrinsic length with induced data.
For equality we exhibit bases adapted to the subspace and each
flag separately, with both norms bounded by $\exp(O(k^{\beta_k}))$
for the active flag and $k^{O(1)}$ for the ordinary flag.
We use this rule only on lattices admitting integral unimodular
coordinates of polynomial size in both directions.

Here is the order in which the width is chosen. Put $D_O=R+d-1$.
Choose a grid radius $N_0$ at least $N_*+D_O$ and large enough
for all generating systems and subquotients of
\Cref{w:paths,w:budget}, including all shifts up to $d$.
Put $L_0=2+12N_0$. Choose a fixed exponent $q_{\rm punc}\ge1$
bounding the puncture counts and residue sums in
\Cref{f:multi} by $k^{q_{\rm punc}}$, and put
\[
    E=2q_{\rm punc}+1,\quad m_0=200R+E+1,\quad
    B_{\rm band}=2(J+R-m_0).
\]
Use the common band $I_b=[-J,J)$ and the larger
$I_g=[-J-C_{\rm norm}-4,J+C_{\rm norm}+4)$. If $C_{\rm tot}$
bounds the sums of the norm and unimodular coordinate exponents for
all lattices below, take
\begin{equation}\label{f:width}
 J\ge 1+\max\{m_0+L_*,\ L_0+C_{\rm tot}+2,\
                       L_0+C_1+2C_{\rm norm}+C_0+5\}.
\end{equation}
Here $C_1,C_{\rm norm},C_0$ bound the two input norms, their
ratios and coordinate changes as specified in \Cref{f:restrictions}.
Increase $J$ also to include $[-L_0-C-3,L_0+C+3)$ on every
translated source band for its own norm exponent $C$. Integer
translations preserve integer width. The extra unit absorbs
rounding. These are fixed polynomial exponents, computed before
sampling. The upper root level $b'=O(1+\log k)$ is taken at least
$b_1$ and large enough for all these widths. The depth constants
chosen using the orbit bound of the grid do not enter this choice.

\subsection{The quotient of the path coordinates}\label{f:adapted}

Use $T_{\mathbf a}$ of \Cref{a:protect}, the short projection
$\pi_H$ of \Cref{a:eval}, and
\begin{align*}
 \mathcal P&=\Z[W,S]_{\mathrm{tot}\le d},&
 V&=\{P(T_{\mathbf a}):\deg P\le d\},\\
 V_-&=\{P(T_{\mathbf a})\in V:P(0)=0\},&
 V_H&=\{P(\pi_H T_{\mathbf a}):\deg P\le d\}.
\end{align*}
The polynomials in these lattices have integral coefficients.
On $\mathcal P$ the monomials are orthogonal, of norms
\begin{equation}\label{f:weights}
          \|W^\nu S^\mu\|=
           k^{m_0+|\nu_T|+|\nu_A|/2+200|\mu|}.
\end{equation}
We allow changes by $k^{o(1)}$ in operator norm in both directions.
The variables $W_{ij}$ have toric and abelian period parts.
On one copy of $\C^D$ let $K_0=\Pi^{-1}\Lie U(A)_\C$.
In the $W$-coordinates take the sum $K$ of the corresponding
$K_0$'s, with $S$-component zero. For an affine center $b$ the
ordinary flag $G_b$ is full through $R$ and at $R+j$, $j\ge1$,
requires order at least $j$ along $b+K$. These are the path
and logarithmic flags in \Cref{w:flags}, including the ordinary
shift on powers of $S$. On a sublattice $W'\in\{0,V,V_H,V_-\}$ put
\begin{equation}\label{f:S}
 S_b(W')=2\left((J+R)\rank W'-
   \lim\frac{\log\operatorname{covol}(W')}{\log k}
   +(1-\eta)\sum_{j\ge1}\dim(W'_\C\cap G_b^{R+j})\right).
\end{equation}
This is the intrinsic value with active jump $R$. Use $S_a$ at the
arc center.

\begin{lemma}\label{f:baseline}
The three lattices $V,V_-,V_H$ are saturated, with polynomially
bounded unimodular coordinates. We have
\begin{align*}
 S_b(V_H)&\ge Q_h(B_{\rm band}-C'_{\rm lin}d),&
 C'_{\rm lin}&=402+4C_a,\\
 S_b(V)&=S_a(V),&
 S_b(V)-S_a(V_-)&=B_{\rm band}.
\end{align*}
In the last identity $T_{\mathbf a}(a)\in K_0$ at the arc center.
\end{lemma}

\begin{proof}
The right inverses in \Cref{a:eval} for the maps of variables give
left inverses for polynomial substitution. The B\'ezout coefficients
can be chosen polynomially bounded by successive extended Euclidean
steps in fixed dimension. To complete a split surjection $L$ with
right inverse $U$, use the columns of $1-UL$ spanning its kernel.
Project a maximal independent set of columns onto rows giving a
nonzero maximal minor. The projected kernel lattice has index at
most the absolute minor. Lift a Hermite basis with entries bounded
by this index using the inverse minor. This gives polynomial bounds
also for the inverse completion by cofactors. Substitution on total
degree $\le d$ gives the asserted unimodular coordinates, with
deletion of the constant for $V_-$. All ranks and degrees are fixed
as $k$ grows.

In the pulled back monomial basis of $V_H$ each coefficient is
bounded by $k^{2C_a d+o(1)}$ by \eqref{a:primitive} and the short
period projection. Each norm in \eqref{f:weights} is at most
$k^{m_0+201d}$. Apply Hadamard's inequality and drop the nonnegative
last term of \eqref{f:S}. This gives the first bound independently
of $m_0,R$ and the subsequent choice of prime.

The map $T_{\mathbf a}$ takes $K$ onto $K_0$ since $\mathbf a\ne0$.
Thus the ordinary dimensions on $V$ are those for vanishing along a
translate of $K_0$ in degree $\le d$, independent of the translate
and depending on the direction only through its dimension. At the
arc center, \eqref{a:comp} and the zero logarithm relation of
\Cref{a:protect} give
$T_{\mathbf a}(a)=-\sum_i\mathbf a_i\Pi^{-1}d\iota(0,v_i)\in K_0$.
Every positive order of vanishing there implies $P(0)=0$.
Passing from $V$ to $V_-$ therefore loses just the constant of
norm $k^{m_0}$, orthogonal to all positive degrees in the reference
norm. This proves the identities.
\end{proof}

We will need a controlled basis for $V$ and the ordinary flag.
Split the abelian part orthogonally into a $g$-plane and its
complement so that $K_0=\{(\Gamma v,v,0)\}$ for a fixed matrix
$\Gamma$. This is possible since $K_0$ misses the torus. First
replace $W_T$ by $W_T-\Gamma W_{A,\parallel}$, then translate
only the transverse coordinates and $S$ by their centers. We use
centers with transverse $W$ of size $k^{o(1)}$ and $S$ of size
at most $k^2$, as verified in \Cref{f:exactarc}.
In the normalized monomials the shear costs $O(k^{-1/2})$ off
the diagonal and the translations cost $O(k^{-1/2+o(1)})$ and
$O(k^{-198})$. The inverse has the same bounds. This substitution
preserves total degree bounds and each space supported on a specified
set of columns. It takes the standard transverse-degree flag to
$G_b$. In the new coordinates the span of the linear forms defining
$T_{\mathbf a}$ splits into a vertical and a transverse part, after
the same shear on the target. The translation introduces only
constants. Make unitary changes separately in the two parts to turn
these spans into coordinate spaces. The induced changes on bounded
total degree monomials have bounded norm and inverse in normalized
coordinates, since symmetric-power and monomial norms differ by
fixed factorial factors. This argument works even for large
$\mathbf a_i$ and the unequal scales of $W_T$ and $S$ because the unitary
changes act on the normalized \emph{spans}. At the arc the
transverse translation contributes zero to the sheared transverse
target by $T_{\mathbf a}(a)\in K_0$, so the construction respects
$V_-$ there as well.
\subsection{The tables to be measured}\label{f:tables}

The following list is fixed by the arithmetic formulas. A scalar
table $D(A)$ for a matrix of functions $A$ has one scalar per
column at norm $k^{m_0}$ and one copy per row of the output lattice
$O_{\rm out}=\Z[Z_q]_{\le D_O}$. Denote the separately constructed
output object by $O$. Inputs are at level $R$, and the split output
flag is order of vanishing in $Z_q$ at $Y_*$. The ordinary flag is
split. By \eqref{f:flagrow} the active flag through level $R$ requires
\[
                        Q'+\Lambda A x\in(\mathfrak m^i)^{s_A}
                             \qquad (1\le i\le R)
\]
for $s_A$ rows, and above $R$ it sets $x=0$ and retains output
order $\ge i$. The common denominator in \eqref{f:multiplier},
the coding multiplier, the roots and the centers are shared.
A horizontal concatenation of matrices puts the columns on
independent inputs and retains the output coordinates.
A vertical pair $(f_1,f_2)$ denotes two outputs of \emph{one} scalar.

Write $[f]$ for an ordinary column and use angle brackets for a
column tested at the arc. Write $J_T$ for the output image of
the indicated table $D_T$. With the sets from \Cref{a:protect} put
\begin{align}
 I&=[\mathcal F]\ \cup\ [I_0\mathcal B],\qquad
                          \mathcal F=F\mathcal B,\label{f:Ilists}\\
 \mathcal D&=[\mathcal F]\ \cup\
   \{\langle f-f^c\rangle:f\in\mathcal B\cup I_0\mathcal B\}.
 \nonumber
\end{align}
Unions here indicate horizontal concatenation. Include the following
tables, their column inclusions and row projections. The list is
finite with size bounded independently of $k$ since the number of
equations in $I_0$ is fixed.
\begin{enumerate}
\item Take the ordinary tables for $1,\mathcal T,\mathcal B,
\mathcal F,\mathcal F\cup\mathcal B_0,D_0\mathcal B,I$, all the
individual $f\in\mathcal B\cup I_0\mathcal B$ and the pairs
$(1,f)$ and $(m,D_0m)$, $m\in\mathcal B$, including the
concatenation of the latter pairs. Here $D_0=g_{\rm irr}^R$.
\item At the arc keep the ordinary formulas as well as $f^c$,
$f-f^c$, the shared-input pair
$E_{12}^{(f)}=D((f-f^c,f^c))$, the pair $(h_f^c,f^c)$ for
$f\in I_0\mathcal B$, and $\mathcal D$. Include the concatenations
of $[(1,f)]$ with $\langle(1,f)\rangle$, of all $[(m,D_0m)]$
with $\langle(h_f^c,f^c)\rangle$, and of $[\mathcal T]$ with
$\langle m^\circ\rangle$ for $m\in\mathcal B_0$. On the arc the last
symbol uses the actual truncation $m^c$ before taking the limit.
The notation $\langle 1\rangle$ is the same constant table as $[1]$.
\item Take the table $D_*$ of \Cref{f:testonce} for the arc list
with an independent full input for every row of every table.
Include the separate inputs, output, and split output $O_0$
at the deep end of the move in \Cref{f:multi}.
\end{enumerate}

The arrows required before taking any restrictions have a useful
direct test. An integral pair of fixed matrices $(U,V')$ acting on
inputs and output rows gives an arrow to $D(A')$ if
$A'U\equiv V'A\bmod\mathfrak m^R$. Indeed
\[
 V'Q'+\Lambda A'Ux
       =V'(Q'+\Lambda A x)+\Lambda(A'U-V'A)x .
\]
The conditions above $R$ and the ordinary flag are preserved, and
the normalized operator norm is bounded by equal weights in
corresponding blocks. Apply \Cref{h:flags}. This gives the input
projections, zero-input inclusions, individual column inclusions,
the row maps into $D_*$ and the arrows adding outputs from
independent columns. On $E_{12}^{(f)}$ take $U=1$ and
$V'=(1,0),(0,1),(1,1)$, respectively. The last arrow uses the
literal identity $(f-f^c)+f^c=f$ before any limiting replacement.
Identical roots on like slots and the common input twist imply that
the arrows commute with the changes of markings. Their dual tests
use the transpose in the reverse direction.

\subsection{Restrictions of the original registers}\label{f:restrictions}

For the path table put $E_d=\{1,\ldots,l_d\}$ and use
\[
  P^+=\bigoplus_{I\subsetneq E_d} A_I^{\rm top}\otimes
                      \Z[S]_{\le d},\qquad
  M^+=P^+\oplus\mathcal B_{\rm wit}\oplus O_{\rm out}\oplus O_{\rm cap}.
\]
Here $I$ as a subscript on a path is a subset of columns, distinct
from the list in \eqref{f:Ilists}. Write $P_I$ for its polynomial
and $c_{I,\alpha,\nu}(S)$ for the auxiliary coefficients of
\eqref{w:jet}. Each legal triple $(I,\alpha,\nu)$, with
$|\alpha|\le d$, $|\nu|<R$ supported in $I$, has a separate witness
polynomial $b_{I,\alpha,\nu}(z)$ of degree $<R$ in the
$m_{\rm tor}=(s+1)t$ torus variables. These are the coordinates
of $\mathcal B_{\rm wit}$, of norm $k^{m_0}$ and ordinary level $R$.
Each triple also has an output in $O_{\rm cap}$ of degree $\le D_O$
in the logarithmic coordinates of $u,B,z$. In \Cref{f:multi} the
rows corresponding to the latter outputs use the functions
\begin{equation}\label{f:cap}
        c_{I,\alpha,\nu}(Z_z)+ b_{I,\alpha,\nu}(z)
\end{equation}
and the single row for $O_{\rm out}$ uses
\begin{equation}\label{f:effective}
 Q_{\rm eff}(c)=-
   \sum_{\substack{I,\alpha,\nu\\
                \operatorname{supp}\alpha\subset I\cap\{1\}}}
       q_I(Y)^\nu (V^{\rm comp}_I(Y))^\alpha c_{I,\alpha,\nu}(Z_z).
\end{equation}
Here $Z_z$ is a logarithmic argument, while $z=\exp(\vartheta Z_z)$
in the witness terms, and $V^{\rm comp}$ is the vector in
\Cref{a:protect}. Each auxiliary input uses
$\delta_\lambda=|\alpha_T|+|\alpha_A|/2$. There is just the constant
witness when $m_{\rm tor}=0$. The coefficient entries are the rational
polynomials after the affine changes and clearing specified in
\Cref{a:graph,a:protect}. In particular $q_I$ and the vector
coordinates are retained as graph coordinates, so no division by
a moving affine denominator is needed in the entries. They and
the scalar entries have ordinary degrees $k^{o(1)}$, $t$-degree
$O(k^2)$ on the arc and $k^{o(1)}$ at the common center. The
logarithms of the absolute values of their cleared coefficients
in degree $j$ of the arc parameter are
$O(k^{5a_+}+j k^{a_-/3})$ by \Cref{a:protect}. Fixed rational affine
formulas and powers of fixed denominators of degree $k^{o(1)}$
allow $\log D_k\le k^{a_+}$.

\paragraph{Two input blocks.}
The initial object $Y^{\rm ext}$ is a product on
\[
 G_{I_g}\left(\bigoplus_{I\subsetneq E_d}
             \Lambda_{I,0,\rm Lau}\otimes\Z[S]_{\le d}\right)
                            \ \oplus\ G_{I_b}(M^+).
\]
It is formed prior to the center subquotients of \eqref{w:chain}.
In the first block, for each $I,\mu$ use the Laurent object tensored
with $\mathbf K_{|\mu|}$ on $I_g-199|\mu|$. Its native norm already
has the factor $k^{|\mu|}$, so the translated band gives the factor
$k^{200|\mu|}$ in total. The active flag is unchanged. The ordinary
flag is shifted by $|\mu|$. Use a common basis on all the copies
for a given $I$, by a final label permutation from each marked basis.
For the empty subset only this first block uses the pair
$\Z(-R),\mathbf K_R$ on $(1,-1),(0,1)$ and hence imposes
$P_\varnothing+c_{\varnothing,0,0}=0$ at positive active steps
through $R$.
Translate the stationary torus variables as in \Cref{w:passive},
so the ordinary basis uses $(S-Y_{z,*})^\mu$.
The active condition is identical on every copy.

In the second block use the ordinary Hodge systems $V_I(-|\mu|)$
of \Cref{w:flags} and the separate auxiliary lines. The source band
for $V_I(-|\mu|)$ is $I_b-(m_0-R+199|\mu|)$. For a constant line
of level $j$ and desired norm $k^a$, use $I_b-(a-j)$. This gives
\eqref{f:weights}, the auxiliary norms above, and output norms
$k^{200|\xi|}$. A norm multiplier $k^a$ reads the band translated
to the left by $a$, by the inverse transpose action on labels and
\Cref{h:shift}. Rounding changes the norm by a factor at most
$\ell$. Use \eqref{w:directmark} on each direct path quotient
on the wide band, as justified in \Cref{w:transport}. At the
empty subset the path and auxiliary constants are the two
coordinate lines, each $\Z(-R)\otimes\Z(-|\mu|)$ for the $S^\mu$
copy. No equation relates these constants in this split input.
The markings are in place before mixing the $S$ coefficients.
On $P^+$ the split second system has both flags
\[
          G_2^i=\bigoplus_{I,\mu}
            G_{\rm Hdg}^{i-|\mu|}(A_I^{\rm top})(S-Y_{z,*})^\mu .
\]
Use the logarithmic translations and the single move of
\Cref{f:multi} for \eqref{f:cap} and \eqref{f:effective} together.
Path columns are unchanged by that move. Its initial point has split
flags. At the end the second block retains ordinary flag $G_2$ on
the inputs, and has the active conditions \eqref{f:flagrow}.
We use the same center and same $u$ endpoints on the scalar tables.
The estimates of \Cref{w:passive,f:gatebounds} apply to these
products since unused coordinates are stationary throughout each
move. The order of the two operations is fixed, first centering
all ordinary coordinates and then moving only $u$.

\paragraph{Two preimages.}
In the first block restrict to $U_1^c$, the sum of the upper members
of the center chains \eqref{w:chain} on all copies. Quotient by the
corresponding $U_0^c$ and apply the direct sum of the integral
isogenies $f_I$ on the finite bands. Denote the composite by $\psi$,
extended by the identity on other factors. Thus only the Laurent
block can contribute a kernel to $\psi$. The direct identification
already made on the original band induces the identifications of
all its subgroups of multiples of $\ell^j$ and the graded wires.
Put
\[
 c_{\rm sh}=\lceil(C_{\rm norm}+1)\log_\ell k\rceil,\qquad
 I_s=I_b+c_{\rm sh}/\log_\ell k,\qquad
 I_-=[\inf I_g,\inf I_s).
\]
Restrict to the wire of $P^+$ on $I_-\cup I_s$ and quotient
by its subgroup on $I_-$. Call this map $\pi_s$, identifying
the output with the wire on $I_b$ by translating the integer
starting digit. The left end of a label band corresponds to a
subgroup on wires. All unmentioned blocks are unchanged.
Restrict to the diagonal $\iota(p,z)=(p,(p,z))$, with $z$ denoting
the witnesses and outputs, to get $A^+$ on $M^+$.
The final restriction sets the cap outputs to zero and imposes
\begin{equation}\label{f:degree}
     \deg_{\rm tot} P_I\le d,\qquad
     \deg_S c_{I,\alpha,\nu}\le d-|\alpha|.
\end{equation}
Write $M_A$ for this lattice, $A$ for its object, $g$ for
summation of its $P_I$ and $Q$ for its total output projection.
For any attached table $D'$ and any required subgroup $S'$ of
the final wire including the table, set
\[
  K_0^{\rm ext}=\psi^{-1}(\ker\pi_s),\qquad
  K_{1,S'}=\psi^{-1}\big(\pi_s^{-1}(\iota S')\big)
\]
on the original product, taking preimages in the indicated domains.
By \eqref{f:kernel} twice,
\begin{equation}\label{f:two}
           |A\times D'|_{S'}=
           |Y^{\rm ext}\times D'|_{K_{1,S'}}-
           |Y^{\rm ext}|_{K_0^{\rm ext}} .
\end{equation}
The two intermediate terms for $\ker\psi$ cancel. The attached-table
component of $K_0^{\rm ext}$ is zero. This identity is valid also
at the receiving end where the subquotients will be taken only
after passing to the metric limit.
\subsection{The common kernel and the diagonal}\label{f:kernelcost}

We calculate \eqref{f:two} first in the complex spaces. In period
coordinates the center chain is saturated and has integral bases
of fixed size on the finite system of marked sectors. The two
adapted frame bounds follow from \Cref{w:spread} and the center
specialization in \Cref{w:transport}. Tensoring by the $S$ variables
leaves the chain invariant under centering those variables. The
ordinary change in normalized coordinates is $1+O(k^{-198})$ and
we keep the original basis for the active system. Thus both
restrictions and quotients in the center chain give their induced
flags by \Cref{h:flags}. Use on the rational target of $f_I$ the
transported quotient norm. The integral isogeny induces an arrow.
Its kernel on any band has bounded size by Smith form, even if
$\ell\mid M_{\rm iso,I}$. Its image therefore has the whole length
of the source by \eqref{f:kernel}. The intrinsic target length is
the same by \eqref{f:intrinsic}, since the log index divided by
$\log k$ vanishes. Strictness identifies the image. No modular
inverse of $f_I$ is used.

Let $B_1^{\rm raw}$ be the norm matrix on this quotient and $B_2$
the desired norm on $P^+$. Choose $C_1$ bounding both directions
of $B_2$ and of all remaining second-block norms by $k^{C_1}$.
Choose $C_{\rm norm}$ bounding both directions of
$B_1^{\rm raw}B_2^{-1}$ by $k^{C_{\rm norm}}$, and $C_0$
bounding the exponent for integral coordinates on the diagonal.
These choices are possible from \eqref{w:gauge} and the fixed
weights. In \eqref{f:two} the subtracted length equals
\[
 |Y_1|_{G_{I_g}(U_0^c)}
   +\left|\psi_!(Y_1|_{G_{I_g}(U_1^c)})\right|_{G_{I_-}(P^+)},
\]
where $Y_1$ is the first block and we restrict $\psi$ to it.
The second term vanishes. Indeed the upper end of the removed
band is $\le -L_0-C_1-C_{\rm norm}-3+o(1)$ by \eqref{f:width}
and the raw norm exponent is $\le C_1+C_{\rm norm}$. Use the
cold tail in \Cref{h:restriction,h:shift}. In the first term, for
a kernel summand of rank $a_I$ with weight multiplicities $d_{I,j}$,
the normalized log covolume in copy $\mu$ is
\[
                \tfrac12\sum_j j d_{I,j}
                            +200|\mu|a_I+o(1)
\]
by \eqref{w:gauge}. The ordinary index sum increases by
$|\mu|a_I$, and the active index sum is unchanged. The ranks,
both index distributions and the weight multiplicities are constant
on the connected open stratum of the diagram. We have proved
\begin{equation}\label{f:kappa}
             |Y_b^{\rm ext}|_{K_{0,b}^{\rm ext}}
         =   |Y_a^{\rm ext}|_{K_{0,a}^{\rm ext}}=:\kappa_0 .
\end{equation}

The shifted norm is $B_1=\ell^{-c_{\rm sh}}B_1^{\rm raw}$.
For $A'=B_1B_2^{-1}$ we have
$\|A'\|\le k^{-1}$ and $\|(A')^{-1}\|\le \ell k^{2C_{\rm norm}+1}$.
This explains the double occurrence of $C_{\rm norm}$ in
\eqref{f:width}. The induced diagonal norm differs from $B_2$
by a factor at most $\sqrt{1+k^{-2}}$. Write $F_1,G_1$ for the
flags of the first block. We have $G_2^i\subseteq G_1^i$ by the
ordinary Hodge identification, and $F_1^i\subseteq F_2^i$ on the
split input because $F_1$ ends at $R$ and $F_2=G_2$ starts at $R$.
To check exact restriction for the ordinary flag, choose orthonormal
bases $v_j,u_j$ adapted to $B_1G_1,B_2G_2$, respectively. Use the
columns $(v_j,0),(A'u_j,u_j)$. They are adapted to the direct
sum flag and diagonal, with bounded inverse. For the active flag
take $u_j$ adapted to $B_2F_1$ and $v_j$ to $B_2F_2$, and use
$(A'u_j,u_j),(0,v_j)$. This time both matrix norms are polynomially
bounded by the estimate for $(A')^{-1}$.

The second-block coupling with the other variables is a triangular
transformation of the form $(p,z)\mapsto(p,z-S_{\rm ext}p)$
after including the witness correction in the remaining flag.
It preserves the subspace $(p,(p,z))$. The off-diagonal block
uses Taylor coefficients through order $R-1$ in
\eqref{f:cap}--\eqref{f:effective}. Its normalized norm is at
most $\exp(O(k^{\beta_k}))$ by \Cref{f:gatebounds} and the
coefficient estimates below. Apply the inverse transformation to
the split active basis including the remaining coordinates.
We have the required simultaneous bases, with the allowed larger
bound only on the active side. Consequently the diagonal restriction
has ordinary flag $G_2$ plus the split remaining flag, and active
conditions $p\in F_1^i$ and
$z-S_{\rm ext}p\in F_{\rm rest}^i$. The flag on the first block
supplies exactly \eqref{w:jet}, coefficient by coefficient in $S$.

\subsection{Replacing approximate arcs before restriction}\label{f:exactarc}

Here are the estimates that permit use of the exact jets of
\Cref{a:protect}. In the selected charts the ordinary coordinates
and inverses of the fixed nonzero denominators on the arc are
$k^{O(1)}$. Fixed-order derivatives of the algebraic chart changes
have the same bounds. For logarithms differentiate by $dq/q$ and
for the relative paths pull back invariant differentials. To control
the constants, cover the compact abelian base by compact portions
of trivializing opens for the split torus and vector torsors. Take
bounded analytic logarithms of the local sections on smaller pieces.
The differences from the chosen algebraic sections have at most
fixed-order poles, as do the inverse torus coordinates. The excluded
loci and nonzero denominators in the choice of charts give polynomial
bounds there. Hence path logarithms modulo the vector kernel have
size $O(1+\log k)$, and their full coordinates are polynomially
bounded. At the arc origin adjust a final endpoint in each sum in
\eqref{a:comp} by the period needed to realize that equality on
logarithms. Projection of the period lattice to $\Lie G$ is a
discrete lattice isomorphism onto its image, so this adjustment
has size $O(1+\log k)$. It corrects the sum only. Individual
division roots may still differ from the exponentials of the
divided logarithms by torsion points. Keep these offsets for the
marking changes of \Cref{f:change}. Continue the logarithm branches
in the small polydisks. The common complex center uses the chosen algebraic
charts and bounded-winding branches in the same way. Thus the
center bounds used in \Cref{f:adapted} hold, including
$\|Y_*\|\le k^2$ for the logarithmic output centers. For the large
variable coefficients at the common point, the selected bound
$\exp(O(k^{1-100a_+}))$ raised to a subpower exponent is still
$\exp(o(k^{\beta_-}))$.

In the arc formulas the error in each of the fixed jets is bounded by
\begin{equation}\label{f:deep}
 e^{o(k)}\left(e^{-C_{e_a}k}+e^{-C_2 k}
                +e^{-c_*^{\rm arc} k^{1+a'_k}/3}\right).
\end{equation}
Use the least of the fixed coordinate depths for $C_{e_a}$.
The first two terms follow by one difference on the good chart
and the last by the truncation estimate in \Cref{a:protect}.
Indeed, on $|t|\le2|t_{\rm arc}|$, the coefficient bound
$\exp(k^{o(1)}+O(j\log k))$ in degree $j$ gives a geometric tail
beyond $k$. A fixed number of derivatives costs at most
$j^{O(R)}|t_{\rm arc}|^{-R}$, the remaining degrees are subpower,
and the multiplier and its inverse cost $\exp(O(k^{\beta_k}))$.
In particular $f^c$ can be replaced by $f^\circ$, and $h_f^c$
by $f^\circ/D_0$ there.

Make these replacements on the whole $M^+$ and the unrestricted
scalar tables. In centered $q_I$ coordinates the low auxiliary
coefficients are the pivots of \eqref{w:jet}, and the low centered
output coefficients are the pivots for \eqref{f:flagrow}.
These two triangular changes and their inverses have norms $e^{o(k)}$,
and preserve each step dimension. The ordinary flags use centered
coordinates and fixed linear subspaces. Thus their projection
errors, and those for the active flags, are bounded by
\eqref{f:deep} times $e^{o(k)}$. With
$C_{e_a},C_2,C_{\rm deep}>2(C_*+1)$, where $C_*$ is the common
elementary orbit exponent of \Cref{h:orbit}, the perturbation
bounds of \Cref{h:flags} apply. This use precedes imposing
\eqref{f:degree} and all output matchings, where ranks could jump.
In the exact calculation $q_I(Y_*)=q_{I,*}$, the graph equations
vanish and $L_{\mathbf a}=0$ at the arc center. In the last
assertion we use the exact logarithm relation on the entire arc,
so the center may have small nonzero parameter.

\section{Counting the jets at the two centers}\label{f:jets}

The height of a flag is additive in a strict exact sequence.
We will compute first with induced flags, then check when the
finite-band restriction gives exactly that value. This distinction
will save a simultaneous basis assertion for the matching equations.

\subsection{The induced flags on the total degree lattice}

Write
\[
 \mathcal P_I=\Z[W_I,S]_{\mathrm{tot}\le d},\qquad
 T_I=\bigoplus_{\alpha,\nu}
              e_{I,\alpha,\nu}\Z[S]_{\le d-|\alpha|},
 \qquad \mathscr P=\bigoplus_{I\subsetneq E_d}(\mathcal P_I\oplus T_I).
\]
Here $|\alpha|\le d$, $|\nu|<R$ and both index sets are supported
in $I$. Under \eqref{f:degree} the two copies of each auxiliary
coefficient are identified. The diagonal norm on such a repeated
summand contributes only a bounded factor. Identify
\[
 M_A=\mathscr P\oplus\mathcal B_{\rm wit}\oplus O_{\rm out},
 \qquad M_{A,W'}=g^{-1}(W'),\quad A_{W'}=A|_{M_{A,W'}}
\]
where restrictions to integral lattices always mean their indicated
bands. Put $g_{\mathscr P}((P_I,c_I)_I)=\sum_I P_I$.
We use only $W'=0,V,V_H,V_-$.

At each level $1\le i\le R$ the active flag imposes three conditions.
\begin{enumerate}
\item For each $I,\mu$ impose \eqref{w:jet} on the coefficient of
$S^\mu$ in $P_I$ with degree bound $d-|\mu|$, using the auxiliary
coefficients of $S^\mu$ with $|\alpha|\le d-|\mu|$.
\item For each $(I,\alpha,\nu)$ require order at least $i$ at
the torus center $z_{\rm tor}$ of
$c_{I,\alpha,\nu}(\log z/\vartheta)+b_{I,\alpha,\nu}(z)$.
\item Require order at least $i$ at $Y_*$ of
$Q+\Lambda Q_{\rm eff}(c)$.
\end{enumerate}
At higher levels all non-output entries vanish and the output has
the indicated order. The ordinary flag is the direct sum of the
path flags of \Cref{f:adapted}, the centered $S$-flags of levels
$R+|\mu|$ on the auxiliary coefficients, the witnesses at $R$, and
the order flag on $O_{\rm out}$.

We verify that the restriction from $M^+$ to $M_A$ is exact in
the sense of \Cref{h:flags}. For the ordinary flag use the affine
change of \Cref{f:adapted} within each path block, with no mixing
of columns. Centering $S$ lowers degrees, hence
\eqref{f:degree} is still a coordinate condition using these bases.
The cap outputs form separate summands. For the active flag consider
the map of $M_{A,\C}$ to $M^+_\C/F^i$.
For $1\le i\le R$ use the three sets of low jet errors as quotient
coordinates, using the full cap outputs before restriction. Each
set has independent pivots in the full space, successively in the
auxiliary, cap output and total output variables. Their coordinate
maps and right inverses have norm $\exp(O(k^{\beta_k}))$
in the weighted metric by \Cref{f:exactarc}. On the image of
$M_{A,\C}$ lift the first errors with $P=0$ using the legal low
auxiliary coefficients, setting the higher ones to zero. Out-of-range
indices have zero error because their extracted coefficients vanish
by degree. For the cap errors divide by the unit $\Lambda$ and
subtract the contribution just produced. Since the cap output
is zero, the remainder is a jet in $z$ alone. Lift by the witness
monomials of degree $<R$, using the invertible local change from
logarithms to $z$. Lift the last errors with the low coefficients
of $Q$. For $i>R$ the quotient retains all non-output entries and
the low output coefficients, so one lifts by coordinates. These
right inverses satisfy the same norm bound. Restricting a right
inverse modulo $F^i$ to the image of $M_{A,\C}\cap F^{i-1}$
lands in $F^{i-1}$ because any two representatives differ by
$F^i$. Hence the graded basis criterion of \Cref{h:flags} applies.
This proves the claimed exactness. In the second condition above
we have divided out $\Lambda$ after setting the cap output to zero.

\begin{proposition}\label{f:exact}
There is a constant $z_*$ common to the two ends such that at either
end the intrinsic length of $M_{A,W'}$ is $z_*+S(W')$ with
the corresponding center. For $0$ and $V$ the actual restriction
lengths attain the intrinsic values. In particular,
\[
        |A_0|=z_*,\qquad |A_V|=z_*+S_b(V)=z_*+S_a(V).
\]
\end{proposition}

\begin{proof}
Each monomial in $\mathcal P$ uses at most $d<l_d$ columns.
Thus the sum $g_{\mathscr P}$ has an integral section, taking
the first copy containing the monomial. Subtract it from the other
copies to get integral kernel coordinates, retaining all the
auxiliary columns. Together with \Cref{f:baseline} this gives the
required polynomial bounds on unimodular coordinates. In the
diagonal reference metric let $m$ be the multiplicity of a path
monomial, between one and $2^{l_d}-1$. On the normalized sum vector
of its copies the map to the target multiplies by $\sqrt m$. The
orthogonal quotient norm is thus equivalent within fixed factors
to the indicated norm of $\mathcal P$. By taking a kernel basis
followed by lifts of a basis of $W'$, the normalized log covolume
of the preimage is the sum of those of the kernel and $W'$ up to
$o(1)$.

For the ordinary flag the shear and centering of \Cref{f:adapted}
commute with summation since they preserve every column block and
apply the same substitution. In the new variables summation is
strict at every level, by the same first-copy section. Kernel
dimensions are independent of the center. For the active flag on
$\mathscr P$, the negative Taylor coefficients of \eqref{w:jet}
through degree $R-1$ lift every $P_{I,\mu}$ to level $R$.
This includes $|\mu|=d$, when $P_{I,\mu}$ is constant.
At level $i\le R$ the remaining auxiliary degrees of freedom are
the terms of degree at least $i$ in centered $q_I$. Thus the
quotient has its sole jump at $R$, and the active dimensions of
the kernel are also independent of the center. Write $z_{\ker}$
for the intrinsic value of $\ker g_{\mathscr P}$.

Let $N_c$ count the triples $(I,\alpha,\nu)$ and
$n_b=N_c\binom{R-1+m_{\rm tor}}{m_{\rm tor}}$.
For $1\le i\le R$ the witness equations have full row rank
in the centered $z$ monomials, leaving
\[
 b_i=n_b-N_c\binom{i-1+m_{\rm tor}}{m_{\rm tor}}
\]
free coefficients. For every such choice the last equation
prescribes just the output jet of degree $<i$, leaving the whole
subspace $F_O^i$ of order $\ge i$. Above $R$ this is the only
remaining freedom. Thus, by \eqref{f:intrinsic}, the common term is
\[
 z_* =z_{\ker}
    +2\sum_{|\xi|\le D_O}(J-199|\xi|)
    +2n_b(J-m_0+(1-\eta)R)+w\sum_{i=1}^R b_i.
\]
The remaining value is exactly \eqref{f:S}.

For actual restrictions to $0,V$, the ordinary simultaneous basis
follows by splitting each multiplicity space into the normalized
sum and its orthogonal complement after the common shear and
centering. Lift the basis of \Cref{f:adapted} on the sum coordinates
with the diagonal factors $1/\sqrt m$, which preserve each transverse
degree. Return by the same substitution on the left. The auxiliary
and output centerings cost $1+O(k^{-198})$ in normalized coordinates
using the $k^2$ bound. For the active basis, first add the Taylor
coefficients of each extracted polynomial to its auxiliary block
and center $q_I$. Then center and correct the witnesses by the
Taylor polynomials of the auxiliary terms, and finally center
and correct $Q$ by the low Taylor polynomial of
$\Lambda Q_{\rm eff}$. All are triangular changes with both norms
$\le\exp(O(k^{\beta_k}))$. In these coordinates the path variables
are arbitrary through level $R$ and zero above it. The condition
that their sum belongs to $0$ or $V$ can therefore be split by
an orthonormal basis within this block. Equivalently the preceding
low-error lift with path variables zero works for both subspaces,
and above $R$ all path variables are already recorded. Apply
\Cref{h:flags}. This proves the proposition.
\end{proof}
\subsection{Matching one output}

For a list $T$ of scalar columns with one output let $B_T$ be
the total input length. Write $Q'$ for the output projection and
define
\[
     L_T(W')=(A_{W'}\times D_T)|_{Q+Q'=0},
          \qquad K_T(W')=(g\,\mathrm{pr}_1)_!L_T(W').
\]
We use these expressions in each system, with the subscript $b$ or
$a$ specifying the complex center. In the underlying wire notation
$M_{L_T(W')}$ imposes the same equations. For a coefficient matrix
$T$ put
\[
     c(T)=\sum_{i=1}^R \dim j_i(T),
\]
where $j_i(T)$ is the span of its columns as vectors of germs modulo
the $i$-th power of the maximal ideal. Use the indicated center.
Any bounded integer rank or dimension varying with $k$ is taken
in the common ultrafilter, which selects just one of its finitely
many possible values.
At the arc use the exact substitutions in \eqref{a:protectset}.
Multiplication by the common unit $\Lambda$ and the local
exponential changes of variables are invertible on jets. Adding
independent coordinates $u,B$ preserves the original rank since
the map on jets ignoring the new variables has a left inverse.

\begin{proposition}\label{f:matched}
At the complex centers,
\begin{align*}
     |L_{b,I}(V_H)|&\ge z_*+S_b(V_H)+B_I-w c_b(I)-wR^h,\\
     |L_{a,\mathcal D}(V_-)|&\ge
          z_*+S_a(V_-)+B_{\mathcal D}-w c_a(\mathcal D_{\rm alg}).
\end{align*}
For every scalar matrix $T$ with $s_T$ rows,
\begin{equation}\label{f:rankupper}
 |D_T|=B_T+s_T|O|,\qquad
 |D_T|_{\ker Q'}\ge B_T-w c(T).
\end{equation}
In the latter inequality equality holds for the ordinary matrices at
the common complex center.
\end{proposition}

\begin{proof}
The total length calculation for a scalar matrix follows at each
level by pivoting on the centered output monomials of degree $<i$
for $i\le R$. For the restriction $Q'=0$, its intrinsic input flag
loses $\dim j_i(T)$ dimensions at level $i\le R$ and none above.
Apply the lower bound of \Cref{h:flags}. For an ordinary matrix at
the common center the nonzero minors of these fixed-size jet
matrices in algebraic coordinates have inverses of size at most
$\exp(O(k^{\beta_k}))$ by \eqref{a:minor} and \Cref{a:tests}.
The logarithmic coordinate changes and multiplication by
$\Lambda$ and their inverses satisfy the same bound. After undoing
them one can project away the extra variables. Inverting a
maximal minor gives a right inverse on the image at each level
(use zero for a zero image). Above $R$ all inputs are retained in
the quotient. Thus the graded basis criterion gives equality.
The ordinary flag in this test is split.

For the matching conditions, use the intrinsic calculation on
the sublattice of $M_A\oplus M_{D_T}$ cut out by
$g\in W'$ and $Q'=-Q$. The coordinates of \Cref{f:baseline} and
the fixed addition of like output coordinates give the necessary
unimodular bound. Relative to the direct sum with $M_{A,W'}$,
matching removes one output from the rank, normalized log covolume
and ordinary flag sum, since the diagonal changes norms by a
constant. At active level $i>R$ it removes one copy of $F_O^i$.
At $1\le i\le R$ we have
\[
     j_i Q=-j_i(\Lambda Q_{\rm eff}),\qquad
     j_i Q'=-j_i\left(\Lambda\sum_\lambda T_\lambda x_\lambda\right).
\]
Here $j_i$ on a single function denotes its residue. Imposing
$Q'=-Q$ leaves \emph{one full copy} of $F_O^i$ free. The remaining
constraint is the vanishing of the joint jet of
$Q_{\rm eff}+\sum T_\lambda x_\lambda$. Indeed, take the Taylor
representative for the prescribed low part of $Q$ and add an
arbitrary polynomial of order at least $i$. The two-output
calculation has therefore removed the length of one output plus
$w$ times the sum of the joint ranks.

By alignment $q_I(Y_*)=q_{I,*}$, the substitution in
\eqref{f:effective} sends a term of order $i$ in $q_I-q_{I,*}$
into $\mathfrak m^i$. Thus all residual choices of the higher
auxiliary coefficients give the same joint jet. The degree
constraint \eqref{f:degree} permits all the coefficient extractions
in \eqref{a:rankidentity} without any further truncation.
Modulo the graph columns $\mathcal F$ the value on a path sum
$P(T_{\mathbf a})$ is $P(L_{\mathbf a})$. At the common center
the extra rank after the $I$ columns is at most
$\binom{i+r-1}{r}$ since the resulting germ depends on the $r$
free coordinates of the smooth primary germ. The sum is at most
$R^h$ because $r<h$. At the exact arc center the extra rank is zero
for $V_-$, by \eqref{a:protectset}. More explicitly, expand the
substitutions at the point of the arc in use. They preserve maximal
ideals in centered coordinates, $D_0$ is a unit on this small disk,
and $L_{\mathbf a}$ vanishes along the arc. Eliminating the dependent
coordinates by $F$ leaves the surjection to the $(U,t)$ jets of
\Cref{a:protect}, at this center as at the origin. Hence
\[
     c_a(\mathcal D_{\rm alg})=D_{\rm all}-D_{\rm tr},
        \qquad j_i(P(L_{\mathbf a}))\in j_i(\mathcal D_{\rm alg})
                    \quad(P(0)=0).
\]
All contributions from the graph ideal are spanned at these orders
by $F\mathcal B$ since $\mathcal B$ spans every input jet space.
This gives the asserted inequalities by \Cref{f:exact} and the
lower bound for restriction. We used no upper bound for either
matching restriction.
\end{proof}

\section{Specialization on the selected replication level}\label{f:receiver}

We establish the comparison used for \eqref{f:two} and
\eqref{f:rankupper}. There are two lists of measurements for each
$\nu$, one in the common markings and one in the arc markings.
Each list starts on unrestricted products. The following statement
summarizes which information survives.

\begin{proposition}\label{f:transfer}
For each $\nu$ there is a system as in \Cref{sec:length} on the arc
wires, with objects for the initial products of \Cref{a:tests}.
Total lengths equal the corresponding complex lengths. The length
on each prescribed subgroup is at least the arc complex length.
For each common reading paired with this $\nu$, the length on
its image subgroup equals the common complex length. Among
$S_{2,\tau}^{(\nu')}$ this pairing uses just $\nu'=\nu$ for each
segment. In particular the value subtracted in
\eqref{f:two} is $\kappa_0$ at the receiver. The initial arrows
of \Cref{f:tables} hold and $D_*|_{x_*=0}=O$. All assertions
for one receiver use one system. The common complex end, with its
evaluation maps and its value of $w$, serves every $\nu$.
\end{proposition}

We prove this in several steps. A comparison for an unlisted
subgroup, or between two different receivers, will not be needed.

\subsection{Static readings in finitely many formats}\label{f:formats}

An exact subgroup reading may have a varying number of digits.
We explain why the corresponding approximations in \Cref{a:tests}
can be specified before any choices of markings. Write
$R_X(0,kt)$ for the template on the replicated alphabet of $X$ in
raw temperature coordinates. For boundedly many temperatures $kt_i$,
$0\le t_i\le C$, take the canonical digit order with cumulative
endpoints $b_1',\ldots,b_s'=b$, $b\le C\log_\ell k$.
Equal-temperature templates split exactly into the digit factors
after synchronized relabeling. For two assignments the apartment
distance squared, in units $d_{\rm mac}=\sqrt2\,d_{\rm raw}/R_*$,
is
\[
             \frac{\log\ell}{\log k}\sum_{j=1}^b
                                 (t(j)-t'(j))^2.
\]
A common permutation and common origin factors preserve it.
For tolerance $\epsilon$ round the interior endpoints down on the
integer mesh
$\Delta=\max(1,\lfloor\epsilon^2\log_\ell k/(16sC^2)\rfloor)$,
enlarging $C$ to at least one. If $\Delta>1$, at most
$(s-1)\epsilon^2\log_\ell k/(16sC^2)$ digits change. There are
at most $(1+32sC^3/\epsilon^2)^{s-1}$ formats, including zero
widths. At each use take the format dictated by the sizes alone.

For each format apply \Cref{w:tree} to the static point with
identity matrix at both places before the final permutation.
In its midpoint construction the auxiliary squared cost for one
factor of rate $c$ and raw temperature $t$ is
$31ct^2/R_*^2$ in macroscopic units, from $3^2+2^2+2\cdot3^2$.
After averaging $h'$ disjoint positions the total cost is at most
$31 C^3/h'$ for the stated rate bound. Thus the required accuracy
uses boundedly many terms independent of the actual digit counts.
Clip and discretize by \Cref{w:tail,w:tree}, then use
\Cref{w:two} with the original moving factors unchanged. A constant
tree gives a constant disk at infinity by the disk comparison
principle, and identical windows at either place. The exact quotient
section, shear or permutation still occurs outside these operations.
Every format is tested on both sides, even when a particular
operand does not use it. Thus a change of subgroup never changes
a paired single-factor row after its format is fixed.

\subsection{The order of selection}\label{f:selection}

Fix the list of \Cref{a:tests} with all the preimages specified
in \Cref{f:restrictions} and the segment groups of
\Cref{f:segments}. Apply \Cref{a:sample}. On the resulting ordinary
sequence of scales pass to a subsequence with constant segment
counts and convergent $\log\#X_k/\log k$ for every wire in the
countable closure. This is possible since the ranks and normalized
log orders are bounded for each fixed expression. All the groups
and kernels are already prescribed by algebraic markings and
integer matrices, including the period-coordinate calculations
at the common end. Neither a cut nor a realization of the comparison
geometry enters these choices. Denote these limits by $L_X$ and fix
the scale ultrafilter $\mathcal U$.

For each $k$ fix a nonprincipal ultrafilter on the increasing list
$B_l^{(k)}$ of \Cref{a:sample}. The tests of \Cref{h:tests} hold
on the selected base samples, with the same deterministic $H$ of
\Cref{f:field}. The distortion in the conditional embedding law
is bounded for fixed $k$ by \eqref{a:density}. For every fixed
$j$ the scaling \eqref{a:scaling} gives the template rules at
$n_*=2^j$ on the very same sequence, since $O(n_*B_l)$ is
$O_j(B_l)$. No convergence uniform in $j$ as $B_l$ varies is
being used.

Apply \Cref{h:heat,h:grid} on this complex base sequence and take
the actual representatives for $[-N_0,N_0]^2$ and
$[l_c,l_c+T]=[1/4,3/4]$. Both radices at infinity occur on that
sample. For the heat comparison the band radius first ranges
through the fixed integers at each fixed $k$, so the alphabet
sizes used in \Cref{h:theta} have finite rate at the block limit.
Take a continuity point $\beta_*\in(\beta_-,\beta_+)$, and interior
$a'_*,s_{0,*}$ in \eqref{a:box}. At each scale choose the closest
retained rational triple with a fixed tie rule. The triples converge
since the prefixes grow to a dense set. Keep that choice for
\emph{all} outer precisions. By \Cref{h:active,h:flags} this gives
one weight $w=2\eta\ge w_*$ with $w\le2$. Use the centered
subgrid of radius $N_*$ for the two outer portions of the bands.
The full grid is used for all shifts and generating systems.
Take one orbit exponent $C_*$ for its finitely many node pairs
and the required elementary transformations, enlarged to dominate
every $C_{\rm orb}$ in \Cref{w:geometry}. Select a fixed tuple
in the enumerated depths with
\[
    C_{e_a},C_2,C_{\rm pt},C_{\rm deep}>2(C_*+1),
            \qquad C_{\rm disk}>C_*+C_{\rm pt}+2
\]
and all lower bounds for convergence and transports satisfied.
This choice affects neither the widths nor the root level.
The depth tuple and any fixed additional finite choices occur in
the same retained prefix for all sufficiently large $k$.

\paragraph{One level for each finite list.}
At outer precision $m\ge2$ put
$M=\lceil l_c+Tm\rceil+2$, $U_*=2M+2$. Translate ideal states
by $M$ and recenter by \Cref{h:bottom} at width $U_*$.
The new anchor of parameter $j$ is represented by
$R_X(0,k(M+l_c+Tj))$. The factor $k$ occurs once.
Take $C_s\ge1$ bounding the constants for subquotient approximation
in \Cref{w:transport} over the finitely many types of original
blocks. Use outer-circle error $4C_s/m$ and clipping, joining and
window errors at most $1/(100m)$ each. The required subquotient
time is at most $\max(1,\lceil m/4\rceil)\le M-1$.
This choice is for each original block. For a fixed test add the
errors over its fixed number of occurrences. New copies do not
require longer approximation times.

With a common clipping bound and the choices $H_0,\theta_0$ of
\Cref{w:recover}, use
\[
 P=2^{\lceil\log_2((H_0/\theta_0)k^{1-\beta_k})\rceil},
 \quad m_B=2^{\lceil\log_2(\theta_0\sqrt{\log k}/\lambda)\rceil},
 \quad N_B=P m_B .
\]
The ratio to $P_0$ of \Cref{w:windows} is a bounded power of two
at fixed $m$. Take $D_*$ for the mode order a power of two
comparable to $k^{-8}\sqrt{\log k}/\lambda$, distinct from the
table with the same subscript. For fixed $m$, then large $k$ and
large $B_l$, it divides $m_B$. Thus every transition acts on a
whole multiplicity, extended by identities. Use the two orders
of every distance test and the meshes of \Cref{w:windows}, with
$\varepsilon=(4C_s+2)/m$. For the seed amplitudes choose
$2^{-q(k)}$ with $q(k)\le m(k)$ tending to infinity sufficiently
slowly. For each fixed bound on $q$ intersect the finitely many
good sets, then increase this bound along the ultrafilter.
This uses only the enumerated alternatives.

Use one finite diagram containing all endpoints, their disjoint
placements, joins of successive transports, reference states and
readings, with the precision in \Cref{h:recovery,w:transport}
tightened to meet the tolerances in the diagram. For each $m,k$
take the maximum of its finitely many geometric thresholds.
Choose \emph{one} $j_k(m)\in J_k$ from \Cref{a:sample} with
$2^{j_k(m)}$ beyond this maximum. The remaining condition $l>j_k(m)$
is cofinite in the block limit. For each fixed $m$ the geometric
estimates need only hold on a $\mathcal U$-large set. Elsewhere
one may use base points, without affecting the limits.

The subquotient and disk construction in \Cref{w:transport} and
the transitions in \Cref{f:gatebounds} now take place on this
level. In \eqref{w:withreference} keep the same independent
factor $W_{\rm aux}$ to compare the middle innovation to the center for
the first transition. In \eqref{w:withoutreference} it cancels
between two innovations on that level. The latter estimate
applies to the original operands of the arithmetic rows. In
particular we have not canceled a factor from the disk or
decomposed its center. The antichain of \eqref{w:middle} has
amplification $O_b(P)$ with $b$ bounded for a fixed test independently
of $m$ by \Cref{w:two}. The bounds on the main rows and the weighted
subtractions \eqref{a:single} absorb this cost. For an arc we
use only the positive part of the main-row discrepancy. By
\Cref{w:windows} each distance of actual operands therefore satisfies
\begin{equation}\label{f:comparison}
        d_p\le d_\infty+o_m(1)+o_{\mathcal U}(1)
\end{equation}
in macroscopic units, with both directions for a common comparison.
Errors indexed by $m$ are taken after the scale limit, separately
for each fixed test.
\subsection{From a finite diagram to lengths}

We now use distances $\widetilde d=d_{\rm mac}/T$. All limits of
a fixed test follow the order
\begin{equation}\label{f:limits}
  B_l^{(k)}\longrightarrow\mathcal U_B^{(k)}
       \quad\text{at } n_*=2^{j_k(m)},\qquad
  k\longrightarrow\mathcal U,\qquad
  m\longrightarrow\mathcal U_{\rm out}.
\end{equation}
The last ultrafilter is any nonprincipal one. Integer reading times
and tensor powers in a test stay fixed throughout \eqref{f:limits}.
The initial objects are $Y^{\rm ext}$, the unrestricted tables,
split inputs and outputs, the deep reference and the independent
products prescribed in \Cref{a:tests}. We treat common and arc
markings separately.

\paragraph{Comparison with the ideal diagram.}
For each initial object take the capped complex representative
$x_{\infty,k}$ on the selected grid. It depends on the arithmetic
data and the cut, independently of $m$. It has bounded distance
from the lower anchor in normalized units by bounded ranks, the
fixed band and the two caps. Its recentered point at precision $m$
is $\mathcal R(x_{\infty,k}+M)$. We use the isometry of
\Cref{h:bottom} on the capped states and their products, including
the shifted anchors in $[0,U_*]$. The image of an isomorphism
acts on the new finite label only.

Denote by $y_{\infty,k},y_{p,k}$ the actual operands on the chosen
level. Every distance test on the complex operands differs from the
corresponding recentered ideal distance by
$O_{\rm test}(1/m)+o_{\mathcal U}(1)$, allowing an upper bound
alone for one-sided tests. To see this, compare each middle window
with the disk center by \eqref{w:withreference}, then compare this
center with the first input and each transported output with the
next input using the edges of the same finite diagram. The errors
are the chosen edge tolerances and the limiting endpoint
identifications in \Cref{w:transport,f:gatebounds,f:restrictions}.
At each step the transition is isometric in the block limit.
Disjoint tensoring preserves each single-factor distance and
permutations act isometrically. Thus errors add over a fixed number
of occurrences. In particular the two disjoint placements of a
single operand have distance tending to zero, and the ideal distance
of $q$ independent copies to the base is $\sqrt q$ times the
single-copy distance. This compares real numbers in two diagrams.
It requires no map of finite representatives back into their
own pointed limit.

Package all auxiliaries as one block with a reference state, using
the same list for each operand and filling unused slots by their
references. In particular reserve the equal-dimensional origins
of \Cref{h:templates}(i) for every static reading in the finite
list, using $O_{|X_k|^{n_* B}}$ for the replicated register $X_k$.
They can be added to both operands and removed by isometry. For
products these origins split as the corresponding product origins.
The additional passive factor used only for geometric
approximation is identical on both sides of each actual test.
Remove it by single-factor isometry before applying the arithmetic
comparison. At the receiving place the corresponding purely passive
slot may be a centered origin. Nonconstant modes, templates and their
permutations have already been included in the comparisons. On
repetition each operand uses a fresh complete block.

\paragraph{Center and support.}
At $p$ take the pointed limits \eqref{f:limits} with base
$R_X(0,k(M+l_c))$ and the reference blocks. The normalized
Hilbert center is taken relative to the base. By the center identity
in \cite[Theorem~B.12]{Adelic} and its two-place version
\cite[Proposition~7.2]{Padic}, the squared distance of $q$
independent tensor copies to the corresponding base is exactly
\[
              q\,\widetilde d(y,o)^2+
                         q(q-1)\|\operatorname{cen}(y)\|^2 .
\]
First $q=1$ gives boundedness by \eqref{f:comparison}. For each
fixed $q$, the limiting expression is at most
$q\,\widetilde d_\infty(x_\infty,c_0)^2$. Divide by $q$ and
let $q\to\infty$. Every initial limit point has center zero.

Take the completion of the union with finitely many auxiliary
blocks appended in the reference state, in the zero-center
subspaces. Then take the closed convex subspace fixed by finite
permutations of the auxiliary blocks. Each initial point belongs
to it because the interchange of the first and second placements has
limiting displacement zero by \eqref{f:comparison}, and the other
unused slots can be interchanged freely. Products on disjoint
slots give the Euclidean metric product. Indeed the cross term
vanishes on the zero-center subspace. Place finite approximations
in even and odd slots. Any finite permutation can be avoided by
moving both approximations to fresh slots, with error at most
twice the sum of the approximation errors by invariance of the
limits. Thus the limit product is fixed, independent of the chosen
disjoint placements, and agrees with the products tested on the
common level. In particular this step does not assume exact
centering of the finite receiving operands.

\paragraph{The controls.}
The anchor $c_t$ is the limit of $R_X(0,k(M+l_c+Tt))$.
Its squared speed is $L_X=\lim\log\#X_k/\log k$ by
\eqref{h:flat}. For every fixed real time the expression is defined
eventually. We need the lower control, upper control and both self
shears of \Cref{h:grading}. We verify them before deducing lengths.

At the complex end the identity, its negative, and the specified
flag-preserving arrows of \Cref{f:tables} have vanishing normalized
defect. The finite-time estimate \eqref{h:finite} with bounded
base distances gives the limiting readout with error $O(1/t)$.
By \eqref{h:shear} these shears have displacement tending to zero.
This uses finite-scale caps and needs no finite-scale equality
of the self shears. Recentring intertwines the group isomorphisms,
so \eqref{f:comparison} transfers invariance under each indicated
shear.

For a joint lower control, first add each controlling label to
its own fresh lower anchor. The exact lower cap and recentering
preserve this operation. At infinity the auxiliary binary argument
of \Cref{h:sec-registers} then permits the entire product label to
control the prescribed permutation of a fresh lower anchor.
Remove the unchanged binary auxiliary by product isometry.
For an upper control introduce a spare upper anchor $x'$ and a
controlling upper anchor $v$. The maps
\[
 A(x,v,x')=(x,v,x'+\tau(v)),\qquad
 B(x,v,x')=(x-x',v,x')
\]
fix the ideal product by equal-temperature relabeling and the
upper cap. The commutator $ABA^{-1}B^{-1}$ adds $\tau(v)$ to $x$
and fixes the spare label. Remove the spare factor. In either
argument only the final permutation is submitted to
\eqref{f:comparison}. This avoids multiplying a small error by
the length of a variable permutation word. The receiving test
uses no binary auxiliary, including when $p=2$.

\paragraph{Full and partial readings.}
The upper bounds on the distances to $c_{\pm j}$ for all positive
integers $j$ imply $h_\pm(x_p)\le h_\pm(x_\infty)$ by
\eqref{h:finite}. The sum on the complex side is zero by parallelism.
The opposite Busemann functions on the receiving side have
nonnegative sum by the triangle inequality. Both are therefore
equalities, and $x_p$ lies in the parallel set if $L_X>0$.
Indeed the two asymptotic rays through it join to a line, since
the unit-speed Busemann functions force their two points at time
$s$ to be at least $2s$ apart. For $L_X=0$ both lengths are zero.
This proves conservation of total length. The control properties
above are separate requirements.

For a listed sequence $0\to K\to X\to Q\to0$ of label groups,
use a set section to read the quotient, at normalized time $j>0$.
The finite template is
\begin{equation}\label{f:ray}
 R_Q(0,kc_Q)\otimes R_K(0,kc_K),\qquad
      c_K=M+l_c,\quad c_Q=M+l_c+Tj.
\end{equation}
It is independent of the section by \Cref{h:templates}.
We check its approximation of the recentered ideal reading also
for nonsplit groups. Choose cyclic generators of $Q$, lifts in
$X$, and representatives in the usual intervals. Actual subtraction
$P_1=Y-X$ and coordinate subtraction $P_2$ in $Q\times K$ differ
in the kernel by the sum of one borrow per cyclic coordinate times
the corresponding lifted order relation. Thus both conditional
entropies are at most $b\log2$ for $b$ generators.

As in the proof of \Cref{h:bottom}, put
$w=c_{Q,c_Q}\otimes c_{K,c_K}$ at fixed scale before recentering.
This point is capped for both group laws in $[0,U_*]$. Indeed
$0\le c_K\le c_Q\le U_*$, so the quotient controls the borrow
on the kernel. Both labels jointly control a fresh cold target.
For the action of a hot source, update the kernel with its carry
using the old quotient first, and then update the quotient, as
in the two-anchor calculation preceding \eqref{w:borrow}.
Flow $w\otimes R_{P_i}(0,kU_*)$ toward the old negative end.
Coordinate subtraction gives exactly the split tail with new
template \eqref{f:ray}, while actual subtraction gives the recentered
point. By contraction it suffices to bound the initial distance.
First take a fixed raw lower endpoint $-M'<0$ for $w$, giving
$w_{M'}$. The rays $w_{M'}\otimes R_{P_i}(0,kt)$ have a common
origin by the controlled permutation rule. Each is within bounded
distance independent of $t$ from the equal-bottom reading
$R_X(-M',0)\otimes R_{P_i}(-M',kt)$, by \eqref{h:flat}.
Apply \eqref{h:entropy} to the latter readings. By convexity from
the common origin, the distance at $U_*$ in fixed-scale units is
at most
\[
        \frac{U_*}{t}\left(2t\sqrt{b\log2}+O_{k,m,M'}(1)\right)
                             \qquad(t\ge U_*).
\]
First let $t\to\infty$ and only then let the lower endpoint recede.
After division by $T\sqrt{\log k}$ the error vanishes since $m$
is fixed and $b$ is bounded for the specified sequence. All steps
here use the exact complex geometry. In particular no entropy bound
at the receiver with arbitrary label sizes is needed.
Applying \eqref{f:comparison} and then \eqref{h:finite} at increasing
integer times gives
\begin{equation}\label{f:sign}
              -h_{x_p}(Q)\ge-h_{x_\infty}(Q)
\end{equation}
with equality for the common readings.
\subsection{Grading after the limits}\label{f:grading}

We explain why the algebra of \Cref{sec:length} is available at the
receiver. The comparison has passed through \eqref{f:limits} only
for the prescribed initial data. In particular we have yet to
construct restriction at the receiver. The proof is metric, using
the construction in \Cref{h:registers,h:grading} a second time,
now \emph{after} the three limits.

Take the supported zero-center space above as one block. At level
$2^j$ take the space for $2^j$ copies of the label group and divide
squared distance by $2^j$. Doubling is isometric by the product
formula for distances. Take the completed union and add a countable
pool of fresh anchor spectators for each type and each birth level
$b$, contributing $2^{j-b}$ copies at level $j\ge b$. Complete
over finite pools and retain the fixed points under finite
permutations of like spectators of the same birth level. All these
steps preserve the original readings. They are purely metric and
use no new arithmetic comparisons. For fixed finite lists they use
only groups in the countable closure of \Cref{a:tests}.

The argument of \Cref{h:registers} applies verbatim to the metric
products here for the following reasons. Refolding at bit $i$
pairs spectator slots of birth level $b$ with their parity in
position $\max(i,b+1)$, so preserves the number of copies even
for $b\ge i$. It divides squared distances by two. A fixed finite
approximation refolds its double to itself at sufficiently late
positions. Thus the late-bit swap test identifies the limit of
the finite permutation projections with projection to split
products. Projection tensorizes on independent inputs because the
product image is closed convex and invariant under simultaneous
permutations, and projection of a joint fixed point to that image
is again fixed. The two marginals are onto their respective
permutation groups. On the product image the minimization therefore
separates. The opposite-end ray criterion preserves parallelism
on removing spectators, and \eqref{h:splitting} holds there with
the new speeds $L_X$. On any flat of independent coordinate readings
the function $v\mapsto h_x(v)$ is sublinear, by convexity of the
squared distance after subtracting the squared Euclidean term
and rescaling the parameter. In the all-ones direction it is
additive by \eqref{h:splitting}. These are the properties needed
for the shear and projection arguments of \Cref{h:grading}.

For clarity we check the closure of the controls for nonsplit
groups. In section coordinates write a label as $\sigma(q)+y$,
$y\in K$. Flow for integer time $s\ge1$ toward the quotient reading.
The limit defining the grading is independent of restricting time
to integers, by the Cauchy bound for $p_s$ in \Cref{h:grading}.
Any permutation fixing a point and the end of the ray fixes its
flow. To test controls on $K$, leave the other independent factors
$Z$ unchanged. A lower test controlled by $(y,Z)$ is already a
test from $(X,Z)$ preserving the quotient. An upper translation
into $K$ lifts by inclusion to $X$. To test the lower control on
$Q$, heat $Q,Z$ and the fresh target together. The prescribed
permutation preserves the whole heated reading and fixes the
initial product, so is still a symmetry after flowing.

In particular one can add a prescribed function $\varphi(q,Z)$
to a fresh kernel anchor at time $s$. Pass this translation to
another fresh kernel anchor at time one, using the nested intervals
for $s\ge1$, and then to $y$ using its upper control. More explicitly
if $A,C,B$ successively add $\varphi$ to $w$, $w$ to $v$ and
$v$ to $y$, the commutator $[B,[C,A]]$ just adds $\varphi$ to
$y$. This proves section independence with $Z$ empty.
For upper control of the quotient, lift the desired translation by
$\tau(z)$ with $\sigma(\tau(z))$ and heat $Q$ together with the
source, initially an upper anchor. The undesired term on $K$ is
\[
               \sigma(q)+\sigma(\tau(z))-\sigma(q+\tau(z)).
\]
Cancel it by the preceding operation as a function of the
\emph{new} quotient and $z$. These functions and their negatives
are in the specified closure. Place the other factors on the side
of the test in the split projection. It commutes with the resulting
side permutation. On the quotient side translate all heated factors
back together, then let $s$ increase. Induction on the total
number of gradings gives the joint controls on the generated
objects.

The shear estimate is used only for these capped objects. For
a label map $f:X\to Y$ write
$e_f=h_{x\otimes y}(Y-fX)-h_y(Y)$ for its defect.
The commutator through a fresh lower anchor fixes the shear on
$x\otimes(y-1)$. Flowing toward the target reading for time one
gives \eqref{h:shear} with $T=1$, and the reverse zero implication
follows by reading $Y$. For a map preserving kernels, carry a
product section through the shear and the inverse quotient shear.
In these sections the shear induces separate quotient and kernel
shears. Nonexpansiveness of grading bounds the sum of their squared
displacements by the original one. Reading the target ray, fixed
by the splitting procedure, gives the analogous bound on the
sum of defects. This preserves both self shears and all induced
arrows. On a group of zero capacity every capped object is the
anchor since both identity defects against it vanish and the signed
swap is a product of three shears.

These checks give exactly the hypotheses of the grading proof
in \Cref{h:grading}, now in the normalized interval $[0,1]$.
On wires the length is the negative full reading, restriction
to $S$ is grading by the quotient of labels onto $S^\vee$, and
the arrow test uses the transpose with reversed source and target.
In particular \eqref{f:sign} proves the required inequality on
each listed subgroup. To see explicitly that images cause no
loss in this model, implement $f_!X$ as the quotient of
$X\times 0_B$ by the kernel of $(a,b)\mapsto f(a)+b$, where
$B$ is the target wire. For any subgroup $P$ of the product,
restriction to $P$ has length $|X|_{\{a:(a,0)\in P\}}$ since
the remaining quotient injects into the cold factor. The injection
has zero length by the restriction property and length conservation
in the grading. Grade along the nested pair consisting of the
kernel and the inverse image of $S$. The difference of these
two lengths is \eqref{f:kernel}.

\subsection{Changing markings at the receiving place}\label{f:change}

First identify the complex computations with the arithmetic
markings in the prescribed tests. At the single complex embedding
write $\sigma_\infty\zeta_N=e^{2\pi i\chi/N}$ and let the ratio
of each arithmetic coordinate root to its analytic root be
$e^{2\pi i\Delta_q/N}$. The initial root at $1$ is $1$.
By \eqref{f:marklaw} the polynomial change is
$P(Z)\mapsto\chi^{D'}P(\chi Z-\Delta)$ with $D'=R$ for inputs
and $D'=0$ for outputs. The sign also follows by equating the two
expressions for the point as root minus marked coordinate. This
agrees with the initial $(-j)$ Tate basis, whose arithmetic
generator is $\chi^{-j}$ times the period generator.

Put $R_SP(S)=P(\chi S-\Delta_z)$. Let $R_I$ send a path
polynomial in period coordinates to
$\chi^R P(A_\infty W+w_{I,\infty})$ by \Cref{w:mark,a:eval},
using the affine change at each included endpoint. It multiplies
the auxiliary coordinates and both empty-set constants by $\chi^R$.
We check the action on the two input blocks before imposing any
degree or diagonal conditions.

On the first block let $D_I$ change the sector lattice basis to
the actual internal coordinates, respecting the center chain,
and let $\bar D_I$ be the induced quotient change. If $g_{I,x}$
is the matrix of $f_I$ in the corresponding markings, then
\[
               g_{I,\rm arith}\bar D_I=R_I g_{I,\rm per}.
\]
This is an identity of maps even at primes dividing the index.
The change on the Laurent block, including the stationary factor,
is $D_I\otimes R_S$. The basis changes permute the labels, while
$f_I$ itself will be used through its image and kernel.

For a direct quotient write $D$ for the change from the period
quotient basis to the arithmetic internal quotient basis on
the $S^\mu$ copy. Before translating $S$, comparison for
$u_{I,\mu}$ gives the identity
\begin{equation}\label{f:directcompare}
     g_{\rm arith}D=(\chi^{|\mu|}R_I)g_{\rm per},
     \qquad g_x=\epsilon_x^{-1}u_{I,\mu}\bar\iota_x .
\end{equation}
Indeed both sides apply the same flat map to the same marked
element, with $\chi^{|\mu|}$ from the Tate twist. The diagonal
action on $S^\mu$ in $R_S$ is exactly this factor. More explicitly,
follow $S\mapsto\chi S$ by substitution $S\mapsto S-\Delta_z/\chi$
in the resulting polynomial. This gives $S\mapsto\chi S-\Delta_z$
and counts the factor once. Thus the combined change in external
coordinates on the direct system is $R_I\otimes R_S$. This also
applies to the two pure Tate lines for $I=\varnothing$. Every
matrix $g_x$ in \eqref{f:directcompare} is invertible on the
original wire by \Cref{w:direct}. Use its inverse transpose on
each real label copy, as in \eqref{w:directmark}. Witnesses and
scalar inputs acquire $\chi^R$, and the cap and total outputs
use the corresponding $D'=0$ changes.

For the arc start at the zero center. Choose the first $l_d-1$
endpoint roots and the torus root in each sum, and use the sum
condition of \eqref{a:total} with right side zero to choose the last
root, including the uniquely divided vector term. Choose logarithms
with the same zero sum, using the single period correction
of \Cref{f:exactarc}. This leaves the individual torsion offsets
in the substitutions. In the product of simply connected charts
the discrepancy between a continued root and the exponential of
the continued logarithm divided by $N$ is a continuous function with
values in the finite torsion group. Each discrepancy is constant,
so the total offset, zero at the starting point, remains zero
even with independent perturbations of the coordinates. This
assertion about offsets does not require the group relation to hold
off the graph. Thus $w_{0,\infty}^{\rm arc}=0$ and $V_-$ is
preserved. At the common end the offset can be arbitrary but is
shared by every request. Since $A_\infty\kappa=\kappa\chi$,
both sets of substitutions induce the stated change of
$T_{\mathbf a}$. They preserve total degree, $M_A$ and $V$.
Both outputs $Q,Q'$ transform identically, preserving the conditions
$Q=0$, $Q'=0$ and $Q+Q'=0$. We use $V_H$ in period coordinates
only at the common complex end.

We compare the two calculations at one receiver $\nu$.
The marking of \Cref{a:transport,a:eval} identifies the original
arithmetic input and the transported one at $p$.
The chart match \eqref{a:match} is exact with the chosen error
coordinates. In each proper subset the internal basis changes
intertwine the center chain and its isogeny by \eqref{w:intertwine}.
On the direct quotient \eqref{w:directmark} intertwines the two
external permutations at this very embedding. Use the single
replication level of \eqref{f:limits} for both changes and every
occurrence of the transitions. The two middle-mode presentations
there have identical matrices
in their transported coordinates by \Cref{w:sheets,w:transport}.
Use the same mode ordering and the same stationary roots on
consecutive transitions. By \eqref{f:marklaw} the interior changes
cancel. The resulting wire change on the first block acts by
the stationary torus change on the $S$ factor, with the internal
basis transported. On the direct block it acts by the path and
torus changes together, by the identity on witnesses, and by
the corresponding translation on the outputs. On ordinary scalar
tables it acts by the same output change with the same input
marking. The label action is the inverse transpose. This argument
requires equalities for the ordinary formulas only. An extra
protected column need not occur in the common system.

All reductions and the subgroups of multiples of $\ell^j$ are
preserved, since the formulas descend from the same upper level.
In particular they respect the shifted band and its kernel.
On the diagonal the induced change agrees with the direct block.
The path substitutions restrict from the same full list of
endpoints to each $I$, hence commute with summing the polynomials
after restriction to total degree. Thus the two preimage
constructions and subsequent evaluations use the external
coordinates throughout. On $V$ the new polynomial is
$P(T+w_{{\rm rel},\nu})$ in the notation of \Cref{a:eval}.
For the segment tests this only identifies the kernel modulo the
width of the segment. It sends the common segment evaluation kernel
to the kernel of the arc constant term. No simultaneous change for
distinct $\nu$ is asserted.

Here is why equality of the two receiving readings follows without
asking for the change of markings as a tested arrow. Write $\rho$
for the wire isomorphism and $K_b,K_a=\rho K_b$ for corresponding
subgroups. In set sections of the label quotient their coordinates
are related by
\[
        (q,z)\longmapsto
        \big(u(q),\,v(z)+\rho^{-\mathsf T}\sigma_b(q)
                                      -\sigma_a(u(q))\big)
\]
where $u,v$ are the induced isomorphisms on quotient and kernel.
The last difference is in the kernel. The product in \eqref{f:ray}
is carried to its counterpart since the hotter quotient controls
this kernel permutation. The operands have been identified on
the same level up to common spectators. Distances to corresponding
templates consequently agree in \eqref{f:limits} at every fixed
integer time. Only afterwards take the Busemann limit. This uses
the two separate lists of controls, each selected under its own
law.

In particular the common preimage $K_0^{\rm ext}$ is carried to the
arc preimage. The common two-sided comparison gives
\[
        |Y^{\rm ext}_{a,p}|_{K_{0,a}^{\rm ext}}
       =|Y^{\rm ext}_{b,p}|_{K_{0,b}^{\rm ext}}=\kappa_0
\]
by \eqref{f:kappa}. For every common $K_{1,S'}$ paired with
this $\nu$ the same argument transfers its value to its actual
image subgroup. With a different index the evaluation would
in general be translated by the difference of two offsets.
For the arc-only matching at $V_-$ we have just the lower bound
on the first term in \eqref{f:two}, but we now subtract the
\emph{same} $\kappa_0$ on both sides. We obtain
\begin{equation}\label{f:arctransfer}
       |L_{\mathcal D}^{(\nu)}(V_-)|\ge
                                  |L_{a,\mathcal D}(V_-)|.
\end{equation}

\subsection{The output at zero input}\label{f:zeroout}

For $D_*$ first prepare its split reference as the product of
all the independent inputs $U_*$ and a separate deep output $O_0$.
Here $U_*$ denotes the input object, no longer the recentering
width. Both have undergone their own preliminary Kummer changes.
Reserve separate subslots for these two lists and for a fresh mode
origin in each complete auxiliary block. Use one copy of the block
for the input and another for the output. Interchanging the two
corresponding output subslots brings the input and output to the
same block with all other subslots in the reference state. If
further input blocks are needed repeat this operation. Each
interchange fixes the product of the references, and the prescribed
two-placement tests justify changing the placement of a full operand.
The terminal transition $T_*$ acts on this product with its fresh
mode, extended by identities. It is isometric in the block limit by
the two norm bounds. Define the actual receiving $D_*$ by applying
this very transition to the padded reference product. This gives
the same operand in the block limit, including the prescribed
permutations and extension of the mode register. No geometric
approximation at $p$ is used here.

By \Cref{f:gatebounds,w:zero}, $T_*$ fixes the static reading
with hotter output and colder input in the complex limit, and
\eqref{f:comparison} transfers its vanishing displacement to $p$.
Thus for each fixed positive integer $j$ the distances of $D_*$
and $U_*\otimes O_0$ to $r(j)=c_{U_*,0}\otimes c_{O,j}$
agree in the receiving limit. Indeed the difference is bounded
by the error in the transition and the displacement of $r(j)$.
For the reference the squared distance is
\[
      \widetilde d(U_*,c_{U_*,0})^2+
                         \widetilde d(O_0,c_{O,j})^2 .
\]
Subtract $j^2 L_O$, divide by $2j$ and let $j\to\infty$.
The restriction of $D_*$ to zero input has length $|O_0|=|O|$.
The latter equality uses conservation of total lengths and
\eqref{f:intrinsic}, since the separate deep and terminal outputs
have the same indices and norm. The inclusion of $O$ was an
initial arrow and strictness gives equality. This proves the last
assertion of \Cref{f:transfer}. Together with \eqref{f:full} it
allows all the following calculations to take place inside the
one receiving system for $\nu$.

\section{Evaluation and the length contradiction}\label{f:final}

We finish the proof of \Cref{thm:local}. All uses of order, length
and grading at the receiving place are now inside the systems of
\Cref{f:transfer}. Their capacities are normalized by $\log k$.
The only communication between different indices $\nu$ will be
through the common complex end.

\subsection{Three comparisons of scalar images}\label{f:joint}

Fix $\nu$ and suppress it in the notation. Write
\[
        C=J_{[1]},\qquad T'=J_{[\mathcal T]} .
\]
By \Cref{f:matched,f:transfer} the rank of an ordinary output image
with $s$ rows is precisely $\rho_s=w c_b$ for the corresponding
matrix. Indeed total length is preserved and the restriction to
$\ker Q'$ was among the common tests. For the arc tables the
same kernel length can only increase, giving the upper bound
$\rho_s\le w c_a$ with exact arc jets. In particular
\begin{equation}\label{f:constant}
                 C\le T',\qquad \rho(C)=wR,\quad
                        \rho(T')=wD_{\rm tr}.
\end{equation}
We will prove
\begin{equation}\label{f:cover}
           J_I\le J_{\mathcal D},\qquad
           \rho(J_{\mathcal D}\vee T')\ge wD_{\rm all}.
\end{equation}
The distinction between the two directions of the rank estimates
is essential here.

\paragraph{The same function on both lists.}
For $f\in\mathcal B\cup I_0\mathcal B$ let $P_1,P_2$ be the
output images of $[(1,f)]$ and $\langle(1,f)\rangle$.
The concatenation has $\rho_2(P_1\vee P_2)\le wR$ because the
arc columns agree and span one direction in every jet. The first
projections both have rank $wR$ by \eqref{f:constant} since the
constant column is shared. The projection bound after
\eqref{f:full} forces each pair to have the length of the join.
Thus $P_1=P_2$, and taking second projections gives
$J_{[f]}=J_{\langle f\rangle}$. By \Cref{f:shared}, applied to
$E_{12}^{(f)}$ with its two row projections and its sum arrow,
\[
         J_{[f]}\le J_{\langle f-f^c\rangle}
                              \vee J_{\langle f^c\rangle}.
\]

\paragraph{Removing an equation evaluated on the arc.}
Take the ordinary concatenation of $(m,D_0m)$,
$m\in\mathcal B$, with output image $P$. Its first projection
has rank $wD_{\rm all}$, and its second has rank zero since
$D_0$ vanishes to order at least $R$ at $\theta$. Thus its
second projection equals $O$. For $f\in I_0\mathcal B$ adjoin
$\langle(h_f^c,f^c)\rangle$. At the arc center $D_0$ is invertible,
and the exact pair is $(f^\circ/D_0,f^\circ)$. All columns lie
in the graph of multiplication by $D_0$ on each jet space, so
the enlarged image has relative pair rank at most $wD_{\rm all}$.
The projection bound forces equality with $P$. Consequently
$J_{\langle f^c\rangle}=O$. This proves the first inclusion in
\eqref{f:cover}, since the graph columns $[F\mathcal B]$ are
literally included in both lists.

\paragraph{Filling the transverse coordinates.}
For $m\in\mathcal B_0$, the substitution $m^\circ$ uses only
$U,t$. Thus $\rho(T'\vee J_{\langle m^c\rangle})\le wD_{\rm tr}$
by the arc bound, forcing $J_{\langle m^c\rangle}\le T'$.
It follows that $J_{\mathcal D}\vee T'$ contains the ordinary
output of $\mathcal F\cup\mathcal B_0$. These columns span every
jet at the common center. In fact the graph Jacobian in $Z$
is invertible and the graph equations are independent of the arc
parameter. Eliminate $Z$ formally, then truncate the coefficients
multiplying each graph equation at degree $R-1$. The resulting
columns are exactly among $F\mathcal B$ and the remainder is
spanned by $\mathcal B_0$. The ordinary rank is $wD_{\rm all}$,
proving \eqref{f:cover}.

\subsection{The two bounds from matching}\label{f:bounds}

At the common complex center set
$X=|K_{b,I}(V_H)|$. The kernel of the sum map on $L_{b,I}(V_H)$
is $L_{b,I}(0)$. By \eqref{f:match} its length is at most
\[
          |A_{b,0}|+|D_{b,I}|-|J_{b,I}|
                     =z_*+B_I-w c_b(I).
\]
Subtracting this from the lower bound of \Cref{f:matched} gives
\begin{equation}\label{f:X}
        X\ge Q_h(B_{\rm band}-C'_{\rm lin}d)-wR^h .
\end{equation}

At a receiver let $e_\nu$ denote constant evaluation in the new
coordinates on $V$, so $\ker e_\nu=V_-$. We need the inclusion
$C\le Q_!A_V$. Prove it first at the common complex end. Map
the table $[1]$ with input $x$ and output $Q'$ to the path
$P_\varnothing=x$, auxiliary coefficient
$c_{\varnothing,0,0}=-x$, constant witness
$b_{\varnothing,0,0,0}=x$, and $Q=Q'$, all other entries zero.
The path condition reads $x-x=0$, the witness condition $-x+x=0$,
and the total output condition is exactly that of the table,
$Q'+\Lambda x$. The three constant coordinates have level $R$
in the ordinary flag and norm $k^{m_0}$. Thus the map is a
bounded integral arrow with path sum in $V$ and gives the inclusion.
By \eqref{f:match} this implies the length identity
\[
             |L_1(V)|=|A_V|_{\ker Q}+|D_{[1]}| .
\]
All three terms are prescribed common readings by \Cref{a:tests}
and \eqref{f:two}. Hence the identity holds at the receiver.
There it says $|Q_!A_V\vee C|=|Q_!A_V|$, proving the inclusion
by strictness. This passage uses lengths, with no need to specialize
the map just constructed.

Put $B=(\mathrm{pr}_1)_! L_I(V)$. Then
$Q_!B\le J_I\le J_{\mathcal D}$ by \eqref{f:match} and \eqref{f:cover}.
Matching $B$ with $D_{\mathcal D}$ therefore projects onto $B$,
again by \eqref{f:match}. This proves $K_I(V)\le K_{\mathcal D}(V)$.
For $Z=Q_!A_V\vee J_{\mathcal D}$ we have $Z\wedge T'\ge C$.
Modularity, \eqref{f:constant} and \eqref{f:cover} give
\[
      \rho(Z)\ge w(D_{\rm all}-D_{\rm tr}+R)
                          =w(c_a(\mathcal D_{\rm alg})+R).
\]
Now $|L_{\mathcal D}(V)|=|A_V|+B_{\mathcal D}-\rho(Z)$,
and the common reading yields $|A_V|=z_*+S_b(V)$.
Use \eqref{f:arctransfer}, \Cref{f:matched} and \Cref{f:baseline}
to obtain
\begin{equation}\label{f:Z}
 \begin{split}
 Z_\nu:=|e_{\nu,!}K_I^{(\nu)}(V)|
  &\le |L_{\mathcal D}^{(\nu)}(V)|-|L_{\mathcal D}^{(\nu)}(V_-)|\\
  &\le S_b(V)-S_a(V_-)-wR=B_{\rm band}-wR .
 \end{split}
\end{equation}
In particular no lower estimate on the arc rank of the protected
table, or claim that its intersection with $C$ is just $O$, has
been used.
\subsection{Segments of a single evaluation map}\label{f:segments}

Divide the common digit interval at
\[
     \lfloor(m_0-L_*)\log_\ell k\rfloor,\qquad
     \lceil(m_0+L_*)\log_\ell k\rceil .
\]
In each of the three pieces take consecutive segments of full width
$b_1=\lfloor\eps\log_\ell k\rfloor$ with at most one shorter last
segment. The middle piece has at most $J_{\max}$ segments since
$b_1\ge(\eps/2)\log_\ell k$ eventually. The total number is bounded
at fixed $J,\eps$. If the integer right endpoint is $b$ and a
label segment is $[a,a+m_\tau)$, set $j_\tau=b-a-m_\tau$.
In increasing order of $j_\tau$ these are the wire filtration by
powers of $\ell$, with successive pieces
$\ell^{j_\tau}V/\ell^{j_\tau+m_\tau}V$ on both real copies.

In the common complex system let $K_\tau^b$ be the grading of
$K_{b,I}(V)$ and $K_{\tau,H}^b$ that of $K_{b,I}(V_H)$.
The inclusion on the latter maps to the former, injectively on the
wires by saturation. Put
\[
       Y_\nu=\sum_\tau |(E_\nu^{\oplus2})_!K_\tau^b|
\]
where $E_\nu$ on each piece uses its own width $m_\tau$.
We claim
\begin{equation}\label{f:Y}
  X\le\sum_{\nu\in\mathcal N}Y_\nu+
      2J_{\max}\delta_* Q_h\,\frac{hd}{h+1},
                   \qquad Y_\nu\le Z_\nu .
\end{equation}

For the first inequality, on a central segment the evaluations
restricted to $V_H$ in the common period marking are
\[
          P\longmapsto u_\nu P(v_H+n\ell^{s_\ell} U_H\nu)
                                  \pmod{\ell^{m_\tau}}
\]
with $u_\nu$ a unit, by \eqref{a:newton}. The translation and the
invertible matrix $U_H$ are the same for all $\nu$ and in both real
copies. By \eqref{a:newtonsize}, the capacity of the joint kernel
is at most $2\delta_*Q_h hd/(h+1)$, including the case in which
the step is zero modulo the segment modulus. The factorial terms
there are fixed as $k$ grows. Apply \eqref{f:kernel} and bound the
length of the joint image by the sum of the lengths of the individual
images on $K_\tau^b$. This is where a common translation is needed.
For example, with $h=2,d=1$, unit step and identity matrix, the
three rows at $0,e_1,e_2$ recover the coefficients, whereas giving
row $\nu$ its own translation $-\nu$ would make every row evaluation
at zero.

Here are the two exterior estimates, which prevent multiplying the
error by the entire band width. On the left send $A$ by the path
sum to independent monomial coordinates of norm $k^{m_0}$, with both
levels $N_*=R+2d$. This preserves both flags and has bounded norm
since every path monomial has norm at least $k^{m_0}$. By
\Cref{h:flags} this gives an arrow from the sum image. The map
remains injective on graded $V_H$ wires by saturation. The target
is cold there by \Cref{h:shift} on the centered subgrid of radius
$N_*$. Hence $|K_{\tau,H}^b|=0$. On the right, send a scalar of
norm $k^{m_0}$ and both levels zero just to
$P_\varnothing=x$, all other entries zero, also in the attached
ordinary equation table. This gives an arrow into $L_I(V)$ since
at positive levels the source vanishes. After summation and each
evaluation the map is a unit on the scalar. The source is hot on
the right by the same subgrid bound, so each image is full there.
Their $Q_h$ lengths sum to the entire capacity of the $V_H$ segment.
For both estimates the induced arrows follow by restricting to the
filtration subgroup and then taking the quotient. Summing by
\eqref{f:filtered} proves the first inequality of \eqref{f:Y}.

For the second inequality write $g'=g\,\mathrm{pr}_1$ on $L_I(V)$.
In its wire set
\begin{align*}
 S_{1,\tau}&=\{g'=\ell^{j_\tau}P'\text{ for some }P'\in V\},\\
 S_{2,\tau}^{(\nu)}&=\{g'=\ell^{j_\tau}P',\
                           E_\nu(P')=0\bmod\ell^{m_\tau}\}.
\end{align*}
Here and in these equations $P'$ includes the two real copies.
Division determines $P'$ to the required precision since
$j_\tau+m_\tau\le b_{I_b}$. By \eqref{f:kernel} the image length
on this piece is exactly
\begin{equation}\label{f:diff}
              |L_I(V)|_{S_{1,\tau}}-
                         |L_I(V)|_{S_{2,\tau}^{(\nu)}}.
\end{equation}
Indeed the subgroup $\ker g'$ is subtracted from both terms in
taking its image, and the next filtration subgroup is likewise
subtracted from both upon grading. These two readings have been
transferred by \eqref{f:two} and \Cref{f:change}. At receiver $\nu$
they are the two readings for the constant coefficient $e_\nu$
in the new coordinates. This is an equality of lengths on the
actual image subgroups, using $m_\tau\le b_1$. Thus
\[
     Y_\nu=\sum_\tau
        |(\operatorname{gr}_\tau e_\nu)_!K_\tau^{(\nu)}|
        \le |e_{\nu,!}K_I^{(\nu)}(V)|=Z_\nu
\]
by \eqref{f:filtered}. In particular the individual pieces are
charged to a single filtered map at that receiver.

\subsection{Conclusion of finite-place separation}

\begin{proof}[Completion of the proof of \Cref{thm:local}]
Start with the group $U_0$ of \Cref{a:small}. If the prohibited
sequence exists for some $U\le U_0$, retain its fixed field,
generators and constants. The integral lift \Cref{a:lift} and
the moving family of \Cref{a:family,a:rank} give $1\le r<h\le D$.
The choices in \Cref{a:scales} and the construction of
\Cref{a:sample,f:selection} give one common system and the
indicated receiving systems. They use the same $w\ge w_*>0$,
$B_{\rm band}$, $R,d$ and $\delta_*$. Combining
\eqref{f:X}, \eqref{f:Z} and \eqref{f:Y}, canceling
$Q_h B_{\rm band}$ and dividing by $Q_h$ yields
\[
            wR\le C'_{\rm lin}d+\frac{wR^h}{Q_h}
                         +2J_{\max}\delta_*\frac{hd}{h+1}.
\]
The first term is strictly less than $wR/8$ since
$d\le cR$ and $c=w_*/(8(C'_{\rm lin}+1))$. The second is
at most $wh!(2/c)^h\le wR/8$ since
$d\ge cR/2$ and $Q_h\ge d^h/h!$. The last is at most
$2J_{\max}\delta_*cR\le wR/8$. This is impossible.
\end{proof}

\Needspace{27\baselineskip}
\section{Concluding remarks}

The exceptional case has a uniform feature. The two orders used in
\Cref{g:reverse} protect a dense translate of the prime-to-$ab$
torsion even at the primes dividing $ab$. In the other direction
the argument establishes non-density without determining the closed
exceptional set. Two quantitative questions are to bound the degrees
of its components for specified data and to make the separation in
\Cref{thm:local} effective. The latter would require controlling the
selection of scales as well as the comparison at a given scale.

\section*{Revision and use of AI}
\addcontentsline{toc}{section}{Revision and use of AI}
The earlier version was withdrawn. In particular the argument for
an orbit direction and the passage from individual comparisons to
a simultaneous measurement required replacement. The present proof
uses a decomposition into conditional distributions, a common height
through the quotient argument, and a single realization for each
finite family of local comparisons. It separates the two
integral presentations of the polynomial spaces. For the direct
Hodge systems it fixes lattice indices before choosing the
auxiliary prime. For the moving systems it computes the kernel
length in passing to a subquotient. It also gives the common-band
restriction in the Smith calculation and the order of the
probability and determinant estimates.

AI systems were used extensively in developing mathematical arguments,
checking intermediate claims, preparing this text and revising it.
The cited preprints on arithmetic tensor geometry are used for the
results specified in the text. The checks on this manuscript are
informal. They do not constitute external peer review or a
proof-assistant verification of the results here.

\Needspace{12\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{References}
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\end{document}